\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Between Walls of Any Two Temperatures, a Planar Hard-Sphere Boltzmann Gas Stays Bounded Forever and Forgets How Large It Started},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Meq}{\mathcal{M}}
\newcommand{\eps}{\varepsilon}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Hard-sphere gases between any two walls]{Between Walls of Any Two Temperatures, a Planar Hard-Sphere Boltzmann Gas Stays Bounded Forever and Forgets How Large It Started}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25780638}{December 30, 2026, 06:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JRBFH.JVZRW}{mathpreprints.org/JRBFH.JVZRW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Does a gas between two walls of different temperatures stay bounded for all time, and does it reach a steady state from every initial state? We study the hard-sphere Boltzmann equation between two parallel walls that reflect particles diffusely. The walls may have any two temperatures and slide parallel to themselves with any two constant velocities. The data depend on one space variable and on all three velocity variables. They are nonnegative and bounded, with velocity decay of order greater than six, but may be large and discontinuous. If the walls are different, the relative entropy need not decrease, and the usual argument gives no uniform bound. We prove that all solutions with the same mass enter one ball: after some time the weighted supremum norm is at most a constant that depends only on the mass, the walls and the order of the decay. For any two walls and every mass we construct a steady state, and between walls at rest it carries heat from the hot one to the cold one. If the walls are nearly equal, where the condition depends only on the mass and the decay, it is the only one with the given mass and decay, and every solution with this mass converges to it exponentially fast, whatever the size of the data. The same is true for any two walls if the mass is below a number that depends only on the walls and on the decay. We extend this to walls that reflect a part of the gas, but not all of it, as a mirror, and in part to walls that change with time. To our knowledge, for the nonlinear Boltzmann equation between diffusely reflecting walls that are not nearly equal, no bound for the energy uniform in time was known for general large data. We also treat hard spheres in two other settings. The first is a rarefied gas in a bounded container in three dimensions with diffusely reflecting walls, for example a box whose faces have different temperatures: for every bound on the data, if the mass is small, depending on this bound, all solutions with the same mass and bound approach one final state exponentially fast. For a class of smooth containers and between two plates Maslova solved the stationary problem for a rarefied gas in 1977, with a given flux at the walls. The second is empty space, without walls: a plane layer of gas with finite mass and energy never becomes free. Almost every particle collides again and again, and these collisions cool the gas to temperature zero in a time average.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JRBFH.JVZRW}{mathpreprints.org/JRBFH.JVZRW} and \href{https://github.com/david44hello/paper_hard_sphere_gas_between_walls/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 06:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25780638}{doi:10.5281/zenodo.25780638} (latest \href{https://doi.org/10.5281/zenodo.25780637}{25780637}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_sphere_gas_between_walls/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hard_sphere_gas_between_walls/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

What becomes of a gas after a long time? If its walls have one temperature and are at rest, one expects equilibrium. We study hard-sphere gases for which, in general, no equilibrium is waiting. Part~\ref{part:walls}, the main part, is about a gas between two parallel walls that may have any two temperatures and slide with any two velocities. Part~\ref{part:container} is about a rarefied gas in a container, for example a box whose six faces have different temperatures. Part~\ref{part:space} is about a cloud of gas in empty space, without walls. In Parts~\ref{part:walls} and~\ref{part:space} the gas varies in one direction, its velocities have three components, and the data may be large. In Part~\ref{part:container} the gas varies in all three directions, and its total mass is small, depending on a bound for the data.

A gas between two parallel walls does not reach equilibrium if the walls have different temperatures, or if one of them slides along the other one. Heat and momentum flow from wall to wall, and after a long time one expects a steady state. These are the basic examples of nonequilibrium steady states in kinetic theory: the flow of heat between two plates and the Couette flow. Two questions suggest themselves. Does the gas stay bounded for all time, however large it is at the beginning, however different the two temperatures are and however fast the walls move? And does it approach a steady state from \emph{any} initial state? If the walls have the same temperature and velocity, the relative entropy decreases, and this is the first step to an answer. If they are different, the relative entropy need not decrease. For example, if the gas starts with the Maxwellian of one of the walls, its entropy relative to this Maxwellian is zero at the beginning and positive later. The usual argument then gives no bound that is uniform in time. Duan and Wang remark this in \cite{DW} for walls of different temperatures. (The bound for the entropy in Theorem~\ref{thm:entropy} comes from another argument, in one space dimension.) We answer the first question for hard spheres in a slab and for any two walls. We answer the second one if the walls have nearly the same temperature and velocity, and for any two walls if the gas is rarefied. The Boltzmann equation is
\[
\partial_tf+v_1\partial_xf=Q(f,f),\qquad 0<x<1,\quad v\in\R^3,
\]
where $x$ is the position between the walls. A particle that hits a wall is emitted again with a random velocity. The density of the emitted gas at the wall is proportional to the Maxwellian with the temperature and the velocity of this wall. This is called diffuse reflection. In Section~\ref{sec:mirror} we also allow that a part of the gas is reflected as by a mirror. The precise setting is in Section~\ref{sub:setting}. We write $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup\ang v^p|g|$, where all suprema are essential suprema, and we consider nonnegative data with positive mass and $\norm{f_0}_p<\infty$ for some $p>6$. They can be large and discontinuous, and they can contain vacuum. The walls have the temperatures $\theta_0,\theta_1>0$, and they move parallel to themselves with the constant velocities $U_0,U_1\in\{0\}\times\R^2$. A constant depends on the walls if it depends on these parameters. Our results on a gas between two walls are the following.
\begin{itemize}
\item \textbf{One bound for all data.} For any two walls there is a number $C_\infty$, which depends only on $p$, on the mass and on the walls, such that every solution satisfies $\norm{f(t)}_p\le C_\infty$ for all $t\ge t_*$. The time $t_*$ depends only on the same numbers and on $\norm{f_0}_p$ (Theorem~\ref{thm:ball}). In particular, the friction at fast walls does not heat the gas without limit. On the way we bound the energy and the relative entropy, for all times in terms of the data, and for large times by numbers that do not depend on the data (Theorems~\ref{thm:energy} and~\ref{thm:entropy}). The initial gas disappears: consider the particles that since a given moment did not touch a wall and did not meet, directly or through a chain of collisions, a particle that has touched a wall since then. At late times their mass falls at least by the factor $\frac12$ whenever a certain amount of gas has hit the walls, and this happens again and again (Theorem~\ref{thm:old}).
\item \textbf{A steady state for any two walls.} For every mass there is a steady state $F$ with $\norm F_p<\infty$ for every $p$. If $\norm F_p<\infty$ for some $p>6$, then a steady state $F$ satisfies $\norm F_p\le C_\infty$, with the number $C_\infty$ for this $p$. Let $\frac12\mathfrak q_0$ be the heat that the wall $x=0$ gives to the gas per unit time and $\frac12\mathfrak q_1$ the heat that the wall $x=1$ receives, each in the frame of the wall. If the walls are different, then $\mathfrak q_0/\theta_0<\mathfrak q_1/\theta_1$, which is Clausius's inequality. So heat flows from the hot wall to the cold one if both walls are at rest. If the temperatures are equal and the velocities are not, the gas exerts a force on the walls that has a component opposing their relative motion. If the walls are different, $F$ is not a local equilibrium: at no point $x$ is its velocity distribution a Maxwellian (Theorem~\ref{thm:steady}).
\item \textbf{For nearly equal walls the steady state attracts data of any size.} Let $|\theta_0-\theta_1|\le\Delta_*\theta_1$ and $|U_0-U_1|\le\Delta_*\theta_1^{1/2}$, where $\Delta_*>0$ depends only on $p$ and the mass. Then there is exactly one steady state $\bar F$ with this mass and with finite norm $\norm\cdot_p$. Every solution with $\norm{f_0}_p<\infty$ and this mass converges to it exponentially fast in $\norm\cdot_p$ (Theorem~\ref{thm:all}). So one number $\Delta_*$ is enough for all data. In particular, if the walls have the same temperature and velocity, every solution converges to equilibrium exponentially fast.
\item \textbf{A rarefied gas between any two walls.} For any two walls there is a number $m_*>0$, which depends only on $p$ and on the walls, with the following property. For every mass $0<m_0\le m_*$ there is exactly one steady state $F$ with $\norm F_p<\infty$, and every solution with this mass and with $\norm{f_0}_p<\infty$ converges to $F$ exponentially fast in $\norm\cdot_p$ (Theorem~\ref{thm:rare}). The norm $\norm F_p$ is at most a constant times $m_0$, but the data can be as large as we like. So here too one number is enough for all data. That there is a steady state at large Knudsen numbers, unique in a space whose norm is an integral over the velocity with an exponential weight, and with a given total flux at the walls, is a theorem of Maslova \cite{Mas}. New are the uniqueness among all steady states with the given mass and with finite norm $\norm\cdot_p$, with one number $m_*$, and the convergence for all data. To first order in $m_0$, in an integral norm with a weight, the steady state is the one of a gas without collisions: the gas that moves away from a wall has the Maxwellian distribution of this wall, and the flows of energy and momentum follow the classical laws (Corollary~\ref{cor:freemol}).
\item \textbf{Partly specular walls.} All this remains true for Maxwell's boundary condition, where the wall $i$ reflects the part $1-\alpha_i$ of the gas as a mirror and the rest diffusely, for any two numbers $\alpha_0,\alpha_1\in(0,1]$ (Theorem~\ref{thm:mirror}). The constants and the numbers $\Delta_*$ and $m_*$ then also depend on $\alpha_0$ and $\alpha_1$, and in the last statement on a rarefied gas the gas that moves away from a wall has another distribution, see \eqref{eq:freemirror}.
\item \textbf{Walls that change with time.} The temperatures and the velocities of the walls may also be measurable functions of time with values in a compact set. Then all solutions with the same mass still enter one ball. If the mass is small, depending only on $p$ and on this compact set, there is exactly one solution on the whole time axis that has this mass and is bounded in $\norm\cdot_p$, and every solution with this mass and with $\norm{f_0}_p<\infty$ converges to it exponentially fast (Theorem~\ref{thm:time}). If the walls have a common period, then for \emph{every} mass there is a solution with this period (Theorem~\ref{thm:periodic}), and for small mass it is the one that attracts all solutions with the same mass.
\end{itemize}
The other two parts treat a gas in a container and a gas without walls.
\begin{itemize}
\item \textbf{A rarefied gas in a container.} The walls of a bounded container in $\R^3$ reflect the gas diffusely. If they are at rest, the container can be any bounded Lipschitz domain, for example a box, and their temperature can be any measurable function of the position between two positive numbers. It may also change with time, if it does so continuously, uniformly in time and position. If the total mass is small, depending on a bound for the data in $\norm\cdot_p$, then the solution exists for all time, and all solutions with the same mass and bound approach one and the same final state exponentially fast (Theorem~\ref{h:thm:main}). It is a steady state if the walls do not change with time, and in general it is a solution on the whole time axis. If the boundary is of class $C^1$, the walls may also move along themselves, and their temperature and velocity may change with time in any bounded measurable way, if the temperature has a positive lower bound. The size of the final state is at most a constant times the mass, so the data can be larger by any factor. To first order in the mass, apart from very slow particles, it is the state of a gas without collisions (Theorem~\ref{h:thm:first}). For a class of smooth containers at large Knudsen numbers Maslova \cite{Mas} solved the stationary problem with a given total flux at the boundary in 1977. New are the convergence of all these solutions, the containers with edges, and walls whose changes in time need not be small. Between two parallel walls Theorem~\ref{thm:rare} gives more, because there one number $m_*$ is enough for all data. In a container free flight can focus much of the gas at one point, and in our proof the number depends on the bound for the data.
\item \textbf{A gas cloud in empty space.} A plane layer of gas has finite mass and energy per unit area and expands into empty space. We prove that it never becomes free: a particle that is in the gas at a given time collides again with probability one, and the total number of collisions is infinite (Theorem~\ref{c:thm:cloud}(i)). These collisions cool the gas to temperature zero in the mean: the thermal energy tends to zero in an average over the time intervals $[t,2t]$ (Theorem~\ref{c:thm:cloud}(ii)). This holds for every solution in the sense of Definition~\ref{c:def:sol}, and for a class of bounded data Proposition~\ref{c:prop:exist} gives such a solution. The main tool is the cubic estimate of Part~\ref{part:walls}, here without walls and for all time (Theorem~\ref{c:thm:cubic}). For an expansion with a linear velocity profile, which has infinite mass, we find the order of the cooling rates, with upper and lower bounds (Theorem~\ref{c:thm:haff}). In contrast, clouds in $\R^3$ that are small in a suitable sense do become free \cite{ISh,BGGL}.
\end{itemize}

\subsection{Earlier work on a gas between two walls}
Earlier work on gases in containers is discussed in Section~\ref{h:sub:earlier}, and earlier work on gases that expand into empty space in Sections~\ref{c:sub:fast} and~\ref{c:sub:earlier}.

\emph{Different walls, large data.} Arkeryd and Cercignani \cite{AC} proved the global existence of weak solutions in domains whose walls have different temperatures. For steady states between walls of any two temperatures, Arkeryd and Nouri \cite{AN2} proved the existence of solutions in $L^1$ in a slab. They treat collision kernels $|v-v_*|^\beta b(\vartheta)$ with $0\le\beta<2$ and an integrable function $b$ that is bounded from below by a positive constant. They remark that functions $b$ that are positive almost everywhere, as for hard spheres, can be treated in the same way, and that the Maxwellians at the walls can be replaced by other profiles under suitable conditions. The Maxwellians of moving walls are natural candidates for this remark. For $\beta>0$ they prescribe the integral of $(1+|v|)^\beta f$ in place of the mass. We construct a steady state with a prescribed mass that is bounded and decays faster than every power of the velocity. For the BGK model on an interval, with one velocity variable and for temperatures that are large and far apart, Evans and Menegaki \cite{EM} proved the existence of a steady state. To our knowledge, for the nonlinear Boltzmann equation between diffusely reflecting walls whose temperatures or velocities are not close to each other, no bound for the energy that is uniform in time was known before for general large data.

\emph{Near a steady state.} For small variations of the wall temperature, steady states of the Boltzmann equation in general bounded domains and their stability under small perturbations are due to Esposito, Guo, Kim and Marra \cite{EGKM}, after Guo's work \cite{Guo} on walls of equal temperature. Duan, Huang, Wang and Zhang \cite{DHWZ} treated soft potentials. In their Theorem~1.3 the amplitude of the perturbation may be large if its $L^p$ norm is small and the variation of the temperature is small, depending on the amplitude. They write that it is unclear how to remove this last condition (Remark~1.4(a)). For hard spheres in a slab we do not need such a condition, and we do not assume that the perturbation is small in any norm. Kuo \cite{Kuo} treated a highly rarefied gas with a reflection law of Maxwell's type in an interval and in a disk, for small variations of the wall temperature. For small domains and truncated collision kernels Illner and Struckmeier \cite{IS} proved the existence and uniqueness of steady solutions. Esposito, Lebowitz and Marra \cite{ELM1,ELM2} constructed steady solutions in a slab in the fluid limit, with a force parallel to the walls and in the second paper also with walls of different temperatures that move relative to each other. Duan, Liu, Yang and Zhang \cite{DLYZ} described the steady flow between two walls of slightly different temperatures in the fluid limit, with a jump of the temperature at the walls. Kim and Seo \cite{KS} recently treated the Landau equation with Coulomb interaction, for small variations of the wall temperature and small perturbations. For moving walls, Duan, Liu and Yang \cite{DLY} constructed the plane Couette flow of Maxwell molecules for a small shear rate and proved its stability. Chang and Zhong \cite{CZ} recently studied moving walls with different temperatures in a channel. For hard and soft potentials they construct the steady state and prove its stability under small perturbations with polynomial decay in velocity. The temperature of their walls may vary with the position, and the state may depend on all three space variables, which we do not treat. They solve a closed system for the two boundary fluxes, and our Lemmas~\ref{lem:damped} and~\ref{lem:2source} are closely related to it. Their walls have a small positive relative speed, and for the stability the order of the weight is sufficiently high. We include a proof that contains walls at rest and every weight of order larger than six, because the large data arrive near equilibrium only in such a norm.

\emph{A rarefied gas.} Maslova \cite{Mas} proved in 1977 for hard spheres that at large Knudsen numbers the stationary problem has exactly one solution, for diffusely reflecting walls whose temperature is any measurable function between two positive numbers and whose tangential velocity is bounded, in bounded domains in $\R^3$ whose boundary is of class $C^{1,\alpha}$ and whose boundary points are joined by chains of a bounded number of flights, and between two plates. Uniqueness is stated in a space whose norm is the integral over the velocity of the supremum in $x$ with an exponential weight (in $\R^3$ a polynomial weight is allowed too), and the proof is a contraction argument in a bounded set of this space. Instead of the mass the total flux at the walls is prescribed, see (1.5) there. In three dimensions the formula (3.6) for the flux in this proof is the one for walls at rest. The time-dependent problem is not treated there. Yu \cite{Yu} studied the existence and the stability of the steady state between two plates for large Knudsen numbers by a stochastic method, see also the remarks in \cite{EGKM,DHWZ}.

\emph{Walls that change with time.} For wall temperatures that are periodic in time and close to a constant, Duan, Wang and Zhang \cite{DWZ} constructed periodic solutions in general bounded domains and proved their stability under small perturbations. Duan and Zhang \cite{DZ} studied a plate that moves in its normal direction with a small displacement, speed and acceleration. For the nonlinear Boltzmann equation we do not know of an earlier result on large times in which the changes of the walls are not small.

\emph{Linear models.} If the particles do not collide with each other, large data are not a difficulty, because the equation is linear. For a reflection law of Maxwell's type in an interval and in a disk Kuo \cite{Kuo} proved the convergence of a gas without collisions for any wall temperature between two positive numbers. Bernou proved convergence to the steady state for walls of variable temperature, for a gas without collisions and a reflection law of Cercignani and Lampis \cite{Ber1}, and for linear Boltzmann equations \cite{Ber2}. The second paper makes no assumption on the size of the variation of the temperature.

\emph{Other ways to drive a gas.} Large data are known to converge to a steady state that is not an equilibrium when the gas is heated in its interior. Mischler and Mouhot \cite{MM} proved this for spatially homogeneous granular gases with diffusive heating. For given mass, momentum and initial energy the steady state attracts each set of data whose norm in a weighted $L^1$ space is bounded, if the inelasticity is small, depending on the energy and on this bound. Carlen, Lebowitz and Mouhot \cite{CLM} treated homogeneous gases with Maxwellian collisions in contact with several reservoirs. Evans and Pilakoutas \cite{EP} recently proved exponential convergence on the torus with a thermal bath whose temperature depends on the position, for data that are far from the steady state, if the collisions between the particles are weak compared with those with the bath, depending on a bound for the data. In our problem energy enters only at the walls. In Theorem~\ref{thm:all} the collisions are not weak, and in Theorem~\ref{thm:rare} the condition on the mass does not depend on the data.

\emph{Large data between walls of equal temperature.} Duan and Wang \cite{DW} allow a large amplitude in bounded domains if the data are close to equilibrium in $L^2$. In a slab, weak solutions for large data and their trend to equilibrium were studied by Cercignani and Illner \cite{CI} and by Cercignani \cite{Cer}, and Arkeryd and Nouri \cite{AN} studied the limit of large times. These solutions are not known to be unique or bounded, and we know of no rate for them.

\emph{Large data in one space dimension.} Zhu \cite{Zhu} proved that solutions on the circle that depend on one space variable exist for all time for data of any size, with a bound that grows in time. In \cite{R1} this bound was made uniform in time, and exponential convergence to equilibrium was proved. Part~\ref{part:walls} extends the method of \cite{R1} to walls. On the circle and between equal walls the entropy decreases. What is new is the proof for different walls, where it need not decrease.

To our knowledge, for the nonlinear Boltzmann equation with elastic collisions and a gas that is driven only by diffusely reflecting walls, convergence to a steady state that is not an equilibrium was known before only for data that are close to it, at least in an integral norm. Theorem~\ref{thm:all} gives it for every nonnegative datum with $\norm{f_0}_p<\infty$ and with the given mass, and Theorem~\ref{thm:rare} for any two walls and small mass.

\subsection{Idea of the proof for a gas between two walls}
The ideas of the proofs for the other two gases are in Sections~\ref{h:sub:idea} and~\ref{c:sub:idea}.

\emph{Time is measured by the walls.} We divide time into windows in which the same large amount $\Phi$ of gas hits the walls. We do not know in advance how long a window is. In a very cold gas it can be long.

\emph{The energy.} For a point $x$ let $\zeta(t,x)$ be the momentum of the slow gas to the right of $x$ minus the momentum of the slow gas to the left of $x$. Collisions conserve momentum. The walls push the gas away from them, and so each unit of flux at the walls lowers $\zeta$ along every trajectory by a fixed amount, up to what the particle meets on its way (Lemma~\ref{lem:zeta}). We use $\zeta$ as a weight for the energy of the fast particles. If their energy were still large at the end of a window, they would have met the slow gas many times with a large relative velocity. This is not possible because of a cubic estimate: on every time interval the integral of $|v-w|^3f(v)f(w)$ over $v$, $w$, $x$ and $t$ is at most a constant, which depends only on the mass, times the sum of the energy at the end and of the energy that hits the walls in this time (Proposition~\ref{prop:cubic}). This holds for data of any size and for all walls. For certain bounded kernels and a gas on the whole line, estimates of this kind are due to Cercignani \cite{Cer92,Cer05}, with a functional of Bony \cite{Bony}. For hard spheres we use the weight $e^{-8M(t,x)}$, where $M(t,x)$ is the mass to the right of $x$.

\emph{The entropy.} The relative entropy increases at most by a constant for each unit of gas that hits the walls (Lemma~\ref{lem:Y}). Here the usual argument ends. We show that, as soon as the energy stays below a fixed bound, in each window the entropy falls by one, or that at its end at most one quarter of the entropy at its beginning is left, up to a constant (Proposition~\ref{prop:contr}). So a large entropy does not last. The weight is now the momentum of the \emph{thin} gas, that is, of the gas whose density in phase space is below a large number. Three facts are used.
\begin{itemize}
\item \emph{Dense gas that meets thin gas dissipates entropy.} Pairs of particles whose phase space densities are very different are controlled by the entropy dissipation, also if their relative velocity is small (Lemma~\ref{lem:peaks}).
\item \emph{The momentum of the thin gas is almost conserved,} because collisions that turn thin gas into dense gas, or the reverse, are controlled by the dissipation and by the number of collisions (Lemma~\ref{lem:thinmom}).
\item \emph{A fixed part of the gas that the walls emit is thin,} in the mean over a long window (Proposition~\ref{prop:thin}). It would not help us if the whole flux came in short and very strong bursts. After a collision with the relative velocity $u$ the first component of the velocity is uniformly distributed on an interval of length $|u|$, and this interval contains the first components of the two velocities before the collision. So a function like $\log\frac1{|v_1|}$ grows in a collision at most by a constant in the mean (Lemmas~\ref{lem:pot} and~\ref{lem:balance}). With such functions we show that only a small part of the gas can gather near $v_1=0$, near a wall, or on trajectories that arrive at a wall within a very short time.
\end{itemize}

\emph{From the entropy to the supremum norm.} In \cite{R1} we used time intervals in which little entropy is dissipated. Between different walls such intervals need not exist. We show that a bounded dissipation is enough, because three kinds of collisions are rare: collisions in a short time interval, collisions of fast particles, and collisions of particles at points of high density (Proposition~\ref{prop:rare}). A particle that hits a wall starts again with a value that is proportional to the flux into the wall at this moment, and the constant of proportionality is larger than one in our norm. So we need a bound for this flux at almost every time. It holds because the integral of the gain term over the two velocity components parallel to the walls is at most the square of the density. The relative speed cancels (Proposition~\ref{prop:anyj}).

\emph{Steady states.} For large $\tau$ the solution map $S_\tau$ maps a convex set, which is compact in a weak topology, into itself. This gives solutions that are periodic in time, and every sufficiently large $\tau$ is a period of such a solution, but it does not give a steady state. We use the Leray--Schauder degree instead. We begin with two equal walls, where the Maxwellian is the only steady state, and change the temperature and the velocity of one wall continuously. The one bound for all steady states shows that no solution is lost on the way. The degree needs a compact map. For this we use the following observation: at a point $v$ the gain term $Q^+(h,h)(v)$ is a quadratic form in the integrals of $h$ along the rays from $v$, with the Funk transform as its operator, and this operator is compact. So $Q^+(h,h)(v)$ is continuous under weak-$*$ convergence of functions $h$ with a common bound for $\norm h_p$ (Lemma~\ref{lem:gaincont}). For periodic walls we use the degree in a space of functions that have the period of the walls from the beginning. There the map contains cut-offs, and the main step is to show that fixed points on which a cut-off acts stay away from the solutions (Lemma~\ref{lem:isolated}).

\emph{Nearly equal walls.} After some time every solution is in one ball, which depends only on $p$ and the mass if the units and the frame are such that $\theta_1=1$ and $U_1=0$. So it is enough to consider data from this ball. We compare with two equal walls on a time interval that is long, but does not depend on the difference of the walls. At its end the solution is close to equilibrium. There the linearized equation decays exponentially for perturbations without mass. This gives exponential stability also for the nonlinear equation and for walls that are slightly different.

\emph{A rarefied gas.} If the mass $m_0$ is small, a typical particle flies many times from wall to wall before it collides. The walls act on the time scale one and the collisions on the scale $1/m_0$. But large data can contain very dense gas or gas that is almost at rest, and then this picture is wrong at the beginning. So we first show that $\norm{f(t)}_p$ becomes smaller than a constant that does not depend on the data. We measure time by the walls again, now with much longer windows: along each path that stays between the walls during a whole window the integral of the collision frequency is large. The entropy inequality shows that on the average there are far fewer collisions than hits at the walls, and that strong bursts of the flux are rare. So in most windows the gas that a particle meets comes, up to a small part, directly from a wall and is not dense. Here this part is measured with the relative speed in the direction $x$ as a weight. In such a window the norm falls by a fixed factor. In the other windows the norm can grow, but they are so rare that it falls in the long run (Section~\ref{sub:rarewindows}). After this the density and the flux at the walls become bounded by a constant times $m_0$. If the gas does not collide, the fluxes at the walls solve a renewal equation, and the fluxes of two solutions with the same mass approach each other. So a gas without collisions forgets its initial state. We use this for the difference of two solutions, whose mass is zero, over a fixed time and with a small error due to collisions: the fluxes of the difference become small. Then the loss term makes the difference smaller, by a version of Zhu's inequality for two functions (Lemma~\ref{lem:zhu2}).

\emph{Why may the walls move?} A wall that moves parallel to itself changes the distribution of $v_2$ and $v_3$ in the emitted gas, but not the one of $v_1$. During a free flight the position and the time of arrival of an emitted particle depend only on $v_1$. Where an estimate uses the other two components, it holds uniformly for all walls with parameters in a compact set. The energy that one unit of emitted gas carries is $4\theta_i+|U_i|^2$ in place of $4\theta_i$, and this changes only constants.

\emph{Where do we use the slab?} The weights need the order of the points on a line. The distribution of $v_1$ after a collision is uniform on an interval. The cubic estimate counts how often one particle overtakes another one.

\subsection{Limits of the results}
The limits of the results on the other two gases are in Sections~\ref{h:sub:limits} and~\ref{c:sub:limits}. In Part~\ref{part:walls} the data depend on one space variable. If the walls are not nearly equal and the mass is not small, we do not know whether the steady state is unique, and we do not know whether solutions converge. The numbers $\Delta_*$ and $m_*$ are small. The first one depends on the mass and on $p$, the second one on the walls and on $p$, and both do not depend on the data. The constants in Theorem~\ref{thm:ball} are found by finitely many choices without an argument by compactness, but we do not compute them. The numbers $\Delta_*$, $C$ and $\lambda$ in Theorem~\ref{thm:all} and the number $m_*$ in Theorem~\ref{thm:rare} are not explicit, because parts of the proofs use compactness. The mean free path is fixed, so we say nothing about Fourier's law or about the viscosity in the fluid limit. The walls move only parallel to themselves. For walls that change with time we have convergence only for small mass. For periodic walls and a larger mass we do not know whether the periodic solution is unique. At each wall a positive part of the gas is reflected diffusely.

\subsection{The three parts, and what we use from an earlier paper}
The proofs of the three parts do not depend on each other. Each part has its own notation: the letters for constants, norms, the mass and the walls are explained in each part anew, and the same letter can have different meanings in two parts.

All three parts use estimates from \cite{R1}, which is called the first paper below. Parts~\ref{part:container} and~\ref{part:space} name them where they use them. In Part~\ref{part:walls} we use the regularization in the proof of the entropy inequality (Lemma~3.1), Zhu's inequality with $\eta\in(0,\frac12)$ and Carleman's formula ((3.3) and (3.5)), the argument for almost every starting point in the flux identity (Lemma~3.3), a weighted estimate for differences of solutions (Lemma~5.3), the estimates for the collision operator and for its linearization ((5.1), (5.2) and Section~5.3), in particular the iteration of Duhamel's formula in Lemma~5.6, steps of the construction near equilibrium (Proposition~5.7), the passage from a weaker to a stronger weight (Lemma~5.8 and (6.1)), and two estimates from the construction of solutions ((6.4) and (6.6)). We say in each place what changes at the walls.

\part{A gas between two walls}\label{part:walls}

\section{Setting and tools}\label{sec:tools}

\subsection{The equation and the walls}\label{sub:setting}
Let $0<x<1$ and $v\in\R^3$. We consider $f=f(t,x,v)\ge0$ with
\begin{equation}\label{eq:B}
\partial_tf+v_1\partial_xf=Q(f,f),\qquad f(0)=f_0,
\end{equation}
where, with $u=v-w$,
\[
Q(f,f)=\int_{\R^3\times\Sph}|u|\,(f'f'_*-ff_*)\dd w\dd\sigma,\qquad v'=\tfrac{v+w}2+\tfrac{|u|}2\sigma,\quad w'=\tfrac{v+w}2-\tfrac{|u|}2\sigma,
\]
and $\dd\sigma$ is the uniform probability measure on $\Sph$. We write $f_*=f(t,x,w)$, $f'=f(t,x,v')$, $f'_*=f(t,x,w')$ and $\nu_f(v)=\int|v-w|f_*\dd w$, and $Q^+$ for the gain part of $Q$. The walls $x=0$ and $x=1$ have the temperatures $\theta_0,\theta_1>0$, and they move parallel to themselves with the constant velocities $U_0,U_1\in\{0\}\times\R^2$. For $i=0,1$ let
\[
\mathcal W_i(v)=\frac1{2\pi\theta_i^2}\,e^{-|v-U_i|^2/(2\theta_i)} .
\]
The distribution of $v_1$ does not depend on $U_i$, and
\begin{equation}\label{eq:Mtheta}
\int_{\{v_1>0\}}v_1\mathcal W_i\dd v=1,\qquad e_i:=\int_{\{v_1>0\}}v_1|v|^2\mathcal W_i\dd v=4\theta_i+|U_i|^2 .
\end{equation}
For walls at rest we write $M_\theta(v)=\frac1{2\pi\theta^2}e^{-|v|^2/(2\theta)}$. Let
\[
j_0(t)=\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v,\qquad j_1(t)=\int_{\{v_1>0\}}v_1f(t,1,v)\dd v
\]
be the fluxes that hit the walls. The boundary condition is
\begin{equation}\label{eq:BC}
f(t,0,v)=\mathcal W_0(v)j_0(t)\quad(v_1>0),\qquad f(t,1,v)=\mathcal W_1(v)j_1(t)\quad(v_1<0).
\end{equation}
Let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup_{x,v}\ang v^p|g(x,v)|$, where $p>6$. All suprema over $x$, $v$, $(x,v)$ or $t$ are essential suprema. We do not distinguish functions that agree almost everywhere, at the walls with respect to $|v_1|\dd v\dd t$. Solutions are nonnegative, bounded in $\norm\cdot_p$ on bounded time intervals, absolutely continuous along almost every characteristic up to the walls, and they satisfy \eqref{eq:BC} for almost every $t$. The value at a given time is the one of the representative that is continuous along characteristics, and the values at the walls are its limits there. They satisfy the same bounds as $f$. The net flux of mass through each wall is zero, so the mass $m_0=\int f\dd v\dd x>0$ is conserved.

\emph{There is no assumption on the temperatures and velocities of the walls}, except in Sections~\ref{sec:conv} and~\ref{sec:two}. We say that a number \emph{depends on the walls} if it depends on $\theta_0,\theta_1,U_0,U_1$. The letters $C$ and $c>0$ stand for constants that may change from line to line. In this section they depend only on $p$, on $m_0$ and on the walls, unless another dependence is shown. All constants of this kind can be chosen uniformly if $(m_0,\theta_0,\theta_1)$ is in a compact subset of $(0,\infty)^3$ and $|U_0|,|U_1|$ are bounded.

\emph{Units.} Let $a>0$, $v=a^{1/2}\tilde v$, $t=a^{-1/2}\tilde t$ and $\tilde f=a^{3/2}f$. In the new variables the equation, the interval $0<x<1$ and the mass are the same, the wall temperatures are divided by $a$ and the wall velocities by $a^{1/2}$, and $\norm\cdot_p$ changes at most by a factor that depends on $a$ and $p$.

\emph{Frames.} Let $U\in\{0\}\times\R^2$. Since $f$ depends only on $x$ and not on the other two coordinates in space, the function $f(t,x,v+U)$ is a solution for walls with the velocities $U_0-U$ and $U_1-U$. The norm changes at most by a factor that depends on $|U|$ and $p$. So only the relative velocity $U_0-U_1$ is important, and we may assume that $U_1=0$ if this is convenient.

\subsection{Two properties of collisions}
Let $\varphi$ be a function on $\R^3$ with Lipschitz continuous gradient, and let $L$ be the Lipschitz constant of $\nabla\varphi$. The four velocities of a collision are $V\pm\frac u2$ and $V\pm\frac{|u|}2\sigma$ with $V=\frac{v+w}2$. So
\begin{equation}\label{eq:phi}
|\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w)|\le\tfrac L2|u|^2,\qquad\Bigl|\int\varphi\,Q(f,f)\dd v\Bigr|\le\tfrac L4\int|u|^3ff_*\dd v\dd w .
\end{equation}
The second property is Zhu's inequality \cite[Lemma 4.1]{Zhu}, which we use in the form of \cite[(3.3)]{R1}: there are $\eta\in(0,\frac12)$ and $C_p$ such that for $F=F(v)\ge0$ with $\norm F_p<\infty$
\begin{equation}\label{eq:zhu}
\ang v^pQ^+(F,F)(v)\le\norm F_p\Bigl[(1-\eta)\nu_F(v)+C_p\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|F(w)\dd w\Bigr].
\end{equation}

\subsection{Flux along characteristics}
\begin{lemma}\label{lem:Wflux}
Let $F\ge0$ be a mild solution of $\partial_tF+w_1\partial_yF=q$ for $0<y<1$, with $q$ integrable on bounded time intervals, $\sup_t\int\ang wF\dd w\dd y<\infty$, and locally integrable wall fluxes $\mathcal J_F(t)=\int|w_1|(F(t,0,w)+F(t,1,w))\dd w$. Let $b\in\R$. For almost every $x\in\R$ the following holds for all intervals $I=[t_0,t_1]$
such that $x_t=x+bt\in(0,1)$ for $t_0<t<t_1$.
\begin{itemize}
\item[(i)] The difference between
\[
\int_I\int|w_1-b|F(t,x_t,w)\dd w\dd t\qquad\text{and}\qquad\frac12\int_I\int\mathrm{sgn}(w_1-b)w_1\bigl(F(t,0,w)+F(t,1,w)\bigr)\dd w\dd t
\]
is at most $\sup_I\norm F_{L^1}+\frac12\int_I\norm q_{L^1}\dd t$ in absolute value.
\item[(ii)] For every $\ell\in(0,1]$
\begin{align*}
\int_I\int|w_1-b|F(t,x_t,w)\dd w\dd t\le{}&\sup_{t\in I}\int_{\{|y-x_t|<\ell\}}F\dd w\dd y+\frac{|I|}{2\ell}\sup_I\int|w_1-b|F\dd w\dd y\\
&+\frac12\int_I\mathcal J_F\dd t+\frac12\int_I\norm q_{L^1}\dd t .
\end{align*}
\item[(iii)] Let $F=f$, and let $\varphi$ be a function with $|\varphi|\le C\ang w^2$ and Lipschitz continuous gradient, or a bounded function. Then
\begin{multline}\label{eq:level}
2\int_I\int(w_1-b)\varphi f(t,x_t,w)\dd w\dd t=\int_I\int w_1\varphi\bigl(f(t,0,w)+f(t,1,w)\bigr)\dd w\dd t\\
+\Bigl[\int\mathrm{sgn}(y-x_t)\varphi f(t,y,w)\dd w\dd y\Bigr]_{t=t_0}^{t=t_1}-\int_I\int\mathrm{sgn}(y-x_t)\varphi\,Q(f,f)(t,y,w)\dd w\dd y\dd t .
\end{multline}
\end{itemize}
\end{lemma}
\begin{proof}
Let $\psi(z)=\frac12\mathrm{sgn}(z)$ for (i) and $\psi(z)=\frac12\mathrm{sgn}(z)(1-|z|/\ell)_+$ for (ii). In the sense of distributions $\psi'=\delta_0$ in the first case and $\psi'=\delta_0-\frac1{2\ell}\mathbf 1_{\{|z|<\ell\}}$ in the second one. Differentiate $\int\psi(y-x_t)\,\mathrm{sgn}(w_1-b)F\dd w\dd y$ in time. Transport gives
$\int\psi'(y-x_t)|w_1-b|F$ and the terms $-[\psi(y-x_t)\,\mathrm{sgn}(w_1-b)w_1F]_{y=0}^{y=1}$. In (i) we have $\psi=\frac12$ at $y=1$ and $\psi=-\frac12$ at $y=0$. As in \cite[Lemma 3.3]{R1} this holds for almost every $x$, simultaneously for all intervals with rational end points and all rational $\ell$. Now let $I$ and $\ell$ be arbitrary. Take rational intervals that increase to $I$ and rational numbers that increase to $\ell$. The integrals over time converge, and the suprema over the smaller intervals and strips are at most those in the claim. So the bounds hold for $I$ and $\ell$ too. For (iii) differentiate $\int\mathrm{sgn}(y-x_t)\varphi f\dd w\dd y$. All integrals are finite since $p>6$, and both sides are continuous in the end points of $I$.
\end{proof}
We use this lemma for $F=f\mathbf 1_S$ with a set $S$ of velocities, and for $F=(f-G)_+$ with a function $G=G(w)\ge0$. In both cases $|q|\le|Q(f,f)|$. If we follow a particle with the velocity $v$, we take $b=v_1$, and $S$ may depend measurably on $v$. We apply the lemma for each fixed $v$. By Fubini's theorem the result holds for almost every $(x,v)$. In (iii) the last term is zero if $\varphi$ is a combination of $1$, $w$ and $|w|^2$, since mass, momentum and energy are conserved.

\subsection{Stability in \texorpdfstring{$L^1$}{L1} and local existence}
The following function has the value one for particles that hit a wall and zero for particles that leave it:
\begin{equation}\label{eq:Phi}
\mathsf H(x,v)=(1-x)\mathbf 1_{\{v_1<0\}}+x\mathbf 1_{\{v_1>0\}}\in[0,1],\qquad v_1\partial_x\mathsf H=|v_1| .
\end{equation}
Let $\mathsf b=(\theta_0,\theta_1,U_0,U_1)$ be the parameters of the walls, and let $\mathcal P$ be a compact set of such parameters. In this subsection constants may depend on $\mathcal P$. By $\mathcal W_i'$ we denote the function $\mathcal W_i$ for other parameters $\mathsf b'$.

\begin{lemma}\label{lem:WL1}
Let $h,k\ge0$ be solutions of \eqref{eq:B} on $[0,T]$ with $\norm h_p,\norm k_p\le P$, where $h$ satisfies \eqref{eq:BC} with the parameters $\mathsf b\in\mathcal P$ and $k$ with $\mathsf b'\in\mathcal P$. Then for $t\le T$
\[
\int\ang v^2|h-k|(t)\dd v\dd x\le C(P,T)\Bigl(\int\ang v^2|h-k|(0)\dd v\dd x+|\mathsf b-\mathsf b'|\Bigr).
\]
\end{lemma}
\begin{proof}
Let $\bar e$ be the maximum of $e_0$ and $e_1$ on $\mathcal P$, $d=h-k$ and $X(t)=\int(\ang v^2+\bar e\,\mathsf H)|d|\dd v\dd x$. The collisions contribute at most $CPX$ to $X'$, as in \cite[Lemma 5.3]{R1}, since $\mathsf H$ is bounded. Transport contributes $\bar e\int|v_1||d|\dd v\dd x\le CX$ and the terms at the walls. At $x=0$ these are
\[
\int_{\{v_1>0\}}v_1\ang v^2|d|\dd v-\int_{\{v_1<0\}}|v_1|(\ang v^2+\bar e)|d|\dd v .
\]
For $v_1>0$ we have $|d|\le\mathcal W_0\int_{\{w_1<0\}}|w_1||d|\dd w+CP|\mathcal W_0-\mathcal W_0'|$, and by \eqref{eq:Mtheta} the integral of $v_1\ang v^2\mathcal W_0$ over $\{v_1>0\}$ is $1+e_0\le1+\bar e$. Since $\ang v^2\ge1$, the terms at $x=0$ are at most $CP|\mathsf b-\mathsf b'|$. The wall $x=1$ is similar. Use Gronwall's inequality.
\end{proof}
So solutions are unique.

\begin{lemma}[Local existence]\label{lem:Wloc}
There is $C$, and for every $P\ge1$ there is $\tau=\tau(P)>0$ with the following property. If $f_0\ge0$ is measurable with $\norm{f_0}_p\le P$ and the parameters of the walls are in $\mathcal P$, then \eqref{eq:B}, \eqref{eq:BC} has a solution $f\ge0$ on $[0,\tau]$ with $f(0)=f_0$ and $\norm{f(t)}_p\le CP$.
\end{lemma}
\begin{proof}
\emph{Approximate solutions.} For $\epsilon\in(0,1)$ let $k=k^\epsilon$ solve
\begin{equation}\label{eq:Wdelay}
\partial_tk+v_1\partial_xk+\nu_{k_\epsilon}k=Q^+(k_\epsilon,k_\epsilon),\qquad k(0)=f_0,
\end{equation}
with the boundary condition \eqref{eq:BC}, where $j_0,j_1$ are now the fluxes of $k$ that hit the walls. Here $k_\epsilon(t,x,v)$ is $k(t-\epsilon,x-\epsilon v_1,v)$ for $t\ge\epsilon$ and $f_0(x-tv_1,v)$ for $t<\epsilon$, if the point $x-\min\{t,\epsilon\}v_1$ is between the walls. If it is not, we put $k_\epsilon=0$. On each interval $[i\epsilon,(i+1)\epsilon]$ the function $k_\epsilon$ is known from earlier times, but the fluxes are not. A particle that hits $x=0$ at time $t$ with velocity $v$ started at time zero, or it left $x=1$ at time $t-1/|v_1|$. So
\[
j_0(t)=g_0(t)+\int_{\{v_1\le-1/t\}}|v_1|\mathcal W_1(v)\,e^{-n(t,v)}\,j_1\Bigl(t-\frac1{|v_1|}\Bigr)\dd v ,
\]
where $n\ge0$ is the integral of $\nu_{k_\epsilon}$ along the flight, and $g_0\ge0$ comes from the initial values and from the source $Q^+(k_\epsilon,k_\epsilon)$. The equation for $j_1$ is similar. For $t\le\tau$ the integral of $|v_1|\mathcal W_i$ over $\{v_1\le-1/\tau\}$ is $e^{-1/(2\theta_i\tau^2)}$, and this is at most $\frac12$ for small $\tau$. So the two equations have exactly one bounded solution $(j_0,j_1)$. It is nonnegative, and $\sup j_i\le2\max_i\sup g_i$. This defines $k\ge0$, step by step in $i$.

\emph{Bounds.} Suppose that $\norm{k_\epsilon}_p\le B$ up to some time $t\le\tau$. Then $Q^+(k_\epsilon,k_\epsilon)\le CB^2\ang v^{1-p}$. So $g_i\le C(P+\tau B^2)$, and hence $j_i\le C(P+\tau B^2)$. Along a characteristic $\ang v^pk$ starts with a value that is at most $P$ or, at a wall, at most $Cj_i$. By \eqref{eq:zhu}
\[
\ang v^pk\le C_3(P+\tau B^2)+(1-\eta)B .
\]
Here the last term in \eqref{eq:zhu} is at most $CB^2$ and is part of the first term. Let $B=2C_3P/\eta$, and let $\tau$ be so small that $C_3\tau B^2\le\frac\eta2B$. Then $\norm k_p\le B$ up to the time $t$. By induction on $i$ this holds on $[0,\tau]$.

\emph{Convergence.} If $x-\min\{t,\epsilon\}v_1$ is between the walls, then $|k-k_\epsilon|\le CB^2\min\{\epsilon\ang v,1\}\ang v^{-p}$, as in \cite[(6.4)]{R1}. For given $v$ the set of the other $x$ has measure at most $\min\{1,\epsilon|v_1|\}$, and there $|k-k_\epsilon|\le B\ang v^{-p}$. Since $p>6$, we get $\int\ang v^3|k-k_\epsilon|\dd v\dd x\to0$ as $\epsilon\to0$, uniformly in time. So $k$ solves $\partial_tk+v_1\partial_xk=Q(k,k)+E_\epsilon$, where $\int\ang v^2|E_\epsilon|\dd v\dd x\le CB\int\ang v^3|k-k_\epsilon|\dd v\dd x\to0$. The proof of Lemma~\ref{lem:WL1}, applied to $k^\epsilon$ and $k^{\epsilon'}$ with these errors as sources, shows that $k^\epsilon$ is a Cauchy family in $L^\infty([0,\tau];L^1(\ang v^2\dd v\dd x))$. Let $f$ be the limit. It satisfies $f\ge0$ and $\norm f_p\le B$.

\emph{Boundary values.} Let $d=k^\epsilon-k^{\epsilon'}$, and let $J_d(t)$ be the sum of the fluxes of $|d|$ that hit the two walls. Integrate the equation of $|d|$ against $\mathsf H$. Particles that leave a wall do not contribute, and those that hit it contribute $-J_d$. So
\[
\int_0^\tau J_d\dd t\le C(B)\int_0^\tau\int\ang v|d|\dd v\dd x\dd t+\int_0^\tau\int\bigl(|E_\epsilon|+|E_{\epsilon'}|\bigr)\dd v\dd x\dd t\to0 .
\]
Hence the boundary values of the particles that hit the walls converge in $L^1(|v_1|\dd v\dd t)$, the fluxes converge in $L^1(0,\tau)$, and by \eqref{eq:BC} the boundary values of the emitted particles converge too. Since $\int|Q(k,k)-Q(f,f)|\dd v\dd x\le CB\int\ang v|k-f|\dd v\dd x$, we can pass to the limit in the integrated form of the equation along characteristics that start at time zero or at a wall. So $f$ solves \eqref{eq:B} and \eqref{eq:BC}.
\end{proof}
So a solution can be continued as long as $\norm{f(t)}_p$ stays bounded.

\subsection{A cubic estimate}
Let
\begin{gather*}
j=j_0+j_1,\qquad J(I)=\int_Ij\dd t,\qquad E(t)=\int|v|^2f\dd v\dd x,\qquad z(t)=\int v_1^2f\dd v\dd x,\\
\mathcal C(t)=\int|u|^3ff_*\dd v\dd w\dd x,\qquad\mathcal T(t)=\int|v_1|^3f\dd v\dd x,
\end{gather*}
and let $q(t)$ be the energy that hits the two walls per unit time, that is, the integral of $|v_1||v|^2f$ over the velocities toward the wall, at both walls. By \eqref{eq:Mtheta}
\begin{equation}\label{eq:Ebal}
E'=e_0j_0+e_1j_1-q .
\end{equation}

The next estimate says that collisions with large relative velocity cost energy at the walls. For certain bounded kernels and a gas on the whole line Cercignani \cite{Cer92,Cer05} proved an estimate of this kind, with the functional of Bony \cite{Bony}. For hard spheres we use a weight that depends on the mass to the right of $x$. Let $M(t,x)=\int_x^1\int f\dd v\dd y\in[0,m_0]$ and
\[
U(t)=\int(\max\{v_1,0\})^2e^{-8M}f\dd v\dd x+\int(\min\{v_1,0\})^2e^{-8(m_0-M)}f\dd v\dd x .
\]

\begin{proposition}[Cubic estimate]\label{prop:cubic}
We have $e^{-8m_0}z\le U\le z$, and for every interval $I=[a,b]$
\begin{equation}\label{eq:cubic}
U(b)-U(a)\ge\tfrac1{64}e^{-8m_0}\int_I\mathcal C\dd t-\int_Iq\dd t .
\end{equation}
In particular $\int_I\mathcal C\dd t\le64\,e^{8m_0}\bigl(E(b)+\int_Iq\dd t\bigr)$.
\end{proposition}
\begin{proof}
The net flux of mass through a wall is zero. So $\partial_tM=\int w_1f(t,x,w)\dd w$ and $\partial_xM=-\int f(t,x,w)\dd w$, that is,
\begin{equation}\label{eq:Mtransport}
(\partial_t+v_1\partial_x)e^{-8M}=8e^{-8M}\int(v_1-w_1)f(t,x,w)\dd w .
\end{equation}
Let $h_+(r)=(\max\{r,0\})^2$, and let $U_+$ be the first integral in the definition of $U$. All moments that occur are finite, because $p>6$. The particles that hit the wall $x=1$ lower $U_+$, and the particles that are emitted at $x=0$ raise it. In the interior we exchange $v$ and $w$ and get
\begin{multline}\label{eq:Uplus}
U_+(b)-U_+(a)\ge\frac12\int_I\int e^{-8M}ff_*\bigl[8u_1(h_+(v_1)-h_+(w_1))+|u|D_+\bigr]\dd v\dd w\dd x\dd t\\
-\int_I\int_{\{v_1>0\}}v_1^3f(t,1,v)\dd v\dd t,
\end{multline}
where $D_+=\int(h_+(v_1')+h_+(w_1')-h_+(v_1)-h_+(w_1))\dd\sigma$. Let $V_1=\frac12(v_1+w_1)$ and $G(z)=h_+(V_1+z)+h_+(V_1-z)$. This function is even and convex, and $D_+=\int_0^1G(\frac12|u|r)\dd r-G(\frac12|u_1|)$, because $|\sigma_1|$ is uniformly distributed on $[0,1]$.

\emph{Case 1: $|u|<4|u_1|$.} We may assume $v_1>w_1$. Since $h_+$ does not decrease,
\[
D_+\ge G(0)-G(\tfrac12u_1)=2h_+(V_1)-h_+(v_1)-h_+(w_1)\ge-\bigl(h_+(v_1)-h_+(w_1)\bigr).
\]
So the bracket in \eqref{eq:Uplus} is at least $4u_1(h_+(v_1)-h_+(w_1))\ge0$.

\emph{Case 2: $|u|\ge4|u_1|$.} By Jensen's inequality $D_+\ge G(\frac14|u|)-G(\frac18|u|)\ge\frac18|u|\,G'(\frac18|u|)\ge0$. If $V_1\ge0$, then $G'(z)\ge2z$ for $z\ge0$, and so $D_+\ge\frac1{32}|u|^2$.

Now let $h_-(r)=(\min\{r,0\})^2$, and let $U_-$ be the second integral in the definition of $U$. The reflection $x\mapsto1-x$, $v_1\mapsto-v_1$ gives the same estimates. In Case 1 the sum of the two lower bounds is at least $e^{-8m_0}$ times
\[
4u_1\bigl(v_1|v_1|-w_1|w_1|\bigr)\ge2|u_1|^3\ge\tfrac1{32}|u|^3,
\]
and in Case 2 at least $e^{-8m_0}\frac1{32}|u|^3$, because $V_1\ge0$ or $V_1\le0$. This proves \eqref{eq:cubic}, since the last term in \eqref{eq:Uplus} and its mirror image are at most $\int_Iq\dd t$. The last claim follows from $U\le z\le E$.
\end{proof}

\section{The energy}\label{sec:energy}

In this section and the next one $C,c>0$ depend only on $m_0$ and on the walls, and not on $p$. The numbers $E_*$ and $Y_*$ below can also be chosen uniformly if $(m_0,\theta_0,\theta_1)$ is in a compact subset of $(0,\infty)^3$ and $|U_0|,|U_1|$ are bounded.

\begin{theorem}[Energy]\label{thm:energy}
There is $E_*$, depending only on $m_0$ and on the walls, such that every solution on $[0,\infty)$ satisfies
\[
\sup_{t\ge0}E(t)\le C(1+E(0)),\qquad\limsup_{t\to\infty}E(t)\le E_* .
\]
\end{theorem}

The second theorem says that the gas forgets its initial state. We call a particle \emph{old} at the time $t$ if since the time $a$ it did not touch a wall, and also none of the particles that it met, none of those that these had met before, and so on. The density $f^{\mathrm{old}}\le f$ of the old gas is the smallest nonnegative solution of
\begin{equation}\label{eq:old}
\partial_tB+v_1\partial_xB=Q^+(B,B)-\nu_fB\quad(t>a),\qquad B(a)=f(a),
\end{equation}
that has no emission at the walls. It is the limit of the usual increasing iteration, which starts with $B=0$, and by induction all iterates are at most $f$.

\begin{theorem}[The initial gas disappears]\label{thm:old}
There is $\Phi_1$, depending only on $m_0$ and on the walls, with the following property. If $E\le2E_*$ on $[a,b]$ and $J([a,b])\ge n\Phi_1$ for an integer $n\ge0$, then $\int f^{\mathrm{old}}(b)\dd v\dd x\le2^{-n}m_0$. Moreover, $J([a,\infty))=\infty$ for every solution and every $a$.
\end{theorem}

\subsection{Three functionals}
All differential inequalities in this section are meant in integrated form.
\begin{lemma}\label{lem:H}
There are $c_1,C_1>0$ and a functional $H(t)$ with $\frac12E\le H\le E$ and
\[
H'\le-\mathcal D+C_1j,\qquad\mathcal D=\tfrac12q+c_1(\mathcal T+\mathcal C).
\]
\end{lemma}
\begin{proof}
Let $U$ be the functional in Proposition~\ref{prop:cubic}. So $e^{-8m_0}z\le U\le z$ and $U'\ge\frac1{64}e^{-8m_0}\mathcal C-q$. Let $X_2=\int(x-\frac12)v_1|v_1|f\dd v\dd x$. The gradient of $v_1|v_1|$ has the Lipschitz constant $2$. So by \eqref{eq:phi}
\[
X_2'\ge\mathcal T-\frac12\sum_{i=0,1}\int|v_1|^3f(t,i,v)\dd v-\mathcal C\ge\mathcal T-q-Cj-\mathcal C .
\]
Let $\Psi=X_2+C_2U$ with $C_2=128e^{8m_0}$. Since $|X_2|\le\frac12z$, we have $z\le\Psi\le C_3z$, and $\Psi'\ge\mathcal T+\mathcal C-C(q+j)$. Take $H=E-\kappa\Psi$ with small $\kappa$ and use \eqref{eq:Ebal}.
\end{proof}

For $R\ge1$ let $\phi_R(w)=w_1\chi(|w|/R)$, where $\chi$ is a smooth function with values in $[0,1]$, $\chi=1$ on $[0,1]$ and $\chi=0$ on $[2,\infty)$. Then $|\phi_R|\le2R$, the function $\phi_R$ has a Lipschitz constant that does not depend on $R$, and its gradient has the Lipschitz constant $C/R$. Let
\begin{equation}\label{eq:zeta}
\zeta(t,x)=\int_0^1\!\int\mathrm{sgn}(y-x)\,\phi_R(w)f(t,y,w)\dd w\dd y,\qquad|\zeta|\le2Rm_0 .
\end{equation}
This is the momentum of the slow gas to the right of $x$ minus that of the slow gas to the left. It does not depend on $v$.

\begin{lemma}\label{lem:zeta}
We have
\begin{equation}\label{eq:zetaD}
(\partial_t+v_1\partial_x)\zeta=-P_R(t)+2\int\phi_R(w)(w_1-v_1)f(t,x,w)\dd w+r(t,x),
\end{equation}
where $|r|\le\frac CR\mathcal C(t)$ and $P_R(t)=\sum_{i=0,1}\int w_1\phi_R(w)f(t,i,w)\dd w\ge c_2j(t)$ with $c_2>0$ that does not depend on $R$.
\end{lemma}
\begin{proof}
Transport gives, in the weak sense and with the limits at the walls,
\[
\partial_t\zeta=2\int w_1\phi_Rf(t,x,w)\dd w-P_R(t)+r,\qquad r=\int_0^1\mathrm{sgn}(y-x)\int\phi_RQ(f,f)(t,y,w)\dd w\dd y,
\]
and $\partial_x\zeta=-2\int\phi_Rf(t,x,w)\dd w$. The bound for $r$ is \eqref{eq:phi}. The function $w_1\phi_R(w)$ is nonnegative, and for $|w|\le1\le R$ it is equal to $w_1^2$. So the emitted particles with $|w|\le1$ alone give the lower bound for $P_R$, with a number $c_2$ that does not depend on $R$.
\end{proof}
These formulas hold for almost every $t$ and in the weak sense. We shall use $\zeta$ as a weight. This has two advantages. First, a weight that does not depend on $v$ is not changed by collisions. Second, the term with $P_R$ in \eqref{eq:zetaD} says that each unit of flux at the walls lowers the weight along every trajectory by a fixed amount, up to what the particle meets on its way.

\subsection{Proof of Theorem~\ref{thm:energy}}
\begin{lemma}\label{lem:Efall}
There are $J_0\ge1$ and $C_4$, depending only on $m_0$ and on the walls, such that $J([a,b])=J_0$ implies
\[
H(b)\le\max\bigl\{H(a)-1,\ \tfrac14H(a)+C_4\bigr\}.
\]
\end{lemma}
\begin{proof}
Let $I=[a,b]$, and suppose that $H(b)>H(a)-1$. Then $\int_I\mathcal D\dd t\le1+C_1J_0\le CJ_0$ by Lemma~\ref{lem:H}. Let $\psi\in C^2(\R^3)$ have bounded second derivatives, with $0\le\psi(v)\le|v|^2$, $\psi(v)=0$ for $|v|\le4$ and $\psi(v)\ge\frac12|v|^2$ for $|v|\ge8$. Let $\psi_R(v)=R^2\psi(v/R)$ and $\omega(t)=\int\psi_Rf\dd v\dd x$. Then
\begin{equation}\label{eq:omega}
\omega\le E\le2\omega+64R^2m_0,\qquad\omega(t)\le\omega(s)+CJ_0\quad(a\le s\le t\le b),
\end{equation}
where the second bound follows from \eqref{eq:phi} and \eqref{eq:Mtheta}. Differentiate $\int(2Rm_0+\zeta)\psi_Rf\dd v\dd x$. The weight has values in $[0,4Rm_0]$, so the particles that hit a wall contribute at most zero, the emitted ones at most $CRj$, and the collisions of $\psi_Rf$ at most $CR\,\mathcal C$. In the local term of \eqref{eq:zetaD} we have $|v|\ge4R$ and $|w|\le2R$. So $|v|\le2|u|$ and $\psi_R(v)|\phi_R(w)||w_1-v_1|\le8R|u|^3$. Together
\[
\int_IP_R\,\omega\dd t\le4Rm_0\,\omega(a)+\frac CR\int_I\mathcal C\,\omega\dd t+CR\int_I(\mathcal C+j)\dd t\le\Bigl(4Rm_0+\frac{CJ_0}R\Bigr)(\omega(a)+CJ_0)+CRJ_0 .
\]
By \eqref{eq:omega} the left side is at least $c_2J_0(\omega(b)-CJ_0)$. So
\[
\omega(b)\le C\Bigl(\frac R{J_0}+\frac1R\Bigr)\omega(a)+C(R,J_0).
\]
Choose first $R$ and then $J_0$ so large that the factor is at most $\frac1{16}$. Then $H(b)\le E(b)\le\frac18E(a)+C\le\frac14H(a)+C$.
\end{proof}

\begin{lemma}\label{lem:Jinf}
Every solution on $[0,\infty)$ satisfies $J([a,\infty))=\infty$ for all $a\ge0$.
\end{lemma}
\begin{proof}
Suppose that $J([a,\infty))<\infty$. By Lemma~\ref{lem:H} the integral of $\mathcal D$ over $[a,\infty)$ is finite, and $E$ is bounded. In particular $\int_a^\infty\mathcal T\dd t<\infty$, and $z\le m_0^{1/3}\mathcal T^{2/3}$ by H\"older's inequality. So $z(t_n)\to0$ for a sequence $t_n\to\infty$. On the other hand, the relative entropy $Y$ in Section~\ref{sec:entropy} stays bounded, because by Lemma~\ref{lem:Y} below it grows at most by $CJ([a,\infty))<\infty$. With the bound for $E$ it follows that the functions $f(t_n)$ are uniformly integrable. So there is $\delta>0$ such that at least half of the mass of $f(t_n)$ has $|v_1|\ge\delta$, and $z(t_n)\ge\frac12m_0\delta^2$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:energy}]
By Lemma~\ref{lem:Jinf} there are times $0=t_0<t_1<\dots$ with $J([t_k,t_{k+1}])=J_0$ for all $k$, and $t_k\to\infty$, since $J$ is finite on bounded intervals. Let $H_k=H(t_k)$, and let $C_4\ge2$. By Lemma~\ref{lem:Efall} $H_{k+1}\le\max\{H_k-1,\frac14H_k+C_4\}$. So $H_k\le\max\{H_0,2C_4\}$ for all $k$, and $H_k\le2C_4$ for $k\ge H_0+1$. In between $H$ grows at most by $C_1J_0$. Since $\frac12E\le H\le E$, this proves the theorem with $E_*=2(2C_4+C_1J_0)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:old}}
The second claim is Lemma~\ref{lem:Jinf}. For the first one it is enough to show that the mass $\mu$ of $B=f^{\mathrm{old}}$ falls at least by the factor $\frac12$ if $J([a,b])=\Phi_1$. Indeed, for $a'>a$ the smallest solution of \eqref{eq:old} on $[a',b]$ with the initial value $f^{\mathrm{old}}(a')$ is $f^{\mathrm{old}}$, because a smaller one, joined to $f^{\mathrm{old}}$ on $[a,a']$, would be a smaller solution on $[a,b]$. And below we do not use $B(a)=f(a)$, but only $B\le f$. Let $G=f-B\ge0$. The emitted gas belongs to $G$. Since $\int(Q^+(B,B)-\nu_fB)\dd v=-\int\nu_GB\dd v$, the mass $\mu$ does not increase, and
\begin{equation}\label{eq:once}
\int_a^b\!\int|u|B(v)G(w)\dd v\dd w\dd x\dd t\le\mu(a).
\end{equation}
In words: an old particle meets new gas only once. Let $\zeta_G$ be defined by \eqref{eq:zeta} with $G$ in place of $f$. The proof of Lemma~\ref{lem:zeta} gives \eqref{eq:zetaD} for $\zeta_G$ with $G$ in place of $f$ also in the integral and in $P_R$. The lower bound for $P_R$ is the same, because all emitted particles belong to $G$. The new error is
\[
r=\int_0^1\mathrm{sgn}(y-x)\int\phi_R\bigl[Q(f,f)-Q(B,B)+\nu_GB\bigr]\dd w\dd y,\qquad|r|\le\frac CR\mathcal C+2R\int\nu_GB\dd v\dd y,
\]
since $B\le f$. We have $\int_a^b\mathcal C\dd t\le C\Phi_1$ by Lemma~\ref{lem:H}, because $H\le2E_*$, and here we take $\Phi_1\ge1$. Differentiate $\int(2Rm_0+\zeta_G)B\dd v\dd x$. Collisions contribute at most zero, and so do the walls. The local term is at most $4R\int|u|B(v)G(w)$. With \eqref{eq:once}
\[
\int_a^bP_R\,\mu\dd t\le\Bigl(4Rm_0+4R+2Rm_0+\frac{C\Phi_1}R\Bigr)\mu(a).
\]
The left side is at least $c_2\Phi_1\mu(b)$. Choose $R$ and then $\Phi_1$ large. Then $\mu(b)\le\frac12\mu(a)$.\hfill\qed

\begin{remark}
In Lemma~\ref{lem:Efall} and in the proof that the old gas disappears the size of the data does not matter, and no bound for the entropy or for the density is used. (Only in Lemma~\ref{lem:Jinf} we needed that the entropy is finite.) Old gas can consist of very dense and very cold clouds or of streams of any density. This works because the momentum of the gas is transported through all collisions without loss.
\end{remark}

\section{The entropy}\label{sec:entropy}

Let $\Theta=\max\{\theta_0,\theta_1\}$, $\Meq=m_0(2\pi\Theta)^{-3/2}e^{-|v|^2/(2\Theta)}$, $h=f\log(f/\Meq)-f+\Meq\ge0$ and $Y(t)=\int h\dd v\dd x$. Let
\[
\mathfrak D(t,x)=\frac14\int|u|\,(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}\dd\sigma\dd w\dd v\ge0,\qquad\mathfrak D(t)=\int_0^1\mathfrak D(t,x)\dd x .
\]
Here $(r-s)\log(r/s)$ is zero if $r=s=0$, and it is infinite if exactly one of the two numbers is zero.

\begin{theorem}[Entropy]\label{thm:entropy}
There is $Y_*$, depending only on $m_0$ and on the walls, such that every solution on $[0,\infty)$ satisfies
\[
\sup_{t\ge0}Y(t)\le C(1+Y(0))\qquad\text{and}\qquad Y(t)\le Y_*\quad\text{for all }t\ge t_0,
\]
where the time $t_0$ depends only on $m_0$, on the walls and on $Y(0)$.
\end{theorem}

\begin{lemma}\label{lem:Y}
Let $\chi=\chi(t,x)\ge0$ be bounded on $[a,b]\times[0,1]$, Lipschitz continuous in $x$ with a constant that does not depend on $t$, and absolutely continuous in $t$ with $\sup_x|\partial_t\chi(\cdot,x)|\in L^1(a,b)$. Then
\[
\Bigl[\int\chi h\dd v\dd x\Bigr]_{t=a}^{t=b}+\int_a^b\!\int\chi\,\mathfrak D(t,x)\dd x\dd t\le\int_a^b\!\int h\,(\partial_t+v_1\partial_x)\chi\dd v\dd x\dd t+C\sup\chi\,J([a,b]) .
\]
In particular $Y(b)+\int_a^b\mathfrak D\dd t\le Y(a)+CJ([a,b])$. Here $C$ depends only on the walls, and not on $m_0$.
\end{lemma}
\begin{proof}
As in \cite[Lemma 3.1]{R1} we replace $f$ by $f+\eps\Meq$ in $h$ and in the logarithm and let $\eps\to0$, with Fatou's lemma for the dissipation. The error term there tends to zero also with the bounded weight $\chi$. This weight does not depend on $v$. So for almost every $(t,x)$ we can use the symmetry of the collision integral for the regularized density, and in the limit the collisions contribute $-\chi\,\mathfrak D(t,x)$, or less. Since $\chi$ is Lipschitz continuous in $x$ and absolutely continuous in $t$ with an integrable bound for $\partial_t\chi$, the chain rule for it holds along almost every characteristic. The function $f+\eps\Meq$ does not satisfy the boundary condition. So we first let $\eps\to0$ in the terms at the walls, where $C|v_1|\ang v^{2-p}$ is an integrable majorant on bounded time intervals, and only then use the boundary condition for $f$. Let $\varkappa_0$ be the integral of $v_1\Meq$ over $\{v_1>0\}$. At $x=0$ the contribution of the emitted particles is the integral of $v_1f\log(f/\Meq)$ over $\{v_1>0\}$, that is, $j_0\log j_0$ plus $j_0$ times the integral of $v_1\mathcal W_0\log(\mathcal W_0/\Meq)$. By Jensen's inequality with the probability measure $\varkappa_0^{-1}|v_1|\Meq\dd v$ on $\{v_1<0\}$ the particles that hit the wall contribute at most $-j_0\log(j_0/\varkappa_0)$. The sum is at most
\[
j_0\int_{\{v_1>0\}}v_1\mathcal W_0\log\frac{\varkappa_0\mathcal W_0}\Meq\dd v=Cj_0 ,
\]
and the quotient $\Meq/\varkappa_0$ does not depend on $m_0$. If $j_0=0$, both contributions are zero. The terms $-f+\Meq$ contribute nothing. The weight $\chi(t,0)\ge0$ is the same for both kinds of particles. The wall $x=1$ is similar.
\end{proof}
So the entropy grows at most by a constant for each unit of flux. This estimate alone does not exclude that it grows without end. We have to show that a large entropy does not last.

\subsection{Windows}\label{sub:windows}
From now on we consider only times after which $E\le2E_*$, with $E_*$ from Theorem~\ref{thm:energy}. All intervals below contain only such times. Let $\Phi\ge1$. A \emph{window} is an interval $I=[a,b]$ with $J(I)=\Phi$. It is \emph{fair} if $Y(b)\ge Y(a)-1$. We write $\langle\cdot\rangle$ for the mean over $\sigma$. For a measurable set $X\subset I\times(0,1)$ let
\[
N(X)=\int_X\int|u|ff_*\dd v\dd w\dd x\dd t,\qquad N(I)=N(I\times(0,1)).
\]

\begin{lemma}\label{lem:window}
Let $I$ be a window. Then
\begin{equation}\label{eq:cheap}
\int_I(q+\mathcal T+\mathcal C)\dd t\le C\Phi,\qquad J(I')\le C(1+|I'|)\quad\text{for all intervals }I',
\end{equation}
and $Y(t)\le Y(s)+C\Phi$ for $s\le t$ in $I$. If $I$ is fair, then
\begin{equation}\label{eq:N}
\int_I\mathfrak D\dd t\le C\Phi,\qquad N(I)\le C\Phi .
\end{equation}
Moreover, for all $A\ge2$ and all measurable $X\subset I\times(0,1)$
\begin{equation}\label{eq:exch}
\tfrac12N(X)\le A\int_X\int|v_1-w_1|ff_*\dd v\dd w\dd x\dd t+\frac8{\log A}\int_X\mathfrak D\dd x\dd t .
\end{equation}
\end{lemma}
\begin{proof}
The first bound is Lemma~\ref{lem:H}, since $0\le H\le2E_*$. Collisions conserve momentum, so
\begin{equation}\label{eq:mom}
\frac{\mathrm d}{\mathrm dt}\int\bigl(x-\tfrac12\bigr)v_1f\dd v\dd x=z-\tfrac12(P_0+P_1),\qquad P_i=\int v_1^2f(t,i,v)\dd v\ge cj_i .
\end{equation}
This gives the bound for $J(I')$. The bounds for $Y$ and $\mathfrak D$ follow from Lemma~\ref{lem:Y}.

Now \eqref{eq:exch}. We have $v'-w'=|u|\sigma$ and $\langle|\sigma_1|\rangle=\frac12$. So the left side is the integral of $\langle|v_1'-w_1'|\rangle ff_*$. Where $ff_*\le Af'f'_*$, we replace $ff_*$ by $Af'f'_*$ and exchange incoming and outgoing velocities. Elsewhere $|v_1'-w_1'|\le|u|$ and
\begin{equation}\label{eq:pay}
\mathbf 1_{\{ff_*>Af'f'_*\}}\,ff_*\le\frac2{\log A}(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*} .
\end{equation}

For the bound of $N(I)$ let $K=\int_I\int|u||f'f'_*-ff_*|$. By $(r-s)\log(r/s)\ge2(r-s)^2/(r+s)$ and the Cauchy--Schwarz inequality $K\le2(N(I)\int_I\mathfrak D)^{1/2}$. Differentiate $\frac12\int\mathrm{sgn}(y-x)\,\mathrm{sgn}(w_1-v_1)f(t,x,v)f(t,y,w)$, which is at most $\frac12m_0^2$ in absolute value \cite{Bony}. (Here and below we first replace $\mathrm{sgn}(y-x)$ by a smooth function of $(y-x)/\epsilon$, use Fubini's theorem and the transport in both variables, and let $\epsilon\to0$. The local term converges, because all densities are at most $f$, and translations in $x$ are continuous in $L^1$.) Transport gives the integral of $|v_1-w_1|ff_*$, the walls give at most $2m_0j$, and collisions at most $m_0$ times the integrand of $K$. So $\int_I\int|v_1-w_1|ff_*\le C(\Phi+K)$. With \eqref{eq:exch} for $A=2$ we get $N(I)\le C(\Phi+N(I)^{1/2}\Phi^{1/2})$, hence \eqref{eq:N}.
\end{proof}

No bound contains the length of the window. This is important, because we do not know it yet: if the gas is almost frozen, a window can last very long.

We also need the flux through a level $x$, that is, \eqref{eq:level} with $b=0$.
Let $I'\subset I$ be an interval. For $\varphi=\mathrm{sgn}(w_1)$ and $\varphi=w_1|w_1|$, and for $\varphi=w_1$, where the last term is zero, we get in a fair window for almost every $x$
\begin{equation}\label{eq:levels}
\int_{I'}\!\int(|w_1|+|w_1|^3)f(t,x,w)\dd w\dd t\le C\Phi,\qquad\int_{I'}\!\int w_1^2f(t,x,w)\dd w\dd t\ge c_0J(I')-C .
\end{equation}

\subsection{Potentials}
After a collision $v_1'$ is uniformly distributed on the interval $I_{v,w}$ with center $\frac12(v_1+w_1)$ and length $|u|$. \emph{This interval contains $v_1$ and $w_1$.} So we look for functions whose mean over any interval is not much larger than their smallest value there.

\begin{lemma}\label{lem:pot}
There is an absolute constant $C_0\ge1$ such that each of the following functions $\mathsf w\ge0$ on $\R$ satisfies
\begin{equation}\label{eq:BLO}
\frac1{|\mathcal I|}\int_{\mathcal I}\mathsf w\dd r\le\mathsf w(r_0)+C_0\qquad\text{for all bounded intervals }\mathcal I\text{ and all }r_0\in\mathcal I .
\end{equation}
\begin{itemize}
\item[(i)] $\mathsf w(r)=\log\frac2{g(r)+\delta}$ with $\delta\in(0,1)$ and $g(r)=\min\{|r|,1\}$ or $g(r)=\mathrm{dist}(r,2\mathbb Z)$. Moreover, the left side of \eqref{eq:BLO} is at most $C_0+\log\frac4{\min\{|\mathcal I|,1\}}$.
\item[(ii)] $\mathsf w=\log^+(\mathsf M\mathbf 1_{\mathcal S}/|\mathcal S|)$, where $\mathcal S\subset\R$ is measurable with $0<|\mathcal S|<1$ and $\mathsf Mk(r)$ is the supremum of the means of $|k|$ over all intervals that contain $r$. Moreover, $\mathsf w\le\log\frac1{|\mathcal S|}$, with equality almost everywhere on $\mathcal S$, and $\int_{\R}\mathsf w\dd r\le C_0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $D=\sup_{\mathcal I}g$. We claim that $|\{r\in\mathcal I:g(r)\le sD\}|\le5s|\mathcal I|$ for $0<s\le1$. This is clear for $s\ge\frac12$. Let $s<\frac12$. If $|\mathcal I|\ge1$, use $D\le1$ and count the zeros of $g$. If $|\mathcal I|<1$ and the set is not empty, then $D-sD\le|\mathcal I|$, since $g$ has the Lipschitz constant $1$. So the set lies in an interval of length $2sD\le4s|\mathcal I|$ around the only zero that is close to $\mathcal I$. This proves the claim. So the mean of $\log(D/g)$ over $\mathcal I$ is at most $\int_0^1\min\{\frac1s,5\}\dd s\le3$. Since $\log\frac2{D+\delta}\le\mathsf w(r_0)$ and $\frac{D+\delta}{g+\delta}\le\frac Dg$, this gives \eqref{eq:BLO}. The last claim follows from $D\ge\frac12\min\{|\mathcal I|,1\}$.

(ii) This is a result of Coifman and Rochberg \cite{CR}. We give the short proof. Let $k=\mathsf M\mathbf 1_{\mathcal S}$ and $r_0\in\mathcal I$, and let $3\mathcal I$ be the interval with the same center and three times the length. The weak bound for the maximal function of $\mathcal S\cap3\mathcal I$ gives
\[
\int_{\mathcal I}(\mathsf M\mathbf 1_{\mathcal S\cap3\mathcal I})^{1/2}\dd r\le\int_0^\infty\min\Bigl\{|\mathcal I|,\frac{C|\mathcal S\cap3\mathcal I|}{s^2}\Bigr\}\dd s\le C\bigl(|\mathcal I||\mathcal S\cap3\mathcal I|\bigr)^{1/2}\le C|\mathcal I|k(r_0)^{1/2}.
\]
An interval that meets both $\mathcal I$ and the complement of $3\mathcal I$ has at least the length $|\mathcal I|$, and the interval with the same center and three times the length contains $\mathcal I$. So $\mathsf M\mathbf 1_{\mathcal S\setminus3\mathcal I}\le3k(r_0)$ on $\mathcal I$. Hence the mean of $k^{1/2}$ over $\mathcal I$ is at most $Ck(r_0)^{1/2}$. Since $e^{\mathsf w/2}\le(k/|\mathcal S|)^{1/2}+1$, the mean of $e^{\mathsf w/2}$ is at most $Ce^{\mathsf w(r_0)/2}$, and \eqref{eq:BLO} follows from Jensen's inequality. We have $k\le1$, and $k=1$ almost everywhere on $\mathcal S$. Finally $\int\mathsf w\dd r=\int_0^\infty|\{k>e^s|\mathcal S|\}|\dd s\le\int_0^\infty Ce^{-s}\dd s$.
\end{proof}

\subsection{The gas is refreshed}
Let $\eta\in(0,1]$. A collision is \emph{fast} if $|u|\ge\eta$, and \emph{slow} otherwise. At the time $a$ all gas gets the mark \emph{stale}. A particle becomes \emph{fresh} in a fast collision or when it hits a wall. In a slow collision of a stale and a fresh particle one of the two outgoing particles is stale and the other one is fresh, with the obvious symmetric choice. So the stale gas $B$ is the solution of the linear equation
\begin{equation}\label{eq:stale}
\partial_tB+v_1\partial_xB=\int_{\{|u|<\eta\}}|u|(B'f'_*-Bf_*)\dd\sigma\dd w-B\int_{\{|u|\ge\eta\}}|u|f_*\dd w,\qquad B(a)=f(a),
\end{equation}
without emission at the walls. It has exactly one solution with $0\le B\le f$. Indeed, the iteration along characteristics that starts with zero increases and stays below $f$, because $f$ solves the same equation with additional nonnegative sources. The difference of two solutions between $0$ and $f$ is zero, by the balance of its $L^1$ norm. In the same way we construct all marked parts of the gas below. If marked gas that hits a wall is emitted as marked gas, each step of the iteration also solves the linear equations for the fluxes at the walls, as in the proof of Lemma~\ref{lem:Wloc}, and the iterates again increase and stay below $f$. Let $G=f-B$ be the fresh gas, and let $\mu(t)=\int B\dd v\dd x$. It does not increase, and
\begin{equation}\label{eq:Bonce}
\int_a^b\!\int_{\{|u|\ge\eta\}}|u|Bf_*\dd v\dd w\dd x\dd t+(\text{mass of }B\text{ that hits the walls})\le\mu(a)=m_0 .
\end{equation}

\begin{lemma}[Refresh]\label{lem:refresh}
Let $I=[a,b]$ be a fair window. If $t\in I$ and $J([a,t])\ge\frac14\Phi$, then $\mu(t)\le C(\Phi^{-1/2}+\eta)$.
\end{lemma}
\begin{proof}
Let $\rho=\int f\dd v$, let $\sigma_0(t,x)=\int_0^1\mathrm{sgn}(y-x)\rho(t,y)\dd y\in[-m_0,m_0]$, and let $\zeta$ be as in \eqref{eq:zeta}, with $R\ge1$. The net flux of mass through the walls is zero. So $(\partial_t+v_1\partial_x)\sigma_0=2\int(w_1-v_1)f(t,x,w)\dd w$. Let
\[
\chi(t,x,v)=4Rm_0+\zeta(t,x)-\phi_R(v)\sigma_0(t,x)\in[0,8Rm_0].
\]
By Lemma~\ref{lem:zeta}
\begin{equation}\label{eq:quad}
(\partial_t+v_1\partial_x)\chi=-P_R+2\int(\phi_R(w)-\phi_R(v))(w_1-v_1)f(t,x,w)\dd w+r .
\end{equation}
\emph{The integral is now quadratic in $u$ for small $u$}: the integrand is at most $C\min\{|u|^2,R|u|\}f$. Differentiate $\int\chi B\dd v\dd x$. The local term is at most
\[
CR\int_{\{|u|\ge\eta\}}|u|Bf_*\dd v\dd w\dd x+C\eta\int|u|Bf_*\dd v\dd w\dd x .
\]
A slow collision changes $\chi$ at most by $m_0|\phi_R(v')-\phi_R(v)|\le C\eta$. Fast collisions and hits remove stale gas, and the weight is nonnegative. With \eqref{eq:Bonce}, \eqref{eq:N} and $|r|\le\frac CR\mathcal C$
\[
\int_a^tP_R\,\mu\dd s\le CR+\frac{C\Phi}R+C\eta\Phi .
\]
The left side is at least $c_2J([a,t])\mu(t)\ge\frac{c_2}4\Phi\mu(t)$. Take $R=\Phi^{1/2}$.
\end{proof}

\begin{lemma}[Potential]\label{lem:balance}
Let $\mathsf w(t,x,v)\ge0$ be bounded and constant along free flights, where its values at the walls are the limits along the flights, and let $A_0,A_1,A_2\ge0$ be such that for almost all $(t,x,v,w)$
\begin{itemize}
\item[(a)] $\langle\mathsf w(t,x,v')\rangle\le\mathsf w(t,x,v)+A_0$ if $|u|<\eta$,
\item[(b)] $\langle\mathsf w(t,x,v')\rangle\le\min\{\mathsf w(t,x,v),\mathsf w(t,x,w)\}+A_0$ and $\langle\mathsf w(t,x,v')\rangle\le A_1$ if $|u|\ge\eta$,
\item[(c)] the integral of $|v_1|\mathcal W_i\mathsf w$ over the velocities that leave the wall $i$ is at most $A_2$, for $i=0,1$.
\end{itemize}
Then $\int\mathsf wG(t)\dd v\dd x\le2A_0N([a,t])+A_1m_0+A_2J([a,t])$.
\end{lemma}
\begin{proof}
At the time $a$ there is no fresh gas. All emitted gas is fresh, and this gives the last term. Slow collisions contribute $\int_{\{|u|<\eta\}}|u|Gf_*\langle\mathsf w(v')-\mathsf w(v)\rangle\le A_0\int|u|ff_*$. Fast collisions contribute $\int_{\{|u|\ge\eta\}}|u|[ff_*\langle\mathsf w(v')\rangle-Gf_*\mathsf w(v)]$. We exchange $v$ and $w$, use $\langle\mathsf w(v')\rangle=\langle\mathsf w(w')\rangle$, insert $f=B+G$, and use the first bound in (b) for each fresh incoming particle. So the fast collisions contribute at most
\begin{multline*}
\int_{\{|u|\ge\eta\}}|u|\Bigl[A_0ff_*+\tfrac12(Bf_*+B_*f)\langle\mathsf w(v')\rangle\Bigr]\dd v\dd w\dd x\\
\le A_0\int|u|ff_*\dd v\dd w\dd x+A_1\int_{\{|u|\ge\eta\}}|u|Bf_*\dd v\dd w\dd x .
\end{multline*}
Use \eqref{eq:Bonce}.
\end{proof}

\begin{lemma}[The last part of a fair window has bounded length]\label{lem:length}
There is $\Phi_2\ge1$, depending only on $m_0$ and on the walls, such that the following holds for every fair window $I=[a,b]$ with $\Phi\ge\Phi_2$. Let $J([a,a_1])=\frac14\Phi$, $a''=a_1+1$ and $I''=[a'',b]$. Then
\[
J(I'')\ge\tfrac12\Phi\qquad\text{and}\qquad|I''|\le L_0:=e^{C\Phi} .
\]
\end{lemma}
\begin{proof}
The first claim follows from \eqref{eq:cheap}. By Lemma~\ref{lem:refresh} we can fix $\eta$, depending only on $m_0$ and on the walls, such that $\mu\le\frac14m_0$ on $[a_1,b]$ for $\Phi\ge\Phi_2$. Let $\mathsf w=\log\frac2{\min\{|v_1|,1\}+\delta}$ with $\delta\in(0,1)$. This is constant along free flights. Lemma~\ref{lem:pot}(i) shows that we can use Lemma~\ref{lem:balance} with $A_0=C_0$ and $A_1\le C$, and $A_2\le C$ since the density of $v_1$ in the emitted gas is bounded. So $\int\mathsf wG(t)\le C\Phi$. For $|v_1|\le\delta$ we have $\mathsf w\ge\log\frac1\delta$. So at each time in $[a_1,b]$ the mass with $|v_1|\le\delta$ is at most $\frac14m_0+C\Phi/\log\frac1\delta$. Choose $\delta=e^{-C\Phi}$ such that this is at most $\frac12m_0$. Then $z\ge\frac12m_0\delta^2$ on $[a_1,b]$. By \eqref{eq:mom}, $P_i\le C(j_i+q)$ and \eqref{eq:cheap} we have $\int_Iz\dd t\le C\Phi$.
\end{proof}
From now on $\Phi\ge\Phi_2$, and $a_1$, $a''$, $I''$ and $L_0$ are as in this lemma.

\subsection{The layer at a wall}
We need the next two lemmas only at the wall $x=0$. They hold at $x=1$ in the same way.
\begin{lemma}\label{lem:layer}
For every $\varepsilon\in(0,1)$ there is $\Phi_3(\varepsilon)$, and for every $\Phi\ge\Phi_3(\varepsilon)$ there is $d=d(\Phi,\varepsilon)\in(0,\frac18)$, such that in every fair window
\[
\int_0^{4d}\!\int f(t,x,v)\dd v\dd x\le\varepsilon\qquad\text{for all }t\in I'' .
\]
\end{lemma}
\begin{proof}
Fix $t_0\in I''$ and $\delta\in(0,1)$. For $t\le t_0$ let $X=x+(t_0-t)v_1\in\R$. This is constant along free flights. Consider
\[
\mathsf w(t,x,v)=\ell(X),\qquad\ell(r)=\log\frac2{\mathrm{dist}(r,2\mathbb Z)+\delta} .
\]
\emph{This function of $X$ is symmetric about both walls $X=0$ and $X=1$.} By Lemma~\ref{lem:pot} condition (b) of Lemma~\ref{lem:balance}, without the bound $A_1$, and condition (a) hold with $A_0=C_0$ at every time, because $X'$ is uniformly distributed on an interval that contains the values of $X$ of both incoming particles.

\emph{Hits.} Let a particle hit $x=0$ at the time $t_0-s$ with $s>0$. Before the hit $X=-s|v_1|$, and after it $X=sv_1^{\mathrm{new}}$, where the velocity has the distribution $v_1\mathcal W_0\dd v$ on $\{v_1>0\}$. We claim that the mean of $\ell$ after the hit is at most
\begin{equation}\label{eq:hit}
\ell(-s|v_1|)+\log^+|v_1|+C\quad\text{for all }s>0,\qquad\text{and at most }C\text{ for }s\ge1 .
\end{equation}
The density of $r=sv_1^{\mathrm{new}}$ does not depend on $U_0$, and it is $\frac r{\theta_0s^2}e^{-r^2/(2\theta_0s^2)}$. For $s\ge1$ the sum over $k\ge0$ of the maxima of this density on $[k,k+1]$ is at most $C$, and $\ell$ has bounded integral over $[k,k+1]$. For $s<1$ the part with $r>1$ contributes at most $C$, since there the density is at most $Cr^{-3}$. If $r\le1$, then
$\ell(r)=\log\frac2{r+\delta}\le\log\frac2{s+\delta}+\log^+\frac1{v_1^{\mathrm{new}}}$, and the mean of the last term is at most $C$. On the other hand, $\ell(-s|v_1|)\ge\log\frac2{s|v_1|+\delta}\ge\log\frac2{s+\delta}-\log^+|v_1|$. This proves \eqref{eq:hit}. After a hit at $x=1$ we have $X=1-r$ with the same density of $r$, with $\theta_1$ in place of $\theta_0$. It is at most $C$ near odd integers also for small $s$, so the mean of $\ell$ is at most $C$ for all $s>0$.

\emph{Until the time $t_0-1$} we use the marks from above. A fast collision at the time $t_0-s$ with $s\ge1$ makes $X'$ uniform on an interval of length at least $\eta$. So $A_1=C_0+\log\frac4\eta$ by Lemma~\ref{lem:pot}(i), and $A_2\le C$ by \eqref{eq:hit}. By Lemma~\ref{lem:balance} and \eqref{eq:N} the integral of $\mathsf wG$ at the time $t_0-1$ is at most $C(\Phi+\log\frac4\eta)$.

\emph{In the last unit of time} nothing becomes fresh. Let $\tilde B$ be the solution of
\[
\partial_t\tilde B+v_1\partial_x\tilde B=\int|u|(\tilde B'f'_*-\tilde Bf_*)\dd\sigma\dd w\quad\text{on }[t_0-1,t_0],\qquad\tilde B(t_0-1)=B(t_0-1),
\]
where stale gas that hits a wall is emitted as stale gas, with $\mathcal W_i$. Its mass is constant. Then $\tilde G=f-\tilde B\ge0$ solves the same linear equation with the same boundary condition. So each collision raises the integral of $\mathsf w\tilde G$ at most by $C_0$ in the mean, and by \eqref{eq:hit} each hit raises it at most by $C(1+\log^+|v_1|)$. In total this is at most $C(N(I)+\Phi+\int_Iq\dd t)\le C\Phi$.

At the time $t_0$ we have $X=x$, and $\ell(x)\ge\log\frac1\delta$ for $0<x<\delta$. So the mass in $(0,\delta)$ is at most
\[
\mu(t_0-1)+\frac{C(\Phi+\log\frac4\eta)}{\log\frac1\delta}\le C(\Phi^{-1/2}+\eta)+\frac{C(\Phi+\log\frac4\eta)}{\log\frac1\delta},
\]
by Lemma~\ref{lem:refresh}, since $t_0-1\ge a_1$. Choose $\eta$ small and $\Phi$ large, depending on $\varepsilon$, and then $\delta=4d$ small.
\end{proof}

\begin{lemma}\label{lem:layercoll}
Let $\varepsilon\in(0,\frac14)$, and let $d$ be as in Lemma~\ref{lem:layer}. Then $N(I''\times(0,2d))\le C\Phi/\log\frac1\varepsilon$ in every fair window with $\Phi\ge\Phi_3(\varepsilon)$.
\end{lemma}
\begin{proof}
Let $\lambda(x)=1$ for $x\le2d$, $\lambda(x)=0$ for $x\ge4d$, and linear between. Differentiate
\[
\frac12\int\mathrm{sgn}(y-x)\,\mathrm{sgn}(w_1-v_1)\lambda(x)\lambda(y)f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y .
\]
This function is at most $\varepsilon^2$. Transport gives the integral of $\lambda^2|v_1-w_1|ff_*$. All other terms carry the factor $\varepsilon$: the flux at the wall $x=0$ gives at most $2\varepsilon j$, the derivative of $\lambda$ gives at most $\varepsilon\int|v_1||\lambda'(x)|f\dd v\dd x$, and collisions give at most $2\varepsilon\int|u|ff_*$. By \eqref{eq:levels} the integral over $I''$ of these terms is at most $C\varepsilon\Phi$. So
\[
\int_{I''}\int_0^{2d}\!\int|v_1-w_1|ff_*\dd v\dd w\dd x\dd t\le C\varepsilon\Phi .
\]
Insert this in \eqref{eq:exch} with $A=\varepsilon^{-1/2}$.
\end{proof}

\subsection{A fixed part of the flux is not dense}
The gas that the wall $x=0$ emits has a density of the order $j_0(t)$. It would not help us if the whole flux came in bursts with very large $j_0$. The next proposition excludes this.

\begin{proposition}\label{prop:thin}
There are $c_3\in(0,1)$ and $\Phi_4\ge\Phi_2$, depending only on $m_0$ and on the walls, and for every $\Phi\ge\Phi_4$ there is $\Lambda_1(\Phi)$ such that in every fair window with $J(I)=\Phi$
\[
\int_{I''}j_0(t)\,\mathbf 1_{\{j_0(t)\le\Lambda_1\}}\dd t\ge c_3\Phi .
\]
\end{proposition}
\begin{proof}
\emph{(a) Many particles come toward the wall.} By \eqref{eq:levels} and $J(I'')\ge\frac12\Phi$ the integral of $w_1^2f(t,x,w)$ over $w$ and $I''$ is at least $c_5\Phi$ for almost every $x$, for large $\Phi$. The part with $|w_1|>R_3$ is at most $CR_3^{-1}\Phi$. So for large $R_3$ the number of particles that cross the level $x$ with $|w_1|\le R_3$ is at least $\frac{c_5}{2R_3}\Phi$. The net number of all crossings, with any speed, is at most $m_0$, by conservation of mass. So at least $\frac{c_5}{4R_3}\Phi-m_0$ particles cross the level from the right to the left. At most $CR_3^{-2}\Phi$ of them have $|w_1|>R_3$, by \eqref{eq:levels}. We fix $R_3$ so large, depending only on $m_0$ and on the walls, that for large $\Phi$ at least $4c_3\Phi$ particles cross from the right to the left with speed $|w_1|\le R_3$, where $c_3=c_5/(32R_3)$.

Now let $\varepsilon$ be so small that $C/\log\frac1\varepsilon\le c_3$ in Lemma~\ref{lem:layercoll}, let $\Phi\ge\Phi_3(\varepsilon)$, and let $d=d(\Phi,\varepsilon)$. The particles with $|w_1|<\delta_2$ cross the levels $x\in(d,2d)$ at most
\[
\frac1d\int_{I''}\int_{\{|w_1|<\delta_2\}}|w_1|f\dd w\dd x\dd t\le\frac{\delta_2m_0L_0}d
\]
times in the mean over $x$. We choose $\delta_2=\delta_2(\Phi)\in(0,1)$ such that this is at most $1$. Let $\mathcal V=\{v:-R_3\le v_1\le-\delta_2\}$. Then
\begin{equation}\label{eq:cross}
\frac1d\int_d^{2d}\int_{I''}\int_{\mathcal V}|v_1|f(t,x,v)\dd v\dd t\dd x\ge4c_3\Phi-1 .
\end{equation}

\emph{(b) Most of them reach the wall without a collision.} Consider $(t,x,v)$ with $v\in\mathcal V$ and $x\in(d,2d)$. The free flight reaches the wall at the time $\tau=t+x/|v_1|$. If $\tau\le b$, then $f(t,x,v)$ is at most $f(\tau,0,v)$ plus the integral of $\nu_ff$ along the flight. If $\tau>b$, we stop at the time $b$. Multiply by $|v_1|$ and integrate over $t$ and $v$. For almost every $x\in(d,2d)$ the integrals of $\nu_ff$ give at most $N(I''\times(0,2d))\le c_3\Phi$, and the flights with $\tau>b$ give at most $m_0$ in addition, because at the time $b$ they are at the point $x_b=x-(b-t)|v_1|$ with $\dd x_b=|v_1|\dd t$ for fixed $x$ and $v$. Let $\Lambda_1\ge1$ and $\mathcal S=\{t\in I'':j_0(t)>\Lambda_1\}$. Then \eqref{eq:cross} gives
\begin{equation}\label{eq:flights}
\int_{I''\setminus\mathcal S}j_0\dd t\ge3c_3\Phi-1-m_0-\mathcal B,\qquad\mathcal B=\frac1d\int_d^{2d}\int_{I''}\int_{\mathcal V}|v_1|f(t,x,v)\mathbf 1_{\{t+x/|v_1|\in\mathcal S\}}\dd v\dd t\dd x .
\end{equation}
We show that $\mathcal B\le C$ if $\Lambda_1$ is large, depending on $\Phi$. Then the proposition follows for large $\Phi$. We have $|\mathcal S|\le\Phi/\Lambda_1$, so $|\mathcal S|<1$ for large $\Lambda_1$. If $|\mathcal S|=0$, then $\mathcal B=0$. So let $0<|\mathcal S|<1$.

\emph{(c) Stale gas.} We use new marks. They start at the time $a''$, with a number $\eta_1\in(0,\frac14\delta_2]$ in place of $\eta$. Let $B$ be the stale gas and $G$ the fresh gas for these marks. Let $s(r)$ be odd, nondecreasing and smooth, with $s(r)=1$ for $r\ge\delta_2$ and $|s'|\le2/\delta_2$. As in \eqref{eq:level}, now for $B$ and $\varphi=s(w_1)$, we get for almost every $x$
\[
2\int_{I''}\int w_1s(w_1)B(t,x,w)\dd w\dd t\le2m_0+m_0+\frac{2\eta_1}{\delta_2}N(I),
\]
because stale gas that is removed by a hit or by a fast collision is removed only once, and a slow collision changes $s(v_1)$ at most by $2\eta_1/\delta_2$. So for small $\eta_1$ the stale gas contributes at most $2m_0$ to $\mathcal B$.

\emph{(d) Fresh gas.} Fix $t_0\in I''$. We estimate the mass of the fresh gas at the time $t_0$ in the set $\mathcal A$ of all $(x,v)$ with $x\in(d,2d)$, $v\in\mathcal V$ and $t_0+x/|v_1|\in\mathcal S$. Let $\mathsf w_{\mathcal S}$ be the function of Lemma~\ref{lem:pot}(ii), and let $\ell_{\mathcal S}=\log\frac1{|\mathcal S|}$ be its maximum. For $t\in[a'',t_0]$ let $X=x+(t_0-t)v_1$ and
\[
\mathsf w(t,x,v)=\vartheta_1(X)\,\vartheta_2(v_1)\,\mathsf w_{\mathcal S}\Bigl(t_0+\frac X{|v_1|}\Bigr),
\]
and $\mathsf w=0$ if $\vartheta_2(v_1)=0$. Here $\vartheta_1,\vartheta_2$ are Lipschitz continuous with values in $[0,1]$, $\vartheta_1=1$ on $[d,2d]$ with support in $[\frac d2,3d]$, and $\vartheta_2=1$ on $[-R_3,-\delta_2]$ with support in $[-2R_3,-\frac12\delta_2]$. This function is constant along free flights. It is equal to $\ell_{\mathcal S}$ almost everywhere on $\mathcal A$ at the time $t_0$.

The main point is this. Let $(t,x,v)$ be such that $\mathsf w(t,x,v)\ne0$. Then $v_1<0$ and $X\ge\frac d2$, so also $x=X+(t_0-t)|v_1|\ge\frac d2$. \emph{So collisions close to the wall do not matter.} The arrival time is $t_0+X/|v_1|=\tau(v_1)$ with $\tau(r)=t+x/|r|$, and
\begin{equation}\label{eq:jac}
\frac d{8R_3^2}\le|\tau'(r)|=\frac x{r^2}\le\frac4{\delta_2^2}\qquad\text{for }-2R_3\le r\le-\tfrac12\delta_2 .
\end{equation}
For $x<\frac d2$ the function $\mathsf w(t,x,\cdot)$ is zero. So let $x\ge\frac d2$. For a fast collision, $|u|\ge\eta_1$, the mean of $\mathsf w(v')$ is at most
\[
\frac1{\eta_1}\int_{-2R_3}^{-\delta_2/2}\mathsf w_{\mathcal S}(\tau(r))\dd r\le\frac{8R_3^2}{\eta_1d}\int_\R\mathsf w_{\mathcal S}\dd\tau\le C_6=C_6(\Phi,\eta_1).
\]
The particles emitted at $x=0$ have $v_1>0$, so $\mathsf w=0$. For those emitted at $x=1$ the density of $v_1$ is bounded, and the mean of $\mathsf w$ is at most $C$ by \eqref{eq:jac} with $x=1$. Now consider a slow collision at $(t,x)$. If $\mathsf w(t,x,v')\ne0$ for at least one $\sigma$, then $x\ge\frac d2$, and the interval $I_{v,w}$, which has length $|u|<\eta_1\le\frac14\delta_2$, lies in $[-3R_3,-\frac14\delta_2]$. On this interval $|\tau'|$ varies at most by the factor $1+C\eta_1/\delta_2$. So $\tau$ maps the uniform distribution on $I_{v,w}$ to a distribution on an interval with density at most $1+C\eta_1/\delta_2$ times the uniform one. By \eqref{eq:BLO}
\[
\langle\mathsf w_{\mathcal S}(\tau(v_1'))\rangle\le\Bigl(1+\frac{C\eta_1}{\delta_2}\Bigr)\bigl(\mathsf w_{\mathcal S}(\tau(v_1))+C_0\bigr)\le\mathsf w_{\mathcal S}(\tau(v_1))+C+\frac{C\eta_1}{\delta_2}\ell_{\mathcal S}.
\]
The function $r\mapsto\vartheta_1(x+(t_0-t)r)\vartheta_2(r)$ has a Lipschitz constant $C(\Phi)$, since $t_0-t\le L_0$. So
\[
\langle\mathsf w(t,x,v')\rangle\le\mathsf w(t,x,v)+C+C_7\eta_1\ell_{\mathcal S},\qquad C_7=C_7(\Phi).
\]
Lemma~\ref{lem:balance}, applied from the time $a''$ on, with $A_0=C+C_7\eta_1\ell_{\mathcal S}+C_6$ and $A_1=C_6$ (for $|u|\ge\eta_1$ the mean of $\mathsf w(v')$ is at most $C_6$), gives
\[
\int_{\mathcal A}G(t_0)\dd v\dd x\le\frac1{\ell_{\mathcal S}}\int\mathsf wG(t_0)\dd v\dd x\le\frac{C(\Phi,\eta_1)}{\ell_{\mathcal S}}+C(\Phi)\eta_1 .
\]
Multiply by $R_3/d$ and integrate over $t_0\in I''$. So the fresh gas contributes at most
\[
\frac{R_3L_0}d\Bigl(\frac{C(\Phi,\eta_1)}{\ell_{\mathcal S}}+C(\Phi)\eta_1\Bigr)
\]
to $\mathcal B$. We choose first $\eta_1$ small, depending on $\Phi$, and then $\Lambda_1$ large, so that $\ell_{\mathcal S}\ge\log(\Lambda_1/\Phi)$ is large. Then this is at most $1$, and $\mathcal B\le2m_0+1$.
\end{proof}

\subsection{Dense gas that meets thin gas}
The next inequality holds for functions of $v$ alone. It says that pairs of very different density are paid for by the dissipation, also if $|u|$ is small.

\begin{lemma}[Peaks]\label{lem:peaks}
Let $\gamma\in(0,\frac18)$. There is $C_\gamma$ such that for all measurable $f=f(v)\ge0$, for which the right side is finite,
\[
\int|u|ff_*\log^+f\;\mathbf 1_{\{f_*\le f^{1-4\gamma}\}}\dd v\dd w\le C_\gamma\int|u|\Bigl[(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}+ff_*\Bigr]\dd\sigma\dd w\dd v .
\]
\end{lemma}
\begin{proof}
The right side contains the integral of $f\nu_f$. So we may fix $v$ with $0<f(v)<\infty$ and $\nu_f(v)<\infty$. Let $F=f(v)$. We may assume $F\ge F_\gamma$ with $F_\gamma^{2\gamma}\ge2$, because otherwise the logarithm is bounded. For $k\in\mathbb Z$ with $2^k\le F^{1-4\gamma}$ let $W_k=\{w:2^k\le f(w)<2^{k+1},\,f(w)\le F^{1-4\gamma}\}$ and $S_k=\{z:f(z)>F^{1/2-\gamma}2^{k/2}\}$. Let $w\in W_k$. If $v'$ and $w'$ are not in $S_k$, then $f'f'_*\le F^{1-2\gamma}2^k\le F^{-2\gamma}ff_*$, and
\[
(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*}\ge\tfrac12ff_*\cdot2\gamma\log F .
\]
If this happens for a set of $\sigma$ of measure at least $\frac12$, call $w$ normal. The normal $w$ satisfy the claim. For the other $w\in W_k$ the measure of $\{\sigma:v'\in S_k\}$ is at least $\frac14$, because $v'$ and $w'$ change places if $\sigma$ is replaced by $-\sigma$. We have $|v'-v|\le\frac14|u|$ only for a set of measure $\frac1{16}$. So $v'\in S_k$ and $|v'-v|\ge\frac14|u|$ for a set of measure at least $\frac3{16}$. In Carleman's variables $v'$ and $w'$, where $w'$ is in the plane through $v$ that is orthogonal to $v'-v$, we have $|u|\dd\sigma\dd w=C|v'-v|^{-1}\dd w'\dd v'$. Here $|w'-v|\le|u|\le4|v'-v|$, so $w'$ lies in a disc with area $C|v'-v|^2$. Hence the integral of $|u|$ over the $w\in W_k$ that are not normal is at most
\[
C\int_{S_k}|v-z|^{-1}|v-z|^2\dd z\le\frac{C\nu_f(v)}{F^{1/2-\gamma}2^{k/2}} .
\]
So these $w$ contribute at most
\begin{multline*}
F\log F\sum_{2^k\le F^{1-4\gamma}}2^{k+1}\frac{C\nu_f(v)}{F^{1/2-\gamma}2^{k/2}}\le C\nu_f(v)F\log F\cdot F^{-1/2+\gamma+(1-4\gamma)/2}\\
=C\nu_f(v)F^{1-\gamma}\log F\le C_\gamma F\nu_f(v).
\end{multline*}
Integrate over $v$.
\end{proof}

For $\Lambda\ge2$ let $\omega(s)=1$ for $0\le s\le\Lambda$, $\omega(s)=2-\frac{\log s}{\log\Lambda}$ for $\Lambda\le s\le\Lambda^2$ and $\omega(s)=0$ for $s\ge\Lambda^2$. The \emph{thin gas} is $g=f\omega(f)$. We use its momentum as a weight. As in \eqref{eq:zeta}, let
\[
\zeta_g(t,x)=\int_0^1\!\int\mathrm{sgn}(y-x)\phi_R(w)g(t,y,w)\dd w\dd y,\qquad|\zeta_g|\le2Rm_0 .
\]

\begin{lemma}\label{lem:thinmom}
For every $\varepsilon\in(0,1)$ there are $R,\Lambda_2\ge1$, depending only on $\varepsilon$, on $m_0$ and on the walls, such that for all $\Lambda\ge\Lambda_2$
\[
(\partial_t+v_1\partial_x)\zeta_g=-P_g(t)+2\int\phi_R(w)(w_1-v_1)g(t,x,w)\dd w+r_g(t,x),
\]
where $P_g(t)\ge c_2j_0(t)\mathbf 1_{\{j_0(t)\le\Lambda/C_8\}}$ with $C_8=\max\mathcal W_0$, and $\int_I\sup_x|r_g|\dd t\le\varepsilon\Phi$ for every fair window $I$.
\end{lemma}
\begin{proof}
The formula and the bound for $P_g=\sum_i\int w_1\phi_Rg(t,i,w)\dd w$ follow as in Lemma~\ref{lem:zeta}, because $\omega(f)=1$ for the gas that $x=0$ emits at a time with $C_8j_0\le\Lambda$. We have $\partial_tg+v_1\partial_xg=\beta(f)Q(f,f)$ with $\beta(s)=\omega(s)-\frac1{\log\Lambda}\mathbf 1_{\{\Lambda<s<\Lambda^2\}}$. So
\[
\sup_x|r_g|\le\int_0^1\Bigl|\int\phi_R\,\omega(f)Q(f,f)\dd w\Bigr|\dd y+\frac{4R}{\log\Lambda}\int|u|ff_*\dd v\dd w\dd y .
\]
By symmetry the inner integral is $\frac12\int|u|ff_*\langle\Delta\rangle$, where
\[
\Delta=\phi'\omega'+\phi'_*\omega'_*-\phi\,\omega-\phi_*\omega_*,\qquad\phi=\phi_R(v),\ \omega=\omega(f(v)),\ \text{and so on.}
\]
Let $\omega^\circ=\omega((ff_*)^{1/2})$ and $\omega^{\circ\prime}=\omega((f'f'_*)^{1/2})$. Since $\omega$ is monotone, $\omega^\circ$ lies between $\omega$ and $\omega_*$, and $\omega^{\circ\prime}$ lies between $\omega'$ and $\omega'_*$. So
\[
|\Delta|\le|\phi'+\phi'_*-\phi-\phi_*|+4R\bigl(|\omega-\omega_*|+|\omega'-\omega'_*|+|\omega^\circ-\omega^{\circ\prime}|\bigr).
\]
The first term is at most $\frac CR|u|^2$, and by \eqref{eq:cheap} it contributes at most $\frac CR\Phi$. Let $a_1$, $a_2$, $a_3$ be the integrals of $|u|ff_*$ times the other three differences over $I$ and all variables.

\emph{The first difference.} By symmetry let $f_*\le f$. If $\omega\ne\omega_*$, then $f>\Lambda$. If $f_*\ge f^{1-4\gamma}$, then $|\omega-\omega_*|\le8\gamma$. Indeed, for $f\le\Lambda^2$ the difference is at most $4\gamma\frac{\log f}{\log\Lambda}$, and for $f>\Lambda^2$ we have $\omega=0$ and $\omega_*\le2-2(1-4\gamma)$. If $f_*<f^{1-4\gamma}$, use Lemma~\ref{lem:peaks} and $\log f\ge\log\Lambda$. With \eqref{eq:N} we get $a_1\le C\gamma\Phi+C_\gamma\Phi/\log\Lambda$.

\emph{The second difference.} Let $A\ge2$. Where $ff_*\le Af'f'_*$, exchange incoming and outgoing velocities. Elsewhere use \eqref{eq:pay}. So $a_2\le Aa_1+C\Phi/\log A$.

\emph{The third difference.} If the ratio of $ff_*$ and $f'f'_*$ is between $\frac1A$ and $A$, then $|\omega^\circ-\omega^{\circ\prime}|\le\frac{\log A}{2\log\Lambda}$. Elsewhere use \eqref{eq:pay} or the same bound with the roles of the two products exchanged. So $a_3\le C\Phi\bigl(\frac{\log A}{\log\Lambda}+\frac1{\log A}\bigr)$.

Together
\[
\int_I\sup_x|r_g|\dd t\le\frac CR\Phi+CR\Bigl(A\gamma+\frac{AC_\gamma+\log A+1}{\log\Lambda}+\frac1{\log A}\Bigr)\Phi .
\]
Choose first $R$, then $A$, then $\gamma$, then $\Lambda_2$.
\end{proof}

\begin{proposition}\label{prop:contr}
There are $\Phi\ge1$ and $C_9$, depending only on $m_0$ and on the walls, such that for every window $[a,b]$ with $J([a,b])=\Phi$ and $E\le2E_*$
\[
Y(b)\le\max\bigl\{Y(a)-1,\ \tfrac14Y(a)+C_9\bigr\}.
\]
\end{proposition}
\begin{proof}
We may assume that the window is fair. Let $c_3$ and $\Phi_4$ be as in Proposition~\ref{prop:thin}. Take $R$ and $\Lambda_2$ from Lemma~\ref{lem:thinmom} for $\varepsilon=\frac18c_2c_3$, then $\Phi\ge\Phi_4$ with $4Rm_0\le\frac18c_2c_3\Phi$, and then $\Lambda=\max\{\Lambda_2,C_8\Lambda_1(\Phi)\}$. All these numbers depend only on $m_0$ and on the walls, and so we do not show the dependence on them below. Use Lemma~\ref{lem:Y} on $I''=[a'',b]$ with the weight $\chi=2Rm_0+\zeta_g\in[0,4Rm_0]$. Since $g\le\Lambda^2$ and $\phi_R(w)=0$ for $|w|\ge2R$, the integrals of $|\phi_R|g$ and of $|w_1\phi_R|g$ over $w$ are bounded, also at the walls, and $\sup_x|r_g|$ is integrable in time. So $\chi$ has the regularity that is needed. We get
\begin{multline}\label{eq:final}
\int_{I''}P_gY\dd t\le4Rm_0Y(a'')+\int_{I''}\sup_x|r_g|\,Y\dd t\\
+4R\int_{I''}\int_{\{|w|\le2R\}}|u|\,h(t,x,v)g(t,x,w)\dd v\dd w\dd x\dd t+C .
\end{multline}

\emph{The local term is at most $C$, without a factor $Y$.} We have $h\le f\log^+f+C(1+|v|^2)f+\Meq$ and $g\le f$. The term with $\Meq$ gives at most $C|I''|\le CL_0$. If $|v|\ge4R$ and $|w|\le2R$, then $|v|\le2|u|$. So the terms with $(1+|v|^2)f$ give at most $C(N(I)+\int_I\mathcal C\dd t)\le C$. In the term with $f\log^+f$ the part with $f(v)\le\Lambda^4$ gives at most $4\log\Lambda\,N(I)\le C$. If $f(v)>\Lambda^4$ and $g(w)\ne0$, then $f(w)\le\Lambda^2\le f(v)^{1/2}$, and Lemma~\ref{lem:peaks} with $\gamma=\frac1{16}$ and \eqref{eq:N} give at most $C(\int_I\mathfrak D\dd t+N(I))\le C$.

By Lemma~\ref{lem:window} we have $Y(b)-C\le Y(t)\le Y(a)+C$ for $t\in I''$. By Proposition~\ref{prop:thin} and Lemma~\ref{lem:thinmom} the integral of $P_g$ over $I''$ is at least $c_2c_3\Phi$. So \eqref{eq:final} gives, if $Y(b)\ge C$,
\[
c_2c_3\Phi\,(Y(b)-C)\le\bigl(4Rm_0+\tfrac18c_2c_3\Phi\bigr)(Y(a)+C)+C\le\tfrac14c_2c_3\Phi\,(Y(a)+C)+C .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
By Theorem~\ref{thm:energy} there is a time $t_*$ with $E\le2E_*$ on $[t_*,\infty)$. In its proof $t_*$ is reached after a flux of at most $C(1+E(0))$. With the inequality $rs\le r\log r-r+e^s$ for $r=f/\Meq$ and $s=|v|^2/(4\Theta)$ we get $E(0)\le C(1+Y(0))$. So $Y\le C(1+Y(0))$ on $[0,t_*]$, by Lemma~\ref{lem:Y}. After the time $t_*$ we divide the time into windows with the flux $\Phi$ of Proposition~\ref{prop:contr}. This is possible by Lemma~\ref{lem:Jinf}. As in the proof of Theorem~\ref{thm:energy}, the values of $Y$ at the ends of the windows fall below $2C_9$, if $C_9\ge2$, after at most $Y(t_*)+1$ windows, and they stay below. Inside a window $Y$ grows at most by $C$.

It remains to bound the time $t_0$ at which this is reached. We have shown that $J([0,t_0])$ is bounded in terms of $Y(0)$, and so are $Y$, $E$ and, by \eqref{eq:Ebal}, the integral of $q$ over $[0,t_0]$. Hence there is $\delta>0$, depending only on $m_0$, on the walls and on $Y(0)$, such that at every time the mass with $|v_1|\le\delta$ is at most $\frac12m_0$, and $z\ge\frac12m_0\delta^2$. We integrate \eqref{eq:mom} over $[0,t_0]$ and use $P_i\le C(j_i+q)$. This bounds $\int_0^{t_0}z\dd t$, and hence $t_0$.
\end{proof}

\section{From the entropy to the supremum norm}\label{sec:norm}

In this section we bound $m(t)=\norm{f(t)}_p$ for late times. The corresponding proof for a gas without walls in \cite{R1} uses time intervals in which little entropy is dissipated. Here the gas is driven by the walls, and such intervals need not exist. We show that a \emph{bounded} dissipation is enough, because three kinds of collisions are rare: collisions in a short time interval, collisions of fast particles, and collisions of particles at points of high density.

\subsection{Setting}
Let $p>6$, and let $\Theta$, $\Meq$ and $Y(t)$ be as in Section~\ref{sec:entropy}. Let $f$ be a solution of \eqref{eq:B}, \eqref{eq:BC} on a time interval $I_0$ on which
\begin{equation}\label{eq:H1}
Y(t)\le H_1 .
\end{equation}
All time intervals in this section are subsets of $I_0$. The constants $C,c>0$ depend only on $p$, $m_0$, $H_1$ and on the walls. Any other dependence is shown. As usual $\omega(r)\ge0$ stands for functions with $\omega(r)\to0$ as $r\to0$ that depend on the same quantities. They may change from line to line.

For an interval $I$ let $J(I)$, $q(I)$ and $\mathcal C(I)$ be the integrals over $I$ of $j=j_0+j_1$, of the energy $q(t)$ that hits the walls, and of $\mathcal C(t)$ from Section~\ref{sec:energy}. Let
\begin{gather*}
\mathfrak D(I)=\frac14\int_I\int|u|(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*},\\
N(I)=\int_I\int|u|ff_*,\qquad K(I)=\int_I\int|u|\,|f'f'_*-ff_*| ,
\end{gather*}
where $u=v-w$, and the integrals are over $x$, $v$, $w$ and, where primed velocities occur, over $\sigma$ with $\dd\sigma$.

\begin{lemma}\label{lem:basic}
At each time $\int|v|^2f\dd v\dd x\le C$, and $\int_{\mathcal A}f\dd v\dd x\le\omega(|\mathcal A|)$ for $\mathcal A\subset(0,1)\times\R^3$. The integral of $f$ over $\{f>\Lambda\}$ is at most $C/\log\Lambda$ for $\Lambda\ge2$, and $\int v_1^2f\dd v\dd x\ge c$. For each interval $I$
\[
J(I)+q(I)+\mathfrak D(I)+\mathcal C(I)+N(I)+K(I)\le C(1+|I|) .
\]
\end{lemma}
\begin{proof}
The first three claims follow from \eqref{eq:H1}. For the third one note that $\int f|\log f|\dd v\dd x\le C$, because $\int f\log\frac1f$ over $\{f\le1\}$ is bounded by the energy. The mass in $\{|v_1|\le\delta\}$ is at most $\frac12m_0$ for some $\delta\ge c$. This gives the fourth claim. Integrate \eqref{eq:mom} over $I$. Since $P_i\ge cj_i$ there, we get $J(I)\le C(1+|I|)$. By \eqref{eq:Ebal} this bounds $q(I)$, and then \eqref{eq:cubic} bounds $\mathcal C(I)$. The balance of the entropy in Lemma~\ref{lem:Y} bounds $\mathfrak D(I)$. By the Cauchy--Schwarz inequality $K(I)\le2(N(I)\mathfrak D(I))^{1/2}$. The mean of $|v_1'-w_1'|$ over $\sigma$ is $\frac12|v-w|$. So if we exchange the velocities before and after the collision, we get
\[
\tfrac12N(I)\le\int_I\int|v_1-w_1|ff_*\dd v\dd w\dd x\dd t+K(I) .
\]
As in the proof of Lemma~\ref{lem:window} the functional \eqref{eq:signfunctional} below with $\ell=\infty$ bounds the integral on the right, and we get $N(I)\le C(1+J(I)+K(I))$.
\end{proof}

\subsection{Rare collisions}
We use two inequalities. The first one exchanges $|u|$ for $|v_1-w_1|$. Let $\chi=\chi(t,x,v,w)\in[0,1]$ be measurable and $A\ge2$. The mean of $|v_1'-w_1'|$ over $\sigma$ is $\frac12|u|$. We exchange incoming and outgoing velocities and use that $|u|f'f'_*\le\frac{2}{\log A}|u|(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}$ where $f'f'_*>Aff_*$. This gives
\begin{equation}\label{eq:exchange}
\frac12\int_I\int\chi|u|ff_*\le A\int_I\int\chi(t,x,v',w')\,\mathbf 1_{\{f'f'_*\le Aff_*\}}|v_1-w_1|ff_*+\frac{8}{\log A}\,\mathfrak D(I).
\end{equation}

For the second one let $F,G\ge0$ be mild solutions of $\partial_tF+v_1\partial_xF=q_F$ and $\partial_tG+v_1\partial_xG=q_G$ with integrable sources and integrable wall fluxes
\[
\mathcal J_F(t)=\int|v_1|\bigl(F(t,0,v)+F(t,1,v)\bigr)\dd v ,
\]
where we count the particles that hit the walls and those that are emitted. For $0<\ell\le\infty$ let $\mathfrak m_\ell(F)$ be the supremum over $t\in I$ and $x$ of the integral of $F(t)$ over $\{|y-x|<\ell\}$, and $\norm F=\mathfrak m_\infty(F)$. Consider
\begin{equation}\label{eq:signfunctional}
\frac12\int\psi(y-x)\,\mathrm{sgn}(w_1-v_1)\,F(t,x,v)G(t,y,w)\dd v\dd w\dd x\dd y,\qquad\psi(z)=\mathrm{sgn}(z)\Bigl(1-\frac{|z|}\ell\Bigr)_+ .
\end{equation}
Since $\psi'=2\delta_0-\frac1\ell\mathbf 1_{\{|z|<\ell\}}$, its derivative in time contains $\int|v_1-w_1|F(t,x,v)G(t,x,w)$. The other terms come from the walls, from the sources and from the second part of $\psi'$. (As in the proof of Lemma~\ref{lem:window} we first smooth $\psi$. We use this only for functions $F$ and $G$ that are bounded by a multiple of $\ang v^{-p}$ on $I$.) So
\begin{multline}\label{eq:sign}
\int_I\int|v_1-w_1|F(t,x,v)G(t,x,w)\dd v\dd w\dd x\dd t\\
\le\mathfrak m_\ell(G)\Bigl[\norm F+\int_I\bigl(\mathcal J_F+\norm{q_F}_{L^1}\bigr)\dd t\Bigr]+\mathfrak m_\ell(F)\int_I\bigl(\mathcal J_G+\norm{q_G}_{L^1}\bigr)\dd t\\
+\frac{1}{2\ell}\int_I\int_{\{|y-x|<\ell\}}|w_1-v_1|F(t,x,v)G(t,y,w)\dd v\dd w\dd x\dd y\dd t .
\end{multline}

\begin{proposition}[Rare collisions]\label{prop:rare}
Let $T\ge1$. There is a function $\varpi=\varpi_T$ with $\varpi(r)\to0$ as $r\to0$, that depends only on $T$ and on the quantities in \eqref{eq:H1}, such that for every interval $I$ with $|I|\le T$ and for $R,\lambda\ge1$ the following holds.
\begin{itemize}
\item[(i)] $J(I)+N(I)+K(I)\le\varpi(|I|)$.
\item[(ii)] $\displaystyle\int_I\int\mathbf 1_{\{|v|^2+|w|^2\ge R^2\}}|u|ff_*\le\varpi(1/R)$ and $\displaystyle\int_I\int_{\{|v|\ge R\}}|Q(f,f)|\dd v\dd x\dd t\le\varpi(1/R)$.
\item[(iii)] Let $G_\lambda=e^\lambda\Meq^{1/2}$. Then $\displaystyle\int_I\int_{\{f>G_\lambda\}}|Q(f,f)|\dd v\dd x\dd t\le\varpi(1/\lambda)$.
\end{itemize}
\end{proposition}
\begin{proof}
In this proof $C$ may depend on $T$.

(i) For $1<|I|\le T$ this is Lemma~\ref{lem:basic}, with a large number $\varpi(r)$ for $r>1$. Let $|I|\le1$ and $\ell=|I|^{1/2}$. By Lemma~\ref{lem:basic}, $\mathfrak m_\ell(f)\le\omega(\ell)$, if one cuts at $|v|=\ell^{-1/4}$. The last term in \eqref{eq:sign} with $F=G=f$ is at most $C|I|/\ell$. So $\int_I\int|v_1-w_1|ff_*\le\omega(|I|)$. By \eqref{eq:exchange} with $\chi=1$, $N(I)\le2A\,\omega(|I|)+C/\log A$ for every $A\ge2$. For given $\eps>0$ choose first $A$ large and then $|I|$ small. So $N(I)\le\varpi(|I|)$, and $K(I)\le2(N(I)\mathfrak D(I))^{1/2}$. The bound for $J(I)$ follows from \eqref{eq:wallshort} below, whose proof uses only (iii) and Lemma~\ref{lem:basic}.

(ii) The function $\chi=\mathbf 1_{\{|v|^2+|w|^2\ge R^2\}}$ does not change in collisions. By \eqref{eq:exchange} and by symmetry the first integral is at most $C/\log A$ plus $4A$ times
\[
\int_I\int|v_1-w_1|\,g(t,x,v)f(t,x,w),\qquad g=f\mathbf 1_{\{|v|\ge R/\sqrt2\}} .
\]
Use \eqref{eq:sign} with $F=g$ and $G=f$. We have $\mathfrak m_\ell(g)\le\norm g\le CR^{-2}$ by the energy, $\int_I\mathcal J_g\dd t\le CR^{-2}(q(I)+J(I))$, and $\int_I\norm{q_g}_{L^1}\dd t\le K(I)$. So the integral is at most $C\,\omega(\ell)+CR^{-2}+C(\ell R)^{-1}$. Choose first $A$ large, then $\ell$ small, then $R$ large. For the second claim exchange velocities in the gain term. This bounds it by twice the first integral.

(iii) Put $R_\lambda=(2\Theta\lambda)^{1/2}$. Then $G_\lambda\ge\Lambda:=ce^{\lambda/2}$ for $|v|\le R_\lambda$. By (ii) it is enough to consider $|v|\le R_\lambda$. We show first that
\begin{equation}\label{eq:denseloss}
\int_I\int\mathbf 1_{\{f(v)\ge\Lambda\}}|u|ff_*\le\frac{CA}{\log\Lambda}+\frac{C}{\log A}\qquad\text{for }2\le A\le\Lambda^{1/2} .
\end{equation}
By Lemma~\ref{lem:peaks} the pairs with $f_*\le f^{3/4}$ contribute at most $C(\mathfrak D(I)+N(I))/\log\Lambda\le C/\log\Lambda$. For the other pairs $f$ and $f_*$ are at least $\Lambda^{3/4}$. Use \eqref{eq:exchange} with the indicator function $\chi$ of these pairs. In the first term on its right side $f'f'_*\ge\Lambda^{3/2}$, so $ff_*\ge\Lambda^{3/2}/A\ge\Lambda$. One of the two factors is at least $\Lambda^{1/2}$, say $f$. If $f_*\le f^{3/4}$, we use Lemma~\ref{lem:peaks} again. If not, then $f$ and $f_*$ are both at least $2c_1$ with $c_1=\frac12\Lambda^{3/8}$, and $ff_*\le4FF_*$ with $F=(f-c_1)_+$. This function solves the transport equation with the source $\mathbf 1_{\{f>c_1\}}Q(f,f)$, and $\norm F\le C/\log\Lambda$ by Lemma~\ref{lem:basic}. So \eqref{eq:sign} with $\ell=\infty$ and $G=F$ gives
\[
\int_I\int|v_1-w_1|FF_*\le C\norm F\bigl(\norm F+J(I)+K(I)\bigr)\le\frac C{\log\Lambda} .
\]
This proves \eqref{eq:denseloss}. With $A=(\log\Lambda)^{1/2}$ the right side tends to zero as $\lambda\to\infty$. For the gain term,
\[
\int_I\int\mathbf 1_{\{f>G_\lambda\}}|u|f'f'_*\le A\int_I\int\mathbf 1_{\{f>G_\lambda\}}|u|ff_*+\frac{8}{\log A}\mathfrak D(I) .
\]
Choose $A$ large first and then $\lambda$ large.
\end{proof}

\begin{lemma}[The dense part]\label{lem:dense}
Let $F_\lambda=(f-G_\lambda)_+$ and $|I|\le T$. Then
\[
\sup_{t\in I}\int\ang vF_\lambda\dd v\dd x+\int_I\mathcal J_{F_\lambda}\dd t\le\varpi(1/\lambda),
\]
and for every $b\in\R$ and almost every $x$, whenever $x_t=x+bt$ is in $(0,1)$ for $t\in I$,
\begin{equation}\label{eq:denseflux}
\int_I\int|w_1-b|F_\lambda(t,x_t,w)\dd w\dd t\le\varpi(1/\lambda) .
\end{equation}
Moreover
\begin{equation}\label{eq:wallshort}
\int_{\mathcal B}(j_0+j_1)\dd t\le\omega_T(|\mathcal B|)\qquad\text{for all measurable }\mathcal B\subset I ,
\end{equation}
where $\omega_T$ depends also on $T$.
\end{lemma}
\begin{proof}
On $\{f>G_\lambda\}$ we have $\log(f/\Meq)\ge\lambda+\frac{|v|^2}{4\Theta}-C$. So \eqref{eq:H1} bounds the integral of $(\lambda+|v|^2)f$ over this set by $C$ for $\lambda\ge C$. This proves the first bound. Since $G_\lambda$ depends only on $v$, $F_\lambda$ solves the transport equation with the source $\mathbf 1_{\{f>G_\lambda\}}Q(f,f)$, whose integral is small by Proposition~\ref{prop:rare}(iii).

\emph{Particles of $F_\lambda$ that hit the walls.} Integrate the equation of $F_\lambda$ against the function $\mathsf H$ in \eqref{eq:Phi}. It is one for particles that hit a wall and zero for those that leave it. The particles that hit the walls in the time $I$ have the total number at most
\begin{equation}\label{eq:densehit}
\sup_{t\in I}\norm{F_\lambda(t)}_{L^1}+\int_I\int|v_1|F_\lambda\dd v\dd x\dd t+\int_I\int_{\{f>G_\lambda\}}|Q(f,f)|\dd v\dd x\dd t\le\varpi(1/\lambda).
\end{equation}

\emph{Emitted particles.} We have $|v-U_i|^2\ge\frac12|v|^2-|U_i|^2$ and $\theta_i\le\Theta$, so $\mathcal W_i\le C\Meq^{1/2}$. Hence the function $(\mathcal W_ij_i-G_\lambda)_+$ vanishes unless $j_i>ce^\lambda$, and it is at most $\mathcal W_ij_i$. Now $j_i$ is the flux of the particles that hit the wall. Splitting $f\le G_{\lambda/2}+F_{\lambda/2}$ we get $j_i\le Ce^{\lambda/2}+j_i^\lambda$, where $j_i^\lambda$ is the flux of $F_{\lambda/2}$. For large $\lambda$ and $j_i>ce^\lambda$ this gives $j_i\le2j_i^\lambda$. So the flux of the emitted particles of $F_\lambda$ is at most $2\int_I(j_0^\lambda+j_1^\lambda)\dd t$, which is small by \eqref{eq:densehit} for $\lambda/2$. This proves the bound for $\mathcal J_{F_\lambda}$. In the same way $\int_{\mathcal B}j_i\dd t\le C|\mathcal B|e^{\lambda/2}+\varpi(1/\lambda)$ for every $\lambda$. This gives \eqref{eq:wallshort}.

By Lemma~\ref{lem:Wflux}(i) the left side of \eqref{eq:denseflux} is at most $\sup_I\norm{F_\lambda}_{L^1}+\frac12\int_I\mathcal J_{F_\lambda}\dd t$ plus half of the integral of the absolute value of the source.
\end{proof}

By Lemma~\ref{lem:Wflux}(ii) with $\ell=|I|^{1/2}$, together with \eqref{eq:wallshort} and Proposition~\ref{prop:rare}(i), we also have for $|b|\le R$, $|I|\le1$ and almost every $x$
\begin{equation}\label{eq:shortflux}
\int_I\int|w_1-b|f(t,x_t,w)\dd w\dd t\le\omega_R(|I|),
\end{equation}
where $\omega_R$ also depends on $R$. In all these bounds the exceptional set of $x$ does not depend on $I$.

\subsection{Loss along slow characteristics}
\begin{lemma}[Loss]\label{lem:anyloss}
There are $T_0\ge1$ and $c_0>0$ such that the following holds for $T\ge T_0$ and almost every $(x,v)$. If $x_t=x+v_1t\in(0,1)$ for all $t\in I=[a,a+T]$, then $\int_I\nu_f(t,x_t,v)\dd t\ge c_0T$.
\end{lemma}
\begin{proof}
Write $b=v_1$. Then $|b|\le1/T\le1$. We use \eqref{eq:level} for two functions $\varphi$.

\emph{The function $\varphi=w_1-b$.} Mass and momentum are conserved in collisions, so the last term vanishes. The net flux of mass at each wall is zero, so the first term on the right is $\int_I(P_0+P_1)\dd t$. By \eqref{eq:mom} and Lemma~\ref{lem:basic} it is at least $2\int_I\int v_1^2f-C\ge2cT-C$. Hence
\[
\int_I\int(w_1-b)^2f(t,x_t,w)\dd w\dd t\ge cT-C .
\]
\emph{Large $|w_1|$.} Let $R_1\ge2$ and $\varphi=w_1(1-\chi_0(w_1/R_1))$ with a smooth even function $\chi_0$, $0\le\chi_0\le1$, $\chi_0=1$ on $[-1,1]$ and $\chi_0=0$ outside of $[-2,2]$. Since $|b|\le1$, we have $(w_1-b)\varphi\ge0$ everywhere and $(w_1-b)\varphi\ge\frac12w_1^2$ for $|w_1|\ge2R_1$. On the right side of \eqref{eq:level} the first term is at most $CR_1^{-1}(q(I)+J(I))$, the second one at most $CR_1^{-1}$ by the energy. The gradient of $\varphi$ has the Lipschitz constant $C/R_1$, so by \eqref{eq:phi} the last term is at most $CR_1^{-1}\mathcal C(I)$. So
\[
\int_I\int_{\{|w_1|\ge2R_1\}}(w_1-b)^2f(t,x_t,w)\dd w\dd t\le\frac{C(1+T)}{R_1} .
\]
For $|w_1|\le2R_1$ we have $(w_1-b)^2\le3R_1|w_1-b|\le3R_1|v-w|$. Choose $R_1$ large, and then $T_0$ large.
\end{proof}

\subsection{A pointwise bound for the wall fluxes}

\begin{proposition}\label{prop:anyj}
For $\eps\in(0,1)$ and $T\ge1$ there is $C'=C'(\eps,T)$ with the following property. Let $t-a\le T$ and $\bar m=\sup_{[a,t]}m$. For almost every such $t$
\[
j_0(t)+j_1(t)\le\eps\bar m+C\min\{1,(t-a)^{-2}\}\,m(a)+C' ,
\]
where $C$ does not depend on $\eps$ and $T$.
\end{proposition}
\begin{proof}
It is enough to bound $j_0(t)$ with $\frac\eps2$ in place of $\eps$. We may assume that $\bar m$ is as large as we like, depending on $\eps$ and $T$, since $j_0\le C\bar m$. The values at the wall satisfy $f(t,0,v)\le\bar m\ang v^{-p}$ for almost every $t$. So the velocities with $|v|>R$ contribute at most $CR^{4-p}\bar m$ to $j_0(t)$. Fix $R\ge1$ such that this is at most $\frac\eps8\bar m$. From now on $|v|\le R$. For $v_1<0$ let $s_*=\min\{t-a,1/|v_1|\}$. By Duhamel's formula $f(t,0,v)$ is at most the sum of
\begin{gather*}
\mathbf 1_{\{|v_1|(t-a)<1\}}f(a,|v_1|(t-a),v),\qquad\mathbf 1_{\{|v_1|(t-a)\ge1\}}\mathcal W_1(v)\,j_1(t-1/|v_1|),\\
\int_0^{s_*}Q^+(f,f)(t-s,|v_1|s,v)\dd s .
\end{gather*}
Multiply by $|v_1|$ and integrate over $v$. The first term gives at most $C\min\{1,(t-a)^{-2}\}m(a)$. The second one gives at most $C\int_0^{t-a}\min\{1,r^{-3}\}j_1(t-r)\dd r\le C$, by Lemma~\ref{lem:basic}.

It remains to estimate the gain. Let $s_1=B/\bar m$, where $B\ge1$ is chosen below. We may assume $s_1\le1/R$. If $t-a<s_1$, only the second one of the following two cases occurs, with $t-a$ in place of $s_1$. The map $(t,s,v_1)\mapsto(t-s,|v_1|s,v_1)$ has the Jacobian $|v_1|$, so exceptional sets do not matter for almost every $t$. This is also true for the exceptional points in \eqref{eq:shortflux}: the path that ends at $x=0$ at the time $t$ was at $-v_1t$ at time zero, and $t\mapsto-v_1t$ preserves null sets for $v_1\ne0$.

\emph{Collisions before the time $t-s_1$.} After a collision $v_1'$ is uniformly distributed on an interval of length $|u|$. So $\int Q^+(f,f)(\tau,x,v)\dd v_2\dd v_3\le\int ff_*\dd v\dd w$ for almost every $(\tau,x,v_1)$. We split this integral at $|u|=\kappa$. It is at most $\kappa^{-1}\int|u|ff_*\dd v\dd w+C\kappa^3\bar m\rho$, where $\rho(\tau,x)=\int f\dd v$. With $x=|v_1|s$ and $\kappa=\kappa_0(s_1/s)^{1/4}$ the contribution to $j_0(t)$ is at most
\begin{multline*}
\int_{s_1}^{t-a}\int_0^1\mathbf 1_{\{x\le Rs\}}\frac x{s^2}\int ff_*(t-s,x)\dd v\dd w\dd x\dd s\\
\le\frac{R}{\kappa_0s_1}N([a,t])+CR\kappa_0^3\bar m\int_{s_1}^\infty\Bigl(\frac{s_1}s\Bigr)^{3/4}\frac{\mathrm ds}s\le\frac{C(T)R}{\kappa_0B}\bar m+CR\kappa_0^3\bar m .
\end{multline*}
Choose $\kappa_0$ small and then $B$ large, such that this is at most $\frac\eps8\bar m$.

\emph{Collisions after the time $t-s_1$.} We still have $v_1<0$. By \eqref{eq:zhu} the contribution is at most
\[
\bar m\int_{\{|v|\le R,\,v_1<0\}}|v_1|\ang v^{-p}\int_0^{s_1}\Bigl[\nu_f+C_p\int|w_1-v_1|f\dd w\Bigr](t-s,|v_1|s,v)\dd s\dd v .
\]
The point $|v_1|s$ at the time $t-s$ moves with the velocity $v_1$, because $v_1<0$. So by \eqref{eq:shortflux} the integral over $s$ of the last term is at most $C\omega_R(s_1)$. In $\nu_f$ the velocities $|w|>R_2$ contribute at most $CRR_2^{4-p}\bar m$, and those with $|w|\le R_2$ and $|w_1-v_1|<\kappa$ at most $CR_2\kappa\bar m$, for $R_2\ge R$ and $\kappa\in(0,1)$. For the others $|v-w|\le2R_2\kappa^{-1}|w_1-v_1|$. Since $s_1\bar m\le B$,
\[
\int_0^{s_1}\nu_f\dd s\le CB\bigl(RR_2^{4-p}+R_2\kappa\bigr)+2R_2\kappa^{-1}\omega_R(s_1) .
\]
Choose $R_2$ large, then $\kappa$ small, and then $\bar m$ large, so that $s_1$ is small. So this contribution is at most $\frac\eps8\bar m$ too.
\end{proof}

\subsection{Growth and contraction}
\begin{lemma}[Growth]\label{lem:anygrow}
There are $\tau\in(0,1]$ and $C$ such that $\sup_{[a,a+\tau]}m\le C(m(a)+1)$ whenever $[a,a+\tau]\subset I_0$. So there is an increasing function $\Gamma$ with $\sup_{[a,a+T]}m\le\Gamma(T)(m(a)+1)$ for all $T>0$.
\end{lemma}
\begin{proof}
Let $\bar m=\sup_{[a,a+\tau]}m$ and $C_w=\sup_v\ang v^p\max\{\mathcal W_0,\mathcal W_1\}$. Along a characteristic $y=\ang v^pf$ starts at time $a$ or at a wall. By Proposition~\ref{prop:anyj} with $T=1$ the first value is at most $Cm(a)+C_w\eps\bar m+C(\eps)$. By \eqref{eq:zhu}
\begin{equation}\label{eq:yode}
y'\le(1-\eta)\bar m\nu_f-\nu_fy+C_p\bar mh,\qquad h=\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|f\dd w .
\end{equation}
So $y\le Cm(a)+C_w\eps\bar m+C(\eps)+(1-\eta)\bar m+C_p\bar m\int h\dd t$. Let $C_w\eps\le\frac\eta4$. For $|v|\ge R_0$ use Lemma~\ref{lem:Wflux}(i) with $f\mathbf 1_{\{\ang w\ge\eta\ang v\}}$. By the energy, by $q$ and $J$, and by Proposition~\ref{prop:rare}(ii),
\begin{equation}\label{eq:fastflux}
\int h\dd t\le C(\eta)(1+T)R_0^{-2}+\varpi(C(\eta)/R_0)\qquad\text{for }|v|\ge R_0,
\end{equation}
on every time interval of length at most $T$. Choose $R_0$ such that $C_p\int h\le\frac\eta4$ here, for $T=1$. For $|v|\le R_0$ the same follows from \eqref{eq:shortflux}, if $\tau$ is small. Hence $\bar m\le(1-\frac\eta2)\bar m+Cm(a)+C$.
\end{proof}

\begin{proposition}[Contraction]\label{prop:anycontr}
There are $T\ge T_0$ and $C_2$ such that, whenever $[t-2T,t]\subset I_0$,
\[
m(t)\le\Bigl(1-\frac\eta2\Bigr)\sup_{[t-2T,t]}m+C_2 .
\]
\end{proposition}
\begin{proof}
Let $\bar m=\sup_{[t-2T,t]}m$ and let $C_w$ be as before. Fix $\eps$ with $C_w\eps\le\frac\eta{32}$, and then $T\ge T_0$ with $e^{-c_0T}\le\frac18$ and $CT^{-2}\le\eps$, where $C$ is the constant in front of $m(a)$ in Proposition~\ref{prop:anyj}. Apply this proposition with $2T$ in place of $T$ and $a=t-2T$. For almost every $s\in[t-T,t]$ we get $C_w(j_0+j_1)(s)\le\frac\eta{16}\bar m+C$.

Follow a characteristic that ends at the time $t$ backward until it meets a wall or until the time $t-T$. Let $t_*$ be this time and $y=\ang v^pf$. At a wall $y(t_*)\le\frac\eta{16}\bar m+C$. Otherwise $y(t_*)\le\bar m$, and $\exp(-\int_{t_*}^t\nu_f)\le\frac18$ by Lemma~\ref{lem:anyloss}. In both cases
\begin{equation}\label{eq:start}
y(t_*)e^{-\int\nu_f}+(1-\eta)\bar m\bigl(1-e^{-\int\nu_f}\bigr)\le\bigl(1-\tfrac{13}{16}\eta\bigr)\bar m+C .
\end{equation}

\emph{Large velocities, $|v|\ge R_0$.} By \eqref{eq:yode} we have to add $C_p\bar m\int h$ to the right side of \eqref{eq:start}. By \eqref{eq:fastflux} this is at most $\frac\eta{16}\bar m$ if $R_0$ is large.

\emph{Bounded velocities, $|v|\le R_0$.} Let $F=F_\lambda$. Then $f\le G_\lambda+F$ and
\[
Q^+(f,f)\le Q^+(G_\lambda,G_\lambda)+2Q^+(F,G_\lambda)+Q^+(F,F).
\]
The first term is $G_\lambda\nu_{G_\lambda}\le C(\lambda)$. The integral of $G_\lambda$ over any plane is at most $C(\lambda)$, so Carleman's formula \cite[(3.5)]{R1} gives $Q^+(F,G_\lambda)(v)\le C(\lambda)\int F(w)|v-w|^{-1}\dd w$. Let $\vartheta\in(0,1)$. The velocities with $|w_1-v_1|<\vartheta$ contribute at most $C(\lambda)\vartheta\bar m$ to it. For the others $|v-w|^{-1}\le\vartheta^{-2}|w_1-v_1|$, and by Lemma~\ref{lem:Wflux}(i) the integral of $\int|w_1-v_1|f\dd w$ along the characteristic is at most $C$. So
\[
\int2\ang v^pQ^+(F,G_\lambda)\dd s\le C(\lambda,R_0)\,\vartheta\,\bar m+C(\lambda,\vartheta,R_0) .
\]
For the last term use \eqref{eq:zhu} with $\nu_F\le\nu_f$. The integral of $C_p\bar m\int|w_1-v_1|F\dd w$ along the characteristic is at most $\bar m\,\varpi(1/\lambda)$ by \eqref{eq:denseflux}. Together with \eqref{eq:start}
\[
y(t)\le\Bigl(1-\frac{13}{16}\eta+\varpi(1/\lambda)+C(\lambda,R_0)\vartheta\Bigr)\bar m+C(\lambda,\vartheta,R_0) .
\]
Choose first $\lambda$ large and then $\vartheta$ small.
\end{proof}

\subsection{One ball for all solutions}
\begin{theorem}\label{thm:ball}
Let $m_0>0$ and $p>6$, and let the walls have any temperatures $\theta_0,\theta_1>0$ and any velocities $U_0,U_1$. For every measurable $f_0\ge0$ with mass $m_0$ and $\norm{f_0}_p<\infty$ there is exactly one solution of \eqref{eq:B}, \eqref{eq:BC} with $f(0)=f_0$. There is a constant $C_\infty$ that depends only on $p$, on $m_0$ and on the walls, and for each $P$ there is a time $t_*=t_*(P)$ that depends also on $P$, such that
\[
\norm{f(t)}_p\le C_\infty\qquad\text{for all }t\ge t_*,\text{ if }\norm{f_0}_p\le P .
\]
For all $t\ge0$ the norm $\norm{f(t)}_p$ is at most a constant that depends only on $P$, $p$, $m_0$ and on the walls. If $(m_0,\theta_0,\theta_1)$ is in a compact subset of $(0,\infty)^3$ and $|U_0|,|U_1|$ are bounded, one can choose the same $C_\infty$, the same function $t_*(P)$ and the same bound for all $t\ge0$.
\end{theorem}
\begin{proof}
\emph{Existence.} By Lemmas~\ref{lem:WL1} and~\ref{lem:Wloc} there is exactly one solution on a short time interval, whose length depends only on $p$, on the walls and on a bound for $\norm\cdot_p$. So the solution can be continued as long as $m$ is bounded. On a bounded time interval $[0,T')$ on which it exists, let $E(t)=\int|v|^2f(t)\dd v\dd x$. By \eqref{eq:mom}, $J([0,t])\le C\int_0^tE\dd s+C(m_0E(t))^{1/2}+C(m_0E(0))^{1/2}$, and $E(t)\le E(0)+\max\{e_0,e_1\}J([0,t])$. So $E$ is bounded on $[0,T')$ by Gronwall's inequality, and with it $J$, $q$ and, by Lemma~\ref{lem:Y}, $Y$. Now \eqref{eq:H1} holds with a constant that depends on $T'$ and on $\norm{f_0}_p$, and Lemma~\ref{lem:anygrow} bounds $m$ on $[0,T')$.

\emph{The ball.} By Theorem~\ref{thm:entropy} there are $H_1$, depending only on $m_0$ and on the walls, and a time $t_0$, depending only on $P$, $p$, $m_0$ and on the walls, such that $Y(t)\le H_1$ for $t\ge t_0$. Let $I_0=[t_0,\infty)$. By the same theorem $Y\le C(1+Y(0))$ for all times. So \eqref{eq:H1} holds on $[0,\infty)$ with a constant that depends on $P$, and Lemma~\ref{lem:anygrow} bounds $m$ on $[0,t_0]$ in terms of $P$. Let $T$ be as in Proposition~\ref{prop:anycontr}, $\beta=1-\frac\eta2$ and $a_k=\sup_{[t_0+2kT,\,t_0+2(k+1)T]}m$. For $k\ge1$ the proposition gives $a_k\le\beta\max\{a_{k-1},a_k\}+C_2$. So $a_k\le\max\{\beta a_{k-1}+C_2,\,C_2/(1-\beta)\}$. Hence $a_k\le2C_2/(1-\beta)=:C_\infty$ after a number of steps that depends only on $a_0$, and Lemma~\ref{lem:anygrow} bounds $a_0$. Before this time $a_k\le\max\{a_0,C_\infty\}$.

\emph{Uniformity.} In this section and in the two before it, all constants are found from $p$, $m_0$ and the walls by finitely many choices, each of which could be made explicit, and only upper and lower bounds for $m_0,\theta_0,\theta_1$ and upper bounds for $|U_0|,|U_1|$ are used. There is no argument by compactness.
\end{proof}

The proof shows that a solution is in the ball after the time $t_0+C\log(2+m(t_0))$. Here $t_0$ and $m(t_0)$ are bounded in terms of $P$. For $t\ge t_*(C_\infty)$ the solution map $S_t$ maps the convex set
\[
\mathcal K=\bigl\{g\ge0:\ \norm g_p\le C_\infty,\ \textstyle\int g\dd v\dd x=m_0\bigr\}
\]
into itself.

\begin{lemma}[Weak continuity]\label{lem:weakcont}
Let $g_n\ge0$ have mass $m_0$ and $\norm{g_n}_p\le P$, and let $g_n\to g$ in the weak-$*$ sense. Then $S_tg_n\to S_tg$ in the weak-$*$ sense for every $t\ge0$.
\end{lemma}
\begin{proof}
The mass of $g$ is $m_0$, because $p>3$. By Theorem~\ref{thm:ball} and Lemma~\ref{lem:anygrow} the solutions $f_n(s)=S_sg_n$ are bounded in $\norm\cdot_p$ on $[0,t]$, uniformly in $n$. So $(\partial_s+v_1\partial_x)f_n$ is bounded by $C\ang v^{1-p}$. The values of $f_n$ at the walls are bounded by $C\ang v^{-p}$ too. After passing to a subsequence, $f_n\to f$ in the weak-$*$ sense on $(0,t)\times(0,1)\times\R^3$, and the values of $f_n$ at the wall $i$ converge in the weak-$*$ sense to a function $\varphi_i(s,v)$, for both signs of $v_1$. Since $p>6$, the fluxes $j_i^n$ converge weakly-$*$ in $L^\infty(0,t)$ to those of $\varphi_i$, and so $\varphi_0$ and $\varphi_1$ satisfy \eqref{eq:BC}. By velocity averaging \cite{GLPS} the integrals $\int f_n\psi\dd v$ converge in $L^2((0,t)\times(0,1))$ for $\psi\in C_c(\R^3)$. Hence $Q(f_n,f_n)\to Q(f,f)$ in the sense of distributions. We pass to the limit in the weak form of the equation, with test functions that do not vanish at the walls and at the time zero. So $(\partial_s+v_1\partial_x)f=Q(f,f)$, and this is bounded by $C\ang v^{1-p}$. Hence $f$ has a representative that is Lipschitz continuous along characteristics. We integrate by parts and compare: its values at the walls are $\varphi_0$ and $\varphi_1$, and its initial value is $g$. So $f$ solves \eqref{eq:B}, \eqref{eq:BC} with datum $g$, and $f(s)=S_sg$ by uniqueness. This does not depend on the subsequence. For $\varphi\in C_c^1((0,1)\times\R^3)$ the functions $s\mapsto\int f_n(s)\varphi\dd v\dd x$ are Lipschitz continuous, uniformly in $n$. So they converge for every $s\le t$.
\end{proof}

\begin{remark}
In the weak-$*$ topology $\mathcal K$ is compact and convex. So by Lemma~\ref{lem:weakcont} and Tychonoff's theorem $S_\tau$ has a fixed point in $\mathcal K$ for every $\tau\ge t_*(C_\infty)$, that is, every sufficiently large $\tau$ is a period of some solution. This argument does not give a steady state, because $S_\tau$ need not map $\mathcal K$ into itself for small $\tau$. Steady states are the subject of the next section.
\end{remark}

\section{Steady states}\label{sec:steady}

\begin{theorem}\label{thm:steady}
Let $\theta_0,\theta_1>0$, $U_0,U_1\in\{0\}\times\R^2$ and $m_0>0$.
\begin{itemize}
\item[(i)] There is a function $F=F(x,v)\ge0$ with mass $m_0$ and $\norm F_p<\infty$ for every $p$ that solves
\begin{equation}\label{eq:steady}
v_1\partial_xF=Q(F,F),\qquad F(0,v)=\mathcal W_0(v)k_0\ (v_1>0),\quad F(1,v)=\mathcal W_1(v)k_1\ (v_1<0),
\end{equation}
where $k_0=\int_{\{v_1<0\}}|v_1|F(0,v)\dd v$ and $k_1=\int_{\{v_1>0\}}v_1F(1,v)\dd v$.
\item[(ii)] Every steady state $F$ with mass $m_0$ and $\norm F_p<\infty$ for some $p>6$ satisfies $\norm F_p\le C_\infty$ with the constant of Theorem~\ref{thm:ball}.
\item[(iii)] Let $F$ be as in {\rm(ii)}. The numbers $\mathfrak q_i=\int v_1|v-U_i|^2F(x,v)\dd v$, $i=0,1$, and the vector $\mathfrak p=\int v_1vF(x,v)\dd v$ do not depend on $x$. If $(\theta_0,U_0)\ne(\theta_1,U_1)$, then
\begin{equation}\label{eq:clausius}
\frac{\mathfrak q_0}{\theta_0}<\frac{\mathfrak q_1}{\theta_1},
\end{equation}
and there is no $x\in[0,1]$ for which $F(x,\cdot)$ is a Maxwellian.
\end{itemize}
\end{theorem}
In (iii) and in its proof $F(x,\cdot)$ is given by the representative of $F$ that is continuous in $x$ for almost every $v$. The number $\frac12\mathfrak q_0$ is the heat that the wall $x=0$ gives to the gas per unit time, in the frame of this wall, and $\frac12\mathfrak q_1$ is the heat that the wall $x=1$ receives. So \eqref{eq:clausius} is Clausius's inequality for the two walls. The net flux of mass is zero, and therefore
\begin{equation}\label{eq:work}
\mathfrak q_1-\mathfrak q_0=2(U_0-U_1)\cdot\mathfrak p .
\end{equation}
The right side is twice the work per unit time that keeps the walls in motion. We mention two cases.
\begin{itemize}
\item \emph{Heat flow.} If $U_0=U_1$ and $\theta_0>\theta_1$, then $\mathfrak q_0=\mathfrak q_1$, and by \eqref{eq:clausius} this number is positive. So heat flows from the hot wall to the cold one.
\item \emph{Friction.} If $\theta_0=\theta_1$ and $U_0\ne U_1$, then $(U_0-U_1)\cdot\mathfrak p>0$ by \eqref{eq:clausius} and \eqref{eq:work}. So the gas transports momentum with a positive component in the direction of $U_0-U_1$ from the wall $x=0$ to the wall $x=1$. It exerts a force on the walls that has a component opposing their relative motion, and the walls together receive heat.
\end{itemize}

Claim (ii) is clear, because $F$ is a solution of the evolution equation. So we have a bound for all steady states with finite norm. We use it for a continuation from two equal walls, where the Maxwellian is the only steady state. The tool is the Leray--Schauder degree \cite{Deimling}. We need a compact map whose fixed points are the steady states.

\subsection{The gain operator and weak convergence}
\begin{lemma}\label{lem:gaincont}
Let $h_n=h_n(v)\ge0$ be bounded in $\norm\cdot_p$ for some $p>4$, let $h_n\to h$ in the weak-$*$ sense, and let $v_n\to v$. Then $Q^+(h_n,h_n)(v_n)\to Q^+(h,h)(v)$ and $\nu_{h_n}(v_n)\to\nu_h(v)$.
\end{lemma}
Here the value of the gain term at a single point $v$ is the one in Carleman's formula. It does not change if $h$ is changed on a null set.
\begin{proof}
The second claim holds because $w\mapsto|v_n-w|\ang w^{-p}$ converges in $L^1$. For the first one we may assume $v_n=v=0$, since the translated functions $h_n(\cdot+v_n)$ converge to $h(\cdot+v)$. For a function $h$ let $H(\omega)=\int_0^\infty rh(r\omega)\dd r$ for $\omega\in\Sph$. Carleman's formula \cite[(3.5)]{R1} reads
\begin{equation}\label{eq:funk}
Q^+(h,h)(0)=\frac1\pi\int_{\Sph}H(\omega)\,(\mathcal FH)(\omega)\dd\omega,\qquad(\mathcal FH)(\omega)=\int_{\Sph\cap\omega^\perp}H(e)\dd e ,
\end{equation}
with the usual area and length. The operator $\mathcal F$ is the Funk transform. By the Funk--Hecke formula it is the multiplication by $2\pi P_l(0)$ on spherical harmonics of degree $l$, where $P_l$ is the Legendre polynomial. These numbers tend to zero, so $\mathcal F$ is compact on $L^2(\Sph)$. The functions $H_n$ are bounded, and
\[
\int_{\Sph}H_n\psi\dd\omega=\int_{\R^3}h_n(w)\,\psi\Bigl(\frac w{|w|}\Bigr)\frac{\mathrm dw}{|w|}\to\int_{\Sph}H\psi\dd\omega\qquad\text{for }\psi\in L^2(\Sph) .
\]
So $H_n\to H$ weakly and $\mathcal FH_n\to\mathcal FH$ strongly in $L^2(\Sph)$. This proves the claim.
\end{proof}

\subsection{A family of equations and a compact map}
In this subsection and in the next one we use the frame in which the wall $x=1$ is at rest, so $U_1=0$ and $\mathcal W_1=M_{\theta_1}$. We begin with the parameters $\mathsf b_1=(\theta_1,0)$ also for the wall $x=0$ and move them to $\mathsf b_0=(\theta_0,U_0)$. Let $\mathcal I$ be the segment between $\mathsf b_1$ and $\mathsf b_0$ in $(0,\infty)\times\{0\}\times\R^2$, and for $\mathsf b=(\theta,U)\in\mathcal I$ let $\mathcal W_{\mathsf b}(v)=\frac1{2\pi\theta^2}e^{-|v-U|^2/(2\theta)}$. Let $p>6$, and fix $q\in(6,p)$. For $\mathsf b\in\mathcal I$ and $\eps,s\in[0,1]$ we consider
\begin{equation}\label{eq:family}
v_1\partial_xF=s\,Q(F,F)+\eps(\Meq_1-F),
\end{equation}
with the boundary condition in \eqref{eq:steady}, where $\mathcal W_0$ is replaced by $\mathcal W_{\mathsf b}$. Here $\Meq_1$ is the Maxwellian with mass $m_0$, mean zero and temperature $\theta_1$. By \eqref{eq:Mtheta} $\Meq_1=j_*M_{\theta_1}$ with $j_*=m_0(\theta_1/2\pi)^{1/2}$. The parameters $\Lambda=(\eps,s,\mathsf b)$ run through three segments, one after the other:
\begin{equation}\label{eq:path}
(1,0,\mathsf b_1)\to(1,1,\mathsf b_1)\to(0,1,\mathsf b_1)\to(0,1,\mathsf b_0).
\end{equation}
At the end \eqref{eq:family} is the steady Boltzmann equation. On this path $\eps+s\ge1$.

Let $Z$ be the Banach space of all $z=(a,b,k_0,k_1)$ with continuous functions $a,b$ on $[0,1]\times\R^3$ and $k_0,k_1\in\R$, with the norm
\[
\norm z_Z=\max\bigl\{\sup\ang v^{-1}|a|,\ \sup\ang v^{q-1}|b|,\ |k_0|,\ |k_1|\bigr\}<\infty .
\]
Let $P\ge1$ and $\kappa\in(0,1)$, which will be chosen below, and $\mathcal U=\{z\in Z:\norm z_Z<P,\ k_0>\kappa,\ k_1>\kappa\}$. For $z\in\overline{\mathcal U}$ and $L\ge1$ put
\[
a^+=\max\{a,0\},\qquad\hat b=\max\bigl\{0,\min\{b,\,L\ang v^{-p}a^+\}\bigr\},
\]
and let $F=\mathcal B_\Lambda(z)$ be the solution of the linear problem
\begin{equation}\label{eq:linear}
v_1\partial_xF+(sa^++\eps)F=s\hat b+\eps\Meq_1,\qquad F(0,v)=\mathcal W_{\mathsf b}(v)k_0\ (v_1>0),\quad F(1,v)=M_{\theta_1}(v)k_1\ (v_1<0).
\end{equation}
It is given by an explicit formula for each $v$ with $v_1\ne0$, it is nonnegative and continuous in $x$, and $F(x,v)$ is at most the maximum of its value at the wall and of the supremum in $x$ of
\begin{equation}\label{eq:ratio}
\frac{s\hat b+\eps\Meq_1}{sa^++\eps}\le\max\Bigl\{\frac{\hat b}{a^+},\,\Meq_1\Bigr\}
\end{equation}
over the points where the denominator on the left is positive. (Where it vanishes, the right side of \eqref{eq:linear} is zero too. If $a^+=0$, then also $\hat b=0$, and we read $\hat b/a^+$ as zero.) By the definition of $\hat b$
\begin{equation}\label{eq:BL}
\norm F_p\le C(P)+L ,
\end{equation}
where here and below constants may also depend on $m_0$, $p$, $q$ and on the walls. Let $|F|$ be the mass of $F$, let $h_0(F)=\int_{\{v_1<0\}}|v_1|F(0,v)\dd v$ and $h_1(F)=\int_{\{v_1>0\}}v_1F(1,v)\dd v$ be the fluxes that hit the walls, and
\[
\Psi_\Lambda(z)=\bigl(\nu_F,\ Q^+(F,F),\ h_0(F)+m_0-|F|,\ h_1(F)+m_0-|F|\bigr),\qquad F=\mathcal B_\Lambda(z).
\]

\begin{lemma}\label{lem:compact}
The map $(\Lambda,z)\mapsto\Psi_\Lambda(z)$ is continuous from the product of the path \eqref{eq:path} and $\overline{\mathcal U}$ to $Z$, and its image is relatively compact.
\end{lemma}
\begin{proof}
Let $z_n\in\overline{\mathcal U}$, let $\Lambda_n$ be points of the path, and $F_n=\mathcal B_{\Lambda_n}(z_n)$. By \eqref{eq:BL} and \eqref{eq:linear} $F_n\le C\ang v^{-p}$ and $|\partial_xF_n|\le C|v_1|^{-1}\ang v^{1-p}$, where $C$ may depend on $L$. So for $\delta\in(0,1)$
\[
\int\ang v|F_n(x,v)-F_n(y,v)|\dd v\le C\bigl(\delta+\delta^{-1}|x-y|\bigr).
\]
Hence the maps $x\mapsto F_n(x,\cdot)$ are equicontinuous for a metric that gives the weak-$*$ topology on bounded sets of $\norm\cdot_p$. After passing to a subsequence there is $F$ such that $x_n\to x$ always implies $F_n(x_n,\cdot)\to F(x,\cdot)$ in the weak-$*$ sense. By Lemma~\ref{lem:gaincont} $\nu_{F_n}$ and $Q^+(F_n,F_n)$ converge uniformly on compact subsets of $[0,1]\times\R^3$ to the continuous functions $\nu_F$ and $Q^+(F,F)$. For large $|v|$ use $Q^+(F_n,F_n)\le C\ang v^{1-p}$ with $q<p$, and $|\nu_{F_n}(x,v)-|v|\int F_n(x,w)\dd w|\le C$, where the density converges uniformly in $x$. The fluxes and the mass converge too. This proves the compactness. If $\Lambda_n\to\Lambda$ and $z_n\to z$ in $Z$, then $F_n\to\mathcal B_\Lambda(z)$ pointwise for $v_1\ne0$ by the explicit formula. So $F=\mathcal B_\Lambda(z)$ for every subsequence, and this proves the continuity.
\end{proof}

\subsection{Fixed points}
\begin{lemma}\label{lem:fixed}
There is $L_0=L_0(P,\kappa)$ such that for $L\ge L_0$ and all $\Lambda$ on the path the following holds. If $z\in\overline{\mathcal U}$ and $z=\Psi_\Lambda(z)$, then $F=\mathcal B_\Lambda(z)$ solves \eqref{eq:family} with the boundary condition \eqref{eq:steady}, it has mass $m_0$, and $\norm F_p<\infty$.
\end{lemma}
\begin{proof}
We have $a=\nu_F$ and $b=Q^+(F,F)$, both nonnegative. In this proof $C,c>0$ depend on $P$ and $\kappa$, but not on $L$. Since $k_0\ge\kappa$ and $a\le P\ang v$,
\[
F(x,v)\ge\kappa\,\mathcal W_{\mathsf b}(v)\exp\Bigl(-\frac{P\ang v+1}{v_1}\Bigr)\quad(v_1>0),\qquad\text{so that}\qquad a=\nu_F\ge c\ang v .
\]
By \eqref{eq:ratio} and $b\le P\ang v^{1-q}$ we get $\norm F_q\le C$. Now we use Zhu's inequality \eqref{eq:zhu} with the weight $p$. If $\ang w\ge\eta\ang v$, then $|w_1-v_1|\le C\ang w$. So the last integral in \eqref{eq:zhu} is at most $C\norm F_q\ang v^{4-q}$, and there is $R$, depending only on $P$ and $\kappa$, such that
\[
\ang v^p\,\frac{Q^+(F,F)(x,v)}{\nu_F(x,v)}\le\Bigl(1-\frac\eta2\Bigr)\norm F_p\qquad\text{for }|v|\ge R .
\]
For $|v|\le R$ the left side is at most $C$. By \eqref{eq:ratio} $\norm F_p\le\max\{C,(1-\frac\eta2)\norm F_p\}$. This norm is finite by \eqref{eq:BL}. Hence $\norm F_p\le C$, and $b\le C\ang v^{1-p}\le C\ang v^{-p}a$. If $L$ is larger than this last constant, then $\hat b=b$, and \eqref{eq:linear} is \eqref{eq:family}, with the emission $\mathcal W_{\mathsf b}k_0$ and $M_{\theta_1}k_1$.

It remains to find $k_0,k_1$ and the mass. We integrate \eqref{eq:family} over $x$ and $v$. The collisions contribute zero, so
\[
h_0(F)+h_1(F)-k_0-k_1=\eps(m_0-|F|).
\]
By the definition of $\Psi_\Lambda$ the left side is $-2(m_0-|F|)$. So $|F|=m_0$, and then $k_i=h_i(F)$.
\end{proof}

Conversely, let $F$ solve \eqref{eq:family} with \eqref{eq:steady}, with mass $m_0$ and $\norm F_p<\infty$, and let $z_F=(\nu_F,Q^+(F,F),h_0(F),h_1(F))$. If $z_F\in\overline{\mathcal U}$, then the proof gives $\hat b=b$ for $L\ge L_0$. So $F=\mathcal B_\Lambda(z_F)$, and $z_F$ is a fixed point.

\begin{lemma}\label{lem:apriori}
One can choose $P$ and $\kappa$ such that $z_F\in\mathcal U$ for every $\Lambda$ on the path and every solution $F$ of \eqref{eq:family}, \eqref{eq:steady} with mass $m_0$ and $\norm F_p<\infty$. On the first two segments of the path $F=\Meq_1$ is the only such solution.
\end{lemma}
\begin{proof}
\emph{Equal walls, $\mathsf b=\mathsf b_1$.} The function $\Meq_1$ is a solution. Let $F$ be any solution, $\delta\in(0,1)$, $g=F/\Meq_1+\delta$ and $\mathsf h(r)=r\log r-r+1$. Let $\Gamma(x)=\int v_1\Meq_1\mathsf h(g)\dd v$. Then
\[
\Gamma(1)-\Gamma(0)=\int_0^1\!\int\log g\,\bigl[s\,Q(F,F)+\eps(\Meq_1-F)\bigr]\dd v\dd x .
\]
At $x=0$ the emitted particles have $g=k_0/j_*+\delta$, and the measure $|v_1|\Meq_1j_*^{-1}\dd v$ on $\{v_1<0\}$ is a probability measure with $\int|v_1|\Meq_1j_*^{-1}g\dd v=k_0/j_*+\delta$. By Jensen's inequality $\Gamma(0)\le0$, and in the same way $\Gamma(1)\ge0$. So the right side is not negative. Let $\delta\to0$. As in the proof of \cite[Lemma 3.1]{R1} the upper limit of the collision term is at most $-s\int_0^1\mathfrak D\dd x$, where $\mathfrak D(x)\ge0$ is the entropy dissipation of $F(x,\cdot)$. For the other term,
\[
\log g\,(\Meq_1-F)=-(g-1)\log g\,\Meq_1+\delta\log g\,\Meq_1 ,
\]
and the integral of the last term tends to zero, because $|\log g|\le C\ang v^2+\log\frac1\delta$. So both terms, which have one sign, are zero. If $\eps>0$, then $\int\int(F-\Meq_1)\log(F/\Meq_1)\dd v\dd x=0$, and so $F=\Meq_1$. If $\eps=0$, then $s=1$ and $\mathfrak D=0$, so $Q(F,F)=0$ and $F$ does not depend on $x$. The function $F(v)$ is a Maxwellian by $\mathfrak D=0$, and it is $k_0M_{\theta_1}$ for $v_1>0$. So it is a multiple of $M_{\theta_1}$, and $F=\Meq_1$ by its mass.

\emph{The third segment.} Here $\eps=0$ and $s=1$, and $F$ is a solution of the evolution equation for walls with the parameters $\mathsf b$ and $\mathsf b_1$ that does not depend on time. By Theorem~\ref{thm:ball}, used with $q$ in place of $p$, we have $\norm F_q\le C_\infty$, with a constant that does not depend on $\mathsf b\in\mathcal I$. This bounds $\nu_F$, $Q^+(F,F)$ and the fluxes, so $\norm{z_F}_Z\le C$. For the lower bound of the fluxes we use that $\Pi=\int v_1^2F(x,v)\dd v$ does not depend on $x$, because momentum is conserved. The mass in $\{|v_1|\le\delta\}$ is at most $CC_\infty\delta$. So $\Pi=\int_0^1\int v_1^2F\dd v\dd x\ge c$. At $x=0$ the emitted particles contribute at most $Ck_0$ to $\Pi$, and the ones that hit the wall contribute at most $Rk_0+CC_\infty R^{5-q}$ for every $R\ge1$. With a large $R$ this gives $k_0\ge c$, and in the same way $k_1\ge c$. All constants are uniform in $\mathsf b\in\mathcal I$. So we can choose $P$ large and $\kappa$ small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:steady}{\rm(i)}]
Let $p>6$, choose $P,\kappa$ by Lemma~\ref{lem:apriori} and then $L=L_0(P,\kappa)$. By Lemmas~\ref{lem:fixed} and~\ref{lem:apriori} $\Psi_\Lambda$ has no fixed point on the boundary of $\mathcal U$, for all $\Lambda$ on the path. By Lemma~\ref{lem:compact} the Leray--Schauder degree $\deg(I-\Psi_\Lambda,\mathcal U,0)$ is defined and does not depend on $\Lambda$. We compute it at the beginning, $\Lambda=(1,0,\mathsf b_1)$.

There \eqref{eq:linear} is $v_1\partial_xF+F=\Meq_1$, and $F$ depends only on $(k_0,k_1)$. So $\Psi_\Lambda(z)=(\Psi'(k),\Psi''(k))$, where $\Psi'(k)$ consists of the two functions and $\Psi''(k)\in\R^2$. The maps $(r\Psi',\Psi'')$ with $r\in[0,1]$ have the only fixed point $(r\nu_{\Meq_1},rQ^+(\Meq_1,\Meq_1),j_*,j_*)\in\mathcal U$, as we see now, so we may take $r=0$, and the degree is the one of $k\mapsto k-\Psi''(k)$ in $\R^2$. The map $\Psi''$ is affine. A particle that leaves a wall gets to the other wall with the probability $\alpha=\int_{\{v_1>0\}}v_1M_{\theta_1}e^{-1/v_1}\dd v\in(0,1)$. The mass of the particles that one unit of emission keeps in the gas is
\[
\int_{\{v_1>0\}}\int_0^1M_{\theta_1}e^{-x/v_1}\dd x\dd v=\int_{\{v_1>0\}}v_1M_{\theta_1}\bigl(1-e^{-1/v_1}\bigr)\dd v=1-\alpha .
\]
So the derivative of $k-\Psi''(k)$ is
\[
\begin{pmatrix}1+(1-\alpha)&-\alpha+(1-\alpha)\\-\alpha+(1-\alpha)&1+(1-\alpha)\end{pmatrix}
=\begin{pmatrix}2-\alpha&1-2\alpha\\1-2\alpha&2-\alpha\end{pmatrix},
\]
with the determinant $3(1+\alpha)(1-\alpha)>0$. Hence there is exactly one fixed point $k$, it is $(j_*,j_*)$, because $F=\Meq_1$ is a solution, and the degree is one.

So $\Psi_\Lambda$ has a fixed point also at the end of the path. This gives a steady state $F$ with mass $m_0$ and $\norm F_p<\infty$, for the given $p$. Finally, let $p_n\to\infty$, and let $F_n$ be such steady states for $p_n$. Let $p>6$. For $p_n\ge p$ the norm $\norm{F_n}_p$ is finite, and by Theorem~\ref{thm:ball} it is at most $C_\infty(p)$. So for every $p$ all but finitely many $F_n$ satisfy one common bound in $\norm\cdot_p$. After passing to a subsequence it converges in the weak-$*$ sense to a function $F$ with mass $m_0$ and $\norm F_p<\infty$ for every $p$. By Lemma~\ref{lem:weakcont} $S_tF=F$ for all $t\ge0$, so $F$ is a steady state.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:steady}{\rm(iii)}]
For almost every $v$ the function $x\mapsto F(x,v)$ is continuous on $[0,1]$. Mass, momentum and energy are conserved, and $p>6$. So $\int v_1F(x,v)\dd v=0$ for every $x\in[0,1]$, and $\mathfrak q_0$, $\mathfrak q_1$ and $\mathfrak p$ do not depend on $x$. Let $\mathfrak D(x)$ be the entropy dissipation of $F(x,\cdot)$. As in the proof of Lemma~\ref{lem:Y} we multiply the equation of $F$ by $\log(F/\Meq_1+\delta)$ and let $\delta\to0$. The function $\log\Meq_1$ is a collision invariant, so the flux $\int v_1F\log\Meq_1\dd v$ does not depend on $x$. The integral $\mathcal E(x)=\int v_1F\log F\dd v$ satisfies $\mathcal E(1)-\mathcal E(0)\le-\int_0^1\mathfrak D\dd x$. At $x=0$ the fluxes of the emitted and of the hitting particles are equal. By Jensen's inequality for the measure $|v_1|\mathcal W_0\dd v$ on $\{v_1<0\}$, $\int_{\{v_1<0\}}|v_1|F\log(F/\mathcal W_0)\dd v\ge k_0\log k_0$. The emitted particles contribute $k_0\log k_0+\int_{\{v_1>0\}}v_1F\log\mathcal W_0\dd v$ to $\mathcal E(0)$. So $\mathcal E(0)\le\int v_1F(0,v)\log\mathcal W_0\dd v$. Since $\log\mathcal W_0=-\frac{|v-U_0|^2}{2\theta_0}+\mathrm{const}$ and $\int v_1F\dd v=0$, this is $\mathcal E(0)\le-\frac{\mathfrak q_0}{2\theta_0}$. In the same way $\mathcal E(1)\ge-\frac{\mathfrak q_1}{2\theta_1}$. Hence
\[
\frac{\mathfrak q_1}{2\theta_1}-\frac{\mathfrak q_0}{2\theta_0}\ge\int_0^1\mathfrak D\dd x\ge0 .
\]
If the left side is zero, then $\mathfrak D=0$. So $F$ is a Maxwellian that does not depend on $x$, and the boundary conditions give $(\theta_0,U_0)=(\theta_1,U_1)$. This proves \eqref{eq:clausius}. Finally, let $F(x,\cdot)$ be a Maxwellian for some $x$. Since $\int v_1F\dd v=0$, it is even in $v_1$, and so $\mathfrak q_0=\mathfrak q_1=0$. This contradicts \eqref{eq:clausius}.
\end{proof}

\begin{remark}
The steady state is unique if the two walls have nearly the same temperature and velocity, and then it attracts all solutions, see Section~\ref{sec:two}. For very different walls we know a statement of this kind only if the mass is small, see Section~\ref{sec:rare}. For the existence of steady states in $L^1$ see \cite{AN2} and the introduction.
\end{remark}

\section{Equal walls}\label{sec:conv}

In this section both walls have the same temperature and the same velocity. With the units and the frames of Section~\ref{sub:setting} we may assume that the temperature is one and that the walls are at rest. Let $M_w=M_1$ and $j_*=m_0(2\pi)^{-1/2}$. Then
\[
\Meq=m_0(2\pi)^{-3/2}e^{-|v|^2/2}=j_*M_w
\]
is a steady state with mass $m_0$, and $Y(t)=H(f(t)|\Meq)$ is the entropy relative to it. We show that it attracts all solutions, uniformly for bounded data. In the next section this is the starting point for nearly equal walls.

\begin{theorem}\label{thm:WB}
Let $B,m_->0$ and $r>0$. There is $T_*=T_*(p,B,m_-,r)$ such that every solution of \eqref{eq:B}, \eqref{eq:BC} with $\theta_0=\theta_1=1$ and $U_0=U_1=0$, $\norm{f_0}_p\le B$ and mass $m_0\ge m_-$ satisfies $\norm{f(t)-\Meq}_p\le r$ for all $t\ge T_*$.
\end{theorem}
For the data in the theorem $m_0$ is between $m_-$ and $C(p)B$, and $Y(0)\le C(p,B)$. By Theorem~\ref{thm:ball} and Lemma~\ref{lem:anygrow} there is $W=W(p,B,m_-)$ with $\norm{f(t)}_p\le W$ for all $t$. In this section constants may depend on $p,B$ and $m_-$. In particular $j_0$ and $j_1$ are at most $C$, and so is the number of collisions $N(I)$ in a time interval of length one.

\subsection{Entropy between equal walls}
Between equal walls the entropy decreases, and the walls contribute to the dissipation.
\begin{lemma}[Darroz\`es and Guiraud \cite{DG}]\label{lem:WH}
For $0\le a\le t$ we have $Y(t)+\int_a^t(\mathfrak D+\mathfrak W)\dd s\le Y(a)$ with
\[
\mathfrak W=\int_{\{v_1<0\}}|v_1|\Bigl(f\log\frac f{M_wj_0}\Bigr)(t,0,v)\dd v+\int_{\{v_1>0\}}v_1\Bigl(f\log\frac f{M_wj_1}\Bigr)(t,1,v)\dd v\ge0 .
\]
\end{lemma}
\begin{proof}
We use the proof of Lemma~\ref{lem:Y} with $\chi=1$ and compute the terms at the walls exactly. At $x=0$ the ratio $M_w/\Meq=1/j_*$ is constant. So the emitted particles contribute $j_0\log(j_0/j_*)$, and those that hit the wall contribute
\[
-\int_{\{v_1<0\}}|v_1|f\Bigl[\log\frac f{M_wj_0}+\log\frac{j_0}{j_*}\Bigr]\dd v .
\]
The sum is minus the first term of $\mathfrak W$. This term is the relative entropy of $|v_1|f$ and $|v_1|M_wj_0$, which have the same integral over $\{v_1<0\}$. So it is nonnegative. If $j_0=0$, it is zero. The wall $x=1$ is similar.
\end{proof}

\begin{lemma}\label{lem:good}
For every interval $I$
\[
\int_I\int_{\{v_1<0\}}|v_1|\,|f(t,0,v)-M_wj_0(t)|\dd v\dd t\le\Bigl(2\int_Ij_0\dd t\int_I\mathfrak W\dd t\Bigr)^{1/2},
\]
and the same holds at $x=1$ with $\{v_1>0\}$ and $j_1$.
\end{lemma}
\begin{proof}
By the inequality of Csisz\'ar, Kullback and Pinsker the inner integral is at most $(2j_0\mathfrak W)^{1/2}$. Use the Cauchy--Schwarz inequality.
\end{proof}

\subsection{Convergence in \texorpdfstring{$L^1$}{L1}}

\begin{proposition}\label{prop:WL1}
For every $\epsilon>0$ there is $T_1(\epsilon)$ such that $\norm{f(t)-\Meq}_{L^1}\le\epsilon$ for all solutions in the theorem and all $t\ge T_1(\epsilon)$.
\end{proposition}
\begin{proof}
The relative entropy $Y(t)$ does not increase, and it bounds the square of the distance in $L^1$. So it is enough to find for every $\epsilon$ a time $T_1$ such that for each solution $Y(t)\le\epsilon$ at some $t\le T_1$. Suppose that this is false. Then for each $n$ there is a solution $f^n$ in the theorem with $H(f^n(t)|\Meq^n)>\epsilon$ on $[0,n]$. Its total dissipation is at most $C$, so on one of the unit intervals $[k,k+1]\subset[0,n]$ it is at most $C/n$. So there are solutions $f^n$, with masses
$m^n$ and wall Maxwellians $\Meq^n$, and times $k_n$ such that $g_n(t)=f^n(k_n+t)$, $0\le t\le1$, satisfies
\begin{equation}\label{eq:gn}
H(g_n(t)|\Meq^n)>\epsilon,\qquad\int_0^1(\mathfrak D+\mathfrak W)[g_n]\dd t\to0 .
\end{equation}
Pass to a subsequence with $m^n\to m$, with $g_n\rightharpoonup G$ in the weak-$*$ sense with the weight $\ang v^p$, and with $j_i^n\rightharpoonup j_i$ weakly-$*$ in $L^\infty(0,1)$ for the wall fluxes, which are at most $CW$.

\emph{Interior.} Let $q_n=Q(g_n,g_n)$. As in the proof of Lemma~\ref{lem:window}, the integral of $|q_n|$ over $t$, $x$ and $v$ is at most
\[
2\Bigl(N\int_0^1\mathfrak D[g_n]\dd t\Bigr)^{1/2}\to0,
\]
where $N\le C$ is the number of collisions. So $G$ solves $\partial_tG+v_1\partial_xG=0$.

We show first that the integrals $\int g_n\psi\dd v$ converge strongly in $L^1((0,1)^2)$ for $\psi\in C_c(\R^3)$. This is velocity averaging \cite{GLPS}, and here it has a short proof. Let $\chi\in C_c^\infty((0,1)^2)$ and $u_n=\chi g_n$. On bounded sets of $v$ the functions $u_n$ and $(\partial_t+v_1\partial_x)u_n=\chi q_n+g_n(\partial_t+v_1\partial_x)\chi$ are bounded in $L^2$, because $|q_n|\le C\ang v^{1-p}$. Let $\hat u_n(\tau,\xi,v)$ be the Fourier transform in $(t,x)$. By the Cauchy--Schwarz inequality
\[
\Bigl|\int\hat u_n\psi\dd v\Bigr|^2\le\int\frac{|\psi|^2\dd v}{1+|\tau+\xi v_1|^2}\int_{\operatorname{supp}\psi}(1+|\tau+\xi v_1|^2)|\hat u_n|^2\dd v ,
\]
and the first integral on the right is at most $C_\psi(1+|\tau|+|\xi|)^{-1}$. So $\int u_n\psi\dd v$ is bounded in $H^{1/2}(\R^2)$, and it converges strongly in $L^2$. The bound for $g_n$ controls the strip where $\chi\ne1$.

Pass to a subsequence. For almost every $(t,x)$ the integrals $\int g_n(t,x,v)\psi(v)\dd v$ converge to $\int G(t,x,v)\psi(v)\dd v$ for all $\psi$ in a countable dense set, that is, $g_n(t,x,\cdot)\to G(t,x,\cdot)$ in the weak-$*$ sense. By Lemma~\ref{lem:gaincont}
\[
Q^+(g_n,g_n)\to Q^+(G,G)\qquad\text{and}\qquad\nu_{g_n}\to\nu_G
\]
for almost every $(t,x)$ and all $v$. Also $Q^+(g_n,g_n)-\nu_{g_n}g_n=q_n\to0$ almost everywhere, for a subsequence. So $g_n$ converges almost everywhere on the set $\{\nu_G>0\}$, and the limit is $G$. If $\nu_G(t,x,v)=0$, then $G(t,x,\cdot)=0$, and the integral of $g_n(t,x,\cdot)$ tends to zero. Since $g_n\le C\ang v^{-p}$, we get $g_n\to G$ strongly in $L^1$, and almost everywhere for a further subsequence. The exchange of the velocities before and after a collision preserves null sets. So the four factors in $\mathfrak D[g_n]$ converge almost everywhere, by Fatou's lemma the dissipation of $G$ is zero, and $GG_*=G'G'_*$ almost everywhere.

Hence for almost every $(t,x)$ the function $G(t,x,\cdot)$ is zero or a Maxwellian. This is classical \cite{CIP}, and it can be seen as follows. Let $\phi$ be the Fourier transform of $G(t,x,\cdot)$, divided by its value at $0$. The function $G(V+\frac u2)G(V-\frac u2)$ depends only on $V$ and $|u|$. So $\phi(a+b)\phi(a-b)$ depends only on $a$ and $|b|$. We have $\phi\in C^2$. Near $0$ we differentiate the logarithm twice in $b$ at $b=0$: the Hessian of $\log\phi$ at $a$ is a multiple $c(a)$ of the identity. So the mixed derivatives are zero, $\log\phi$ is a sum of three functions of one variable each, and their second derivatives agree. Hence $c$ is constant. So $\phi$ is a Gaussian function in a ball around $0$. With $a=\xi/2$, $|b|=|a|$ and $b$ orthogonal to $a$ we have $\phi(\xi)=\phi(a+b)\phi(a-b)$ and $|a\pm b|=|\xi|/\sqrt2$. This extends the formula to all of $\R^3$. The quadratic form in the exponent is not zero, because $G(t,x,\cdot)$ is an integrable function and not a point mass.

\emph{Walls.} By Lemma~\ref{lem:good} and \eqref{eq:BC} the boundary values of $g_n$ at $x=0$ differ from $M_wj_0^n$ by functions that tend to zero in $L^1(|v_1|\dd v\dd t)$, now for \emph{both} signs of $v_1$. Test the equation for $g_n$ with smooth functions that vanish near $t=0$, $t=1$ and $v_1=0$, but not at the walls. The source tends to zero in $L^1$, and the terms at the walls converge, because $j_i^n\rightharpoonup j_i$. So $\partial_tG+v_1\partial_xG=0$ with $G(t,0,v)=M_w(v)j_0(t)$ for almost every $(t,v)$. Let $0<t<1$, $0<x<1$ and $|v_1|>x/\min\{t,1-t\}$. The line $x-v_1(t-t')$ meets the wall $x=0$ at the time
$t'=t-x/v_1\in(0,1)$, in the past if $v_1>0$ and in the future if $v_1<0$. Therefore
\begin{equation}\label{eq:Gj}
G(t,x,v)=M_w(v)\,j_0\Bigl(t-\frac x{v_1}\Bigr)\qquad\text{for almost every such }(t,x,v).
\end{equation}

\emph{The limit is $\Meq$.} Fix $(t,x)$ outside a null set. If $G(t,x,\cdot)=0$, then $j_0=0$ almost everywhere on $(t-\min\{t,1-t\},t+\min\{t,1-t\})$ by \eqref{eq:Gj}. If not, then $\log G(t,x,v)=\alpha+\beta\cdot v-\gamma|v|^2$, and the dependence of \eqref{eq:Gj} on $v_2,v_3$ shows that
$\gamma=\frac12$ and $\beta_2=\beta_3=0$. So $2\pi e^{\alpha+\beta_1v_1}=j_0(t-x/v_1)$, that is,
\[
j_0(t')=2\pi\exp\Bigl(\alpha+\frac{\beta_1x}{t-t'}\Bigr)\qquad\text{for almost every }t'\text{ with }|t-t'|<\min\{t,1-t\}.
\]
Since $j_0$ is bounded on both sides of $t$, $\beta_1=0$. So in both cases $j_0$ is constant on this interval, and $G(t,x,\cdot)=j_0M_w$. Let $t$ tend to $\frac12$. Then $j_0$ is constant on $(0,1)$, and $G=j_0M_w$ for almost every $(t,x)$. The mass is conserved, so $G$ has mass $m>0$, and it is the wall Maxwellian with this mass.

Hence $g_n-\Meq^n\to0$ in $L^1$. By the uniform bound in $\norm\cdot_p$ and $p>5$, for a subsequence
\[
\int_0^1H(g_n(t)|\Meq^n)\dd t\to0 .
\]
This contradicts \eqref{eq:gn}.
\end{proof}

\subsection{Convergence in the supremum norm}
\begin{proof}[Proof of Theorem~\ref{thm:WB}]
Let $d=f-\Meq$, and let $j_*$ be the wall flux of $\Meq$, so that $\Meq=j_*M_w$. Then
\begin{equation}\label{eq:dW}
(\partial_t+v_1\partial_x+\nu_f)|d|\le\mathcal R:=Q^+(|d|,f+\Meq)+\Meq\nu_{|d|},
\end{equation}
and at the walls $|d|=M_w|j_i-j_*|$ for the emitted particles. In this section let $J(t)$ be the sum of the fluxes of $|d|$ that hit the two walls, so that $|j_i-j_*|\le J$, and let $\Xi(t,x)=\int\ang w|d(t,x,w)|\dd w$. The flux $J$ is known for almost every $t$, so bounds and suprema of $J$ are essential ones. As in the first paper, see (5.1) and (6.6) there, for $\delta\in(0,1)$
\begin{equation}\label{eq:RW}
\mathcal R\le C\ang v^{1-p},\qquad\mathcal R(t,x,v)\le C\bigl(\delta^{-1}\Xi(t,x)+\delta^2\bigr).
\end{equation}
We say that a quantity is \emph{small} if for every $\epsilon>0$ it is at most $\epsilon$ for all times after some $T(\epsilon)$ and for all solutions in the theorem. By Proposition~\ref{prop:WL1} and the bound in $\norm\cdot_p$, $\int\ang v^2|d|\dd v\dd x$ is small.

\emph{(i) $\int_t^{t+1}J\dd s$ is small.} Integrate \eqref{eq:dW} against the function $\mathsf H$ in \eqref{eq:Phi}. Particles that leave a wall do not contribute, and those that hit it contribute $-J$. So
\[
\int_t^{t+1}J\dd s\le\norm{d(t)}_{L^1}+C\int_t^{t+1}\int\ang v|d|\dd v\dd x\dd s .
\]

\emph{(ii) A general estimate.} Let $L\ge1$ and $\kappa\in(0,1)$, and let $\chi(v)\ge0$ with $\chi\le\ang v$. Follow a characteristic from $(t,x)$ backward until the time $t-L$ or until it meets a wall, at the time $t-s_*$. The gain part of $|d|$ satisfies
\begin{equation}\label{eq:gainW}
\int\chi(v)\int_0^{\min\{L,s_*\}}\mathcal R(t-s,x-v_1s,v)\dd s\dd v\le C\kappa+C(L,\kappa,A,\delta)\sup_{[t-L,t]}\int\Xi\dd x+C(L)\bigl(A^{5-p}+A^4\delta^2\bigr)
\end{equation}
for all $A\ge1$, $\delta\in(0,1)$ and $x\in[0,1]$. Indeed, the times $s<\kappa$ and the velocities $|v|>A$ are controlled by the first bound in \eqref{eq:RW}. For the rest use the second bound and substitute $y=x-v_1s$ for $v_1$, with $\dd v_1=\dd y/s\le\kappa^{-1}\dd y$. So the left side of \eqref{eq:gainW} is small for each $L$.

\emph{(iii) $J(t)$ is small.} Take $x=0$ and $\chi=|v_1|\mathbf 1_{\{v_1<0\}}$. A characteristic that arrives from the time $t-L$ has $|v_1|\le1/L$, and these contribute at most $CL^{-2}$. Those that come from the other wall contribute at most
\begin{equation}\label{eq:kr}
\int_0^Lk(r)J(t-r)\dd r\le C\int_{t-L}^tJ\dd s,\qquad k(r)=r^{-3}e^{-1/(2r^2)} ,
\end{equation}
where $k$ is the density of $r=1/v_1$ under the measure $v_1M_w\dd v$ on $\{v_1>0\}$. This is small by (i). The gain is small by (ii). Choose $L$ large first.

\emph{(iv) $\sup_x\Xi(t,x)$ is small.} Take $\chi=\ang v$. The characteristics that arrive from the time $t-L$ have $|v_1|\le1/L$ and contribute at most $CL^{-1}$. Those that come from a wall contribute at most $C\sup_{[t-L,t]}J$. The gain is small by (ii).

\emph{(v) $\sup_{x,v}|d(t,x,v)|$ is small.} By (iv), $\nu_f\ge\nu_\Meq-2\ang v\,\Xi\ge c\ang v$ for all late times. So along a characteristic $|d|$ is at most $Ce^{-cL}$, or $CJ$ at a wall, plus the integral of $\mathcal R$. By \eqref{eq:RW} the last one is at most $CL(\delta^{-1}\sup\Xi+\delta^2)$, which is small.

\emph{(vi) The norm $\norm\cdot_p$.} Let $q=\frac{6+p}2$. By (v) and the bound $\norm d_p\le C$ the norm $\norm d_q$ is small. Now the proof of \cite[Lemma 5.8]{R1} applies. The only new point is that a characteristic can start at a wall, where $\ang v^p|d|\le CJ$ is small. Let $\epsilon(a)$ be the supremum of $\norm{d(s)}_q+J(s)$ over $s\ge a$ and over all solutions in the theorem. It tends to zero as $a\to\infty$. We get for $t\ge a$ and large $a$, such that $\nu_f\ge c\ang v$ after the time $a$ and the coefficient for large $|v|$ in this proof stays below one,
\[
\norm{d(t)}_p\le Ce^{-c(t-a)}\norm{d(a)}_p+(1-\eta_1)\sup_{a\le s\le t}\norm{d(s)}_p+C\epsilon(a),
\]
with $\eta_1\in(0,1)$. Let $D(a)=\sup_{s\ge a}\norm{d(s)}_p\le C$, now also with the supremum over all solutions in the theorem. Then $D(a+L)\le Ce^{-cL}+(1-\eta_1)D(a)+C\epsilon(a)$ for every $L\ge0$ and large $a$. The function $D$ does not increase, so it has a limit $D_\infty$. For fixed $L$ and $a\to\infty$ we get $D_\infty\le Ce^{-cL}+(1-\eta_1)D_\infty$. Now let $L\to\infty$. So $D_\infty=0$.
\end{proof}

\section{Nearly equal walls}\label{sec:two}

\subsection{Statement}
If the two walls have nearly the same temperature and velocity, much more is true: there is only one steady state, and it attracts all solutions.

\begin{theorem}[Nearly equal walls]\label{thm:all}
Let $p>6$ and $m_0>0$. There is $\Delta_*>0$, depending only on $p$ and $m_0$, such that the following holds for all walls with
\[
|\theta_0-\theta_1|\le\Delta_*\theta_1\qquad\text{and}\qquad|U_0-U_1|\le\Delta_*\theta_1^{1/2} .
\]
There is exactly one steady state $\bar F\ge0$ of \eqref{eq:B}, \eqref{eq:BC} with mass $m_0$ and $\norm{\bar F}_p<\infty$. For every datum $f_0\ge0$ with mass $m_0$ and $\norm{f_0}_p<\infty$ the solution satisfies
\[
\norm{f(t)-\bar F}_p\le Ce^{-\lambda t}\qquad\text{for all }t\ge0,
\]
where $\lambda>0$ depends only on $p$, $m_0$ and $\theta_1$, and $C$ depends only on these numbers, on $|U_1|$ and on $\norm{f_0}_p$.
\end{theorem}
If the two walls are equal, the steady state is the Maxwellian with their temperature and velocity, and the theorem says that the gas converges to equilibrium exponentially fast. Near $\bar F$ such a statement is known in general bounded domains for small variations of the wall temperature, for walls at rest and for data with exponential velocity decay, by Esposito, Guo, Kim and Marra \cite{EGKM}. Here the data have any size, and they need only polynomial decay in velocity.

We use the frame in which the wall $x=1$ is at rest, and the units with $a=\theta_1$, see Section~\ref{sub:setting}. So we may assume that $\theta_1=1$ and $U_1=0$. In the lemmas below we allow any two walls with
\[
\Delta=|\theta_0-1|+|\theta_1-1|+|U_0|+|U_1|\le\tfrac12 .
\]

In this section $C,c>0$ depend only on $p$ and $m_0$, unless another dependence is shown. They do not depend on $\Delta$. The letter $J$ stands for fluxes of differences of solutions in this section, as in Section~\ref{sec:conv}. We write $M_w=M_1$, and $\Meq$ is the wall Maxwellian of temperature one with mass $m_0$. For every $q$ there is $C_q$ with
\begin{equation}\label{eq:MM}
|\mathcal W_i(v)-M_w(v)|\le C_q\Delta\ang v^{-q},\qquad\int_{\{v_1>0\}}v_1(\mathcal W_i-M_w)\dd v=0 .
\end{equation}

\subsection{The linear equation near \texorpdfstring{$\Meq$}{the Maxwellian}}
In this subsection the walls have temperature one. Let $\nu=\nu_\Meq\ge\nu_0\ang v$, and let $Q(g,h)$ be the symmetric bilinear form with $Q(g,g)$ as above. Let $Lg=2Q(\Meq,g)=-\nu g+Kg$ as in \cite[Section 5.3]{R1}. For a function $g$ let $j_0[g]=\int_{\{v_1<0\}}|v_1|g(0,v)\dd v$ and $j_1[g]=\int_{\{v_1>0\}}v_1g(1,v)\dd v$. We consider
\begin{equation}\label{eq:lin}
\partial_tg+v_1\partial_xg=Lg+N,\qquad g(t,0,v)=M_wj_0[g]+b_0\ (v_1>0),\qquad g(t,1,v)=M_wj_1[g]+b_1\ (v_1<0),
\end{equation}
with given $N(t,x,v)$ and $b_i(t,v)$. Let $\norm g_X=\sup\ang v^2\Meq^{-1/2}|g|$, and let ${\mathcal Y}=L^2((0,1)\times\R^3;\Meq^{-1}\dd x\dd v)$.

\begin{lemma}[Damped transport]\label{lem:damped}
Let $0\le\lambda<\nu_0$ and
\begin{equation}\label{eq:kappal}
\kappa_\lambda=\int_{\{v_1>0\}}v_1M_w(v)e^{-(\nu(v)-\lambda)/v_1}\dd v .
\end{equation}
Then $\kappa_\lambda<1$. Let $U(t)$ be the semigroup of $\partial_tg+v_1\partial_xg=-\nu g$ with $g=M_wj_i[g]$ for the particles that leave the walls. Then $\norm{U(t)g}_{\mathcal Y}\le\norm g_{\mathcal Y}$ and $\norm{U(t)g}_X\le C_\lambda e^{-\lambda t}\norm g_X$.
\end{lemma}
\begin{proof}
For $g\in X$ the two fluxes $j_i[U(t)g]$ solve a system of two renewal equations, because a particle that hits a wall comes from time zero or from the other wall. The kernels have integrals of at most $\kappa_0<1$, so there is exactly one bounded solution, and it defines $U(t)g$ along characteristics.

We have $\kappa_\lambda<\int_{\{v_1>0\}}v_1M_w=1$, because $\nu>\lambda$. A particle that hits the wall $x=0$ at time $t$ with velocity $v$ started at time zero, or it left the wall $x=1$ at time $t-1/|v_1|$. So $J(t)=e^{\lambda t}\max_i|j_i[U(t)g]|$ satisfies $\sup_{s\le t}J\le C\norm g_X+\kappa_\lambda\sup_{s\le t}J$. Hence $J\le C\norm g_X$. Along a characteristic $e^{\lambda t}|U(t)g|$ is at most its value at time zero or $M_wJ$ at a wall, and $\norm{M_w}_X<\infty$. In ${\mathcal Y}$ the walls contribute to $\frac{\mathrm d}{\mathrm dt}\norm{U(t)g}_{\mathcal Y}^2$ the terms $j_i^2/j_*-\int_{\mathrm{hits}}|v_1|g^2\Meq^{-1}\dd v\le0$, where $\Meq=j_*M_w$, by the Cauchy--Schwarz inequality. For $g\in X$ one can integrate along characteristics, first over $|v|\le V$, and then let $V\to\infty$, since the fluxes are bounded and the other terms have one sign. Since $X$ is dense in ${\mathcal Y}$, $U(t)$ extends to a contraction semigroup on ${\mathcal Y}$. It is strongly continuous, because this is clear for bounded functions $g$ with bounded support in $v$ that vanish near the walls.
\end{proof}

The operator $K$ is bounded on $X$ and on ${\mathcal Y}$, \cite[Lemma 5.5]{R1}. So Duhamel's formula defines the semigroup $S(t)$ of \eqref{eq:lin} with $N=0$ and $b_i=0$ on both spaces. Translations are not strongly continuous in the norm of $X$. Therefore all integrals over time are taken in ${\mathcal Y}$ or along characteristics, and are then estimated in the supremum norms. On $X$ the operators $S(t)$ are bounded for bounded times. On ${\mathcal Y}$ they form a contraction semigroup, since $\langle Lg,g\rangle_{\mathcal Y}\le0$. They preserve the mass, and $S(t)\Meq=\Meq$.

\begin{lemma}[Linear decay]\label{lem:2lin}
There are $\lambda_0>0$ and $C$ with $\norm{S(t)g}_X\le Ce^{-\lambda_0t}\norm g_X$ for all $g\in X$ with $\int g\dd v\dd x=0$.
\end{lemma}
\begin{proof}
\emph{Decay in ${\mathcal Y}$.} We claim that there is $\vartheta<1$ with $\norm{S(1)g}_{\mathcal Y}\le\vartheta\norm g_{\mathcal Y}$ if $\int g=0$. It is enough to show this for $g\in X$, because these functions are dense in $\{g\in {\mathcal Y}:\int g=0\}$. For them $S(t)g$ is bounded in $X$ for $t\le1$ and has traces at the walls along characteristics. For $g(t)=S(t)g$ and with $\mathsf P_ig=M_wj_i[g]$,
\begin{equation}\label{eq:2energy}
\norm{g(1)}_{\mathcal Y}^2+2\int_0^1\langle-Lg,g\rangle_{\mathcal Y}\dd t+\int_0^1\sum_i\int_{\mathrm{hits}}|v_1||g-\mathsf P_ig|^2\Meq^{-1}\dd v\dd t=\norm{g(0)}_{\mathcal Y}^2 .
\end{equation}
Here we first integrate over $|v|\le V$ and $0<t<1$, and then let $V\to\infty$. The emitted particles have bounded fluxes, so their square is integrable with the weight $|v_1|\Meq^{-1}$, and the term with $K$ is integrable, because $K$ is bounded on ${\mathcal Y}$. The terms with $\nu g^2$ and with the particles that hit a wall have one sign. So they are integrable too, although a bound in $X$ does not give this at a fixed time.
Suppose that the claim is false. Then there are solutions $g_n$ with $g_n(0)\in X$, $\norm{g_n(0)}_{\mathcal Y}=1$, $\int g_n=0$ and $\norm{g_n(1)}_{\mathcal Y}\to1$. The two integrals in \eqref{eq:2energy} tend to zero, and $g_n\rightharpoonup g$ weakly in $L^2(0,1;{\mathcal Y})$ for a subsequence. Let $\mathsf P$ be the projection of $L^2(\Meq^{-1}\dd v)$ onto $\mathrm{span}\{\Meq,v_i\Meq,|v|^2\Meq\}$. By the coercivity of $L$, $(1-\mathsf P)g_n\to0$ in $L^2(0,1;{\mathcal Y})$, also with the weight $\nu$.

\emph{No concentration at the walls.} Use the function $\mathsf H$ in \eqref{eq:Phi}. The derivative of $\int\mathsf Hg_n^2\Meq^{-1}\dd v\dd x$ in time shows that $\int_0^1\int_{\mathrm{hits}}|v_1|g_n^2\Meq^{-1}\dd v\dd t\le C$, since the emitted particles do not contribute and $\int_0^1\int\nu g_n^2\Meq^{-1}\le C$. The fluxes of $g_n^2\Meq^{-1}$ out of the walls are not larger. A particle with $|v_1|\ge\rho$ leaves the strip $\{x<\rho^2\}$ within the time $\rho$. So the integral of $g_n^2\Meq^{-1}$ over the strip, over $|v_1|\ge\rho$ and over $t\in(0,1)$ is at most $C\rho$: multiply the equation for $g_n^2\Meq^{-1}$ by the function $\min\{x,\rho^2\}/v_1$, which has size at most $\rho$. For $|v_1|<\rho$ we use that $g_n$ is close to $\mathsf Pg_n$, and $\int_{\{|v_1|<\rho\}}|\mathsf Pg_n|^2\Meq^{-1}\dd v\le C\rho\int|\mathsf Pg_n|^2\Meq^{-1}\dd v$. The strip at $x=1$ is similar.

By velocity averaging in the interior \cite{GLPS} the functions $\mathsf Pg_n$ converge strongly in $L^2_{\mathrm{loc}}$, and with the last step in $L^2(0,1;{\mathcal Y})$. As $\norm{g_n(t)}_{\mathcal Y}$ does not increase in $t$, it tends to $1$ for every $t$, and $g\ne0$. So $g=\mathsf Pg=(a+b\cdot v+c|v|^2)\Meq$ solves $\partial_tg+v_1\partial_xg=0$. Comparison of the powers of $v$ gives
\[
\partial_xc=0,\quad\partial_tc=0,\quad\partial_xb=0,\quad\partial_tb_2=\partial_tb_3=0,\quad\partial_tb_1+\partial_xa=0,\quad\partial_ta=0 .
\]
By the bound for $\int_0^1\int_{\mathrm{hits}}$ above, the traces of $g_n$ are bounded in $L^2$ with the weight $|v_1|\Meq^{-1}$. Also $Lg_n=L(1-\mathsf P)g_n\to0$ in $L^2$ with the weight $\nu^{-1}\Meq^{-1}$. So we can pass to the limit in the weak form of the equation with test functions that vanish near $t=0$, $t=1$ and $v_1=0$, but not at the walls. This shows that the traces of $g_n$ converge weakly to those of $g$. The last term in \eqref{eq:2energy} tends to zero. So the trace of $g$ at $x=0$ is a multiple of $\Meq$ for almost every $t$, first for $v_1<0$ and by the boundary condition also for $v_1>0$. Hence $b=0$ and $c=0$, and then $\partial_xa=0$. So $g$ is a multiple of $\Meq$. Its integral is zero, thus $g=0$, a contradiction. This proves the claim, and so $\norm{S(t)g}_{\mathcal Y}\le Ce^{-\lambda_1t}\norm g_{\mathcal Y}$ if $\int g=0$.

\emph{From ${\mathcal Y}$ to $X$.} Let $0<\lambda_0<\min\{\frac12\nu_0,\lambda_1\}$, and use Lemma~\ref{lem:damped} with a rate strictly between $\lambda_0$ and $\nu_0$. As in \cite[Lemma 5.6]{R1} we use Duhamel's formula twice:
\[
g(t)=U(t)g(0)+\int_0^tU(t-s)KU(s)g(0)\dd s+\int_0^t\int_0^sU(t-s)KU(s-s')Kg(s')\dd s'\dd s ,
\]
replace the kernel $k$ of $\Meq^{-1/2}K\Meq^{1/2}$ by the bounded kernel $k_N$ with support in $\{|v|,|w|\le A_N\}$ of \cite[Lemma 5.5]{R1}, and remove the times with $s-s'<\kappa$. By Lemma~\ref{lem:damped} the errors are at most $C(N^{-1}+\kappa)e^{-\lambda_0t}\sup_{s\le t}e^{\lambda_0s}\norm{g(s)}_X$. It remains to show that for $g\in X$, $\tau\ge\kappa$ and with $K_N$ the operator with kernel $\Meq(v)^{1/2}k_N(v,w)\Meq(w)^{-1/2}$
\begin{equation}\label{eq:smooth}
\norm{K_NU(\tau)K_Ng}_X\le C(N,\kappa)e^{-\lambda_0\tau}\norm g_{\mathcal Y} .
\end{equation}
Then the proof ends as in \cite{R1}: the double integral over $s$ and $s'$ is bounded by $Ce^{-\lambda_0t}\norm{g(0)}_{\mathcal Y}\le Ce^{-\lambda_0t}\norm{g(0)}_X$, because the damped transport decays at a rate larger than $\lambda_0$ and $g$ decays in ${\mathcal Y}$ at the rate $\lambda_1>\lambda_0$. Let $\gamma(x)=(\int|g(x,v)|^2\Meq^{-1}\dd v)^{1/2}$. Then $|K_Ng(x,w)|\le C_N\gamma(x)\mathbf 1_{\{|w|\le A_N\}}$, and the left side of \eqref{eq:smooth} is at most $C_N\sup_x\int_{\{|w|\le A_N\}}|U(\tau)K_Ng(x,w)|\dd w$. For the particles that did not meet a wall this integral is at most $C_Ne^{-\nu_0\tau}\int\gamma(x-\tau w_1)\dd w_1\le C_N\kappa^{-1}e^{-\nu_0\tau}\norm\gamma_{L^1}$.

Now let $j(\tau)$ be the sum of the absolute fluxes of $U(\tau)K_Ng$ that hit the walls. The particles that come from time zero contribute at most
\[
C_Ne^{-\nu_0\tau}\int_0^{A_N}|w_1|\bigl[\gamma(\tau w_1)\mathbf 1_{\{\tau w_1<1\}}+\gamma(1-\tau w_1)\mathbf 1_{\{\tau w_1<1\}}\bigr]\dd w_1\le C_Ne^{-\nu_0\tau}\tau^{-1/2}\norm\gamma_{L^2}
\]
by the Cauchy--Schwarz inequality. The particles that come from the other wall contribute at most $\int_0^\tau k(r)e^{-\nu_0r}j(\tau-r)\dd r$, with the bounded kernel $k(r)$ in \eqref{eq:kr} and $\int_0^\infty k(r)e^{(\lambda_0-\nu_0)r}\dd r<1$. Iteration of this inequality gives $j(\tau)\le C_N(1+\tau^{-1/2})e^{-\lambda_0\tau}\norm\gamma_{L^2}$, because $k$ is bounded and its convolution with $\tau^{-1/2}e^{-\lambda_0\tau}$ has no singularity. The particles that left the wall $x=0$ at time $\tau-r$, $r=x/w_1$, contribute to the integral over $\{|w|\le A_N\}$ nothing if $\tau<x/A_N$, and otherwise at most
\[
C\int_{x/A_N}^\tau\frac x{r^2}e^{-\nu_0r}j(\tau-r)\dd r .
\]
For $r\le\tau/2$ use $j(\tau-r)\le C_N(1+\kappa^{-1/2})e^{-\lambda_0(\tau-r)}\norm\gamma_{L^2}$ and $\int_{x/A_N}^\infty xr^{-2}\dd r=A_N$. For $r\ge\tau/2$ use $xr^{-2}\le4\kappa^{-2}$, $e^{-\nu_0r}\le e^{-\nu_0\tau/2}\le e^{-\lambda_0\tau}$ and that $j$ is integrable. The other wall is similar. This proves \eqref{eq:smooth}.
\end{proof}

\subsection{Nonlinear stability near \texorpdfstring{$\Meq$}{the Maxwellian}}
By a solution of \eqref{eq:lin} we mean a measurable function $g$, bounded in $\norm\cdot_q$ on bounded time intervals, that is absolutely continuous along almost every characteristic up to the walls, satisfies the equation along it, and satisfies the two conditions at the walls for almost every $t$. The values at the walls are the limits along characteristics. So the fluxes $j_i[g]$ are defined for almost every $t$, and they are bounded by $C\sup_t\norm{g(t)}_q$.
\begin{lemma}\label{lem:2source}
Let $q>6$. There is $\lambda_2>0$ such that for $0\le\lambda\le\lambda_2$ the following holds. Let $g_0$, $N$ and $b_i$ be measurable with $\norm{g_0}_q<\infty$, $\int g_0\dd v\dd x=0$, $\int N\dd v=0$, $\int_{\{v_1>0\}}v_1b_0\dd v=\int_{\{v_1<0\}}v_1b_1\dd v=0$ and
\[
\ang v^q|N(t)|\le\nu\,n\,e^{-\lambda t},\qquad\ang v^q|b_i(t)|\le\beta e^{-\lambda t}.
\]
Then \eqref{eq:lin} has exactly one solution with $g(0)=g_0$, and $\sup_te^{\lambda t}(\norm{g(t)}_q+|j_0[g]|+|j_1[g]|)\le C(\norm{g_0}_q+n+\beta)$, where $C$ depends only on $q$ and $m_0$.
\end{lemma}
\begin{proof}
By \cite[Lemma 5.4]{R1} there are $\eta_1\in(0,\frac14)$ and $R_0$ such that for $R\ge R_0$ the operator $K_s=\mathbf 1_{\{|v|\ge R\}}K$ satisfies $\ang v^q|K_sg|\le(1-2\eta_1)\nu\norm g_q$. Let $K_c=K-K_s$. Then $\norm{K_cg}_X\le C(R)\norm g_q$. We choose $\lambda_2<\lambda_0$ with $\lambda_2\le\min\{\eta_1\nu_0,\frac12\nu_0\}$. We write $g=e_1+e_2$ with
\begin{align*}
\partial_te_1+v_1\partial_xe_1&=-\nu e_1+K_se_1+N,&e_1(0)&=g_0,&e_1&=M_wj_i[e_1]+b_i\text{ at the walls},\\
\partial_te_2+v_1\partial_xe_2&=Le_2+K_ce_1,&e_2(0)&=0,&e_2&=M_wj_i[e_2]\text{ at the walls}.
\end{align*}

\emph{The function $e_1$.} Let $|||g|||=\sup_te^{\lambda t}\norm{g(t)}_q$ and $J=\sup_te^{\lambda t}\max_i|j_i[e_1](t)|$. A particle that hits a wall comes from time zero or from the other wall. On its way it collects $K_se_1+N$, where $K_se_1$ is zero for $|v|<R$. Since $\int_{\{|v|\ge R\}}|v_1|\ang v^{-q}\dd v\le CR^{4-q}$,
\[
J\le\kappa_\lambda J+C\bigl(\norm{g_0}_q+n+\beta+R^{4-q}|||e_1|||\bigr).
\]
Since $\lambda\le\nu_0/2$, we have $\kappa_\lambda\le\kappa_{\nu_0/2}<1$, and so $J\le C(\norm{g_0}_q+n+\beta+R^{4-q}|||e_1|||)$ with $C$ independent of $R$. Along characteristics, and since $\lambda\le\eta_1\nu_0$,
\[
|||e_1|||\le\norm{g_0}_q+CJ+\beta+\frac{1-2\eta_1}{1-\eta_1}|||e_1|||+\frac n{1-\eta_1}.
\]
Now fix $R$ so large that $CR^{4-q}$ is small compared with $\eta_1$. Then $|||e_1|||+J\le C(\norm{g_0}_q+n+\beta)$.

The same estimates give the existence of $e_1$. For a measurable function $z$ with $|||z|||<\infty$ and measurable trial fluxes $\phi_0,\phi_1$ with $e^{\lambda t}|\phi_i|$ bounded, all modulo null sets, let $e$ solve the equation without collisions $\partial_te+v_1\partial_xe=-\nu e+K_sz+N$ with $e(0)=g_0$ and $e=M_w\phi_i+b_i$ for the particles that leave the walls. It is given by an explicit integral along each characteristic, and so are its values at the walls. We map $(z,\phi_0,\phi_1)$ to $(e,j_0[e],j_1[e])$. By the two estimates above this map is a contraction in the norm $|||z|||+A\sup_te^{\lambda t}\max_i|\phi_i|$, if first $A$ and then $R$ is large. The space of these triples is complete. So there is a fixed point $(z,\phi_0,\phi_1)$. Then $z=e$ almost everywhere, and $e$ is absolutely continuous along characteristics and has the fluxes $\phi_i$. This is $e_1$.

\emph{The function $e_2$.} Let $\Pi g=m_0^{-1}(\int g\dd v\dd x)\Meq$. We first define $e_2$ as a function with values in ${\mathcal Y}$ by Duhamel's formula $e_2(t)=\int_0^tS(t-s)K_ce_1(s)\dd s$. Since $S$ preserves the mass, the mass of $e_2$ changes at the rate $\int K_ce_1$. The fluxes of $M_wj_i$ and of what hits the walls are equal, and those of $b_i$ are zero. So the mass of $e_1$ changes at the rate $-\int K_ce_1$. Hence $\Pi e_2=-\Pi e_1$, and $(1-\Pi)e_2(t)=\int_0^tS(t-s)(1-\Pi)K_ce_1(s)\dd s$. Since $\lambda\le\lambda_2<\lambda_0$, Lemma~\ref{lem:2lin} bounds this in $X$ by $Ce^{-\lambda t}|||e_1|||$, where the integral is taken in ${\mathcal Y}$ as in \cite[Proposition 5.7]{R1}. It remains to find the representative of $e_2$ with its values at the walls. The function $\mathsf S=Ke_2+K_ce_1$ is bounded in $X$ on bounded time intervals, and $e_2(t)=\int_0^tU(t-s)\mathsf S(s)\dd s$ in ${\mathcal Y}$. Let $\phi_0,\phi_1$ be the bounded solutions of the two renewal equations in the proof of Lemma~\ref{lem:damped}, where the particles do not start at time zero but from the source $\mathsf S$. Define $\bar e$ along each characteristic by $\partial_t\bar e+v_1\partial_x\bar e=-\nu\bar e+\mathsf S$, $\bar e(0)=0$ and $\bar e=M_w\phi_i$ for the particles that leave the wall $i$. Then $\bar e$ is absolutely continuous along characteristics up to the walls, it has the fluxes $j_i[\bar e]=\phi_i$, and these are bounded in terms of the norm of $\mathsf S$ in $X$. This holds for all times with the weight $e^{\lambda t}$, as in the proof of Lemma~\ref{lem:damped}, since $e^{\lambda t}\norm{\mathsf S(t)}_X\le C|||e_1|||$ and $\lambda<\nu_0$. If all particles start at one time $s$ with the density $\mathsf S(s)$, the same construction gives $U(t-s)\mathsf S(s)$. Everything is linear in the source. So by Fubini's theorem $\bar e(t)=\int_0^tU(t-s)\mathsf S(s)\dd s=e_2(t)$ almost everywhere.

\emph{Uniqueness.} The difference $g$ of two solutions satisfies \eqref{eq:lin} with $N=0$, $b_i=0$ and $g(0)=0$. So $(\partial_t+v_1\partial_x+\nu)|g|\le2Q^+(\Meq,|g|)+\Meq\nu_{|g|}$, and for the particles that leave a wall $|g|\le M_wj_i[|g|]$. As in the proof of Lemma~\ref{lem:WL1} the integral of $(\ang v^2+4\mathsf H)|g|$ satisfies Gronwall's inequality. Hence $g=0$.
\end{proof}

\begin{proposition}\label{prop:2near}
Let $q>6$. There are $r_0,\Delta_1,\lambda,C>0$, depending only on $q$ and $m_0$, such that for $\Delta\le\Delta_1$:
\begin{itemize}
\item[(i)] If $h_0\ge0$ has mass $m_0$ and $\norm{h_0-\Meq}_q\le r_0$, then \eqref{eq:B}, \eqref{eq:BC} has a global solution $h\ge0$, unique among nonnegative solutions that are bounded in $\norm\cdot_q$ on bounded time intervals, and $\norm{h(t)-\Meq}_q\le C(\norm{h_0-\Meq}_q+\Delta)$.
\item[(ii)] Two such solutions satisfy $\norm{h(t)-\tilde h(t)}_q\le Ce^{-\lambda t}\norm{h_0-\tilde h_0}_q$.
\item[(iii)] There is a stationary solution $\bar F\ge0$ with mass $m_0$ and $\norm{\bar F-\Meq}_q\le C\Delta$, and $\norm{h(t)-\bar F}_q\le Ce^{-\lambda t}$ for every solution in {\rm(i)}.
\end{itemize}
\end{proposition}
\begin{proof}
Let $e=h-\Meq$, and let $j_*$ be the wall flux of $\Meq$, so $\Meq=j_*M_w$. Then \eqref{eq:B}, \eqref{eq:BC} is \eqref{eq:lin} for $g=e$ with
\[
N=Q(e,e),\qquad b_i=(\mathcal W_i-M_w)(j_*+j_i[e]) .
\]
Here $\int N\dd v=0$, and by \eqref{eq:MM} the $b_i$ have flux zero and $\ang v^q|b_i|\le C\Delta(1+|j_i[e]|)$. Also $\ang v^q|N|\le C\nu\norm e_q^2$. We look for a fixed point $(e,\phi_0,\phi_1)$, where the $\phi_i(t)$ are trial fluxes. Take $\phi_i$ in place of $j_i[e]$ in $b_i$, let $\bar e$ be the solution of the linear problem with these data, and map $(e,\phi_0,\phi_1)$ to $(\bar e,j_0[\bar e],j_1[\bar e])$. Here $e$ runs through measurable functions and the $\phi_i$ through bounded measurable functions, modulo null sets, so the space is complete. They define $N$ and $b_i$, and the lemma gives an output $\bar e$ that is absolutely continuous along characteristics, with its values at the walls. The fixed point inherits this representative. By Lemma~\ref{lem:2source} with $\lambda=0$ this is a contraction on a ball of radius $C(\norm{h_0-\Meq}_q+\Delta)$, in the norm $\sup_t(\norm e_q+\max_i|\phi_i|)$. This gives a solution with the bound in (i). For two solutions $e-\tilde e$ solves \eqref{eq:lin} with $N=Q(e-\tilde e,e+\tilde e)$ and $b_i=(\mathcal W_i-M_w)j_i[e-\tilde e]$. Lemma~\ref{lem:2source} with a small $\lambda>0$ gives (ii), because $N$ and $b_i$ are absorbed if $r_0$ and $\Delta_1$ are small. (To have finite norms, first replace $N$ and $b_i$ by zero after a time $T$. By uniqueness this does not change the solution up to $T$. The constants do not depend on $T$.)

\emph{Nonnegativity.} We modify the argument in \cite[Proposition 5.7]{R1}. Let $k_0=\Meq$ and let $k_{n+1}$ solve
\[
\partial_tk_{n+1}+v_1\partial_xk_{n+1}+\nu_{k_n}k_{n+1}=Q^+(k_n,k_n),\qquad k_{n+1}(0)=h_0,
\]
with $k_{n+1}=\mathcal W_ij_i[k_{n+1}]$ for the particles that leave the walls. For given $k_n$ the function $k_{n+1}$ exists on a short time interval by the renewal argument in the proof of Lemma~\ref{lem:Wloc}.
All $k_n$ are nonnegative. Let $\norm{h_0-\Meq}_q\le\epsilon$, $\Delta\le\epsilon$ and $d_n=k_n-\Meq$. We show that $\norm{d_n}_q\le A\epsilon$ on $[0,\tau]$ for all $n$, if $A$ is large, and then $\tau$ and $\epsilon$ are small. Suppose this for $n$. We have
\[
(\partial_t+v_1\partial_x+\nu_{k_n})d_{n+1}=Q^+(d_n,2\Meq+d_n)-\Meq\nu_{d_n},
\]
and $d_{n+1}=\mathcal W_ij_i[d_{n+1}]+(\mathcal W_i-M_w)j_*$ for the particles that leave the walls. Also $\nu_{k_n}\ge(1-CA\epsilon)\nu$. As in \cite{R1}, the right side, multiplied by $\ang v^q$, is at most $(1-2\eta_1+CA\epsilon)\nu A\epsilon$ for $|v|\ge R$ and at most $C(R)A\epsilon$ for $|v|\le R$. For $t\le\tau$ a particle that hits a wall started at time zero, or it has $|v_1|\ge1/\tau$. For $\Delta\le\frac12$ we have $|v-rU_i|^2\ge\frac34|v|^2-1$ for $0\le r\le1$ and $\theta_i\le\frac32$, and so $|\mathcal W_i-M_w|\le C\Delta e^{-|v|^2/5}$. Hence
\[
\sup_{[0,\tau]}|j_i[d_{n+1}]|\le C\epsilon+Ce^{-1/(5\tau^2)}\Bigl(\sup_{[0,\tau]}|j_{1-i}[d_{n+1}]|+\epsilon\Bigr)+C\bigl(R^{4-q}+C(R)\tau\bigr)A\epsilon .
\]
Here $C$ does not depend on $R$. The particles that leave a wall have $\ang v^q|d_{n+1}|\le C|j_i[d_{n+1}]|+C\epsilon$. Choose first $R$ large, then $A$ large, then $\tau$ and $\epsilon$ small. Then this is at most $\frac12A\epsilon$, and along each characteristic $\ang v^q|d_{n+1}|\le\max\{\frac12A\epsilon,(1-\eta_1)A\epsilon\}$ for $|v|\ge R$, and $\ang v^q|d_{n+1}|\le\frac12A\epsilon+C(R)\tau A\epsilon$ for $|v|\le R$. Let $D_n=k_{n+1}-k_n$ for $n\ge0$. For $n\ge1$ these differences have datum zero, are reflected at the walls without a further term, and satisfy
\[
(\partial_t+v_1\partial_x+\nu_{k_n})D_n=Q^+(D_{n-1},k_n+k_{n-1})-k_n\nu_{D_{n-1}} .
\]
So they are estimated in the same way, now without the additive terms $C\epsilon$. With the same choice of the constants $\sup_{[0,\tau]}\norm{D_n}_q\le(1-\frac12\eta_1)\sup_{[0,\tau]}\norm{D_{n-1}}_q$. So $k_n$ converges to a nonnegative solution on $[0,\tau]$, and it is equal to $h$ by the same estimate for $h-k_n$, since by (i) also $h-\Meq$ is small. By (i) the solution $h$ stays in a small neighborhood of $\Meq$, and one repeats the argument on $[\tau,2\tau]$ and so on. Uniqueness is Lemma~\ref{lem:WL1}, whose proof needs only the weight $q>6$.

\emph{The stationary solution.} Let $h$ be the solution with $h_0=\Meq$. For $a\ge0$ also $h(\cdot+a)$ is a solution, and by (i) its datum satisfies the hypothesis of (ii) if $\Delta_1$ is small. So $\norm{h(t+a)-h(t)}_q\le C\Delta e^{-\lambda t}$, and $h(t)$ converges in $\norm\cdot_q$ to a function $\bar F$. The solution with datum $\bar F$ at time $a$ is the limit of $h(t+a)$ by (ii), so it is $\bar F$. The bound in (iii) follows from (i), and the convergence from (ii).
\end{proof}

\subsection{Comparison on a finite time interval}
Let $\mathfrak n[g]$ be the supremum over $x$ of $\int\ang w|g(x,w)|\dd w$.
\begin{lemma}\label{lem:2close}
Let $P\ge1$ and $T>0$. There is a function $\omega$ with $\omega(\Delta)\to0$ as $\Delta\to0$, depending only on $p,P,T$, such that the following holds. Let $f$ and $h$ be solutions with the same datum on $[0,T']$, $T'\le T$, the first one with walls at rest of temperature one and the second one with \eqref{eq:BC}, and let $\norm{f(t)}_p,\norm{h(t)}_p\le P$. Then for $d=h-f$ and almost all $t\le T'$
\[
\mathfrak n[d(t)]+\sup_{x,v}|d(t,x,v)|+|j_0[|d|](t)|+|j_1[|d|](t)|\le\omega(\Delta).
\]
\end{lemma}
\begin{proof}
If $\Delta=0$, then $d=0$ by uniqueness. Let $\Delta>0$. By Lemma~\ref{lem:WL1}, $\int\ang v^2|d(t)|\dd v\dd x\le C(P,T)\Delta$. As in \eqref{eq:dW} and \eqref{eq:RW}, $(\partial_t+v_1\partial_x)|d|\le\mathcal R$ with $\mathcal R\le C(P)\ang v^{1-p}$ and $\mathcal R\le C(P)(\delta^{-1}\Xi+\delta^2)$ for $\delta\in(0,1)$, where $\Xi=\int\ang w|d|\dd w$. Let $J=j_0[|d|]+j_1[|d|]$. The particles that leave a wall have $|d|\le \mathcal W_iJ+C(P)\Delta\ang v^{-p}$. The estimate \eqref{eq:gainW} holds with $L=T$, for characteristics that are followed back to time zero or to a wall. So with $k(r)\le C$ as before, now with a constant for all walls with $\Delta\le\frac12$,
\[
J(t)\le C\int_0^tJ(s)\dd s+\omega(\Delta),\qquad\Xi(t,x)\le C\sup_{[0,t]}J+\omega(\Delta).
\]
Here $\omega(\Delta)$ is obtained by choosing $A$, $\kappa$ and $\delta$ first and then $\Delta$. Gronwall's inequality gives the bounds for $J$ and $\Xi$. The bound for $|d|$ follows from the second bound for $\mathcal R$ along characteristics, with $\delta=\min\{\frac12,(\sup\Xi+\Delta)^{1/2}\}$.
\end{proof}
We may assume that $\omega$ is nondecreasing. The function $d$ is continuous in time with values in $L^1$, and bounds for $\mathfrak n[d(t)]$ and for $\sup|d(t)|$ are preserved by convergence in $L^1$. So these two bounds hold for every $t\le T'$.

\subsection{Proof of Theorem~\ref{thm:all}}
Let $\theta_1=1$, $U_1=0$ and $\Delta=|\theta_0-1|+|U_0|\le\frac12$. \emph{By Theorem~\ref{thm:ball} there is one constant $C_\infty$ for all these walls}, such that every solution $h$ satisfies $\norm{h(t)}_p\le C_\infty$ for $t\ge t_*(\norm{h(0)}_p)$. Before this time the norm is bounded in terms of $\norm{h(0)}_p$. So it is enough to consider data $f_0$ with $\norm{f_0}_p\le C_\infty$. Again by Theorem~\ref{thm:ball}, all solutions with such data satisfy $\norm{h(t)}_p\le W$ for all $t\ge0$, where $W$ depends only on $p$ and $m_0$. This is also true for the solution $f$ with the same datum between walls at rest of temperature one.

\emph{The solution comes close to $\Meq$.} Let $q=\frac{6+p}2$, let $r_0$ and $\Delta_1$ be the numbers in Proposition~\ref{prop:2near} for this $q$, and let $T_*$ be the time in Theorem~\ref{thm:WB} for $B=C_\infty$, $m_-=m_0$ and $r=r_0/2$. Here we first make $r_0$ so small that the estimates for the weight $p$ below hold. After this $T_*$ is fixed. Lemma~\ref{lem:2close} for $P=W$ and $T=T_*$ gives for $R\ge1$
\[
\norm{h(T_*)-f(T_*)}_q\le CR^q\omega(\Delta)+CR^{q-p},
\]
and this is at most $r_0/2$ if $R$ is large and $\Delta\le2\Delta_*$, where $\Delta_*$ is small and depends only on $p$ and $m_0$. So $\norm{h(T_*)-\Meq}_q\le r_0$. Let $\bar F$ be the steady state in Proposition~\ref{prop:2near}. For $t\ge T_*$ this proposition gives
\begin{equation}\label{eq:2q}
\norm{h(t)-\Meq}_q\le C(r_0+\Delta),\qquad\norm{h(t)-\bar F}_q\le Ce^{-\lambda t}.
\end{equation}
In particular $\norm{\bar F}_p\le W$, since by the second bound $\bar F$ is a limit of the functions $h(t)$, which satisfy $\norm{h(t)}_p\le W$.

\emph{The weight $p$.} By \eqref{eq:zhu}, as in \cite[(6.1)]{R1}, $\ang v^pQ^+(g,g)\le C\ang v\norm g_p\,\mathfrak n[g]$ for $g\ge0$. With $g=a/\norm a_p+b/\norm b_p$ this gives for $a,b\ge0$
\begin{equation}\label{eq:2bil}
\ang v^pQ^+(a,b)\le C\ang v\bigl(\norm a_p\,\mathfrak n[b]+\norm b_p\,\mathfrak n[a]\bigr).
\end{equation}
Let $d=\bar F-h$ and $u=|h-\Meq|+|\bar F-\Meq|$. Then
\[
(\partial_t+v_1\partial_x+\nu_h)|d|\le Q^+(|d|,h+\bar F)+\bar F\,\nu_{|d|}\le2Q^+(\Meq,|d|)+\Meq\nu_{|d|}+Q^+(|d|,u)+u\,\nu_{|d|} .
\]
By \cite[Lemma 5.4]{R1} there are $\eta_1\in(0,\frac14)$ and $R$, such that for $|v|\ge R$ the first two terms on the right are at most $(1-2\eta_1)\nu_\Meq\ang v^{-p}\norm d_p$. By \eqref{eq:2bil} the other two are at most $C\ang v^{1-p}(\norm d_p\,\mathfrak n[u]+\norm u_p\,\mathfrak n[d])$, and $\norm u_p\le C$. For $t\ge T_*$ we have $\mathfrak n[u]\le C(r_0+\Delta)$ by \eqref{eq:2q}. This is as small as we need, if $r_0$ and $\Delta_*$ are small. Then also $\nu_h\ge(1-C\mathfrak n[u])\nu_\Meq$. For $|v|\le R$ we have $\ang v^p|d|\le C\norm d_q$, and at almost every time $s>a$ the emitted particles satisfy $\ang v^p|d|\le C|j_i[d](s)|\le C\sup_{a\le s'\le s}\norm{d(s')}_q$. So with $\nu_0=\inf\nu_\Meq>0$ and for $t\ge a\ge T_*$
\[
\norm{d(t)}_p\le e^{-\nu_0(t-a)/2}\norm{d(a)}_p+(1-\eta_1)\sup_{a\le s\le t}\norm{d(s)}_p+C\sup_{a\le s\le t}\norm{d(s)}_q .
\]
By \eqref{eq:2q} the last term is at most $Ce^{-\lambda a}$. So $D(a)=\sup_{t\ge a}\norm{d(t)}_p\le C$ satisfies $D(a+\ell)\le(1-\eta_1+e^{-\nu_0\ell/2})D(a)+Ce^{-\lambda a}$ for $\ell>0$. Choose $\ell$ large and iterate. This gives $\norm{h(t)-\bar F}_p\le Ce^{-ct}$ for $t\ge T_*$, and before the time $T_*$ the norms are bounded.

\emph{Uniqueness.} Let $F\ge0$ be a steady state with mass $m_0$ and $\norm F_p<\infty$. It is a solution that does not depend on time, and by what we have shown it converges to $\bar F$. So $F=\bar F$.\hfill\qed

\section{A rarefied gas between any two walls}\label{sec:rare}

In this section the temperatures and the velocities of the walls are arbitrary, but the mass $m_0$ is small. In our units $m_0$ is, up to a constant factor, the ratio of the distance of the walls and the mean free path. So the walls act much faster than the collisions, and the questions that Theorem~\ref{thm:steady} leaves open have an answer.

\begin{theorem}[Small mass]\label{thm:rare}
Let $p>6$, and let the walls have any temperatures $\theta_0,\theta_1>0$ and any velocities $U_0,U_1$. There are $m_*,\lambda>0$ and $C_0$, depending only on $p$ and on the walls, such that the following holds for $0<m_0\le m_*$.
\begin{itemize}
\item[(i)] There is exactly one steady state $F$ with mass $m_0$ and $\norm F_p<\infty$. It satisfies $\norm F_p\le C_0m_0$.
\item[(ii)] Every solution with mass $m_0$ and $\norm{f_0}_p<\infty$ satisfies $\norm{f(t)-F}_p\le Ce^{-\lambda m_0t}$ for all $t\ge0$, where $C$ depends only on $p$, on $m_0$, on the walls and on an upper bound for $\norm{f_0}_p$.
\end{itemize}
\end{theorem}
So a rarefied gas forgets its initial state between any two walls. The data can be as large as we like, and the number $m_*$ does not depend on them. For steady solutions in small domains, with truncated collision kernels, see Illner and Struckmeier \cite{IS}.

The steady state is explicit in first order. Per unit of emitted flux, the density of the particles that a wall emits is
\[
\int_{\{v_1>0\}}\mathcal W_i\dd v=\Bigl(\frac\pi{2\theta_i}\Bigr)^{1/2}.
\]
\begin{corollary}[Free molecular flow]\label{cor:freemol}
Let $\varkappa_*=\Bigl(\bigl(\tfrac\pi{2\theta_0}\bigr)^{1/2}+\bigl(\tfrac\pi{2\theta_1}\bigr)^{1/2}\Bigr)^{-1}$, and let $G_*=\varkappa_*\mathcal W_0$ for $v_1>0$ and $G_*=\varkappa_*\mathcal W_1$ for $v_1<0$. Then the steady state in Theorem~\ref{thm:rare} satisfies
\[
\sup_{0<x<1}\int(1+|v_1|)\ang v^2\,|F(x,v)-m_0G_*(v)|\dd v\le Cm_0^2\log\frac1{m_0},
\]
where $C$ depends only on $p$ and on the walls.
\end{corollary}
So all solutions finally transport energy and momentum according to the classical laws for a gas without collisions, up to an error of the order $m_0^2\log\frac1{m_0}$. For walls at rest the numbers $\mathfrak q_0=\mathfrak q_1$ in Theorem~\ref{thm:steady} are $4\varkappa_*m_0(\theta_0-\theta_1)$ up to this error, and in general the part of $\mathfrak p$ that is parallel to the walls is $\varkappa_*m_0(U_0-U_1)$ up to the same error. In particular, to first order the heat flow does not depend on the distance of the walls, if the mean density stays the same. (If the distance is $\ell$ and the mean density is $n$, then $m_0$ is proportional to $n\ell$, and the physical flow is proportional to $m_0/\ell$.)

In this section $C,c>0$ depend only on $p$ and on the walls, unless another dependence is shown. Let $f$ be a solution with mass $m_0\le\frac12$ and $g=f/m_0$. Then $g$ has mass one, satisfies \eqref{eq:BC} with its own fluxes, which we denote by $j_0,j_1$, and
\begin{equation}\label{eq:g}
\partial_tg+v_1\partial_xg=m_0\,Q(g,g) .
\end{equation}
Let $j=j_0+j_1$, $J(I)=\int_Ij\dd t$ and
\[
m(t)=\norm{g(t)}_p,\qquad\rho_q(t,x)=\int\ang v^qg(t,x,v)\dd v,\qquad D(t)=\sup_x\rho_2(t,x),\qquad\mathsf L=\log\tfrac1{m_0} .
\]
As in \eqref{eq:yode}, along a characteristic $y=\ang v^pg$ satisfies on each time interval $I$, with $\bar m=\sup_Im$,
\begin{equation}\label{eq:rareode}
y'\le m_0\nu_g\bigl((1-\eta)\bar m-y\bigr)+C_p\bar m\,m_0h_g,\qquad h_g=\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|g\dd w .
\end{equation}
A particle that leaves the wall $i$ and reaches the other wall after a flight of the time $r$ has $|v_1|=1/r$. So the density of $r$ is
\begin{equation}\label{eq:ki}
k_i(r)=\frac1{\theta_ir^3}e^{-1/(2\theta_ir^2)}\le C\min\{1,r^{-3}\} .
\end{equation}

The proof has three parts. First we show that for every solution there is a time at which $\norm f_p$ is at most a constant $P_0$. Then $\norm g_p$ falls from $P_0/m_0$ to a constant. Finally two solutions that are bounded in this sense approach each other.

\subsection{Time counted by the flux}\label{sub:rarewindows}
\begin{proposition}\label{prop:rareentry}
There are $P_0\ge1$ and $m_2>0$, depending only on $p$ and on the walls, such that every solution with mass $m_0\le m_2$ and $\norm{f_0}_p<\infty$ satisfies $\norm{f(t)}_p\le P_0$ at some time $t$. This time is bounded in terms of $p$, $m_0$, the walls and $\norm{f_0}_p$.
\end{proposition}

We consider time intervals with $J(I)=K/m_0$, where $K$ is a large constant. We do not know how long they are, because we have no lower bound for the flux. But along each path that stays between the walls during such a time the integral of the collision frequency $m_0\nu_g$ is at least a constant times $K$. We show that in most of these intervals the gas on such a path consists, up to a small part, of particles that come directly from a wall and are not dense. The small part is measured by its flux relative to the path, that is, with the weight $|w_1-v_1|$. Then the norm falls by a constant factor. In the other intervals it can grow, but they are rare.

By Theorem~\ref{thm:energy} the energy of $f$ is at most $2E_*$ after some time. In its proof and in the one of Lemma~\ref{lem:H} only an upper bound for the mass is used. So for $m_0\le1$ the number $E_*$ and the constants in Lemma~\ref{lem:H} depend only on the walls. We shift the time, so that the energy of $f$ is at most $2E_*$ for all $t\ge0$. In this subsection $E$, $z$, $q$, $\mathcal T$ and $\mathcal C$ are the quantities of Section~\ref{sec:tools} \emph{with $g$ in place of $f$}, and
\[
N(I)=\int_I\int|u|\,gg_*\dd v\dd w\dd x\dd t .
\]
So $E\le C/m_0$. By $q(I)$, $\mathcal T(I)$ and $\mathcal C(I)$ we denote the integrals over $I$.

\begin{lemma}\label{lem:raretotal}
For every interval $I$
\begin{equation}\label{eq:rarecheap}
q(I)+\mathcal T(I)+m_0\,\mathcal C(I)\le C\Bigl(J(I)+\frac1{m_0}\Bigr),\qquad J(I)\le\frac C{m_0}(1+|I|) .
\end{equation}
If $m_0$ is small, then for all sufficiently large $t$ and all $\Lambda\ge1$
\begin{equation}\label{eq:raremean}
N([0,t])\le\frac C{m_0\mathsf L}J([0,t]),\qquad\int_0^tj\,\mathbf 1_{\{j>\Lambda\}}\dd s\le C\Bigl(\frac1{\Lambda^{1/2}}+\frac1{\mathsf L}\Bigr)J([0,t]) .
\end{equation}
\end{lemma}
\begin{proof}
The first bound is Lemma~\ref{lem:H} for $f$, divided by $m_0$. For the second one integrate \eqref{eq:mom} for $g$ over $I$ and use $z\le E\le C/m_0$.

\emph{The collisions.} We divide the last inequality in Lemma~\ref{lem:Y} by $m_0$. The constant there does not depend on $m_0$. So the dissipation $\mathfrak D$ of $g$ satisfies
\[
m_0\int_0^t\mathfrak D\dd s\le CJ([0,t])+Y_0 ,
\]
where $Y_0$ is the initial value of the entropy, divided by $m_0$. The functional \eqref{eq:signfunctional} with $\ell=\infty$ and with $g$ in both places gives, as in the proof of Lemma~\ref{lem:window},
\begin{equation}\label{eq:rarebony}
\int_0^t\!\int|v_1-w_1|gg_*\dd v\dd w\dd x\dd s\le1+2J([0,t])+2m_0N([0,t]) .
\end{equation}
Insert both bounds in \eqref{eq:exch} with $A=m_0^{-1/2}$. The term with $N$ on the right side is $2m_0^{1/2}N([0,t])$, and it is absorbed if $m_0$ is small. So
\[
N([0,t])\le\frac C{m_0^{1/2}}\bigl(1+J([0,t])\bigr)+\frac C{m_0\mathsf L}\bigl(J([0,t])+Y_0\bigr).
\]
By Lemma~\ref{lem:Jinf} we have $J([0,t])\to\infty$ as $t\to\infty$. This proves the first bound in \eqref{eq:raremean}.

\emph{Bursts of the flux in unit intervals.} For an integer $k\ge1$ let $S_k$ be the integral of $\mathcal T$ over $[k-1,k+2]$. The mass is one, so $z\le\mathcal T^{2/3}$. We integrate \eqref{eq:mom} from a time in $[k-1,k]$ to a time in $[k+1,k+2]$ at which $z$ is at most its mean over these intervals. Since $|\int(x-\frac12)v_1g\dd v\dd x|\le z^{1/2}$, this gives $J([k,k+1])\le C(S_k^{2/3}+S_k^{1/3})$. Let $\Lambda'\ge1$, and call the interval $[k,k+1]$ \emph{bad} if $J([k,k+1])>\Lambda'$. Then $S_k\ge c\,\Lambda'^{3/2}$, and so $J([k,k+1])\le C\Lambda'^{-1/2}S_k$. We sum over $k$ and use \eqref{eq:rarecheap}. The bad intervals in $[0,t]$, together with $[0,1]$, contribute at most $C\Lambda'^{-1/2}J([0,t])+C/m_0$ to $J([0,t])$. (The intervals in the definition of $S_k$, and a last unit interval that is not complete, extend at most two units beyond $[0,t]$. By \eqref{eq:rarecheap} the additional parts cost at most $C/m_0$.)

\emph{Bursts at a given time.} Let $j^{\mathrm c}$ be the flux of the particles that hit the walls and have collided since they left a wall, or did not touch a wall since the time zero. The mass of this gas is at most one, and it grows only by collisions. So $\int_0^tj^{\mathrm c}\dd s\le1+m_0N([0,t])$. The other particles that hit a wall come directly from the other wall. So $j\le k_1*j_1+k_0*j_0+j^{\mathrm c}$, with convolutions on $(0,t)$. Let $j_i=j_i'+j_i''$, where $j_i''$ is $j_i$ in the bad intervals and in $[0,1]$, and zero elsewhere. By \eqref{eq:ki} the convolutions with $j_0'$ and $j_1'$ are together at most $C_{10}\Lambda'$. If $j(s)>2C_{10}\Lambda'$, then at least one half of $j(s)$ comes from $j^{\mathrm c}$ and from the convolutions with $j_0''$ and $j_1''$. So the second integral in \eqref{eq:raremean} is for $\Lambda=2C_{10}\Lambda'$ at most
\[
2\int_0^t(j_0''+j_1''+j^{\mathrm c})\dd s\le C\Lambda^{-1/2}J([0,t])+\frac C{m_0}+2+2m_0N([0,t]) .
\]
Use the bound for $N$ and $J([0,t])\to\infty$. For $\Lambda<2C_{10}$ there is nothing to prove.
\end{proof}

For a characteristic $x_t=x+v_1t$ and a function $F\ge0$ let
\[
\mathsf F[F](t)=\int|w_1-v_1|F(t,x_t,w)\dd w .
\]
As before, statements on characteristics hold for almost all of them.

\begin{lemma}\label{lem:rarewin}
Let $I=[a,b]$. Assume in (i) and (ii) that $x_t\in(0,1)$ for $a<t<b$.
\begin{itemize}
\item[(i)] We have $\int_I\mathsf F[g]\dd t\le1+J(I)+m_0N(I)$.
\item[(ii)] There are $K_0\ge1$ and $c_0>0$ such that $m_0\int_I\nu_g(t,x_t,v)\dd t\ge c_0K$ if $J(I)=K/m_0$ with $K\ge K_0$ and $m_0\le1/K_0$.
\item[(iii)] Let $R\ge1$, $\kappa\in(0,1)$, $m_0^2N(I)\le\kappa$ and $\bar m=\sup_Im$. Then for almost every $t\in I$
\[
j(t)\le C\bigl(R^{4-p}+R\kappa^{1/2}+Rm_0\bigr)\bar m+C\min\{1,(t-a)^{-2}\}\,m(a)+\frac C{m_0} .
\]
\end{itemize}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{lem:Wflux}(i), because the walls emit as many particles as hit them.

(ii) We repeat the proof of Lemma~\ref{lem:anyloss} and count by the flux. Let $K_0$ be large. By \eqref{eq:rarecheap} we have $|I|\ge cK-1\ge1$, so $|v_1|\le1$. The equality \eqref{eq:level} for $g$ and $\varphi=w_1-v_1$ gives
\[
2\int_I\int(w_1-v_1)^2g(t,x_t,w)\dd w\dd t\ge cJ(I)-C(1+\sup_IE)^{1/2}\ge\frac{cK}{m_0} .
\]
Let $R_1\ge2$ and $\varphi=w_1(1-\chi_0(w_1/R_1))$ as in that proof. The last term in \eqref{eq:level} now has the factor $m_0$. So the part of the integral with $|w_1|\ge2R_1$ is at most
\[
\frac C{R_1}\bigl(q(I)+J(I)+\sup_IE+m_0\,\mathcal C(I)\bigr)\le\frac{C(1+K)}{R_1m_0} .
\]
For $|w_1|\le2R_1$ we have $(w_1-v_1)^2\le3R_1|v-w|$. Choose $R_1$ large.

(iii) By symmetry we consider $j_0(t)$. The velocities with $|v|>R$ contribute at most $CR^{4-p}\bar m$. The particles that were in the gas at the time $a$ and moved freely since then give the second term, as in the proof of Proposition~\ref{prop:anyj}. Those that come directly from the other wall give at most $\int_0^{t-a}k_1(r)j_1(t-r)\dd r$, which is at most $C/m_0$ by \eqref{eq:ki} and \eqref{eq:rarecheap}. The rest has collided and contributes at most
\[
m_0\int_0^{t-a}\int_{\{v_1<0,\,|v|\le R\}}\mathbf 1_{\{|v_1|s<1\}}|v_1|\,Q^+(g,g)(t-s,|v_1|s,v)\dd v\dd s .
\]
Let $s_1=\kappa^{1/2}/(m_0\bar m)$. For $s<s_1$ we use $Q^+(g,g)\le C\bar m^2\ang v^{1-p}$. This gives at most $Cm_0s_1\bar m^2=C\kappa^{1/2}\bar m$. For $s>s_1$, if there are such $s<t-a$, we split at $|u|=\kappa_s:=(s_1/s)^{1/4}$. After a collision $v_1$ is uniformly distributed on an interval of length $|u|$. With $y=|v_1|s\le Rs$ the contribution is at most
\begin{multline*}
m_0\int_{s_1}^{t-a}\frac Rs\int_0^1\!\int gg_*(t-s,y)\dd v\dd w\dd y\dd s\\
\le m_0R\int_{s_1}^{t-a}\Bigl[\frac1{s\kappa_s}\int|u|gg_*(t-s,y,v,w)\dd v\dd w\dd y+\frac{C\kappa_s^3\bar m}s\Bigr]\dd s
\le\frac{m_0R}{s_1}N(I)+CRm_0\bar m ,
\end{multline*}
since the mass is one. The first term is at most $R\kappa/(m_0s_1)=R\kappa^{1/2}\bar m$.
\end{proof}

\begin{lemma}\label{lem:raregrow}
There is $C_{11}$ such that for small $m_0$ and all intervals $I=[a,b]$ with $J(I)=K/m_0$, $K\ge1$,
\[
\sup_Im\le e^{C_{11}(K+m_0^2N(I))}\Bigl(m(a)+\frac1{m_0}\Bigr).
\]
\end{lemma}
\begin{proof}
Let $\kappa\in(0,1)$, and let first $m_0J(I)+m_0^2N(I)\le\kappa$. Let $\bar m=\sup_Im$. This is finite by Theorem~\ref{thm:ball}. Along a characteristic $y=\ang v^pg$ starts at the time $a$, or at a wall with a value of at most $Cj$. Since $h_g\le\mathsf F[g]$, we get from \eqref{eq:rareode} and Lemma~\ref{lem:rarewin}
\[
\bar m\le(1-\eta)\bar m+C(m_0+\kappa)\bar m+C\bigl(R^{4-p}+R\kappa^{1/2}+Rm_0\bigr)\bar m+Cm(a)+\frac C{m_0} .
\]
We fix first $R$ and then $\kappa$, such that $\bar m\le(1-\frac\eta2)\bar m+Cm(a)+C/m_0$ for small $m_0$. So $\bar m\le C(m(a)+1/m_0)$. In general we divide $I$ into at most $1+\kappa^{-1}(K+m_0^2N(I))$ intervals of this kind.
\end{proof}

\emph{Regular gas.} Let $\Lambda\ge1$. Consider the particles that the wall $i$ emits at the time $s$ with a given $v_1$. We call the triple $(i,s,v_1)$ \emph{regular} if $j_i(s)\le\Lambda$ and if at least $\frac34$ of these particles reach the other wall without a collision. (The part is measured with the distribution of the other two components of the velocity at the emission. So it is defined also if $j_i(s)=0$.) Let $\mathsf e\le g$ be the density of the particles that come from regular triples and have not collided since they left the wall, and let $\mathsf s=g-\mathsf e\ge0$. So
\begin{equation}\label{eq:regular}
\mathsf e(t,x,v)=\mathcal W_0(v)\,a(t,x,v_1)\,e^{-n(t,x,v)}\quad(v_1>0),\qquad0\le a\le\Lambda ,
\end{equation}
where $a(t,x,v_1)=j_0(s)$ with $s=t-x/v_1$ if $s\ge0$ and $(0,s,v_1)$ is regular, $a=0$ otherwise, and $n$ is the integral of $m_0\nu_g$ along the flight. For $v_1<0$ we have the same with the wall $x=1$. Let $\mathsf S(I)$ be the number of the particles that are emitted in the time $I$ and do not belong to regular triples.

\begin{lemma}\label{lem:regular}
(i) If $x_t\in(0,1)$ for $t$ in the interior of $I$, then $\int_I\mathsf F[\mathsf s]\dd t\le2(1+\mathsf S(I)+m_0N(I))$.

(ii) For all $t\ge0$ we have $\mathsf S([0,t])\le\int_0^tj\,\mathbf 1_{\{j>\Lambda\}}\dd s+4(1+m_0N([0,t]))$.

(iii) Let $\vartheta\in(0,1)$ and $\bar m\ge\norm{\mathsf s(t)}_p$. Then for almost every $(t,x)$ and all $v$
\[
Q^+(\mathsf e,\mathsf s)(v)\le C\nu_g(v)\,\vartheta\,\bar m+\frac{C\Lambda}{\vartheta^3}\int|w_1-v_1|\,\mathsf s(w)\dd w ,
\]
where $Q^+(\cdot,\cdot)$ is the symmetric bilinear form that belongs to $Q^+$.
\end{lemma}
\begin{proof}
(i) The function $\mathsf s$ solves the transport equation with the source $m_0(Q(g,g)+\nu_g\mathsf e)$, and the integral of the absolute value of this source over $I$, $x$ and $v$ is at most $2m_0N(I)$. The gas $\mathsf s$ gains mass only by emission, at most $\mathsf S(I)$, and by the collisions of $\mathsf e$, at most $m_0N(I)$. So at most $1+\mathsf S(I)+m_0N(I)$ particles of $\mathsf s$ hit the walls. Use Lemma~\ref{lem:Wflux}(i).

(ii) If $j_i(s)\le\Lambda$ and $(i,s,v_1)$ is not regular, then at least one fourth of its particles collide before they reach the other wall. At most $m_0N([0,t])$ of these first collisions take place before the time $t$. The other particles are still in the gas at this time, and their number is at most one.

(iii) Let
\[
\mathsf A=\int_0^\infty a(t,x,r)e^{-r^2/(2\theta_0)}\dd r+\int_{-\infty}^0a(t,x,r)e^{-r^2/(2\theta_1)}\dd r\le C\Lambda .
\]
We show first that $\mathsf A\le C\nu_g(v)$. Fix $r=w_1$. If the triple that belongs to $r$ is regular, then at least $\frac34$ of its particles have not collided when they arrive at $x$. Among all its particles, with those that collide later, the component $w_\perp$ has a Gaussian distribution on $\R^2$ at the emission, and there is $r_0>0$ such that every disc of radius $r_0$ has at most the probability $\frac14$. So for at least one half of the particles $|w_\perp-v_\perp|\ge r_0$, and they are still in $\mathsf e$. Integration over $r$ gives $\nu_{\mathsf e}(v)\ge c\,\mathsf A$.

Now let $(w-v)_\perp\ne0$, which is true for almost every $w$, and let $\mathcal E$ be the plane through $v$ that is orthogonal to $w-v$. The projection of the first basis vector to this plane has the length $\mathsf t=|(w-v)_\perp|/|w-v|$. We integrate \eqref{eq:regular} over $\mathcal E$, first in the direction that is orthogonal to the first basis vector, and then in the other one, where $v_1$ changes with the slope $\mathsf t$. So the integral of $\mathsf e$ over $\mathcal E$ is at most $C\mathsf A/\mathsf t$. By Carleman's formula, in the variables of the proof of Lemma~\ref{lem:peaks},
\[
Q^+(\mathsf e,\mathsf s)(v)\le C\int\frac{\mathsf s(w)}{|v-w|}\cdot\frac{\mathsf A\,|v-w|}{|(v-w)_\perp|}\dd w=C\mathsf A\int\frac{\mathsf s(w)}{|v_\perp-w_\perp|}\dd w .
\]
The velocities with $|v_\perp-w_\perp|<\vartheta^2$ contribute at most $C\vartheta^2\bar m$ to the last integral, and those with $|v_\perp-w_\perp|\ge\vartheta^2$ and $|v_1-w_1|<\vartheta$ at most $C\vartheta\bar m$, because $p>3$. For the others the integrand is at most $\vartheta^{-3}|w_1-v_1|\mathsf s(w)$. We use $\mathsf A\le C\nu_g(v)$ in the first two parts and $\mathsf A\le C\Lambda$ in the last one.
\end{proof}
The point of (iii) is that the first term is controlled by the collision frequency at the same time and place. So it does no harm in a long period in which almost no gas is emitted.

\begin{lemma}\label{lem:rarecontr}
There are $K\ge K_0$ and $\kappa\in(0,1)$, and for each $\Lambda\ge1$ there are $m(\Lambda)>0$ and $C(\Lambda)$, such that the following holds for $m_0\le m(\Lambda)$. Let $I_1,I_2,I_3$ be consecutive intervals with $J(I_k)=K/m_0$, let $I$ be their union, and assume
\[
m_0^2N(I)+m_0\mathsf S(I)\le\kappa .
\]
Then $\sup_{I_3}m\le(1-\frac\eta2)\sup_Im+C(\Lambda)/m_0$.
\end{lemma}
\begin{proof}
Let $\bar m=\sup_Im$ and $t\in I_3$, and let $a\in I_2$ be such that $J([a,t])=K/m_0$. At each time $s\ge a$ at least the time $|I_1|\ge cK-1$ has passed since the beginning of $I$, by \eqref{eq:rarecheap}. We use Lemma~\ref{lem:rarewin}(iii) on $I$. So at each wall, for the particles that leave it, and at almost every time $s\in[a,t]$
\begin{equation}\label{eq:rarewall}
\ang v^pg\le Cj(s)\le C\bigl(R^{4-p}+K^{-2}+R\kappa^{1/2}+Rm_0\bigr)\bar m+\frac C{m_0}\le\frac\eta8\bar m+\frac C{m_0} ,
\end{equation}
if $R$ and $K$ are large, $\kappa$ is small, depending on $R$, and $m_0$ is small. We also take $K$ so large that $e^{-c_0K}\le\frac18$ in Lemma~\ref{lem:rarewin}(ii). From now on $K$ is fixed.

Follow a characteristic that ends at the time $t$ backward until it meets a wall or until the time $a$. Let $t_*$ be this time, and let $\mathsf n$ be the integral of $m_0\nu_g$ over $[t_*,t]$ along it. By Lemmas~\ref{lem:rarewin}(i) and~\ref{lem:regular}(i)
\begin{equation}\label{eq:rarefl}
m_0\int_{t_*}^t\mathsf F[g]\dd s\le2K,\qquad m_0\int_{t_*}^t\mathsf F[\mathsf s]\dd s\le2(m_0+\kappa).
\end{equation}

\emph{Bounded velocities, $|v|\le R_0$.} Here $R_0$ is chosen below. We have $Q^+(g,g)=Q^+(\mathsf e,\mathsf e)+2Q^+(\mathsf e,\mathsf s)+Q^+(\mathsf s,\mathsf s)$ and $\norm{\mathsf e}_p\le C\Lambda$. Use \eqref{eq:zhu} for the first and the third term and Lemma~\ref{lem:regular}(iii) for the second one. So $\ang v^pQ^+(g,g)$ is at most
\[
\nu_g\bigl[(1-\eta)\bar m+C(R_0)\vartheta\bar m+C\Lambda\bigr]+C\Lambda\,\mathsf F[g]+\bigl(C\bar m+C(R_0)\Lambda\vartheta^{-3}\bigr)\mathsf F[\mathsf s] .
\]
Hence with \eqref{eq:rarefl}, for $y=\ang v^pg$ along the characteristic,
\[
y(t)\le y(t_*)e^{-\mathsf n}+(1-e^{-\mathsf n})(1-\eta)\bar m+\bigl[C(R_0)\vartheta+C(m_0+\kappa)\bigr]\bar m+C(\Lambda,R_0,\vartheta).
\]
If $t_*=a$, then $y(t_*)\le\bar m$ and $e^{-\mathsf n}\le\frac18$. Otherwise use \eqref{eq:rarewall}. In both cases the first two terms are together at most $(1-\frac78\eta)\bar m+C/m_0$.

\emph{Large velocities, $|v|\ge R_0$.} Use \eqref{eq:rareode}. We have to add $C\bar m$ times the integral of $m_0h_g$. The part of $h_g$ that belongs to $\mathsf s$ is at most $\mathsf F[\mathsf s]$. For the other part apply Lemma~\ref{lem:Wflux}(i) to $\mathsf e\mathbf 1_{\{\ang w\ge\eta R_0\}}$. The number of such particles that are emitted in $[a,t]$ is at most $Ce^{-cR_0^2}K/m_0$. So the integral of $m_0h_g$ is at most $C(m_0+\kappa)+CKe^{-cR_0^2}$.

Choose first $R_0$ large, depending on $K$, then $\vartheta$ small, then $\kappa$ and $m_0$ small. In both cases $y(t)\le(1-\frac\eta2)\bar m+C(\Lambda)/m_0$. The number $\kappa$ does not depend on $\Lambda$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rareentry}]
Let $K$ and $\kappa$ be as in Lemma~\ref{lem:rarecontr}. By Lemma~\ref{lem:Jinf} there are times $0=t_0<t_1<\dots$ with $J(I_n)=K/m_0$ for $I_n=[t_{n-1},t_n]$. Let $\bar m_n=\sup_{I_n}m$ and $b_n=m_0^2N(I_n)+m_0\mathsf S(I_n)$. Since $J([0,t_n])=nK/m_0$, we get from \eqref{eq:raremean} and Lemma~\ref{lem:regular}(ii) for all large $n$
\begin{equation}\label{eq:bmean}
\sum_{k=1}^nb_k\le CK\Bigl(\frac1{\Lambda^{1/2}}+\frac1{\mathsf L}\Bigr)n .
\end{equation}
Let $P_0=4C(\Lambda)/\eta$, and suppose that $\norm{f(t)}_p>P_0$ for all $t\in[0,t_n]$. So $m>P_0/m_0$ on this interval. We call $k\in\{3,\dots,n\}$ \emph{good} if $b_{k-2}+b_{k-1}+b_k\le\kappa$. If $k$ is good, then Lemma~\ref{lem:rarecontr} gives $\bar m_k\le(1-\frac\eta4)\max\{\bar m_{k-2},\bar m_{k-1},\bar m_k\}$, and so
\[
\log\bar m_k\le\max\{\log\bar m_{k-1},\log\bar m_{k-2}\}-2\varsigma,\qquad\varsigma=-\tfrac12\log\bigl(1-\tfrac\eta4\bigr)>0 .
\]
For all $k\ge2$ we have $\log\bar m_k\le\log\bar m_{k-1}+C(K+b_k)$ by Lemma~\ref{lem:raregrow}, since $1/m_0\le\bar m_{k-1}$. Let $\mathsf z_k=\max\{\log\bar m_k,\,\log\bar m_{k-1}-\varsigma\}$. Then $\mathsf z_k\le\mathsf z_{k-1}-\varsigma$ if $k$ is good, and $\mathsf z_k\le\mathsf z_{k-1}+C(K+b_k)$ for all other $k\ge3$. At most $2+3\kappa^{-1}\sum_{k\le n}b_k$ of the numbers $k\le n$ are not good. So
\[
\mathsf z_n\le\mathsf z_2-\varsigma n+C(K+1)\Bigl(1+\frac1\kappa\sum_{k=1}^nb_k\Bigr).
\]
The numbers $K$, $\kappa$ and $\varsigma$ do not depend on $\Lambda$. By \eqref{eq:bmean} we can choose first $\Lambda$ large and then $m_2$ small, such that for $m_0\le m_2$ and all large $n$ the right side is at most $\mathsf z_2+C(K+1)-\frac\varsigma2n$. But $\mathsf z_n\ge\log(P_0/m_0)$. So $n$ is bounded, and this proves the first claim.

All numbers that we called large depend only on $p$, on $m_0$, on the walls, on $Y_0$ and on $\mathsf z_2$. By Theorem~\ref{thm:ball} the norm of $f$ is bounded for all times in terms of $p$, $m_0$, the walls and $\norm{f_0}_p$. So the same is true for $n$. Since $\norm f_p$ is bounded, $z$ is bounded from below by a number $z_*>0$. For $R\ge1$ the sum of the two terms $P_i$ in \eqref{eq:mom}, formed with $g$, is at most $CRj+CR^{5-p}\sup_t\norm{g(t)}_p$. We choose $R$ such that the last term is less than $z_*$. So by \eqref{eq:mom} the flux in an interval is at least a constant times its length minus another constant. So $t_n$ is bounded too, and in the same way the time until the energy is at most $2E_*$.
\end{proof}

\subsection{Density and flux}
From now on constants may depend on $P_0$, since this number depends only on $p$ and on the walls. Let $a<t$. By Duhamel's formula $g(t,x,v)$ is at most the sum of three terms: the free flight of $g(a)$, which is present only for $|v_1|<1/(t-a)$, the gas $\mathcal W_i(v)j_i(t-s)$ that left a wall at the time $t-s>a$ and has the distance $|v_1|s$ from it, and
\begin{equation}\label{eq:coll}
g^{\mathrm c}(t,x,v)=m_0\int_0^{s_*}Q^+(g,g)(t-s,x-v_1s,v)\dd s,
\end{equation}
where $t-s_*$ is the last time at which the flight touches a wall, or $a$. This is an upper bound for the gas that has \emph{collided} since then, and we use this name for $g^{\mathrm c}$.

\begin{lemma}\label{lem:coll}
The integrals of $\ang v^2g^{\mathrm c}(t,x,v)$ over $v$ for almost every $x\in(0,1)$ and, at the walls and for almost every $t$, of $|v_1|g^{\mathrm c}$ over the particles that hit them, are at most
\[
Cm_0\int_0^{t-a}\min\Bigl\{\frac{D(t-s)}s,\,m(t-s)^2\Bigr\}\dd s .
\]
\end{lemma}
\begin{proof}
After a collision $v_1'$ is uniformly distributed on an interval of length $|u|$, and $\ang{v'}^2\le\ang v^2+\ang w^2$. So for almost every $v_1$
\[
\int\ang v^2Q^+(g,g)\dd v_2\dd v_3\le\int(\ang v^2+\ang w^2)gg_*\dd v\dd w=2\rho_0\rho_2 .
\]
At the time $t-s$ we substitute $y=x-v_1s$. For given $t$ the map $(x,s,v_1)\mapsto(x-v_1s,s,v_1)$ preserves the measure, and at a wall the map $(t,s,v_1)\mapsto(t-s,x-v_1s,v_1)$ has the Jacobian $|v_1|$. So exceptional sets do not matter for almost every $x$, and at the walls for almost every $t$. Since $\int\rho_0\dd y=1$, the integral over $v$ is at most $2s^{-1}D(t-s)$. The second bound follows from $Q^+(g,g)\le Cm^2\ang v^{1-p}$ and $p>6$. At the walls use $|v_1|\le\ang v^2$.
\end{proof}

\begin{lemma}\label{lem:Junit}
If $0<b-a\le\frac12$, then $J([a,b])\le C\bigl(1+m_0\int_a^bD\dd t\bigr)$. If, for such $a$ and $b$, $m_0\int\nu_g\dd t\le1$ along almost all flights in the time $[a,b]$ with $|v|\le2$, then $J([a,b])\le C$.
\end{lemma}
\begin{proof}
Consider the particles that leave a wall in this time with $\frac12\le|v_1|\le1$ and $|v|\le2$. Their number is at least $cJ([a,b])$. They do not reach the other wall before the time $b$. So those that have not collided are in the gas at this time, and their number is at most one. The number of collisions is at most $m_0\int_a^b\int|u|gg_*\dd v\dd w\dd x\dd t\le2m_0\int_a^bD\dd t$. In the second case at least the part $e^{-1}$ of these particles has not collided.
\end{proof}

\begin{lemma}\label{lem:rarejD}
Let $a=0$. The density for every $t>0$ and the fluxes for almost every $t>0$ satisfy
\begin{align*}
j(t)&\le\frac{C\,m(0)}{(1+t)^2}+C\sup_{I\subset[0,t],\,|I|\le1/2}J(I)+Cm_0\int_0^t\min\Bigl\{\frac{D(t-s)}s,m(t-s)^2\Bigr\}\dd s,\\
D(t)&\le\frac{C\,m(0)}{1+t}+C\sup_{I_t}j+\frac C{(1+t)^2}\int_0^tj\dd s+Cm_0\int_0^t\min\Bigl\{\frac{D(t-s)}s,m(t-s)^2\Bigr\}\dd s ,
\end{align*}
where $I_t=[t/2,t]$ for $t\ge1$ and $I_t=[0,t]$ for $t<1$.
\end{lemma}
\begin{proof}
The last terms are Lemma~\ref{lem:coll}. The first ones are the integrals of $|v_1|\ang v^{-p}$ and of $\ang v^{2-p}$ over $\{|v_1|<1/t\}$, or over $\R^3$ for $t\le1$. The gas that was emitted at the other wall $i$ and has not collided contributes at most $\int_0^tk_i(r)j_i(t-r)\dd r$ to $j(t)$, with the density in \eqref{eq:ki}. Sum over intervals of length $\frac12$. In the same way the gas that $x=0$ has emitted contributes at most $C\int_0^txr^{-2}e^{-cx^2/r^2}j_0(t-r)\dd r$ to $\rho_2(t,x)$. This kernel has an integral of at most $C$. If $t\ge1$, it is at most $Ct^{-2}$ for $r\ge t/2$.
\end{proof}

\subsection{Every solution becomes small}
\begin{proposition}\label{prop:rareball}
There are $C_0$ and $m_3>0$, depending only on $p$ and on the walls, such that for $m_0\le m_3$ and $\norm{f(0)}_p\le P_0$ there is a time $t_2\le m_0^{-2}$ with
\begin{equation}\label{eq:rareball}
\norm{g(t)}_p\le C_0,\qquad\frac1{C_0}\le j_i(t)\le C_0,\qquad\nu_g(t,x,v)\ge\frac{\ang v}{C_0}\qquad\text{for }t\ge t_2 ,
\end{equation}
where the first bound holds for all these $t$, the bounds for $j_i$ hold for almost every $t$, and the last one holds for almost every $(t,x)$ and for all $v$.
\end{proposition}
\begin{proof}
We write $o(1)$ for numbers that tend to zero as $m_0\to0$ if the numbers $A$ and $\mathsf q$ below are fixed. All bounds for the fluxes hold for almost every $t$, and all statements along characteristics for almost every characteristic.

\emph{Step 1. A first period with few collisions.} There are $P'$, depending only on $p$ and on the walls, and $\gamma=\gamma(p)\in(0,1)$ with $\norm{f(t)}_p\le P'$ for $0\le t\le T_1:=m_0^{-\gamma}$. Moreover, $m_0\int\nu_g\dd t=\int\nu_f\dd t=o(1)$ along almost all flights with $|v|\le2$ in time intervals of length at most one in $[0,T_1]$. Suppose that $\norm f_p\le P'$ up to some time. The numbers $\kappa_1$ below are at most $C(P')m_0^{\beta}$ with some $\beta=\beta(p)>0$, and may change from line to line. By interpolation between the mass $m_0$ and the norm, $\int\ang v^2f\dd v\dd x\le\kappa_1$. So $\int\ang v|Q(f,f)|\dd v\dd x\le CP'\int\ang v^2f\dd v\dd x\le\kappa_1$. Integrate the equation of $\ang vf$ against $\mathsf H$ in \eqref{eq:Phi}. So the particles that hit the walls in a time interval $I$ with $|I|\le1$ give at most $\kappa_1$ to the integral of $\ang v|v_1|f$, and by \eqref{eq:BC} the same holds for the emitted ones. By Lemma~\ref{lem:Wflux}(i) for $\ang wf$
\[
\int_I\int|w_1-b|\ang wf(t,x+bt,w)\dd w\dd t\le\kappa_1
\]
for each $b$ and almost every $x$. In particular $\int_Ih_f\dd t\le\kappa_1$. Split $\nu_f$ at $|w_1-v_1|=\kappa$. Then $\int_I\nu_f\dd t\le C\ang v(\kappa^{-1}\kappa_1+\kappa P')$, and this is at most $\ang v\kappa_1$ for a suitable $\kappa$. The first terms in Lemma~\ref{lem:rarejD}, multiplied by $m_0$, show that the flux of $f$ at the time $t$ is at most $C+\kappa_1$ plus the contribution of the collisions. In the proof of Lemma~\ref{lem:coll} we now use $\int\rho_0\rho_2\dd y$ for $f$, which is at most $CP'\kappa_1$. So this contribution is at most $C\int_0^{T_1}\min\{\kappa_1/s,P'^2\}\dd s\le\kappa_1$. Hence $\ang v^pf$ is at most $C$ at time zero and at the walls. By \eqref{eq:rareode}, multiplied by $m_0$, the supremum $\bar m_f$ of $\norm f_p$ up to this time is at most $\max\{C,(1-\eta)\bar m_f\}+C_p\bar m_fT_1\kappa_1$. If $\gamma$ is small, then $T_1\kappa_1=o(1)$, and so $\bar m_f\le C$, where $C$ does not depend on $P'$. By Lemma~\ref{lem:Wloc} the norm grows at most by a constant factor in a short time. So for a large $P'$ the bound cannot fail before the time $T_1$.

\emph{Step 2. Density and flux.} Let $\mathsf q\ge4$ and $\hat t\le m_0^{-4}$ be such that $m\le m_0^{-\mathsf q}$ on $[0,\hat t]$. We claim that for small $m_0$, depending on $\mathsf q$,
\begin{equation}\label{eq:rareD}
D(t)\le C\Bigl(1+\frac1{m_0(1+t)}\Bigr),\qquad j(t)\le C\Bigl(1+\frac1{m_0(1+t)^2}\Bigr)\qquad(0\le t\le\hat t).
\end{equation}
Let $B$ be the smallest number with $D(t)\le B(1+1/(m_0(1+t)))$ on $[0,\hat t]$. It is finite, since $D\le Cm$. By Step 1 and the second part of Lemma~\ref{lem:Junit}, $J(I)\le C$ for $I\subset[0,T_1]$ with $|I|\le\frac12$. After the time $T_1$ we have $m_0D\le B(m_0+m_0^\gamma)=o(1)B$. We divide an interval that contains $T_1$ in two parts. So $J(I)\le C+o(1)B$ for all $I\subset[0,\hat t]$ with $|I|\le\frac12$. In the integral over the collisions we use the second bound for $s\le m_0^{2\mathsf q+1}$, and the first one for larger $s$. Since
\[
\int_{m_0^{2\mathsf q+1}}^t\frac{\mathrm ds}{s(1+t-s)}\le\frac{C(\mathsf q)\mathsf L}{1+t},
\]
the integral, multiplied by $m_0$, is at most $o(1)B(1+1/(m_0(1+t)))+m_0$, where $o(1)$ is at most $C(\mathsf q)m_0\mathsf L$. This and Lemma~\ref{lem:rarejD} give first
\[
j(t)\le C\Bigl(1+\frac1{m_0(1+t)^2}\Bigr)+o(1)B\Bigl(1+\frac1{m_0(1+t)}\Bigr),
\]
and then $D(t)\le(C+o(1)B)(1+1/(m_0(1+t)))$. So $B\le C+o(1)B$, and $B\le C$. The collisions contribute to $j$ at most $C(\mathsf q)\mathsf L(m_0+1/(1+t))$ plus $m_0$. For small $m_0$ this is at most $C(1+1/(m_0(1+t)^2))$: compare $1+t$ with $(C(\mathsf q)m_0\mathsf L)^{-1}$. The constants in \eqref{eq:rareD} do not depend on $\mathsf q$.

\emph{Step 3. The norm up to the time $T_2:=(A+1)/m_0$.} Let $A\ge1$. We choose it in Step 5. By \eqref{eq:rareD}
\[
m_0\int_0^{T_2}D\dd t\le C\log\frac{2A}{m_0}+CA .
\]
Divide $[0,T_2]$ into intervals on which $C_pm_0\int h_g\dd t\le\frac\eta2$ for almost every characteristic. This is possible with at most $C(1+A+\log\frac{2A}{m_0})$ intervals, since $h_g\le CD$. By \eqref{eq:rareode} the supremum of $m$ on such an interval is at most $C$ times the maximum of its value at the beginning and of $C\sup j\le C/m_0$. So there are $C_1$ and $C(A)$ with $m\le C(A)m_0^{-C_1}$ on each interval $[0,t']\subset[0,T_2]$ on which $m\le m_0^{-\mathsf q}$. The norm $m(t)$ need not be continuous. But by Lemma~\ref{lem:Wloc} it grows at most by a constant factor in a short time, which depends only on $p$, on the walls and on a bound for $\norm f_p$. We choose $\mathsf q>C_1$, depending on $A$, and then $m_0$ so small that this factor times $C(A)m_0^{-C_1}$ is less than $m_0^{-\mathsf q}$. So the bound $m\le m_0^{-\mathsf q}$ can always be continued by a fixed time beyond $t'$, and it holds on $[0,T_2]$.

\emph{Step 4. Lower bounds.} Let $A/m_0\le t\le\hat t$. Then $D\le C$ and $j\le C$ on $[t/2,t]$. Let $\mathsf W=C(\mathcal W_0+\mathcal W_1)$, so that the emitted gas that has not collided is at most $\mathsf W$ if it left the wall after the time $t/2$, and let $\mathsf r=(g-\mathsf W)_+$. The rest of $g$ is the free flight from time zero, the gas that was emitted before the time $t/2$, and the gas that has collided. So the integral of $\ang v^2$ over all of this rest satisfies
\begin{equation}\label{eq:rarer}
\sup_x\int\ang v^2\mathsf r(t,x,v)\dd v\le\sup_x\int\ang v^2(\text{rest})\dd v\le\kappa:=\frac CA+o(1).
\end{equation}
The gas that has not collided and was emitted after the time $t/2$ therefore has at least the mass $1-\kappa\ge\frac12$, for large $A$. At most the part $C\min\{1,s^{-2}\}$ of the particles that leave a wall is after the time $s$ still on the same flight without a collision. So there is a constant $S\ge1$ with $J([t-S,t])\ge c$. We use this at the time $t-2$. So one of the walls emits at least $c$ particles in the time $[t-2-S,t-2]$. One flight brings them to the other wall, and two flights bring them back to the same wall. The kernels $k_0$, $k_1$ and $k_0*k_1$ are bounded from below on $[2,S+2]$, also if we admit only bounded velocities, and particles with bounded velocities collide in bounded times only with probability $o(1)$. So $j_i(t)\ge c$ for $i=0,1$ and almost every $t\in[A/m_0+C,\hat t]$. After one more unit of time the gas that left the wall $x=0$ with $1\le v_1\le2$ and has not collided gives $\nu_g(t,x,v)\ge c\ang v$ for almost every $(t,x)$ and all $v$.

\emph{Step 5. Contraction.} Let $t_3=A/m_0+C$, which is less than $T_2$ for small $m_0$. Let $\hat t\ge T_2$ and $t\in[t_3,\hat t]$. By \eqref{eq:rareode} and $h_g\le C\ang v^{-1}$ there is a constant $R_0$ with
\[
\ang v^pQ^+(g,g)\le\bigl(1-\tfrac\eta2\bigr)\nu_g\bar m\qquad\text{for }|v|\ge R_0 .
\]
Let $|v|\le R_0$. We have $g\le\mathsf W+\mathsf r$, and the integrals of $\mathsf W$ over planes are bounded. By Carleman's formula \cite[(3.5)]{R1}, and by \eqref{eq:zhu} for $\mathsf r$,
\[
\ang v^pQ^+(g,g)\le C+C\int\frac{\mathsf r(w)}{|v-w|}\dd w+C\bar m\kappa\le C+C(\delta^{-1}\kappa+\delta^2\bar m)+C\bar m\kappa
\]
for each $\delta\in(0,1)$, since $\mathsf r\le g$. Choose first $\delta$ small, then $A$ large, then $\mathsf q$ as in Step 3, and then $m_0$ small. Then the right side is at most $\nu_g(C+\frac12\bar m)$. At the walls $y\le Cj\le C$. So in both cases
\[
y'\le m_0\nu_g\bigl(\max\{(1-\tfrac\eta2)\bar m,\,C+\tfrac12\bar m\}-y\bigr),\qquad m_0\nu_g\ge cm_0 .
\]
Hence $m\le\max\{m(t_3),C\}$ after the time $t_3$, and as in Step 3 we can continue the bound $m\le m_0^{-\mathsf q}$ up to the time $\hat t=m_0^{-4}$. Follow a characteristic backward for the time $K/m_0$ with a large constant $K$. The supremum of $m$ over $[t_3+kK/m_0,\,t_3+(k+1)K/m_0]$ falls at least by the factor $1-\frac\eta4$ from one $k$ to the next one until it is at most a constant $C_0'$, and then it stays below $C_0'$ up to the time $m_0^{-4}$. This takes $C\mathsf L$ steps, so it happens before the time $\frac12m_0^{-2}$.

\emph{After this time.} We do not repeat the proof with other constants. We only make $m_3$ smaller, such that $m_3C_0'\le P_0$. Let $s\ge0$ be a time with $\norm{f(s)}_p\le P_0$. Then everything that we have proved holds for the solution that starts at the time $s$, with \emph{the same} constants. So on $[s+\frac12m_0^{-2},s+m_0^{-4}]$ we have $m\le C_0'$, and the bounds in Steps 2 and 4 for $D$, $j_i$ and $\nu_g$ hold there too. We use this first for $s=0$. If it is used for $s=nm_0^{-2}$ with an integer $n\ge0$, then $m\le C_0'$ at the time $s'=(n+1)m_0^{-2}$, for small $m_0$. So $\norm{f(s')}_p\le m_0C_0'\le P_0$, and we can use it for $s'$. The intervals for $n=0,1,2,\dots$ overlap and cover all times $t\ge t_2:=\frac12m_0^{-2}$. This proves the proposition, with a number $C_0\ge C_0'$ that is large enough for all bounds.
\end{proof}

\subsection{Free flights between the walls}
For walls at rest that do not change and for one constant accommodation coefficient Kuo \cite[Theorem 2.3]{Kuo} has a rate for the decay of the deviations of the fluxes from the steady ones. We prove the next lemma for walls that may change with time, because we need this in Section~\ref{sec:time}. Let $\mathcal P$ be a compact set of parameters $(\theta,U)$ of a wall, and let $(\theta_i(t),U_i(t))\in\mathcal P$ be measurable functions of $t\ge0$. By $\mathcal W_i(t,v)$ we denote the function $\mathcal W_i$ for these parameters. For walls that do not change, $\mathcal P$ consists of the two points $(\theta_i,U_i)$. For $a\le t$ let $V(t,a)$ be the solution operator of $\partial_tg+v_1\partial_xg=0$ with \eqref{eq:BC} from the time $a$ to the time $t$, for functions $g$ of any sign. Let $V(t)=V(t,0)$. If the walls do not change, then $V(t,a)=V(t-a)$.
\begin{lemma}\label{lem:free}
Let $q>5$. There is a decreasing function $\omega$ with $\omega(t)\to0$ as $t\to\infty$, depending only on $q$ and $\mathcal P$, such that for all walls of this kind and all $g$ with $\norm g_q<\infty$ and $\int g\dd v\dd x=0$
\begin{align*}
\bigl|j_i[V(t)g]\bigr|&\le\omega(t)\norm g_q&&\text{for }i=0,1\text{ and almost every }t\ge0,\\
\sup_x\int\ang v^2|V(t)g|\dd v&\le\omega(t)\norm g_q&&\text{for every }t\ge0 .
\end{align*}
Without the condition on the integral the left sides are at most $C\norm g_q$ in the same sense, where $C$ depends only on $q$ and $\mathcal P$.
\end{lemma}
\begin{proof}
In this proof $C,c>0$ depend only on $q$ and $\mathcal P$. For a particle that the wall $i$ emits at the time $s$, let $\kappa_i(s,r)$ be the density of the time $r$ of its flight, that is, the function in \eqref{eq:ki} for $\theta_i(s)$, and let $S_i(s,r)=\int_r^\infty\kappa_i(s,r')\dd r'$ be the probability that the flight takes longer than $r$. So
\[
\kappa_i\le C\min\{1,r^{-3}\},\qquad S_i\le C\min\{1,r^{-2}\},\qquad\kappa_i(s,r)\ge c(R)>0\quad\text{for }\tfrac1R\le r\le R .
\]
Let $\norm g_q\le1$ and $j_i=j_i[V(t)g]$. We count the particles that hit a wall at the time $t$, and all particles in the gas at this time, by their last contact with a wall:
\begin{equation}\label{eq:lastcontact}
\begin{gathered}
j_0(t)=a_0(t)+\int_0^t\kappa_1(t-r,r)j_1(t-r)\dd r,\qquad j_1(t)=a_1(t)+\int_0^t\kappa_0(t-r,r)j_0(t-r)\dd r,\\
\int g\dd v\dd x=a(t)+\sum_{i=0,1}\int_0^tS_i(t-r,r)j_i(t-r)\dd r .
\end{gathered}
\end{equation}
The first two equations hold for almost every $t$, and the last one for every $t$. Here $a_i$ and $a$ belong to the particles that did not touch a wall before the time $t$. So $|a_i|\le C(1+t)^{-2}$ and $|a|\le C(1+t)^{-1}$.

\emph{Bounds.} If $g\ge0$, then the mass is at most $C$, and at least a fixed part of the particles that the walls emit in a time interval of length $\frac12$ is still in the gas at its end. So the integral of $j_0+j_1$ over such an interval is at most $C$, and $j_i\le C$ by \eqref{eq:lastcontact}. For $g$ of any sign use $|V(t)g|\le V(t)|g|$. The density is estimated as in Lemma~\ref{lem:rarejD}. This proves the last claim.

\emph{A positive solution.} Let $G(t)=V(t)G(0)$, where $G(0)$ is the multiple of $\ang v^{-q}$ with mass one, and let $J_i\le C$ be its fluxes. By the last equation in \eqref{eq:lastcontact} for $G$ there are constants $R$ and $t_0$ such that $\int_{t-R}^t(J_0+J_1)\dd s\ge c$ for $t\ge t_0$. One flight or two flights show as in Step 4 of the proof of Proposition~\ref{prop:rareball} that $J_i(t)\ge c$ for $i=0,1$ and $t\ge t_0$, after we enlarge $t_0$.

\emph{Mass zero.} Now let $\int g\dd v\dd x=0$, and let $h_i=j_i/J_i$ for $t\ge t_0$. So $|h_i|\le C$. For each $g$, each choice of the walls and each $i$ take the essential supremum of $|h_i(t)|$ over $t\ge T$, and then the supremum of these numbers over $i$, over all these $g$ and over all walls of this kind. Let $M$ be the limit of this supremum as $T\to\infty$. Suppose that $M>0$. We may replace $g$ by $-g$ and exchange the walls. So there is a sequence of such functions $g$ and walls, for which we do not write the index $n$, and there are times $t_n\to\infty$ with $h_0(t_n)\to M$, outside of the exceptional sets for this $g$ and these walls. We subtract $M$ times the first equation in \eqref{eq:lastcontact} for $G$ from the one for $g$. The integrals over $r>t_n/2$ tend to zero. So
\[
\int_0^{t_n/2}\kappa_1(t_n-r,r)\,J_1(t_n-r)\,\bigl(M-h_1(t_n-r)\bigr)\dd r\to0 .
\]
Here $h_1(t_n-r)\le M+o(1)$ uniformly for $r\le t_n/2$, and $\kappa_1J_1\ge c(R)$ for $\frac1R\le r\le R$. So $h_1(t_n-\cdot)\to M$ in $L^1(\frac1R,R)$ for every $R$. In particular there are $r_n\in[1,2]$ with $h_1(t_n-r_n)\to M$, and the same argument at the times $t_n-r_n$ gives $h_0(t_n-r_n-\cdot)\to M$ in $L^1(\frac1R,R)$. So $h_i(t_n-3-\cdot)\to M$ in $L^1(0,R)$ for $i=0,1$ and every $R$. We insert this in the last equation of \eqref{eq:lastcontact} at the time $t_n-3$, first for $g$ and then for $G$. Since $S_iJ_i\le C\min\{1,r^{-2}\}$,
\[
0=\int g\dd v\dd x=M\sum_{i=0,1}\int_0^{t_n-3}S_iJ_i\dd r+o(1)=M+o(1).
\]
This is a contradiction. So $M=0$, and $j_i(t)\to0$ uniformly. The bound for the density follows as in Lemma~\ref{lem:rarejD}.
\end{proof}

\subsection{Two solutions approach each other}
Zhu's inequality has a version for two functions. As before, $Q^+(\cdot,\cdot)$ is the symmetric bilinear form that belongs to $Q^+$.
\begin{lemma}\label{lem:zhu2}
For all $b,d\ge0$ with finite norm $\norm\cdot_p$ and with $\eta$ from \eqref{eq:zhu}
\[
2\ang v^pQ^+(b,d)\le\bigl(1-\tfrac\eta2\bigr)\nu_b\norm d_p+C\norm d_ph_b+C\norm b_p(\nu_d+h_d),
\]
where $h_b$ is as in \eqref{eq:rareode}.
\end{lemma}
\begin{proof}
We may assume that $b,d\ne0$. Let $\Lambda_0=2/\eta$ and $\lambda=\Lambda_0\norm b_p/\norm d_p$. Apply \eqref{eq:zhu} to $b+\lambda d$ and use $\nu_{b+\lambda d}=\nu_b+\lambda\nu_d$ and $h_{b+\lambda d}=h_b+\lambda h_d$. The left side is at least $2\lambda\ang v^pQ^+(b,d)$, and $\norm{b+\lambda d}_p\le(1+\Lambda_0^{-1})\lambda\norm d_p$. Divide by $\lambda$. The factor of $\nu_b\norm d_p$ is $(1+\frac\eta2)(1-\eta)\le1-\frac\eta2$, and $\lambda\norm d_p=\Lambda_0\norm b_p$.
\end{proof}

\begin{proposition}\label{prop:raretwo}
There are $m_1,\lambda,C>0$, depending only on $p$ and on the walls, with the following property. Let $m_0\le m_1$, and let $g$ and $h$ be two solutions of \eqref{eq:g} with mass one that satisfy \eqref{eq:rareball} for all $t\ge0$. Then $\norm{g(t)-h(t)}_p\le Ce^{-\lambda m_0t}$.
\end{proposition}
\begin{proof}
Let $d=g-h$ and $\delta(t)=\norm{d(t)}_p\le2C_0$. The integral of $d$ is zero. The right side of the equation for $d$ is $m_0S$ with
\[
S=Q^+(d,g+h)-\nu_gd-h(\nu_g-\nu_h),\qquad\int S\dd v=0,\qquad\norm{S(t)}_{p-1}\le C\delta(t) .
\]
Let $T\ge1$, $t\ge T+1$ and $\bar\delta=\sup_{[t-T-1,t]}\delta$. By $d(t)=V(t,t-T)d(t-T)+m_0\int_0^TV(t,t-s)S(t-s)\dd s$ and Lemma~\ref{lem:free}, with $q=p$ and with $q=p-1$,
\begin{equation}\label{eq:rarefast}
|j_i[d](t)|+\sup_x\int\ang v^2|d(t,x,v)|\dd v\le\bigl(\omega(T)+Cm_0T\bigr)\bar\delta .
\end{equation}
At the walls this holds for almost every $t$, if we choose the delay well: by Fubini's theorem Duhamel's formula at the walls holds for almost every pair of a starting time and a time $t$, and so there is a delay $T'\in[T,T+1]$ such that it holds with $T'\le2T$ in place of $T$ for almost every $t$. The interval in the definition of $\bar\delta$ contains $[t-T',t]$. So the left side is as small as we like compared with $\bar\delta$, if first $T$ is large and then $m_0$ is small. Denote the factor on the right by $\omega_1$.

Now let $\bar\delta=\sup_{[t-T-1-K/m_0,t]}\delta$ with a constant $K$, and follow a characteristic. We use \eqref{eq:rarefast} at each time of this path. For $y=\ang v^p|d|$
\[
y'\le m_0\bigl(\ang v^pQ^+(|d|,g+h)+\ang v^ph\,\nu_{|d|}-\nu_gy\bigr).
\]
The second term is at most $C\omega_1\ang v\bar\delta$. For $|v|\ge R_0$ we use Lemma~\ref{lem:zhu2} with $b=\frac12(g+h)$. Here $\nu_b\le\nu_g+\frac12\nu_{|d|}$, $\nu_{|d|}\le C\ang v\omega_1\bar\delta$, $\norm d_p\le2C_0$ and $h_b\le C\ang v^{-1}$. So for a large constant $R_0$ the first term is at most $(1-\frac\eta4)\nu_g\bar\delta+C\omega_1\ang v\bar\delta$. For $|v|\le R_0$ Carleman's formula gives
\[
Q^+(|d|,g+h)\le C\int\frac{|d(w)|}{|v-w|}\dd w\le C(\varkappa^{-1}\omega_1+\varkappa^2)\bar\delta\qquad\text{for }\varkappa\in(0,1).
\]
Choose $\varkappa$ small and then $\omega_1$ small. Since $\nu_g\ge\ang v/C_0$, we get $y'\le m_0\nu_g\bigl((1-\frac\eta8)\bar\delta-y\bigr)$ in both cases. At a wall $y\le C|j_i[d]|\le C\omega_1\bar\delta$. So $\delta(t)\le(1-\frac\eta8+e^{-K/C_0})\bar\delta$, and for a large constant $K$ the factor is at most $1-\frac\eta{16}$. This holds for all $t\ge T+1+K/m_0$, and iteration proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rare}]
Let $m_*=\min\{m_1,m_2,m_3\}$ and $0<m_0\le m_*$. Let $f$ be a solution with mass $m_0$ and $\norm{f_0}_p<\infty$, for example the one that starts with a Maxwellian, and $g=f/m_0$. By Propositions~\ref{prop:rareentry} and~\ref{prop:rareball} it satisfies \eqref{eq:rareball} after some time $t_4$, which is bounded in terms of $p$, $m_0$, the walls and $\norm{f_0}_p$. For $s\ge0$ the function $g(\cdot+s)$ is a solution too, and it satisfies \eqref{eq:rareball} after the same time. So by Proposition~\ref{prop:raretwo} $\norm{g(t+s)-g(t)}_p\le Ce^{-\lambda m_0(t-t_4)}$ for all $s\ge0$ and $t\ge t_4$. Hence $g(t)$ converges in $\norm\cdot_p$ to a function $G$ with mass one and $\norm G_p\le C_0$. By Lemma~\ref{lem:WL1}, applied to $f$ and to the solution with the datum $m_0G$, the latter is constant in time. Let $F=m_0G$. Every other solution with the same mass and with finite norm, and in particular every steady state as in (i), satisfies \eqref{eq:rareball} after some time and then approaches $f$ by Proposition~\ref{prop:raretwo}. So $F$ does not depend on $f$, and it is the only steady state as in (i). For $t\le t_4$ all norms are bounded by Theorem~\ref{thm:ball}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:freemol}]
Let $G=F/m_0$. We have $\norm G_p\le C_0$ and $\nu_G\le C\ang v$. Let $k_i\le C$ be the fluxes of $G$ at the walls, and let $\mathsf G=k_0\mathcal W_0$ for $v_1>0$ and $\mathsf G=k_1\mathcal W_1$ for $v_1<0$. This is the value of $G$ for the particles that leave the walls. Since $|v_1\partial_xG|=m_0|Q(G,G)|\le Cm_0\ang v^{1-p}$, we get
\[
|G-\mathsf G|\le C\ang v^{-p}\min\Bigl\{1,\frac{m_0\ang v}{|v_1|}\Bigr\} .
\]
For $p>6$ the integral of this function with the weight $\ang v^2$ is at most $Cm_0\log\frac1{m_0}$, and with the weight $|v_1|\ang v^2$ it is at most $Cm_0$. The net flux of mass of $G$ is zero, so $|k_0-k_1|\le Cm_0$. The mass of $G$ is one, so $k_0(\pi/(2\theta_0))^{1/2}+k_1(\pi/(2\theta_1))^{1/2}$ differs from one at most by $Cm_0\log\frac1{m_0}$. Hence $|k_i-\varkappa_*|\le Cm_0\log\frac1{m_0}$ for $i=0,1$.
\end{proof}

\section{Partly specular reflection}\label{sec:mirror}

In Maxwell's model of a wall one part of the gas is reflected as by a mirror, and only the rest is reflected diffusely. For a gas without collisions in an interval see Kuo \cite{Kuo}, who also treats the equation with collisions for small variations of the wall temperature. Let $\alpha_0,\alpha_1\in(0,1]$ and $\mathsf Rv=(-v_1,v_2,v_3)$. In place of \eqref{eq:BC} we now consider
\begin{equation}\label{eq:maxwell}
\begin{aligned}
f(t,0,v)&=(1-\alpha_0)f(t,0,\mathsf Rv)+\alpha_0\mathcal W_0(v)j_0(t)&&(v_1>0),\\
f(t,1,v)&=(1-\alpha_1)f(t,1,\mathsf Rv)+\alpha_1\mathcal W_1(v)j_1(t)&&(v_1<0),
\end{aligned}
\end{equation}
where $j_0$ and $j_1$ are still the whole fluxes that hit the walls. The two numbers may be different.

\begin{theorem}\label{thm:mirror}
Theorems~\ref{thm:energy}, \ref{thm:entropy}, \ref{thm:ball}, \ref{thm:steady}, \ref{thm:WB}, \ref{thm:all} and~\ref{thm:rare} hold with \eqref{eq:maxwell} in place of \eqref{eq:BC}, for all $\alpha_0,\alpha_1\in(0,1]$. The constants, the times and the numbers $\Delta_*$ and $m_*$ then also depend on $\alpha_0$ and $\alpha_1$. They can be chosen uniformly for $\alpha_0,\alpha_1\ge\alpha_*$ if $\alpha_*>0$. Theorem~\ref{thm:old} holds if old gas that is reflected specularly stays old.
\end{theorem}
Corollary~\ref{cor:freemol} holds with another function $G_*$. Let $\mathsf d=\alpha_0+\alpha_1-\alpha_0\alpha_1$ and
\begin{equation}\label{eq:freemirror}
G_*=\frac{\varkappa_*}{\mathsf d}\cdot
\begin{cases}
\alpha_0\mathcal W_0+(1-\alpha_0)\alpha_1\mathcal W_1&(v_1>0),\\
\alpha_1\mathcal W_1+(1-\alpha_1)\alpha_0\mathcal W_0&(v_1<0),
\end{cases}
\end{equation}
where $\varkappa_*$ is the number for which $G_*$ has mass one. (For walls at rest and $\alpha_0=\alpha_1$ this is the steady state in \cite[(17)]{Kuo}, which is written there as a series over the reflections.) For a rarefied gas the flow of energy, measured with $|v|^2$ as in the definition of $e_i$, from the wall $0$ to the wall $1$ is therefore $\varkappa_*m_0(e_0-e_1)\,\alpha_0\alpha_1/\mathsf d$ in first order. So mirrors slow down the exchange between the walls by the factor $\alpha_0\alpha_1/\mathsf d$, apart from the change of $\varkappa_*$.

If one of the two numbers is zero, this wall is a mirror, and one can remove it. Let for example $\alpha_1=0<\alpha_0$. The function that is equal to $f(t,x,v)$ for $0<x<1$ and to $f(t,2-x,\mathsf Rv)$ for $1<x<2$ is a gas between two equal walls at the distance two. The function $2f(2t,2x,v)$ is then a solution at the distance one, with twice the mass of the gas in $0<x<1$. So by Theorem~\ref{thm:mirror}, for equal walls with the number $\alpha_0$ on both sides, every solution converges to equilibrium exponentially fast. If $\alpha_0=\alpha_1=0$, the energy is constant, and there is no ball that attracts all solutions. Then the same reflection gives a solution on a circle of length two, and its behavior for large times is described in \cite{R1}.

\begin{proof}
We go through the proofs and say what changes. Constants may now depend on $\alpha_*=\min\{\alpha_0,\alpha_1\}$. We call only the gas with the density $\alpha_i\mathcal W_ij_i$ \emph{emitted}. The rest of the gas that leaves a wall is \emph{reflected}. We use four facts.
\begin{itemize}
\item[(a)] \emph{Weights.} If a weight has the same value at $v$ and $\mathsf Rv$ at a wall, then reflected gas does not change the weighted integral of $f$. At the wall $i$ the contribution of the walls is then $\alpha_i$ times the one for diffuse reflection. In particular the mass is conserved, and in place of \eqref{eq:Ebal} we have $E'=\alpha_0(e_0j_0-q_0)+\alpha_1(e_1j_1-q_1)$, where $q_i$ is the energy that hits the wall $i$ per unit time.
\item[(b)] \emph{Convexity.} Let $\varphi(v,r)$ be convex in $r$ and even in $v_1$. Then for $v_1>0$ by \eqref{eq:maxwell}
\[
\varphi\bigl(v,f(t,0,v)\bigr)\le(1-\alpha_0)\,\varphi\bigl(\mathsf Rv,f(t,0,\mathsf Rv)\bigr)+\alpha_0\,\varphi\bigl(v,\mathcal W_0(v)j_0(t)\bigr),
\]
and the same holds at $x=1$. So for integrals of $\varphi(v,f)$ the contribution of the walls is at most $\alpha_i$ times the one for diffuse reflection.
\item[(c)] \emph{Fluxes.} The emitted gas alone gives $P_i\ge cj_i$ in \eqref{eq:mom} and $P_R\ge c_2j$ in Lemma~\ref{lem:zeta}. The integral of $|v_1||v|^2f$ over all velocities at both walls is at most $C(q+j)$.
\item[(d)] \emph{Broken paths.} We follow a particle through its reflections. On such a path $|v_1|$ and $|v|$ are constant, and the path meets a wall after each time $1/|v_1|$. Followed backward in time, each contact with a wall multiplies the contribution of the gas before the contact by at most $1-\alpha_*$, and it adds at most $\mathcal W_ij_i$. The density after a contact is a convex combination of the one before it and of $\mathcal W_ij_i$. So a common bound for these two, with a weight that is even in $v_1$, remains true after the contact.
\end{itemize}
In some proofs a coefficient below one belongs to the collisions, and now a second one belongs to the reflections. \emph{We never add them.} Either we follow the whole broken path, and then the sources are integrated with the damping over the whole path, or we use that the value at the end of a flight is a convex combination of the value at its beginning and of a bound for the gas inside.

\emph{Section~\ref{sec:tools}.} In the proof of Lemma~\ref{lem:WL1} the terms at $x=0$ are by (b) at most
\[
-\alpha_0\int_{\{v_1<0\}}|v_1|\ang v^2|d|\dd v+\bigl(\alpha_0(1+e_0)-\bar e\bigr)\int_{\{v_1<0\}}|v_1||d|\dd v+CP|\mathsf b-\mathsf b'|\le CP|\mathsf b-\mathsf b'| .
\]
In Lemma~\ref{lem:Wloc} the system for $(j_0,j_1)$ has a kernel for each number of reflections. In a time $t\le\tau$ emitted gas can hit a wall only if $|v_1|\ge1/\tau$. So the sum of the integrals of these kernels is at most $\alpha_*^{-1}\max_ie^{-1/(2\theta_i\tau^2)}$, which is small. At a contact with a wall $\ang v^pk$ becomes at most the maximum of its value before and of $Cj_i$, and so the bounds do not change. The function $\mathsf H$ is zero for all particles that leave a wall, also for reflected ones, and this is what the proof of the convergence uses. Proposition~\ref{prop:cubic} uses only which particles hit the walls.

\emph{Section~\ref{sec:energy}.} In Lemma~\ref{lem:H} we have $E'\le Cj-\alpha_*q$. So $\kappa$ has to be small compared with $\alpha_*$, the first term of $\mathcal D$ is $\frac12\alpha_*q$, and the bounds for integrals of $q$ over time get a factor $1/\alpha_*$. In the other proofs let $\psi$ be a function of $|v|$ and use (a) and (c). In \eqref{eq:old} we now ask for $B(t,0,v)=(1-\alpha_0)B(t,0,\mathsf Rv)$ for $v_1>0$ and the same at $x=1$. The mass of $B$ does not increase, so \eqref{eq:once} holds.

\emph{Section~\ref{sec:entropy}.} Lemma~\ref{lem:Y} follows from (b), because $h$ is convex in $f$ and $\Meq$ and $\mathcal W_i$ are even in $v_1$. A stale particle that is reflected stays stale. So in \eqref{eq:Bonce} the mass that hits the walls gets the factor $\alpha_*$. The weight $\chi$ in the proof of Lemma~\ref{lem:refresh} is not even in $v_1$. But $\sigma_0(t,0)=m_0$ and $\sigma_0(t,1)=-m_0$, so $-\phi_R(v)\sigma_0$ is nonnegative for the particles that hit a wall, and a reflection changes its sign. \emph{So the weight falls in each reflection.}

In Lemma~\ref{lem:balance} we need in addition that $\mathsf w(t,x,v)=\mathsf w(t,x,\mathsf Rv)$ at $x=0$ and $x=1$. The function in the proof of Lemma~\ref{lem:length} depends only on $|v_1|$. In the proof of Lemma~\ref{lem:layer} a reflection at $x=0$ replaces $X$ by $-X$, and a reflection at $x=1$ replaces $X$ by $2-X$. Since $\ell$ is even and has the period two, $\ell(X)$ does not change. The bounds after a hit are used for the emitted gas. In the last unit of time stale gas that hits a wall stays stale, and both $\tilde B$ and $\tilde G$ satisfy the whole condition \eqref{eq:maxwell}.

In the proof of Proposition~\ref{prop:thin} parts (a) and (b) do not change. In part (c) the stale gas hits the walls with a total mass of at most $m_0/\alpha_*$, so its contribution to $\mathcal B$ is still bounded by a constant. In part (d) we have to count the reflections before the time $t_0$. Follow the broken path from $(t,x,v)$. If at the time $t_0$ it is at the point $y$ and moves to the left, let
\[
\mathsf w(t,x,v)=\vartheta_1(y)\,\vartheta_2(-|v_1|)\,\mathsf w_{\mathcal S}\Bigl(t_0+\frac y{|v_1|}\Bigr),
\]
and if it moves to the right, let $\mathsf w=0$. This function is constant along broken paths, also through reflections. Let $\lambda=y+(t_0-t)|v_1|$ be the length in $x$ of the path until it arrives at $x=0$ after the time $t_0$. So $\lambda=x+2n$ if $v_1<0$ and $\lambda=2n-x$ if $v_1>0$, with an integer $n$. The arrival time is $\tau(v_1)=t+\lambda/|v_1|$. Where $\mathsf w\ne0$, we have $y\ge\frac d2$ and hence $\lambda\ge\frac d2$ for each $n$. Also $\lambda\le1+2R_3L_0$. So
\[
\frac d{8R_3^2}\le|\tau'(r)|=\frac\lambda{r^2}\le C(\Phi)\qquad\text{for }\tfrac12\delta_2\le|r|\le2R_3 ,
\]
and since $|v_1|\le2R_3$ where $\mathsf w\ne0$, at most $C(\Phi)$ numbers $n$ occur. Hence the means of $\mathsf w$ after a fast collision and after an emission are at most $C(\Phi,\eta_1)$. In a slow collision $X'=x+(t_0-t)v_1'$ lies in an interval of length at most $L_0\eta_1$. If $\eta_1\le(4L_0)^{-1}$, this interval meets the set where $\mathsf w\ne0$ for at most one $n$, because $3d<\frac12$. As before $\eta_1\le\frac14\delta_2$, so $v_1'$ does not change its sign if $\mathsf w\ne0$ for one of these $v'$. Where the path turns, $\vartheta_1$ is zero in a neighborhood, and so the Lipschitz bounds remain true. For this $n$ the estimate is the same as before. The rest of the proof does not change.

In Lemma~\ref{lem:thinmom} we need the lower bound for $P_g$ only at times with $j_0(t)\le\Lambda_1$. At such a time let $\mathcal Z$ be the set of all $v$ with $v_1>0$, $|v|\le1$ and $f(t,0,\mathsf Rv)>\Lambda/2$. Then
\[
\int_{\mathcal Z}v_1\dd v\le\frac2\Lambda\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v\le\frac{2\Lambda_1}\Lambda .
\]
If $\Lambda\ge2C_8\Lambda_1$, then for the other $v$ with $v_1>0$ and $|v|\le1$ the density $f(t,0,v)$ is at most $\Lambda$, and so $g=f\ge\alpha_0\mathcal W_0j_0$ there. Hence $P_g\ge c_2j_0$ with a new $c_2>0$, if $\Lambda\ge C\Lambda_1$. In the proof of Proposition~\ref{prop:contr} we take $\Lambda=\max\{\Lambda_2,C\Lambda_1(\Phi)\}$.

\emph{Section~\ref{sec:norm}.} Lemmas~\ref{lem:window}, \ref{lem:basic} and~\ref{lem:anyloss} follow from (c) and from the factor $1/\alpha_*$ in the bound for $q$. Zhu's inequality \eqref{eq:zhu} remains true if we make $\eta$ smaller. So we may assume that $\eta\le\alpha_*$. In Lemma~\ref{lem:dense} use (b) with $\varphi=(r-G_\lambda)_+$. In Proposition~\ref{prop:anyj} we follow the broken paths backward from $(t,0)$. By (d) a path that has met $k$ walls carries a factor of at most $(1-\alpha_*)^k$. The gas from the time $a$ contributes at most
\[
\int|v_1|(1-\alpha_*)^{\lfloor|v_1|(t-a)\rfloor}m(a)\ang v^{-p}\dd v\le C\min\{1,(t-a)^{-2}\}\,m(a),
\]
and the emitted gas at most
\[
C\sum_{k\ge1}(1-\alpha_*)^{k-1}\int_0^{t-a}\min\{1,k^2r^{-3}\}(j_0+j_1)(t-r)\dd r\le C .
\]
In the gain term the substitution $x=|v_1|s$ now gives points $x\in(0,\infty)$, which stand for points on the broken path. Each interval $k<x<k+1$ is estimated as before, with the factor $(1-\alpha_*)^k$. During the last time $s_1\le1/R$ before $t$ the path of a particle with $|v|\le R$ meets no wall. So it has the velocity $v_1<0$ during this time, and the last part of the proof does not change.

In Lemma~\ref{lem:anygrow} and Proposition~\ref{prop:anycontr} a characteristic can start at a wall with the value $\ang v^pf\le(1-\alpha_*)\bar m+C_w(j_0+j_1)$. Let $\mathsf N$ be the integral of $\nu_f$ along it from there on. By \eqref{eq:yode} the value at the end is at most
\begin{equation}\label{eq:mirrorconvex}
(1-\alpha_*)\bar m\,e^{-\mathsf N}+(1-\eta)\bar m\bigl(1-e^{-\mathsf N}\bigr)+C_w(j_0+j_1)+C_p\bar m\int h\dd t ,
\end{equation}
and since $\eta\le\alpha_*$, the first two terms are together at most $(1-\eta)\bar m$. So \eqref{eq:start} remains true, and the estimates end in the same way.

\emph{Section~\ref{sec:steady}.} In \eqref{eq:linear} we take the boundary condition \eqref{eq:maxwell} with $k_i$ in place of $j_i$. For each pair $v,\mathsf Rv$ this is a linear system for two boundary values. Its determinant is at least $1-(1-\alpha_*)^2$, so there is still an explicit formula. The upper bound for $F$ is now the one for a pair. For given $v$ let $\mathsf m$ be the maximum of $F(x,v)$ and $F(x,\mathsf Rv)$ over $x\in[0,1]$. During a flight $F$ does not increase as long as it is larger than the supremum of \eqref{eq:ratio} over $x$ and both signs of $v_1$. So if $\mathsf m$ is larger than this supremum, it is the value at the beginning of a flight, at a wall $i$. There $\mathsf m\le(1-\alpha_i)\mathsf m+\alpha_i\mathcal W_ik_i$ by \eqref{eq:maxwell}, and hence $\mathsf m\le\mathcal W_ik_i$. In Lemma~\ref{lem:fixed} the integral of the equation gives
\[
\alpha_0(h_0(F)-k_0)+\alpha_1(h_1(F)-k_1)=\eps(m_0-|F|).
\]
The left side is $-(\alpha_0+\alpha_1)(m_0-|F|)$, and so again $|F|=m_0$ and $k_i=h_i(F)$. In Lemmas~\ref{lem:fixed} and~\ref{lem:apriori} the emitted gas gives the lower bounds for $F$ with a factor $\alpha_i$, and in the second one we use Jensen's inequality together with (b). The reflected gas contributes to $\Pi$ at most as much as the gas that hits the wall. For Clausius's inequality take $\varphi=r\log(r/\mathcal W_i(v))$ in (b). So the integral of $v_1F\log(F/\mathcal W_0)$ over all $v$ is at most zero at $x=0$, the one with $\mathcal W_1$ is at least zero at $x=1$, and the proof goes on as before. If $\eps=0$ and $\mathfrak D=0$, then $F$ is a Maxwellian that does not depend on $x$ and has no net flux. So it is even in $v_1$, and \eqref{eq:maxwell} gives $F=\mathcal W_ik_i$ at both walls.

At the beginning of the path we do not compute the determinant, but show that it is not zero. This is enough, since then the degree is $1$ or $-1$. The map $k\mapsto k-\Psi''(k)$ is affine. Suppose that its linear part maps $(\kappa_0,\kappa_1)$ to zero. Let $g$ be the solution of $v_1\partial_xg+g=0$ with the boundary condition \eqref{eq:maxwell} for $\kappa_i$ in place of $j_i$. Then $\kappa_i=h_i(g)-\int g\dd v\dd x$, and the integral of the equation is
\[
\int g\dd v\dd x=-\alpha_0(h_0(g)-\kappa_0)-\alpha_1(h_1(g)-\kappa_1)=-(\alpha_0+\alpha_1)\int g\dd v\dd x .
\]
So $\int g\dd v\dd x=0$ and $\kappa_i=h_i(g)$. The equation for $|g|$ and (b) give $\int|g|\dd v\dd x\le\sum_i\alpha_i(|h_i(g)|-h_i(|g|))\le0$. Hence $g=0$ and $\kappa_0=\kappa_1=0$.

\emph{Section~\ref{sec:conv}.} By (b) the two terms of $\mathfrak W$ get at least the factors $\alpha_0$ and $\alpha_1$. If the gas that hits a wall is close to $M_wj_i$, then by \eqref{eq:maxwell} the gas that leaves it is close to $M_wj_i$ too. So the proof of Proposition~\ref{prop:WL1} does not change. The coefficients of the solutions in the sequence there may depend on $n$, as long as they lie in $[\alpha_*,1]$, because $\mathfrak W$ keeps at least the factor $\alpha_*$. In the proof of Theorem~\ref{thm:WB} we follow broken paths. In (iii) and (iv) those that come from the time $t-L$ have the factor $(1-\alpha_*)^{\lfloor|v_1|L\rfloor}$ and contribute at most $CL^{-2}$ and $CL^{-1}$. The emitted gas gives a sum over the number of contacts, as in Proposition~\ref{prop:anyj}. In \eqref{eq:gainW} a path with $|v|\le A$ meets at most $AL+1$ walls. In (v) we follow the broken path during the whole time $L$, and not only until the last contact. The gas from the time $t-L$ contributes at most $Ce^{-cL}$, each contact adds at most $CJ$, and because of the powers of $1-\alpha_*$ the sum of these terms is at most $C\sup_{[t-L,t]}J$. In (vi) the value at a wall is at most $(1-\alpha_*)\norm{d}_p+CJ$, and as in \eqref{eq:mirrorconvex} the value at the end of the flight is a convex combination of this and of the bound for the gas inside, where the coefficient of $\norm d_p$ is below one too.

\emph{Section~\ref{sec:two}.} In Lemma~\ref{lem:damped} we follow the gas that hits the wall $i$ backward in time to its last emission. So $j_i$ is the sum of a term from time zero and of the convolutions of $j_0$ and $j_1$ with two kernels. They contain the factor $\alpha_l$ of the wall $l$ of the last emission, the factors of the reflections and the damping along the whole path. Without the damping the integrals of these two kernels add up to one, because the gas $M_w$ with constant fluxes solves the equation without collisions. This is true for each $i$, also if $\alpha_0\ne\alpha_1$. (It is important that we use the whole fluxes $j_i$. For the fluxes $\alpha_ij_i$ of the emitted gas the corresponding sum is $\alpha_i\sum_l\alpha_l^{-1}\int\kappa_{li}$, with the kernels $\kappa_{li}$ just described, and this can be larger than one.) Each path contains at least one whole flight. So with the damping and with the factor $e^{\lambda r}$ for a path of duration $r$ the sum of the integrals is at most $\kappa_\lambda<1$ for each $i$. So the operator that maps the pair $(j_0,j_1)$ to the pair of these sums has at most the norm $\kappa_\lambda$, if we take $\sup_te^{\lambda t}\max_i|j_i(t)|$ as norm of a pair. (The maximum is taken after the sum over the two kernels, and not over the kernels.) With this norm the estimate of $J$ does not change. The contraction in ${\mathcal Y}$ follows from (b) with $\varphi=r^2\Meq^{-1}$, and in \eqref{eq:2energy} the terms at the walls get the factors $\alpha_i(2-\alpha_i)$. To see that they are integrable, we first take the particles with $|v|\le V$ that hit a wall and those that leave it together. By (b) their difference is at least $\alpha_*$ times the integral over the hits, minus a term that is bounded by the fluxes. The function $\mathsf H$ again does not see the particles that leave a wall. The proof by contradiction in Lemma~\ref{lem:2lin} can be done with a sequence of coefficients in $[\alpha_*,1]$. So $\lambda_1$ depends on them only through $\alpha_*$. In the proof of \eqref{eq:smooth} we take the maximum of the two fluxes in place of their sum. Consider the particles from the time zero that hit a wall after $k$ reflections and have not been emitted. As before the Cauchy--Schwarz inequality, now with the substitution of the point on the broken path for $\tau w_1$, bounds their flux by $C_N(1-\alpha_*)^ke^{-\nu_0\tau}\tau^{-1/2}\norm\gamma_{L^2}$. In the same way those that have not yet hit the wall again contribute at most $C_N(1-\alpha_*)^k\kappa^{-1}e^{-\nu_0\tau}\norm\gamma_{L^1}$ to the density. The kernels from one emission to a later hit are bounded, as in Proposition~\ref{prop:anyj}. For the gas that was emitted at the time $\tau-r$ and has been reflected $k$ times since then, the distance $x$ in the last integral of that proof is replaced by $k+x$ or $k+1-x$. The integral of $(k+x)r^{-2}$ over $r\ge(k+x)/A_N$ is again $A_N$, and for $r\ge\tau/2$ we have $(k+x)r^{-2}\le4(k+1)\kappa^{-2}$. All sums over $k$ converge because of the factors $(1-\alpha_*)^k$.

In Lemma~\ref{lem:2source} the gas that leaves the wall $i$ is the sum of the reflected gas, of $\alpha_iM_wj_i$ and of $b_i$. For given $z$ and given trial fluxes we solve the equation of $e$ along whole broken paths. The sources $K_sz$ and $N$ are integrated with the damping over the whole path, and we only omit the factors $1-\alpha_i\le1$. This is possible because $|v|$ and $\nu(v)$ are constant along the path. So $K_sz$ contributes with the same factor $\mathsf a=(1-2\eta_1)/(1-\eta_1)<1$ as before. The emitted gas and the $b_i$ contribute sums with the powers of $1-\alpha_*$. With $\bar\phi=\sup_te^{\lambda t}\max_i|\phi_i|$ for the trial fluxes and with $\mathsf c=\norm{g_0}_q+n+\beta$ we get
\[
|||e|||\le\mathsf a\,|||z|||+C\bar\phi+C\mathsf c,\qquad\sup_te^{\lambda t}\max_i|j_i[e]|\le\kappa_\lambda\bar\phi+CR^{4-q}\,|||z|||+C\mathsf c .
\]
These are the two estimates in the proof of Lemma~\ref{lem:2source}. So the map is a contraction in the norm $|||z|||+A\bar\phi$, if first $A$ and then $R$ is large.

In Proposition~\ref{prop:2near} we have $b_i=\alpha_i(\mathcal W_i-M_w)(j_*+j_i[e])$. In the proof of nonnegativity let $k_{n+1}$ satisfy \eqref{eq:maxwell}. After a contact $d_{n+1}$ is the convex combination of its value before, with the coefficient $1-\alpha_i$, and of $\mathcal W_ij_i[d_{n+1}]+(\mathcal W_i-M_w)j_*$. For the flux on $[0,\tau]$ we follow the particles that hit a wall along the broken path to their last emission or to the time zero. If there was an emission, then $|v_1|\ge1/\tau$, and the sum over the number of reflections costs a factor $1/\alpha_*$. The source is integrated with the damping over the whole path. So the bound for $\sup_{[0,\tau]}\max_i|j_i[d_{n+1}]|$ is the same as before with other constants, and with the same order of the choices $\ang v^q$ times the emitted part is at most $\frac12A\epsilon$. For $|v|\ge R$ the bound $(1-\eta_1)A\epsilon$ is preserved during a flight, because the source is smaller than $\nu_{k_n}$ times this number, and it is preserved at a contact by (d). For $|v|\le R$ the source adds at most $C(R)\tau A\epsilon$ on the whole path. The differences $D_n$ are estimated in the same way.

In the proof of Lemma~\ref{lem:2close} the gas that leaves the wall $i$ satisfies
\[
|d(t,x_i,v)|\le(1-\alpha_i)|d(t,x_i,\mathsf Rv)|+\alpha_i\mathcal W_i(v)J(t)+C(P)\Delta\ang v^{-p}\qquad(x_0=0,\ x_1=1).
\]
We use this at each contact and follow the broken path back to the time zero, where $d=0$. The fluxes and the density have three parts. The gas that was emitted $k$ flights ago contributes to the flux at the time $t$ the convolution of $J$ with a kernel that is at most $C(1-\alpha_*)^{k-1}k^2r^{-3}e^{-ck^2/r^2}$, as in Proposition~\ref{prop:anyj}. It contributes to the density at the point $x$ at most
\[
C(1-\alpha_*)^k\int_0^t\frac{k+x'}{r^2}\,e^{-c(k+x')^2/r^2}J(t-r)\dd r,\qquad x'\in\{x,1-x\},
\]
where $k$ is now the number of reflections since the emission. The integral of this kernel over all $r>0$, without the factor $(1-\alpha_*)^k$, does not depend on $k+x'$. So the sum over $k$ is at most $C\alpha_*^{-1}\sup_{[0,t]}J$. In the flux the kernels are bounded, and their sum over $k$ is at most $C$. The terms with $\Delta$ contribute at most $C(P)\Delta/\alpha_*$. For the gain part we use \eqref{eq:gainW} on the whole broken path. For $|v|\le A$ it has at most $AT+2$ straight pieces. For a fixed time $s$ the map from $v_1\in[-A,A]$ to the point $y$ of the broken path at the time $t-s$ has at most $2+2As$ branches, and on each of them we substitute $y$ for $v_1$, again with $\dd v_1=\dd y/s$. The velocities with $|v|>A$ are controlled by $C(P)\ang v^{1-p}$ on the whole path. Hence with a constant $C$ that depends on $\alpha_*$, $P$ and $T$
\[
J(t)\le C\int_0^tJ(s)\dd s+\omega(\Delta),\qquad\Xi(t,x)\le C\sup_{[0,t]}J+\omega(\Delta),
\]
and Gronwall's inequality gives the bounds for $J$ and $\Xi$. \emph{Only now} we use the last remark in (d): the bound for $|d|$ along a characteristic is a maximum of a bound for the gas inside and of a bound for the emitted gas, and so it remains true after a contact, up to $C(P)\Delta$ for each of the at most $C(T,A)$ contacts if $|v|\le A$. For $|v|>A$ we have $|d|\le CPA^{-p}$. 
At the end of the proof of Theorem~\ref{thm:all} we need the full weight. There $d=\bar F-h$ satisfies \eqref{eq:maxwell} with the same walls. So for $t\ge a$ the density after a contact satisfies
\[
\ang v^p|d|\le(1-\alpha_*)\sup_{[a,t]}\norm d_p+C\sup_{[a,t]}\norm d_q ,
\]
because the fluxes are controlled by $\norm d_q$. We make $\eta_1$ smaller such that $\eta_1\le\alpha_*$. Let $|v|\ge R$, and let $\mathsf N$ be the integral of $\nu_h$ over the last flight before the time $t$. If this flight begins at a wall after the time $a$, then the value of $\ang v^p|d|$ at its end is at most
\[
\bigl[(1-\alpha_*)e^{-\mathsf N}+(1-\eta_1)(1-e^{-\mathsf N})\bigr]\sup_{[a,t]}\norm d_p+C\sup_{[a,t]}\norm d_q\le(1-\eta_1)\sup_{[a,t]}\norm d_p+C\sup_{[a,t]}\norm d_q .
\]
If it begins at the time $a$, the first term is $e^{-\mathsf N}\norm{d(a)}_p$, as before. So the inequality for $\norm{d(t)}_p$ there remains true.

\emph{Section~\ref{sec:rare}, time counted by the flux.} We now say that a particle has collided if it had a collision since its last emission, or if it was not emitted since the time zero. This gas loses at each contact at least the part $\alpha_*$. So in the proof of Lemma~\ref{lem:raretotal} we have $\int_0^tj^{\mathrm c}\dd s\le\alpha_*^{-1}(1+m_0N([0,t]))$. The other particles that hit a wall come from an emission after some number of flights, and the kernels are sums over this number as in Proposition~\ref{prop:anyj}. In Lemma~\ref{lem:rarewin}(iii) we follow broken paths. The points $y=|v_1|s$ in $(k,k+1)$ belong to the flight after $k$ contacts and carry the factor $(1-\alpha_*)^k$, so the sum over $k$ costs a factor $1/\alpha_*$. In Lemmas~\ref{lem:raregrow} and~\ref{lem:rarecontr} the value of $\ang v^pg$ at a wall is at most $(1-\alpha_*)\bar m+Cj$, and $1-\alpha_*\le1-\eta$. So we can use the convex combination in \eqref{eq:mirrorconvex}.

\emph{Regular gas} is now defined flight by flight. Let $\bar k\ge1$. Consider the particles that the wall $i$ emits at the time $s$ with a given $v_1$, and their flight after $k\ge0$ reflections. We call this flight regular if $k<\bar k$, if $j_i(s)\le\Lambda$, and if at least $\frac34$ of these particles would complete the first $k+1$ flights without a collision, supposed that each contact with a wall were a reflection. Then all earlier flights are regular too. Let $\mathsf e$ be the gas in regular flights that has not collided, and let $\mathsf S(I)$ be the number of the particles that begin a flight in the time $I$, by emission or by reflection from $\mathsf e$, that is not regular. In place of \eqref{eq:regular}, $\mathsf e$ is a sum over the number $k<\bar k$ of reflections since the last emission. For given $(t,x)$ and $r=v_1$ let $a_k(t,x,r)$ be the function $a$ in \eqref{eq:regular} for the particles that were reflected $k$ times. It contains the factor of the emission and those of the reflections, which do not depend on $v_2,v_3$, and so $0\le a_k\le(1-\alpha_*)^k\Lambda$. After reflections gas with $v_1>0$ can come from both walls. So the function $\mathsf A$ in the proof of Lemma~\ref{lem:regular}(iii) is now
\[
\mathsf A(t,x)=\sum_{k<\bar k}\int_{\R}a_k(t,x,r)\,e^{-r^2/(2\theta_{(k)})}\dd r\le\frac{C\Lambda}{\alpha_*},
\]
where $\theta_{(k)}$ is the temperature of the wall of the last emission, at the time of this emission. In each term at least $\frac34$ of the particles have not collided. So for each term the estimates of this proof hold with the density $\mathsf e_k$ of its own particles, also $\mathsf A_k\le C\nu_{\mathsf e_k}(v)$ for the term $\mathsf A_k$ of the last sum. The sum of the densities $\mathsf e_k$ is at most $g$. So we can take the sum over $k$, and $\mathsf A\le C\nu_g(v)$. The constants do not depend on $\bar k$. In part (i) at least the part $\alpha_*$ of the hits of $\mathsf s$ is lost for $\mathsf s$, which costs a factor $1/\alpha_*$. In place of part (ii) we have
\[
\mathsf S([0,t])\le\int_0^tj\,\mathbf 1_{\{j>\Lambda\}}\dd s+(1-\alpha_*)^{\bar k}J([0,t])+4\bigl(1+m_0N([0,t])\bigr).
\]
Indeed, let $j_i(s)\le\Lambda$, and let the flight after $k<\bar k$ reflections be the first one that is not regular. Let $p_l$ be the part of the emitted particles that would complete $l$ flights without a collision if each contact were a reflection, and let $r_l$ be the product of the factors of the first $l$ reflections. So $p_0=r_0=1$, both sequences fall, and $p_{k+1}<\frac34$. The flight after $k$ reflections begins with the part $r_kp_k$ of the particles, and the part that collides in the first $k+1$ flights is
\[
\sum_{l=0}^kr_l(p_l-p_{l+1})\ge r_k(1-p_{k+1})\ge\tfrac14r_k\ge\tfrac14r_kp_k .
\]
Each particle is counted only at its first flight that is not regular. Collisions after the time $t$ belong to particles that are in the gas at this time. The numbers $K$ and $\kappa$ in Lemma~\ref{lem:rarecontr} do not depend on $\bar k$. So in the proof of Proposition~\ref{prop:rareentry} we choose $\bar k$ large together with $\Lambda$, and then $m_0$ small.

\emph{Fast particles of the regular gas.} In the proof of Lemma~\ref{lem:rarecontr}, for large velocities, we apply Lemma~\ref{lem:Wflux}(i) to $\mathsf e_R=\mathsf e\mathbf 1_{\{\ang w\ge\eta R_0\}}$. The gas that leaves the walls now contains reflected particles, also some that were emitted before the time $a$. We need a bound that does not depend on $\bar k$ and $\Lambda$. In the interior $\mathsf e_R$ only loses particles. At a contact at most the part $1-\alpha_*$ of what arrives remains in $\mathsf e_R$, and the emission adds at most $Ce^{-cR_0^2}J([a,t])$ particles in all. So the balance of the mass of $\mathsf e_R$, which is at most one, says that $\alpha_*$ times the number of its hits in $[a,t]$ and the number of particles that it loses in the interior are together at most $1+Ce^{-cR_0^2}J([a,t])$. Hence Lemma~\ref{lem:Wflux}(i) gives
\[
m_0\int_{t_*}^t\mathsf F[\mathsf e_R]\dd s\le\frac C{\alpha_*}\bigl(m_0+Ke^{-cR_0^2}\bigr),
\]
and this takes the place of the bound that was used there.

\emph{Section~\ref{sec:rare}, bounded data.} In Lemma~\ref{lem:coll} the substitution $y=x-v_1s$ gives points on a broken path, and the points after $k$ reflections carry the factor $(1-\alpha_*)^k$. The gas from the time $a$ that has not collided is at most $m(a)\ang v^{-p}(1-\alpha_*)^{\lfloor|v_1|(t-a)\rfloor}$. So its integral with the weight $\ang v^2$ is at most $Cm(a)/(1+t-a)$, and its flux is at most $Cm(a)/(1+t-a)^2$, as in Lemma~\ref{lem:rarejD}. In Lemma~\ref{lem:Junit} we count only the particles that are emitted, and this costs a factor $1/\alpha_*$. In Lemma~\ref{lem:rarejD} the emitted gas can hit a wall after each number $k$ of flights. As in Proposition~\ref{prop:anyj} the sum of the kernels is at most $C\min\{1,r^{-3}\}$, and the gas that was emitted before the time $t/2$ and is still in free flight contributes at most $Ct^{-2}\int_0^tj\dd s$ to the density. In Proposition~\ref{prop:rareball} the function $\mathsf W$ also bounds the emitted gas after reflections. In Step 4 we use that at most the part $C\min\{1,s^{-2}\}$ of the emitted particles has after the time $s$ neither collided nor been emitted again. This is a sum over $k$ with the terms $(1-\alpha_*)^k(k+1)^2s^{-2}$. The lower bounds for the two fluxes come from particles that are emitted, make one flight and are emitted again. Each emission costs a factor $\alpha_*$. In this proof and in the one of Proposition~\ref{prop:raretwo} the value at a wall is at most $1-\alpha_*\le1-\eta$ times the supremum, plus the terms that were there before, and we use the convex combination \eqref{eq:mirrorconvex}.

In the proof of Lemma~\ref{lem:free} we count the particles by their last \emph{emission}. So in \eqref{eq:lastcontact}
\[
j_i(t)=a_i(t)+\sum_{l=0,1}\int_0^t\kappa_{li}(t-r,r)\,j_l(t-r)\dd r .
\]
Here $\kappa_{li}(s,r)$ is $\alpha_l$ times the density of the times $r$ after which a particle that the wall $l$ emits at the time $s$ hits the wall $i$ and was only reflected before. A particle that makes $k$ flights in the time $r$ has $|v_1|=k/r$. So the part with $k$ flights is at most $C(1-\alpha_*)^{k-1}k^2r^{-3}e^{-ck^2/r^2}$, and the sum over $k$ is at most $C\min\{1,r^{-3}\}$. In the last equation in \eqref{eq:lastcontact} $S_l(s,r)$ is now $\alpha_l$ times the probability that the particle is not emitted again within the time $r$, and it is at most $C\min\{1,r^{-2}\}$ as above. The functions $a_i$ and $a$ belong to the particles that were not emitted before the time $t$. After $k$ reflections they have $|v_1|\le(k+1)/t$. So these functions have the same bounds as before. The particles that make only one flight show that $\kappa_{10}\ge\alpha_*\kappa_1$ and $\kappa_{01}\ge\alpha_*\kappa_0$. The bounds for the fluxes and the positive solution $G$ are found as before. In the last step the terms $\kappa_{l0}J_l(M-h_l)$ are nonnegative for $l=0$ and $l=1$, up to an error that tends to zero. So the integral for $l=1$ alone tends to zero, and with $\kappa_{10}\ge\alpha_*\kappa_1$ we get $h_1(t_n-\cdot)\to M$ as before. The rest of the proof does not change. All constants depend on the coefficients only through $\alpha_*$, and $\alpha_0$, $\alpha_1$ may even be measurable functions of time with values in $[\alpha_*,1]$.

In the proof of Corollary~\ref{cor:freemol} let $\mathsf G$ be the solution of $v_1\partial_x\mathsf G=0$ with \eqref{eq:maxwell} for the fluxes $k_i$ of $G$ in place of $j_i$. For each pair $v,\mathsf Rv$ this is a linear system with the determinant $\mathsf d\ge\alpha_*$, and $\mathsf G$ is given by \eqref{eq:freemirror} with $k_i\mathcal W_i$ in place of $\varkappa_*\mathcal W_i$. The difference $G-\mathsf G$ satisfies the same conditions at the walls without emission, and so it has the same bound as before. The flux of $\mathsf G$ that hits the wall $0$ is $(\alpha_1k_1+(1-\alpha_1)\alpha_0k_0)/\mathsf d$, and it differs from $k_0$ at most by $Cm_0$. Hence $\alpha_1|k_0-k_1|\le Cm_0$, and the proof ends as before.
\end{proof}

\section{Walls that change with time}\label{sec:time}

The temperatures and the velocities of the walls may also change with time. Let $\mathcal P$ be a compact subset of $(0,\infty)\times(\{0\}\times\R^2)$, and for $i=0,1$ let $t\mapsto(\theta_i(t),U_i(t))\in\mathcal P$ be a measurable function on $\R$. It need not be continuous. In \eqref{eq:BC} we now take $\mathcal W_i(t,v)$, the function $\mathcal W_i$ for the parameters at the time $t$. The walls stay in the planes $x=0$ and $x=1$. Solutions may start at any time $s\in\R$.

\begin{theorem}\label{thm:time}
Let $p>6$.
\begin{itemize}
\item[(i)] There is $C_\infty$, depending only on $p$, $m_0$ and $\mathcal P$, and for each $P$ there is a time $t_*(P)$, depending also on $P$, such that every solution with mass $m_0$ and $\norm{f(s)}_p\le P$ satisfies $\norm{f(t)}_p\le C_\infty$ for all $t\ge s+t_*(P)$.
\item[(ii)] There are $m_*,\lambda>0$ and $C_0$, depending only on $p$ and $\mathcal P$, such that for $0<m_0\le m_*$ there is exactly one solution $F$ on the whole time axis with mass $m_0$ and $\sup_{t\in\R}\norm{F(t)}_p<\infty$. This supremum is at most $C_0m_0$. Every solution with mass $m_0$ that starts at a time $s$ with $\norm{f(s)}_p\le P$ satisfies
\[
\norm{f(t)-F(t)}_p\le Ce^{-\lambda m_0(t-s)}\qquad(t\ge s),
\]
where $C$ depends only on $p$, $m_0$, $\mathcal P$ and $P$.
\item[(iii)] If in {\rm(ii)} the parameters of both walls have the period $T$, then $F$ has the period $T$.
\end{itemize}
\end{theorem}
With the changes in Section~\ref{sec:mirror} the theorem holds also for \eqref{eq:maxwell}, where $\alpha_0$ and $\alpha_1$ may be measurable functions of time with values in $[\alpha_*,1]$. The constants then depend also on $\alpha_*>0$. In (iii) these functions must have the period $T$ too. Indeed, in Sections~\ref{sec:tools} to~\ref{sec:norm} and~\ref{sec:rare} the number $\alpha_i$ is used only at the time of a contact. In place of the densities $\kappa_i(s,r)$ in the proof below we then have the densities of the time $r$ until the next diffuse emission. Their integrals over $r$ add up to one for each $s$.

So if the walls of a rarefied gas are heated periodically, or if they oscillate parallel to themselves as in Stokes's second problem, then the gas finally oscillates with them and forgets its initial state. The changes need not be small or slow. For wall temperatures that are close to a constant, periodic solutions in general bounded domains and their stability under small perturbations are due to Duan, Wang and Zhang \cite{DWZ}. A plate that oscillates with a small amplitude in its normal direction, at the temperature of the other plate, is studied by Duan and Zhang \cite{DZ}. For periodic walls and any mass there is always a solution with the period of the walls, see Theorem~\ref{thm:periodic} at the end of this section.

\begin{proof}
\emph{The estimates.} In Sections~\ref{sec:tools} to~\ref{sec:norm} the temperatures and velocities of the walls enter only in the terms at $x=0$ and $x=1$, at the time at which a particle is emitted. There we used upper and lower bounds for the functions $\mathcal W_i$ and for their moments, and these bounds are uniform for parameters in $\mathcal P$. We mention the places where one could expect a difference.
\begin{itemize}
\item In Lemma~\ref{lem:WL1} we compare two solutions with the same walls at the same time. In Lemma~\ref{lem:Wloc} the function $\mathcal W_1$ in the equation for $j_0(t)$ belongs to the time $t-1/|v_1|$. The two integral operators are still small for small $\tau$.
\item In \eqref{eq:Ebal} the numbers $e_i$ depend on time and are bounded. In Lemma~\ref{lem:zeta} the constant $c_2$ is a lower bound for all parameters in $\mathcal P$.
\item In Section~\ref{sec:entropy} let $\Theta$ be the maximum of $\theta$ on $\mathcal P$. So $\Meq$ does not depend on time. In the proof of Lemma~\ref{lem:Y} Jensen's inequality is used at each time. In the proof of Lemma~\ref{lem:layer} the density of $r=sv_1^{\mathrm{new}}$ belongs to the temperature at the time of the hit, and the bounds for it are uniform. The constant $C_8$ in Lemma~\ref{lem:thinmom} is an upper bound for $\mathcal W_0$.
\item In Section~\ref{sec:norm} we use $\mathcal W_i\le C\Meq^{1/2}$, and in Proposition~\ref{prop:anyj} the bound $C\min\{1,r^{-3}\}$ for the density of the time of a flight.
\end{itemize}
So Theorem~\ref{thm:ball} holds with constants that depend on the walls only through $\mathcal P$. This is (i).

\emph{Small mass.} Lemma~\ref{lem:free} is already proved for such walls. In the rest of Section~\ref{sec:rare} we replace $k_i(r)$ by the density $\kappa_i(s,r)$ introduced there, where $s$ is the time of the emission. We used the upper bound in \eqref{eq:ki}, the integral over $r$, which is one for each $s$, and lower bounds on compact intervals in $(0,\infty)$. All this remains true. In the definition of $\mathsf A$ in Lemma~\ref{lem:regular} the temperature is the one at the time of the emission, which depends on $r$, and in Proposition~\ref{prop:rareball} $\mathsf W$ is a multiple of the supremum of the functions $\mathcal W$ for parameters in $\mathcal P$. In the proof of Proposition~\ref{prop:raretwo} we use Lemma~\ref{lem:free} for the operators $V(t,t-T)$ and $V(t,t-s)$, that is, for the walls after the time $t-T$ and after the time $t-s$. So there is a number $m_*$ that depends only on $p$ and $\mathcal P$, such that for $m_0\le m_*$ the following holds. For each solution with $\norm{f(s)}_p\le P$ the function $f/m_0$ satisfies \eqref{eq:rareball} after a time that depends only on $p$, $m_0$, $\mathcal P$ and $P$, and for any two solutions $f,\tilde f$ of this kind
\begin{equation}\label{eq:forget}
\norm{f(t)-\tilde f(t)}_p\le Ce^{-\lambda m_0(t-s)}\qquad(t\ge s).
\end{equation}
Here $C$ depends on $P$, but not on $s$.

\emph{The solution $F$.} For $n\ge1$ let $f_n$ be the solution that starts at the time $-n$ with a fixed function of mass $m_0$ and finite norm. The numbers $\norm{f_n(t)}_p$ are bounded, uniformly in $n$ and $t\ge-n$: for $t\ge-n+t_*$ by (i), and before this time by the bound for all times in Theorem~\ref{thm:ball}, whose proof also holds here. So we can use \eqref{eq:forget} for $f_n$ and $f_{n'}$ with $n'>n$ and $s=-n$. This gives $\norm{f_n(t)-f_{n'}(t)}_p\le Ce^{-\lambda m_0(t+n)}$. Hence $f_n(t)$ converges for each $t\in\R$ to a function $F(t)$ with $\norm{F(t)}_p\le C_0m_0$, and by Lemma~\ref{lem:WL1} $F$ is a solution on every interval $[s,\infty)$. The estimate in (ii) is \eqref{eq:forget} with $\tilde f=F$. If $\tilde F$ is another solution on $\R$ with mass $m_0$ and bounded norm, then \eqref{eq:forget} holds for $F$ and $\tilde F$ and all $s\le t$ with the same constant. Let $s\to-\infty$. So $\tilde F=F$.

\emph{Periodic walls.} If the parameters have the period $T$, then $F(\cdot+T)$ is a solution as in (ii) for the same walls. So it is equal to $F$.
\end{proof}

\subsection{Periodic walls and any mass}\label{sub:periodic}
\begin{theorem}\label{thm:periodic}
Let $p>6$, $m_0>0$ and $T>0$, and let the parameters $(\theta_i(t),U_i(t))\in\mathcal P$ of both walls be measurable functions with the period $T$. Then there is a solution $F$ on $\R$ with mass $m_0$ and the period $T$, and $\norm{F(t)}_p\le C_\infty$ for all $t$, with the constant in Theorem~\ref{thm:time}(i).
\end{theorem}
So for every mass there is a state of the gas that oscillates with the walls. We do not know whether it is unique if the mass is not small. A solution with the period $nT$ for some large integer $n$ would follow from (i) and Lemma~\ref{lem:weakcont} by Tychonoff's theorem. But a ball for the norm $\norm\cdot_p$ need not be invariant after \emph{one} period. So we do not use the solution operator. As in Section~\ref{sec:steady} we use the degree, now for functions that have the period $T$ from the beginning.

Let $\mathbb T=\R/T\mathbb Z$ and $\mathcal X=\mathbb T\times(0,1)$. In the proof we replace $\mathcal P$ by the convex hull of $\mathcal P$ and of a point $\mathsf b_*=(\theta_*,0)$. At the end we return to the original set. Let $\Meq_1$ be the Maxwellian with mass $m_0$, mean zero and temperature $\theta_*$. For $s,\tau\in[0,1]$ we consider functions $F\ge0$ of $(t,x,v)$ with the period $T$ in $t$ that satisfy
\begin{equation}\label{eq:pfamily}
\partial_tF+v_1\partial_xF=s\,Q(F,F)+(1-s)(\Meq_1-F)
\end{equation}
and \eqref{eq:BC}, where the wall $i$ has at the time $t$ the parameters $(1-\tau)\mathsf b_*+\tau(\theta_i(t),U_i(t))$. The pair $\Lambda=(s,\tau)$ runs first from $(0,0)$ to $(1,0)$ and then to $(1,1)$. By $\mathcal F_\Lambda$ we denote the set of these functions with mass $m_0$ at each time and with $\sup_t\norm{F(t)}_p<\infty$. We have to show that $\mathcal F_{(1,1)}$ is not empty. In this subsection $C,c>0$ depend only on $p$, $m_0$, $T$ and $\mathcal P$, unless another dependence is shown.

\begin{lemma}\label{lem:papriori}
There are $C_1$ and $c_0\in(0,1)$ such that $\norm{F(t)}_p\le C_1$ and $\nu_F(t,x,v)\ge2c_0\ang v$ for all $\Lambda$ on the path and all $F\in\mathcal F_\Lambda$, for almost every $(t,x)$ and all $v$. If $\tau=0$, then $\mathcal F_\Lambda=\{\Meq_1\}$.
\end{lemma}
\begin{proof}
Let $\tau=0$. Then both walls have the parameters $\mathsf b_*$, and $\Meq_1$ satisfies \eqref{eq:pfamily} and \eqref{eq:BC}. Let $F\in\mathcal F_\Lambda$. If $s<1$, we argue as for equal walls in the proof of Lemma~\ref{lem:apriori}, where we integrate also over one period. The derivative in $t$ then contributes nothing, and at the walls we use Jensen's inequality at each time. This gives $F=\Meq_1$. If $s=1$, then $F$ is a solution between equal walls at rest. By Theorem~\ref{thm:WB} it converges to $\Meq_1$, and since $F(t)=F(t+nT)$, it is equal to $\Meq_1$.

Let $s=1$. By Theorem~\ref{thm:time}(i) and since $F(t)=F(t+nT)$ for all $n$, we have $\norm{F(t)}_p\le C_\infty$, with a constant that does not depend on $\tau$. So $\nu_F\le C\ang v$, and a particle with a bounded velocity flies for a bounded time without a collision at least with the probability $c$. For a large constant $R$ at least the mass $\frac12m_0$ has $|v|\le R$ and $|v_1|\ge\frac1R$. So in each time interval of length $R$ at least $c$ particles hit the walls. As in Step 4 of the proof of Proposition~\ref{prop:rareball}, one flight or two flights show that both fluxes are at least $c$ at almost every time, and the gas that left the wall $x=0$ with $1\le v_1\le2$ gives $\nu_F\ge c\ang v$.
\end{proof}

\subsubsection*{The map}
Let $B\ge1$ be a constant, which we choose in Lemma~\ref{lem:isolated}. Let $\mathcal K$ be the convex set of all measurable functions $G$ on $\mathcal X\times\R^3$ with $0\le G\le B\ang v^{-p}$. Let $\psi_1,\psi_2,\dots\in C_c(\R^3)$ be dense in $L^1(\R^3)$. On the space of all $G$ for which $\ang v^pG$ is bounded we use the norm
\[
\norm G_Z=\sum_{k\ge1}\frac{2^{-k}}{1+\norm{\psi_k}_{L^1}}\Bigl(\int_{\mathcal X}\Bigl|\int\psi_kG\dd v\Bigr|^2\dd x\dd t\Bigr)^{1/2},
\]
and we call its completion $Z$. It is strong in $(t,x)$ and weak in $v$. A Cauchy sequence in $\mathcal K$ has a subsequence that converges in the weak-$*$ sense to an element of $\mathcal K$, and this is also its limit in $Z$. So $\mathcal K$ is closed in $Z$. If $G_n\to G$ in $Z$ and $G_n\in\mathcal K$, then for a subsequence
\begin{equation}\label{eq:ae}
G_n(t,x,\cdot)\to G(t,x,\cdot)\ \text{ in the weak-$*$ sense, for almost every }(t,x)\in\mathcal X .
\end{equation}
For $G\in\mathcal K$ and $\Lambda$ on the path let
\[
a=s\max\{\nu_G,c_0\ang v\}+1-s,\qquad b=s\,Q^+(G,G)+(1-s)\Meq_1 .
\]
So $c\le a\le C(B)\ang v$, $b\le C(B)\ang v^{1-p}$ and
\begin{equation}\label{eq:pratio}
\frac ba\le\max\Bigl\{\frac{Q^+(G,G)}{\max\{\nu_G,c_0\ang v\}},\,\Meq_1\Bigr\}\le C(B)\ang v^{-p}.
\end{equation}
Let $\hat F=\hat F_\Lambda(G)$ be the function with the period $T$ that satisfies $\partial_t\hat F+v_1\partial_x\hat F+a\hat F=b$ and \eqref{eq:BC} with the walls that belong to $\Lambda$. \emph{It exists and is unique.} Indeed, for its fluxes $j=(j_0,j_1)$ at the walls we have an equation $j=\mathcal Aj+\mathsf g$. The operator $\mathcal A$ belongs to the emitted particles that reach the other wall, and $\mathsf g\ge0$ comes from $b$. On each flight $a\ge c$. So at most a part $\mathsf q<1$ of the emitted particles reaches the other wall, where $\mathsf q$ depends only on the constants above, and $\mathcal A$ is a contraction in $L^1(\mathbb T)^2$ with this factor. Moreover, the density of the time of a flight is at most $C\min\{1,r^{-3}\}$, and so
\begin{equation}\label{eq:pfluxsup}
\sup_{\mathbb T}|\mathcal Aj|\le C\norm j_{L^1(\mathbb T)} .
\end{equation}
Hence there is exactly one solution $j\in L^1(\mathbb T)^2$, it is nonnegative, and $j\le C(B)$. Along each path $\hat F$ is at most the maximum of its value at the wall and of the supremum of $b/a$. So $\norm{\hat F}_p\le C(B)$. Let $|\hat F|$ be the integral of $\hat F$ over $\mathcal X\times\R^3$ and
\[
\varphi_\Lambda(G)=\min\bigl\{\varsigma\hat F,\,B\ang v^{-p}\bigr\},\qquad\varsigma=\frac{m_0T}{\max\{|\hat F|,\frac12m_0T\}} .
\]

\begin{lemma}\label{lem:pcompact}
The map $(\Lambda,G)\mapsto\varphi_\Lambda(G)$ is continuous from the product of the path and $\mathcal K$ to $\mathcal K$, with the norm of $Z$, and its image is relatively compact.
\end{lemma}
\begin{proof}
Let $\Lambda_n\to\Lambda$ and $G_n\to G$ in $Z$, and let $a_n,b_n,j_n,\hat F_n$ belong to $(\Lambda_n,G_n)$. It is enough to consider a subsequence with \eqref{eq:ae}. By Lemma~\ref{lem:gaincont} $a_n\to a$ and $b_n\to b$ for almost every $(t,x)$ and all $v$. So the integrals of $a_n$ and of $b_n$ along almost every flight converge. By dominated convergence $\mathcal A_nj\to\mathcal Aj$ and $\mathsf g_n\to\mathsf g$ in $L^1(\mathbb T)^2$. Since
\[
j_n-j=\mathcal A_n(j_n-j)+(\mathcal A_n-\mathcal A)j+\mathsf g_n-\mathsf g
\]
and the operators $\mathcal A_n$ are contractions with the same factor $\mathsf q$, we get $j_n\to j$ in $L^1(\mathbb T)^2$. Hence $\hat F_n\to\hat F$ and $\varphi_{\Lambda_n}(G_n)\to\varphi_\Lambda(G)$ in $L^1$, and since these functions are at most $C(B)\ang v^{-p}$, also in $Z$.

The function $H=\varphi_\Lambda(G)$ satisfies $0\le H\le B\ang v^{-p}$ and
\[
(\partial_t+v_1\partial_x)H=\varsigma\,(b-a\hat F)\,\mathbf 1_{\{\varsigma\hat F<B\ang v^{-p}\}} ,
\]
because the second function in the minimum depends only on $v$. The right side is at most $C(B)\ang v^{1-p}$. So by velocity averaging \cite{GLPS} the functions $\int\psi_kH\dd v$ stay for each $k$ in a relatively compact subset of $L^2(\mathbb T\times(\epsilon,1-\epsilon))$ for every small $\epsilon>0$. Since they are bounded, the strips of the width $\epsilon$ at the walls contribute at most $C\epsilon^{1/2}$ to the norm. So the set is relatively compact in $L^2(\mathcal X)$ too. This proves the second claim.
\end{proof}

We say that \emph{no cut-off acts} on a fixed point $G=\varphi_\Lambda(G)$ if $\nu_G\ge c_0\ang v$, $|\hat F|\ge\frac12m_0T$ and $\varsigma\hat F\le B\ang v^{-p}$ almost everywhere.
\begin{lemma}\label{lem:pfixed}
Let $B\ge C_1$. The elements of $\mathcal F_\Lambda$ are exactly the fixed points of $\varphi_\Lambda$ on which no cut-off acts.
\end{lemma}
\begin{proof}
Let $G$ be such a fixed point. Then $G=\varsigma\hat F$, the integral of $G$ over $\mathcal X\times\R^3$ is $m_0T$, and
\[
\partial_tG+v_1\partial_xG=\varsigma\bigl(s\,Q^+(G,G)+(1-s)\Meq_1\bigr)-s\,\nu_GG-(1-s)G .
\]
Integrate over $\mathcal X\times\R^3$. The walls contribute nothing. Let $\mathsf N$ be the integral of $\nu_GG$, which is also the one of $Q^+(G,G)$. So $(\varsigma-1)(s\mathsf N+(1-s)m_0T)=0$. Since $\mathsf N\ge c_0m_0T$, we have $\varsigma=1$. So $G$ satisfies \eqref{eq:pfamily}. Its mass $\mathsf m(t)$ satisfies $\mathsf m'=(1-s)(m_0-\mathsf m)$ and has the period $T$ and the mean $m_0$. So it is $m_0$ at each time, and $G\in\mathcal F_\Lambda$.

Conversely, let $F\in\mathcal F_\Lambda$. By Lemma~\ref{lem:papriori} $F\in\mathcal K$ and $\nu_F\ge c_0\ang v$. So $F$ satisfies the linear problem for $G=F$, and $\hat F_\Lambda(F)=F$ by uniqueness. Its integral is $m_0T$, so $\varsigma=1$ and $\varphi_\Lambda(F)=F$.
\end{proof}

\subsubsection*{Other fixed points stay away}
\begin{lemma}\label{lem:isolated}
One can choose $B$ such that the following holds. Let $G_n=\varphi_{\Lambda_n}(G_n)$, and let $(\Lambda_n,G_n)\to(\Lambda,G)$ in the product of the path and $Z$, where $G\in\mathcal F_\Lambda$. Then $G_n\in\mathcal F_{\Lambda_n}$ for all large $n$.
\end{lemma}
\begin{proof}
It is enough to show this for a subsequence of each subsequence. So we may assume \eqref{eq:ae}. Let $a_n,b_n,j_n,\hat F_n,\varsigma_n$ belong to $(\Lambda_n,G_n)$ and $a,b,j$ to $(\Lambda,G)$. We have $\hat F_\Lambda(G)=G$. As in the proof of Lemma~\ref{lem:pcompact} $\hat F_n\to G$ in $L^1$, and $\varsigma_n\to1$. In this proof constants may depend on $B$, except for $C_2$ below, and $o(1)$ is a number that tends to zero as $n\to\infty$.

\emph{Step 1. Uniform convergence of the moments.} We show that
\begin{equation}\label{eq:pDn}
\sup_{\mathbb T}|j_n-j|\to0\qquad\text{and}\qquad D_n:=\sup_{\mathcal X}\int\ang v^2|G_n-G|\dd v\to0 .
\end{equation}
Let $V\ge1$, and let $\beta_n(t,x)$ be the supremum of $|a_n-a|+|b_n-b|$ over $|v|\le V$. By Lemma~\ref{lem:gaincont} the functions $a_n(t,x,\cdot)$ and $b_n(t,x,\cdot)$ converge uniformly on bounded sets for almost every $(t,x)$. So $\beta_n\to0$ almost everywhere, and in $L^1(\mathcal X)$, since $\beta_n$ is bounded. The difference $\Delta=\hat F_n-G$ satisfies $\partial_t\Delta+v_1\partial_x\Delta+a_n\Delta=b_n-b-(a_n-a)G$, and $a_n\ge c$. So the gas in the interior contributes to $|\Delta(t,x,v)|$, for $|v|\le V$, at most the integral of $Ce^{-cr}\beta_n(t-r,x-rv_1)$ over the times $r>0$ of the flight before the time $t$. We integrate over $\{|v|\le V\}$. The part with $r<\varrho$ is at most $C(V)\varrho$. In the other part we replace $v_1$ by $y=x-rv_1\in(0,1)$, with $\dd v_1=r^{-1}\dd y$. So this part is at most
\[
\frac{C(V)}\varrho\int_0^\infty e^{-cr}\int_0^1\beta_n(t-r,y)\dd y\dd r\le\frac{C(V)}\varrho\norm{\beta_n}_{L^1(\mathcal X)} .
\]
\emph{This does not depend on $(t,x)$.} Let first $n\to\infty$ and then $\varrho\to0$. The velocities with $|v|>V$ contribute at most $CV^{5-p}$ to all integrals with the weights $\ang v^2$ and $|v_1|$. We use this at the walls. In
\[
j_n-j=\mathcal A_n(j_n-j)+\mathsf e_n,\qquad\mathsf e_n=(\mathcal A_n-\mathcal A)j+\mathsf g_n-\mathsf g,
\]
the function $\mathsf e_n$ is the flux at the walls that we get from the equation of $\Delta$ if the walls emit only the product of $j$ with the difference of the functions $\mathcal W_i$ for $\Lambda_n$ and for $\Lambda$. This difference tends to zero uniformly. So $\sup|\mathsf e_n|\to0$. Since $\mathcal A_n$ is a contraction in $L^1(\mathbb T)^2$, we have $j_n\to j$ in $L^1(\mathbb T)^2$, and then \eqref{eq:pfluxsup} gives the first claim in \eqref{eq:pDn}. Now also the gas from the walls is under control, and $|G_n-G|\le|\varsigma_n\hat F_n-G|$, because $G\le B\ang v^{-p}$. This proves the second claim.

\emph{Step 2. Bounded velocities.} Let $V\ge1$. By Step 1 $|\nu_{G_n}-\nu_G|\le C\ang vD_n$. The integrals of $G_n+G$ over planes are bounded. So by Carleman's formula \cite[(3.5)]{R1}
\[
|Q^+(G_n,G_n)-Q^+(G,G)|\le C\int\frac{|G_n-G|(w)}{|v-w|}\dd w\le C(\varrho^{-1}D_n+\varrho^2)\qquad\text{for }\varrho\in(0,1).
\]
Hence $a_n-a$ and $b_n-b$ tend to zero uniformly for $(t,x)\in\mathcal X$ and $|v|\le V$. Now we integrate along each single path. Since $a_n\ge c$ and by the first part of \eqref{eq:pDn}, $\hat F_n-G$ tends to zero in the same sense.

\emph{Step 3. No cut-off acts.} By Lemma~\ref{lem:papriori} and Step 1 $\nu_{G_n}\ge(2c_0-CD_n)\ang v\ge c_0\ang v$ for large $n$. Also $|\hat F_n|\to m_0T$. It remains to show that $\varsigma_n\hat F_n\le B\ang v^{-p}$. For $|v|\le V$ and large $n$ this follows from Step 2, if $B\ge2C_1$. For large $|v|$ we use Zhu's inequality \eqref{eq:zhu} and $\norm{G_n}_p\le B$. The last integral in \eqref{eq:zhu} is at most $C\ang v^{4-p}$. So there is $V$, depending on $B$, such that
\[
\ang v^pQ^+(G_n,G_n)\le\Bigl(1-\frac\eta2\Bigr)B\,\nu_{G_n}\qquad\text{for }|v|\ge V .
\]
The fluxes $j$ of $G$ are bounded by a constant that depends on $C_1$, but not on $B$. So for large $n$ the emitted gas, and also $\Meq_1$, is at most $C_2\ang v^{-p}$, where $C_2$ does not depend on $B$. By \eqref{eq:pratio}, for $|v|\ge V$ and large $n$,
\[
\hat F_n\le\max\Bigl\{C_2,\Bigl(1-\frac\eta2\Bigr)B\Bigr\}\ang v^{-p}.
\]
We choose $B=\max\{2C_1,2C_2,1\}$. Since $\varsigma_n\to1$ and $\eta<\frac12$, we get $\varsigma_n\hat F_n\le B\ang v^{-p}$ for large $n$. By Lemma~\ref{lem:pfixed} $G_n\in\mathcal F_{\Lambda_n}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}]
Let $\Sigma$ be the set of all $(\Lambda,G)$ with $G=\varphi_\Lambda(G)$, and let $\Sigma_0$ be the subset with $G\in\mathcal F_\Lambda$. By Lemma~\ref{lem:pcompact} $\Sigma$ is compact in the product of the path and $Z$. The set $\Sigma_0$ is closed. For let $(\Lambda_n,G_n)\in\Sigma_0$ converge to $(\Lambda,G)$. Then $G$ is a fixed point, the bounds in Lemma~\ref{lem:papriori} hold for $G$ too, by \eqref{eq:ae}, and $\hat F_\Lambda(G)$ is the limit of $\hat F_{\Lambda_n}(G_n)=G_n$. So $\hat F_\Lambda(G)=G$, and no cut-off acts on $G$. By Lemma~\ref{lem:isolated} $\Sigma\setminus\Sigma_0$ is closed too. So there is $\epsilon>0$ such that the open $\epsilon$-neighborhood $\mathcal O$ of $\Sigma_0$ and its boundary contain no point of $\Sigma\setminus\Sigma_0$. By Dugundji's theorem \cite{Deimling} there is a continuous map $\mathsf r\colon Z\to\mathcal K$ with $\mathsf r(G)=G$ for $G\in\mathcal K$. The maps $\varphi_\Lambda\circ\mathsf r$ on $Z$ are compact and have the same fixed points as $\varphi_\Lambda$. For $\mathcal O_\Lambda=\{G:(\Lambda,G)\in\mathcal O\}$ the Leray--Schauder degree $\deg(I-\varphi_\Lambda\circ\mathsf r,\mathcal O_\Lambda,0)$ is therefore defined, and by its homotopy invariance it does not depend on $\Lambda$. (The set $\mathcal O_\Lambda$ changes with $\Lambda$. But $\Sigma_0$ is compact, so near each $\Lambda_0$ on the path one fixed open neighborhood of the fixed points in $\mathcal O_{\Lambda_0}$ can take its place, by excision. So the degree is locally constant on the path.)

At $\Lambda=(0,0)$ we have $a=1$ and $b=\Meq_1$ for every $G$. So $\hat F=\Meq_1$ and $\varphi_\Lambda(G)=\Meq_1$ for all $G\in\mathcal K$. The map is constant, and $\Meq_1\in\mathcal O_\Lambda$ by Lemma~\ref{lem:papriori}. So the degree is one. Hence $\varphi_{(1,1)}$ has a fixed point $F$ in $\mathcal O_{(1,1)}$, and it belongs to $\mathcal F_{(1,1)}$ by the choice of $\mathcal O$. So $F$ is a solution between the original walls. Theorem~\ref{thm:time}(i) for the original set $\mathcal P$ holds for $F(t)=F(t+nT)$ and $n\to\infty$, and it gives $\norm{F(t)}_p\le C_\infty$.
\end{proof}

\subsubsection*{Walls that reflect a part as a mirror}
Theorem~\ref{thm:periodic} holds also for \eqref{eq:maxwell}, if $\alpha_0$ and $\alpha_1$ are measurable functions with the period $T$ and values in $[\alpha_*,1]$, $\alpha_*>0$. On the first segment of the path in $\Lambda$ both numbers are one, and on the second one we take $1-\tau+\tau\alpha_i(t)\ge\alpha_*$. We write again $\alpha_i$ for these numbers. All constants depend on $\alpha_*$ too. Lemma~\ref{lem:papriori} holds, because Theorem~\ref{thm:time}(i) does and because the emitted gas gives the lower bounds with a factor $\alpha_*$. In the other proofs four things change.

\emph{(1) The fluxes.} In place of $j$ we use the fluxes $u_i=\alpha_ij_i$ of the gas that is emitted. So $u=\mathcal Au+\mathsf g$, where $\mathcal A$ and $\mathsf g$ now contain whole broken paths up to the next emission. Consider a particle that is emitted at the time $s$ with $|v_1|=z$. It meets the walls at the times $t_k=s+k/z$, $k\ge1$. Let $i_k$ be the wall at the time $t_k$, and let $r_0=1$ and $r_k=\prod_{l\le k}(1-\alpha_{i_l}(t_l))$. The part that is emitted again at the contact $k$ is $r_{k-1}\alpha_{i_k}(t_k)=r_{k-1}-r_k$ times the damping, which is at most $e^{-c/z}$, since each path contains a whole flight and $a\ge c$. So all these parts together are at most
\[
e^{-c/z}\sum_{k\ge1}(r_{k-1}-r_k)\le e^{-c/z} .
\]
The mean of this over the distribution of $z$ for emitted particles is at most a number $\mathsf q<1$ that depends neither on $s$ nor on $\Lambda$. We integrate over the time $s$ of the emission. Hence $\mathcal A$ is a contraction in $L^1(\mathbb T)^2$ with the factor $\mathsf q$, also if the numbers $\alpha_i$ are only measurable. A path with $k$ flights has $z=k/r$ if its time is $r$. So the part of the paths with exactly $k$ flights contributes at most $C(1-\alpha_*)^{k-1}k^2r^{-3}e^{-ck^2/r^2}$ to the density of the time $r$. The sum over $k$ is at most $C\min\{1,r^{-3}\}$, and \eqref{eq:pfluxsup} holds again.

\emph{(2) The difference in Lemma~\ref{lem:isolated}.} We use the index $n$ for all quantities that belong to $(\Lambda_n,G_n)$. At the wall $i$ the function $\Delta=\hat F_n-G$ satisfies for the velocities $v$ that leave the wall
\begin{multline*}
\Delta(v)=(1-\alpha_{i,n})\Delta(\mathsf Rv)+\mathcal W_{i,n}(v)(u_{i,n}-u_i)\\
+(\alpha_i-\alpha_{i,n})\,G(\mathsf Rv)+(\mathcal W_{i,n}-\mathcal W_i)(v)\,u_i .
\end{multline*}
Since $G\le C_1\ang v^{-p}$ and $\Lambda_n\to\Lambda$, the last two terms are at most $o(1)\ang v^{-p}$, uniformly in $t$. In the equation for $u_n-u$ there is also the flux of $G$ that hits the wall times $\alpha_{i,n}-\alpha_i$, which is $o(1)$. On a broken path the contributions of the contacts carry the factors $(1-\alpha_*)^{k-1}$, so their sum is $o(1)$ too, and $\sup|\mathsf e_n|\to0$ as before. In Lemma~\ref{lem:pcompact} the same formula, for $\hat F_n-\hat F$ with $\hat F$ in place of $G$ and $C(B)$ in place of $C_1$, gives the convergence in $L^1(\mathbb T)^2$.

\emph{(3) Branches.} In Step 1 the point $y$ is now the point of the broken path at the time $t-r$. For $|v_1|\le V$ the path without reflections ends in an interval of the length $2rV$. So the map $v_1\mapsto y$ has for each $r$ at most $2+2rV$ branches, and $|\mathrm dy/\mathrm dv_1|=r$ on each of them. For $r>\varrho$ the function $e^{-cr}(2+2rV)r^{-1}$ is at most $C(V,\varrho)e^{-cr/2}$. Since $\beta_n$ has the period $T$ in time, the part with $r>\varrho$ is again at most $C(V,\varrho)\norm{\beta_n}_{L^1(\mathcal X)}$.

\emph{(4) Large velocities.} In Step 3 we follow the broken path backward. By \eqref{eq:maxwell} the density after a contact is the convex combination of the one before it, with the coefficient $1-\alpha_i$, and of $\mathcal W_ij_i$, where $j_i=u_i/\alpha_i$. Neither $|v|$ nor the bound in \eqref{eq:pratio} changes at a contact. So $\hat F_n$ is at most the maximum of the supremum of $\mathcal W_{i,n}j_{i,n}$ and of the supremum of $b_n/a_n$ along the path. For large $n$ the first one is at most $C_2\ang v^{-p}$, with a constant $C_2$ that depends on $\alpha_*$ but not on $B$, because the fluxes converge uniformly to those of $G$. The rest of the proof does not change.

\part{A rarefied gas in a container}\label{part:container}

\section{The problem and the results}\label{h:sec:intro}
The notation of this part is its own. For a gas between two parallel walls, where the data depend on one space variable, Theorem~\ref{thm:rare} is a similar result with one bound for the mass that serves all data. Here the space has three dimensions and the containers are general, the bound for the mass depends on a bound for the data, and the proofs are different.

A dilute gas fills a container. Some parts of the wall are hot and others are cold, and the temperature may even jump from one part to another. What does the gas do after a long time? One expects that it forgets how it started, and that a steady flow remains which is determined by the walls. If the walls are heated periodically, one expects a periodic state. For the Boltzmann equation in containers in $\R^3$ this is known for certain classes of initial data if the temperature of the wall is close to a constant. We prove it for walls of any temperature if the gas is sufficiently rarefied, that is, if the mean free path is large compared with the container. The initial state may be far from the final one.

\subsection{The result}
Let $\Omega\subset\R^3$ be a bounded domain with a Lipschitz boundary, that is, a bounded connected open set such that near each point of $\partial\Omega$ it is the region on one side of the graph of a Lipschitz function. The domain need not be convex, and it may have holes. Let $n(y)$ be the outer unit normal at $y\in\partial\Omega$. It exists at almost every point. We consider
\begin{equation}\label{h:eq:B}
\partial_tf+v\cdot\nabla_xf=Q(f,f),\qquad x\in\Omega,\quad v\in\R^3,
\end{equation}
\[
Q(f,f)=\int_{\R^3\times\Sph}|v-w|\,(f'f'_*-ff_*)\dd w\dd\sigma,\qquad v'=\tfrac{v+w}2+\tfrac{|v-w|}2\sigma,\quad w'=\tfrac{v+w}2-\tfrac{|v-w|}2\sigma,
\]
where $\dd\sigma$ is the uniform probability measure on $\Sph$. We write $Q(f,f)=Q^+(f,f)-\nu_ff$ with $\nu_f(v)=\int|v-w|f(w)\dd w$. The wall at the point $y$ has at the time $t$ the temperature $\theta(t,y)>0$ and the velocity $U(t,y)$ with $U\cdot n(y)=0$. Let
\begin{equation}\label{h:eq:W}
\mathcal W(t,y,v)=\frac1{2\pi\theta^2}\,e^{-|v-U|^2/(2\theta)},\qquad\theta=\theta(t,y),\quad U=U(t,y).
\end{equation}
The integral of $|v\cdot n(y)|\,\mathcal W(t,y,v)$ over $\{v\cdot n(y)<0\}$ is one. The gas is reflected diffusely:
\begin{equation}\label{h:eq:BC}
f(t,y,v)=\mathcal W(t,y,v)\,j(t,y)\quad(v\cdot n(y)<0),\qquad j(t,y)=\int_{\{v\cdot n(y)>0\}}(v\cdot n(y))\,f(t,y,v)\dd v .
\end{equation}
So the mass $\int f\dd v\dd x$ is conserved. We assume that $\theta$ and $U$ are measurable, with $\theta_-\le\theta\le\theta_+$ and $|U|\le U_+$ for three constants $\theta_-,\theta_+>0$ and $U_+\ge0$, and that one of the following two conditions holds.
\begin{itemize}
\item[(a)] \emph{Walls at rest.} $U=0$, and there is a nondecreasing function $\omega_0$ with $\omega_0(r)\to0$ as $r\to0$ such that for almost every $y\in\partial\Omega$ we have $|\theta(t,y)-\theta(s,y)|\le\omega_0(|t-s|)$ for all $s,t\in\R$.
\item[(b)] \emph{Smooth walls.} The boundary is of class $C^1$.
\end{itemize}
In both cases the temperature may jump from one part of the wall to another. In case (a) our bound for the flux at the wall needs a condition in time, because near an edge short flights are not rare. If the temperature changed suddenly, slow and fast particles that left the wall at different times could arrive together, again and again, and walls that move could push the gas into the edge. Case (a) contains a box whose six faces have different temperatures, and a room with several corners. Case (b) contains the gas between two concentric spheres that rotate with different velocities, even if these velocities change suddenly. By \emph{the bounds for the walls} we mean $\theta_-,\theta_+,U_+$, and $\omega_0$ in case (a). Let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup\ang v^p|g(x,v)|$, where all suprema are essential suprema. A \emph{solution} is a measurable function $f\ge0$ that is bounded in $\norm\cdot_p$ on bounded time intervals and satisfies \eqref{h:eq:B} in integrated form along almost every path from a contact with the wall, or from the initial time, to the next contact. Its values at the wall are the limits along these paths, and they satisfy \eqref{h:eq:BC} for almost every $(t,y)$. The value at a given time is the one of the representative that is continuous along the paths. Functions that are equal almost everywhere are not distinguished, also when we say that there is exactly one.

\begin{theorem}\label{h:thm:main}
Let $p>6$ and $P\ge1$, and let {\rm(a)} or {\rm(b)} hold. There are $m_*>0$, depending only on $p$, $P$, $\Omega$ and the bounds for the walls, and $C_0,\lambda>0$, depending on the same numbers except $P$, such that the following holds for $0<m_0\le m_*$.
\begin{itemize}
\item[(i)] For each time $s\in\R$ and each measurable $f_s\ge0$ with mass $m_0$ and $\norm{f_s}_p\le P$ there is exactly one solution $f$ for $t\ge s$ with $f(s)=f_s$ that is bounded in $\norm\cdot_p$ on bounded time intervals. It is bounded for all $t\ge s$, by a number that depends only on the same numbers as $m_*$.
\item[(ii)] There is exactly one solution $F$ on the whole time axis with mass $m_0$ and $\sup_{t\in\R}\norm{F(t)}_p\le P$. It satisfies $\norm{F(t)}_p\le C_0m_0$ for all $t$.
\item[(iii)] Every solution as in {\rm(i)} satisfies $\norm{f(t)-F(t)}_p\le Ce^{-\lambda m_0(t-s)}$ for $t\ge s$, where $C$ depends only on the same numbers as $m_*$.
\item[(iv)] If the walls do not change with time, then $F$ is a steady state, and it is the only one with mass $m_0$ and norm at most $P$. If $\theta$ and $U$ have the period $T$ in time, then $F$ has the period $T$.
\end{itemize}
\end{theorem}
For walls that do not change with time Maslova \cite[Theorems 1 and 2]{Mas} gave in 1977 existence and uniqueness results at large Knudsen numbers for the stationary problem, in domains with a boundary of class $C^{1,\alpha}$ that satisfy a geometric condition, and between two plates. They hold in a class of functions with a velocity weight and with a given total flux at the boundary. The temperature of the walls can be any measurable function between two positive numbers, and the formulation allows bounded tangential velocities of the walls. In three dimensions the formula (3.6) for the flux in the proof is the one for walls at rest. Here we prescribe the mass. New is that every solution as in {\rm(i)} approaches $F(t)$, for data that may be much larger than the final state, and for walls whose temperature need not be close to a constant and may change with time. New are also the containers with edges.

Since $\norm F_p$ has the size of $m_0$, the datum can be larger than the final state by a factor of the order $P/m_0$, which is as large as we like. In our units the mean free path of the final state is of the order $1/m_0$, and the exponent $\lambda m_0$ is therefore of the right order: a particle has to collide before the slow gas is renewed. The precise statement is in Remark~\ref{h:rem:order}. In our proof the number $m_*$ depends on $P$. The reason is the focusing at the beginning: the gas that has collided is known to be thin only if the mass is small, depending on $P$ (Lemma~\ref{h:lem:collided3}), and the later choices of the constants depend on this.

The next theorem gives the solution $F$ in the first order in the mass. For $x\in\Omega$ and $v\ne0$ let $y_{\mathrm b}(x,v)$ be the point of the wall from which a particle comes that is at $x$ and has flown with the velocity $v$ since it left the wall.
\begin{theorem}\label{h:thm:first}
Let $p>6$, and let {\rm(a)} or {\rm(b)} hold. There is exactly one function $G_*$ on $\R\times\Omega\times\R^3$ that solves $\partial_tG+v\cdot\nabla_xG=0$ with the reflection law \eqref{h:eq:BC}, has mass one, and is bounded in $\norm\cdot_p$ uniformly in time. The solution $F$ in Theorem~\ref{h:thm:main} satisfies for all $t$ and almost all $(x,v)$
\[
|F(t,x,v)-m_0G_*(t,x,v)|\le Cm_0^2\Bigl(1+\frac1{|v|}\Bigr)\ang v^{-p},
\]
where $C$ depends only on the same numbers as $C_0$. If the walls are at rest and their temperature $\theta=\theta(y)$ does not depend on the time, then
\[
G_*(x,v)=j_*\,\mathcal W(y_{\mathrm b}(x,v),v)
\]
with a constant $j_*>0$. In this case the flow of mass $\int vF\dd v$ is at most $Cm_0^2$, uniformly in $x\in\Omega$, and so the mean velocity of the gas is at most $Cm_0$.
\end{theorem}
So as $m_0\to0$ the function $F/m_0$ tends to $G_*$ in the moments up to the order three, and with the weight $\ang v^p$ uniformly for $|v|\ge a$, for every $a>0$. We do not claim convergence in $\norm\cdot_p$. In general we do not expect it, because particles with $|v|$ much smaller than $m_0$ collide before they reach a wall. (If the walls are at rest and have one constant temperature, then $F=m_0G_*$ is a Maxwellian.) The steady solution in the last part is classical for a gas without collisions \cite[Section 2.5]{Sone}. For smooth containers with walls at rest its form, up to the normalization, can also be read from (3.10) and the bounds in Section 4 of \cite{Mas}, where it is the leading part of the steady state. Here it describes the final state for all data as in Theorem~\ref{h:thm:main}, and the first part holds for all walls that satisfy {\rm(a)} or {\rm(b)}. Theorem~\ref{h:thm:first} follows from Proposition~\ref{h:prop:limit} and Corollary~\ref{h:cor:rest}, which also gives the flow of heat.

\subsection{Earlier work}\label{h:sub:earlier}
\emph{Weak solutions.} Arkeryd and Cercignani \cite{AC} proved the global existence of weak solutions in bounded domains whose walls have different temperatures, for data of any size. These solutions are not known to be unique.

\emph{Walls whose temperature is close to a constant.} Guiraud \cite{Guiraud} studied steady solutions of the weakly nonlinear problem in convex domains. Esposito, Guo, Kim and Marra \cite{EGKM} constructed steady states in general bounded domains with a $C^1$ boundary and proved their stability under small perturbations, after Guo's work \cite{Guo} on walls of constant temperature. Duan, Huang, Wang and Zhang \cite{DHWZ} treated soft potentials and a class of large perturbations that are small in an integral norm and whose size is limited by the variation of the temperature, and Duan, Wang and Zhang \cite{DWZ} walls whose temperature is periodic in time. In \cite{EGKM,DHWZ,DWZ} the temperature varies little.

\emph{Rarefied gases.} The results of Maslova \cite{Mas} on the stationary problem are described after Theorem~\ref{h:thm:main}. The geometric condition says that any two points of the boundary are joined by a chain of a bounded number of segments in the domain. The proof is a contraction argument in a bounded set of a space of functions with exponential or polynomial decay in the velocity, between two plates with exponential decay. The time-dependent problem is not treated there. Yu \cite{Yu} studied the existence and the stability of the steady state between two plates for large Knudsen numbers by a stochastic method, see also the remarks in \cite{EGKM,DHWZ}. If the particles do not collide with each other, the equation is linear, and Bernou proved convergence to a steady state with a rate for walls whose temperature varies with the position, first for Maxwell's reflection law with a diffuse part that is bounded from below \cite{Ber0} and then for the one of Cercignani and Lampis \cite{Ber1}. For particles that collide with a given background see \cite{Ber2}. Kuo, Liu and Tsai \cite{KLT} studied rarefied gases in a ball with variable wall temperature. They proved the optimal rate for the gas without collisions, and for the Boltzmann equation exponential convergence for small perturbations. Kuo \cite{Kuo} treated a reflection law of Maxwell's type in an interval and in a disk, without collisions for any wall temperature between two positive numbers, and with collisions for large Knudsen numbers and small variations of the wall temperature. For small domains and truncated collision kernels Illner and Struckmeier \cite{IS} proved the existence and uniqueness of steady solutions, and Chen, Hsia, Kawagoe and Su \cite{CHKS} constructed steady solutions in small domains whose $C^2$ boundary has a positive Gaussian curvature, if the gas that enters through the boundary is close to a Maxwellian in a norm that contains derivatives.

\emph{Data of large amplitude.} Duan and Wang \cite{DW} allow data of large amplitude in bounded domains with walls of one temperature, if the datum is close to equilibrium in an integral norm. Our condition is of the same kind. The mass is small, but the supremum is not. The method is different, since here the gas need not be close to an equilibrium, and we do not use an entropy that decreases.

To our knowledge, for the nonlinear Boltzmann equation for hard spheres in general three-dimensional containers with diffusely reflecting walls no result on the convergence to a steady state was known before if the temperature of the walls is not close to a constant.

\subsection{Idea of the proof}\label{h:sub:idea}
\emph{Focusing.} If the mass is small, one could hope that a particle meets very little gas. In the mean this is true, but not for each particle. In free flight the initial gas has at each time $t>0$ and at almost every point $x$ at most the density $t^{-3}\int_\Omega f_0(y,(x-y)/t)\dd y$, and this integral is not controlled by the mass: the initial gas can be arranged such that much of it meets at one point, or that one particle meets dense gas all along its way. Free flight preserves the values along each path. But where the density is large, the collisions and the flux at the wall can make the norm grow at the beginning. The initial gas leaves by free flight in a time that depends on its velocity, its density is at most $CPt^{-3}$, and this is integrable for large times. So the growth is bounded by a number that depends on $P$ and not on the time.

\emph{Walls and collisions destroy focusing.} A wall emits with a bounded density in all directions. So the flux that comes from the other parts of the wall is bounded by the number of hits in a unit of time, up to very short flights. (For a short time at the beginning the flux can still have the order of $P$.) For a boundary of class $C^1$ these are rare. At an edge they are not rare. But a fixed part of all flights is long, and if the walls are at rest, this is enough: the part of the emitted particles that goes in a given direction does not depend on the temperature. Collisions have a similar effect. By Carleman's formula the gain term at a point $v$ is an integral over all velocities and over planes. So we use the following quantity: the supremum $\mathsf S(t)$ of the gain term with a weight. A gas that has flown for the time $a$ since its last collision without a contact with the wall has $|v|\le C/a$, and so its integral over a plane is at most $Ca^{-2}$. This is integrable for large $a$ and gives a quadratic inequality for $\mathsf S$ (Lemma~\ref{h:lem:quad}). It closes as soon as $\mathsf S$ is small, and then $\mathsf S$ falls to the order $m_0^2$.

\emph{Forgetting.} After a time of the order $\frac1{m_0}\log\frac1{m_0}$ the solution has the size of $m_0$. Now we follow the difference of two solutions over a long time that does not depend on $m_0$. During this time there are almost no collisions, and the difference has the mass zero. We show that a gas without collisions between walls that may change with place and time forgets its initial state, uniformly for all walls with the same bounds. This holds for the flux at the walls and for the density, not for the norm $\norm\cdot_p$, because very slow particles remember for a long time where they started. Almost any two points of the wall are joined by a chain of at most $N$ flights, with a number $N$ that depends only on $\Omega$ (Lemma~\ref{h:lem:see}). So the positive and the negative part of the difference mix, and the mass of each of them falls by a fixed factor in each period of a certain length, as long as this mass is not carried by very slow particles. It follows that the difference decays like $t^{-3}$, and this rate is optimal for the density and for the integral of the absolute value over $\Omega\times\R^3$ (Proposition~\ref{h:prop:free}). We use this for the difference of the two solutions, where the collisions give a small error. So its fluxes become small after a time that does not depend on $m_0$. Then the loss term makes the difference smaller, in a time of the order $1/m_0$.

\subsection{Limits of the result}\label{h:sub:limits}
Our proof needs a small mass, depending on the bound for the data. We do not know whether the theorem is true for a larger mass, and we did not try to find a good value of $m_*$. The conditions (a) and (b) are sufficient for our bound of the flux at the wall, but not necessary. For example, in case (a) it would be enough that in sufficiently short time intervals the temperature at almost every point of the wall changes by less than a certain positive number, which depends on $\Omega$, $\theta_-$ and $\theta_+$. For walls with edges that move with any bounded velocity, or whose temperature jumps in time between any two values, the question is open. All reflections are diffuse. The mean free path is large, so we say nothing about the fluid limit.

\subsection*{Notation}
The letters $C$ and $c>0$ stand for constants that may change from line to line. They depend only on $p$, $\Omega$ and the bounds for the walls, unless another dependence is shown.

\section{Solutions in a container}\label{h:sec:local}

\subsection{Notation}
We use the setting of Section~\ref{h:sec:intro}. Let $\mathsf d$ be the diameter of $\Omega$. There are $C_w$ and $c_w>0$, depending only on $\theta_-,\theta_+,U_+$, with
\[
\mathcal W(t,y,v)\le\overline{\mathcal W}(v):=C_we^{-c_w|v|^2}.
\]
For $v\ne0$ and $x\in\Omega$, or $x\in\partial\Omega$ with $v\cdot n(x)>0$, let $t_{\mathrm b}(x,v)>0$ be the time after which the path $x-sv$ meets the wall, and $y_{\mathrm b}(x,v)$ the point where this happens. So $t_{\mathrm b}\le\mathsf d/|v|$. We set $t_{\mathrm b}=\infty$ for $v=0$. Equation \eqref{h:eq:B} holds along almost every path from its last contact with the wall, or from the time zero, until its next contact with the wall. The values at the wall are the limits along the paths. The normal $n(y)$ exists for almost every $y\in\partial\Omega$. A path in $\Omega$ can touch the wall without crossing it, or it can meet an edge. But almost no path does this. Let $v\ne0$ be fixed. By the area formula for the Lipschitz map $(s,y)\mapsto y+sv$ from $\R\times\partial\Omega$ to $\R^3$ the integral of $|v\cdot n(y)|$ over a measurable set $\mathcal E\subset\R\times\partial\Omega$ is the integral over $x\in\R^3$ of the number of points of $\mathcal E$ that are mapped to $x$. If $\mathcal E$ is the set where $n(y)$ does not exist or $v\cdot n(y)=0$, then the first integral is zero. If $\mathcal E$ is bounded, then the first integral is finite. So for almost every $x$ the line through $x$ with the direction $v$ meets $\partial\Omega$ in finitely many points, and at each of them $n$ exists and $v\cdot n\ne0$. We use three facts. First, the map $(t,s,y,v)\mapsto(t-s,y-sv,v)$ with $v\cdot n(y)>0$ and $0<s<t_{\mathrm b}(y,v)$ has the Jacobian $|v\cdot n(y)|$, so exceptional sets do not matter for almost every $(t,y)$. Secondly, for a fixed time almost all points of $\Omega\times\R^3$ are of the form $(y+rv,v)$ with $v\cdot n(y)<0$ and $0<r<t_{\mathrm b}(y,-v)$, and this map has the same Jacobian. Thirdly, free flight from one contact with the wall to the next one preserves the measure $|v\cdot n(y)|\dd S(y)\dd v$, because for fixed $v$ both surface elements have the same projection to the plane orthogonal to $v$. Finally, let $y\in\partial\Omega$ be fixed. The velocities of the flights that arrive at $y$ are $v=(y-z)/r$, where $z=y_{\mathrm b}(y,v)$ and $r=t_{\mathrm b}(y,v)$, and by the area formula $\dd v=|(y-z)\cdot n(z)|\,r^{-4}\dd S(z)\dd r$. So for almost every $v$ the point $(t-t_{\mathrm b}(y,v),y_{\mathrm b}(y,v))$ is not in a given null set of $\R\times\partial\Omega$. This is why the operators at the wall below are defined for functions that are given almost everywhere. We choose Borel measurable representatives of $\theta$ and $U$ that satisfy the bounds everywhere. The kernels $\gamma$ and $\mathcal W$ below are set equal to zero if one of their points on the wall has no normal. This concerns only null sets. In the case {\rm(a)} we choose $\theta$ such that $|\theta(s,y)-\theta(t,y)|\le\omega_0(|s-t|)$ for all $s,t$ and almost every $y$: take a countable dense set of good times and extend $\theta(\cdot,y)$ from it, with good times that lie between $s$ and $t$. Statements along paths hold for almost every path. All bounds for the flux $j(t,\cdot)$ hold for almost every $t$, and a supremum of $j$ over a time interval is an essential supremum. The exceptional set of times may depend on the time $a$ at which a solution starts. If $a$ depends on $t$, we use the bounds for all rational $a$ at once, so that one null set of times is enough. The bounds for $f(t)$ in $\Omega$ hold for every $t$. Indeed, let $|f(s,x,v)|\le B(v)$ for almost every $(s,x,v)$ with $s$ in a time interval. For fixed $t$ in this interval and almost every $(x,v)$ the path through $x$ does not meet the wall for a short time before or after $t$, the bound $B(v)$ holds at almost every point of this piece, and $f$ is continuous along it. So the bound holds at the time $t$ for almost every $(x,v)$. For a function $g$ that may change its sign let $\nu_g(v)=\int|v-w|g(w)\dd w$ and
\[
\mathfrak n[g]=\sup_{x\in\Omega}\int\ang w|g(x,w)|\dd w .
\]
Constants may also depend on the exponent $q$.

\subsection{Three estimates}
\begin{lemma}[Short flights]\label{h:lem:short}
Let {\rm(a)} or {\rm(b)} in Theorem~\ref{h:thm:main} hold. There are $\tau_0\in(0,1]$ and $\delta_0\in(0,1)$ with $(1+\tau_0)^4\delta_0\le\frac12(1+\delta_0)$ such that for almost every $(t,y)\in\R\times\partial\Omega$
\begin{align}
\int_{\{v\cdot n(y)>0,\ t_{\mathrm b}(y,v)\le\tau_0\}}(v\cdot n(y))\,\mathcal W\bigl(t-t_{\mathrm b}(y,v),y_{\mathrm b}(y,v),v\bigr)\dd v&\le\delta_0,\label{h:eq:shortb}\\
\int_{\{v\cdot n(y)<0,\ t_{\mathrm b}(y,-v)\le\tau_0\}}|v\cdot n(y)|\,\mathcal W(t,y,v)\dd v&\le\delta_0.\label{h:eq:shortf}
\end{align}
\end{lemma}
The first integral belongs to particles that arrive at the point $y$ at the time $t$, and the second one to particles that leave this point. In the second one $t_{\mathrm b}(y,-v)$ is the time of the flight that begins there with the velocity $v$.
\begin{proof}
\emph{The case {\rm(b)}.} Since $\partial\Omega$ is compact and of class $C^1$, there is a function $\omega$ with $\omega(r)\to0$ as $r\to0$ and $|n(y)\cdot(y-y')|\le\omega(|y-y'|)\,|y-y'|$ for all $y,y'\in\partial\Omega$. We may assume that $\omega$ does not decrease. Let $v\cdot n(y)>0$, $t_{\mathrm b}(y,v)\le\tau$ and $|v|\le\tau^{-1/2}$. Then $y'=y_{\mathrm b}(y,v)$ has at most the distance $\tau^{1/2}$ from $y$, and $v$ has the direction of $y-y'$. So $0<v\cdot n(y)\le\omega(\tau^{1/2})|v|$. The integral of $(v\cdot n)\overline{\mathcal W}$ over these $v$ is at most $C\omega(\tau^{1/2})^2$. The velocities with $|v|>\tau^{-1/2}$ contribute at most $Ce^{-c/\tau}$. So both integrals, with $\tau$ in place of $\tau_0$, tend to zero as $\tau\to0$, uniformly in $(t,y)$. We take $\delta_0=\frac12$ and a small $\tau_0$.

\emph{The case {\rm(a)}.} Since $\Omega$ is a bounded Lipschitz domain, there are $r_0,c>0$ and for each $y\in\partial\Omega$ a ball $\mathcal K_y\subset\Sph$ of a fixed radius such that $y-se\in\Omega$ for $e\in\mathcal K_y$ and $0<s<r_0$, and $e\cdot n(y)\ge c$ if $n(y)$ exists. So there is $c_1>0$ with
\[
\frac1\pi\int_{\mathcal K_y}e\cdot n(y)\dd e\ge c_1,\qquad\text{while}\quad\frac1\pi\int_{\{e\cdot n(y)>0\}}e\cdot n(y)\dd e=1 .
\]
Since $U=0$, the integral of $\rho^3\,\mathcal W(t,y',\rho e)$ over $\rho>0$ is $1/\pi$ for all $t$ and $y'$, \emph{whatever the temperature is}. Let $\tau\in(0,1)$. In the second integral, with $\tau$ in place of $\tau_0$, let $v=-\rho e$. If $e\in\mathcal K_y$, then $\rho\tau\ge r_0$, and so the directions in $\mathcal K_y$ contribute at most $Ce^{-c/\tau^2}$. The others contribute at most $1-c_1$. In the first integral let $v=\rho e$. For $e\in\mathcal K_y$ we have the same bound. For the other $e$ the point $y'=y_{\mathrm b}(y,e)$ does not depend on $\rho$, and with $\theta=\theta(t,y')$ and $\varpi=\omega_0(\tau)$ the temperature at the time $t-t_{\mathrm b}$ is between $\theta-\varpi$ and $\theta+\varpi$, if $t_{\mathrm b}\le\tau$. If $\varpi<\theta_-$, then for these $\rho$
\[
\mathcal W(t-t_{\mathrm b},y',\rho e)\le\Bigl(\frac{\theta+\varpi}{\theta-\varpi}\Bigr)^2\,\frac1{2\pi(\theta+\varpi)^2}\,e^{-\rho^2/(2(\theta+\varpi))} .
\]
We integrate the right side over all $\rho>0$. So the integral of $\rho^3\,\mathcal W(t-t_{\mathrm b},y',\rho e)$ over the numbers $\rho$ with $t_{\mathrm b}\le\tau$ is at most $\frac1\pi$ times the first factor, which tends to one as $\tau\to0$. Hence both integrals are at most $1-c_1+o(1)$ as $\tau\to0$, uniformly in $(t,y)$. We take $\delta_0=1-\frac12c_1$ and a small $\tau_0$.
\end{proof}

For $p>6$ there are $\eta\in(0,\frac12)$ and $C_p$ such that for $g\ge0$ with $\norm g_p<\infty$
\begin{equation}\label{h:eq:zhu3}
\ang v^pQ^+(g,g)\le\norm g_p\bigl[(1-\eta)\nu_g+C_p\,\mathfrak n[g]\bigr] .
\end{equation}
This is \cite[(6.1)]{R1}, which follows from Zhu's inequality \cite[Lemma 4.1]{Zhu}. Let $Q^+(b,d)$ be the symmetric bilinear form that belongs to $Q^+$. We apply \eqref{h:eq:zhu3} for the exponent $q>6$ to the sum of $b/\norm b_q$ and $d/\norm d_q$, where $b,d\ge0$, and keep only the mixed term. So
\begin{equation}\label{h:eq:mixed}
\ang v^qQ^+(b,d)\le C\ang v\norm b_q\norm d_q .
\end{equation}
We need a sharper estimate if one function has a higher weight.

\begin{lemma}\label{h:lem:two}
Let $6<q<p$. There is $\eta_1\in(0,1)$, and for each $\epsilon\in(0,1)$ there is $C(\epsilon)$, such that for all $b,d\ge0$ and all $v$
\[
2\ang v^qQ^+(b,d)(v)\le\norm d_q\bigl[(1-\eta_1)\nu_b(v)+\bigl(\epsilon\ang v+C(\epsilon)\bigr)\norm b_p\bigr].
\]
\end{lemma}
\begin{proof}
If one of the two norms is zero, there is nothing to prove. So we may assume that $\norm b_p=\norm d_q=1$. Let $A\ge1$, and split $b=b_1+b_2$ with $b_1=b\mathbf 1_{\{|w|\le A\}}$.

\emph{The part $b_2$.} We have $\norm{b_2}_q\le CA^{q-p}$. So \eqref{h:eq:mixed} gives $2\ang v^qQ^+(b_2,d)\le CA^{q-p}\ang v$.

\emph{The part $b_1$.} Let $\delta\in(0,\frac12)$ and $|v|\ge R$. We use Carleman's formula \cite[(3.5)]{R1} with $b_1(v+s\omega)$ and $d(v+re)$, where $e\cdot\omega=0$. If $|v+s\omega|\le A$, then $|v\cdot e|=|(v+s\omega)\cdot e|\le A$, and so $\ang{v+re}^2\ge(1-\delta)(\ang v^2+r^2)$ if $R$ is large, depending on $A$ and $\delta$. The integral of $r\,d(v+re)$ over $r>0$ is therefore at most $(1-\delta)^{-q/2}\ang v^{2-q}/(q-2)$. The integral of $s\,b_1(v+s\omega)$ over $s$ and $\omega$ is the one of $b_1(w)/|v-w|$, which is at most $\rho_1/(|v|-A)$, where $\rho_1$ is the integral of $b_1$. The circle of all $e$ has the length $2\pi$. So
\[
2\ang v^qQ^+(b_1,d)\le\frac4{q-2}\,(1-\delta)^{-q/2}\,\frac{\ang v^2}{|v|-A}\,\rho_1,\qquad\nu_{b_1}(v)\ge(|v|-A)\rho_1 .
\]
Since $q>6$, we have $\frac4{q-2}<1$. So for small $\delta$ and large $R$ the left side is at most $(1-\eta_1)\nu_{b_1}(v)$ with a number $\eta_1\in(0,1)$ that depends only on $q$. For $|v|\le R$ it is at most $C(A)$.

Add the two parts, use $\nu_{b_1}\le\nu_b$, and choose $A$ such that $CA^{q-p}\le\epsilon$.
\end{proof}

\begin{lemma}[Growth]\label{h:lem:grow3}
Let $f\ge0$ be a solution on $[0,T]$ that is bounded in $\norm\cdot_p$, and let $\bar\jmath(t)$ be the supremum of $j$ over $[0,t]\times\partial\Omega$. Then for $t\le T$
\[
\sup_{s\le t}\norm{f(s)}_p\le\frac1\eta\max\bigl\{\norm{f(0)}_p,\ C\bar\jmath(t)\bigr\}\exp\Bigl(\frac{C_p}\eta\int_0^t\mathfrak n[f(s)]\dd s\Bigr).
\]
\end{lemma}
\begin{proof}
Let $\bar m(s)=\sup_{r\le s}\norm{f(r)}_p$ and $y=\ang v^pf$ along a path. Its value at the time zero is at most $\norm{f(0)}_p$, and after a contact with the wall it is at most $C\bar\jmath(t)$. By \eqref{h:eq:zhu3} $y'\le[(1-\eta)\bar m(t)-y]\nu_f+C_p\bar m(s)\,\mathfrak n[f(s)]$ for $s\le t$. So $\bar m(t)\le\max\{\norm{f(0)}_p,C\bar\jmath(t)\}+(1-\eta)\bar m(t)+C_p\int_0^t\bar m\,\mathfrak n[f]\dd s$. Use Gronwall's inequality.
\end{proof}

\subsection{Existence and uniqueness}
\begin{proposition}\label{h:prop:local3}
Let $p>6$.
\begin{itemize}
\item[(i)] There is $C$, and for every $P\ge1$ there is $\tau(P)>0$, such that for every measurable $f_0\ge0$ with $\norm{f_0}_p\le P$ there is a solution $f\ge0$ of \eqref{h:eq:B}, \eqref{h:eq:BC} on $[0,\tau(P)]$ with $f(0)=f_0$ and $\norm{f(t)}_p\le CP$. So a solution can be continued as long as its norm $\norm\cdot_p$ is bounded.
\item[(ii)] Let $6<q<p$, and let $f,\tilde f\ge0$ be solutions on $[0,T]$ with $\norm\cdot_p\le P$. Then
\[
\norm{f(t)-\tilde f(t)}_q+\sup_{\partial\Omega}|j(t,\cdot)-\tilde\jmath(t,\cdot)|\le C(P,T,q)\norm{f(0)-\tilde f(0)}_q ,
\]
for the first term at every $t\in[0,T]$ and for the second one at almost every $t$. In particular there is at most one solution for each datum.
\item[(iii)] The mass $\int_\Omega\int f(t)\dd v\dd x$ does not depend on $t$.
\end{itemize}
\end{proposition}
\begin{proof}
\emph{Linear equations.} Let $\tau\le\tau_0$, with the numbers $\tau_0$ and $\delta_0$ in Lemma~\ref{h:lem:short}. Let $\mu\ge0$ and $\mathcal R$ be measurable on $[0,\tau]\times\Omega\times\R^3$ with $\mu\le C'\ang v$ and $\norm{\mathcal R(t)}_{q-1}\le r$ for some $q>5$, and let $\norm{\mathsf a}_q<\infty$ for a function $\mathsf a(x,v)$. We look for a solution of
\begin{equation}\label{h:eq:linbox}
\partial_tk+v\cdot\nabla_xk+\mu k=\mathcal R,\qquad k(0)=\mathsf a,\qquad k=\mathcal W\,j[k]\ \text{ at the wall for }v\cdot n<0,
\end{equation}
where $j[k]$ is the flux of $k$ that hits the wall. A particle that hits the wall at the time $t$ was in $\Omega$ at the time zero and did not meet the wall since then, or it left the wall at the point $y_{\mathrm b}$ at the time $t-t_{\mathrm b}$. So
\[
j[k](t,y)=\mathsf g(t,y)+\int_{\{v\cdot n(y)>0,\ t_{\mathrm b}(y,v)<t\}}(v\cdot n(y))\,e^{-\int\mu}\,\mathcal W(t-t_{\mathrm b},y_{\mathrm b},v)\,j[k](t-t_{\mathrm b},y_{\mathrm b})\dd v .
\]
On bounded functions the integral operator has at most the norm $\delta_0<1$, by \eqref{h:eq:shortb}. So this equation has exactly one bounded solution, and $k$ is given by an integral along each path. If $\mathsf a,\mathcal R\ge0$, then $k\ge0$. The function $\mathsf g$ comes from $\mathsf a$ and $\mathcal R$. The integral of $|v|\ang v^{1-q}$ is finite, and so
\begin{equation}\label{h:eq:jlin}
\sup|j[k]|\le\frac1{1-\delta_0}\sup|\mathsf g|\le C\bigl(\norm{\mathsf a}_q+\tau r\bigr),
\end{equation}
with essential suprema over $[0,\tau]\times\partial\Omega$.

\emph{Duhamel's formula.} Let $\mu=0$, and let $V(t,a)\mathsf a$ be the solution at the time $t$ that starts with $\mathsf a$ at the time $a$, for $\mathcal R=0$. This operator is defined for all $\mathsf a$ with a finite norm $\norm{\mathsf a}_{q'}$ for some $q'>4$, because the integral of $|v|\ang v^{-q'}$ is finite and the argument above needs no more if $\mathcal R=0$. So $V(t,s)\mathcal R(s)$ is defined too, with $q'=q-1$. For every $\mathcal R$ as above the solution of \eqref{h:eq:linbox} is
\begin{equation}\label{h:eq:duhbox}
k(t)=V(t,0)\mathsf a+\int_0^tV(t,s)\mathcal R(s)\dd s ,\qquad j[k](t,\cdot)=j[V(t,0)\mathsf a]+\int_0^tj[V(t,s)\mathcal R(s)]\dd s .
\end{equation}
We do not need that $V$ is continuous in time in any norm. The integral equation for $j$ is solved by a Neumann series. Its $n$-th term belongs to the particles that had exactly $n$ contacts with the wall before, and it is an integral over $n$ flights of functions that are jointly measurable in all variables. The function $\mathcal R$ enters only in the first flight, by an integral over the time $s$ at which this flight begins. The series converges absolutely. So by Fubini's theorem we can take the integral over $s$ to the outside. This proves \eqref{h:eq:duhbox} for $t\le\tau$, the first formula for every $t$ and almost every $(x,v)$, and the second one for almost every $(t,y)$. In the same way $V(t,s)V(s,a)=V(t,a)$. So \eqref{h:eq:duhbox} holds on longer time intervals too, where we join finitely many short ones. Both formulas also hold with any starting time $a$ in place of zero, the second one for almost every $t$ with a null set that may depend on $a$.

\emph{The iteration.} Let $k_0=0$, and let $k_{n+1}$ be the solution of \eqref{h:eq:linbox} with $\mu=\nu_{k_n}$, $\mathcal R=Q^+(k_n,k_n)$ and the datum $f_0$. Let $\norm{k_n(t)}_p\le B$ for $t\le\tau$. Then $\norm{Q^+(k_n,k_n)}_{p-1}\le CB^2$, and by \eqref{h:eq:jlin} $j[k_{n+1}]\le C(P+\tau B^2)$. By \eqref{h:eq:zhu3} the function $y=\ang v^pk_{n+1}$ satisfies $y'\le[(1-\eta)B-y]\nu_{k_n}+CB^2$ along each path. So $y\le C_2(P+\tau B^2)+(1-\eta)B$ with a constant $C_2\ge1$. For $B=2C_2P/\eta$ and small $\tau=\tau(P)$ this is at most $B$. So $\norm{k_n(t)}_p\le B$ for all $n$ and $t\le\tau$.

\emph{Convergence.} Fix $q\in(6,p)$. Let $D_n=k_{n+1}-k_n$ for $n\ge0$, and for $n\ge1$ let $b=\frac12(k_n+k_{n-1})$. We write
\begin{align*}
\nu_{k_n}k_{n+1}-\nu_{k_{n-1}}k_n&=\nu_bD_n+\tfrac12\nu_{D_{n-1}}(k_{n+1}+k_n),\\
Q^+(k_n,k_n)-Q^+(k_{n-1},k_{n-1})&=2Q^+(b,D_{n-1}).
\end{align*}
Hence $D_n$ solves \eqref{h:eq:linbox} with the datum zero, with $\mu=\nu_b$ and with a function $\mathcal R$ that satisfies
\[
|\mathcal R|\le2Q^+(b,|D_{n-1}|)+\tfrac12\nu_{|D_{n-1}|}(k_{n+1}+k_n).
\]
Let $\bar D_n=\sup_{t\le\tau}\norm{D_n(t)}_q$. The gain and the loss contain \emph{the same function $b$}. So by Lemma~\ref{h:lem:two} along each path
\[
\ang v^q|\mathcal R|\le\bar D_{n-1}\bigl[(1-\eta_1)\nu_b+B(\epsilon\ang v+C(\epsilon))+CB\ang v^{1+q-p}\bigr].
\]
Between two contacts with the wall a path has at most the length $\min\{\tau,\mathsf d/|v|\}$ in time. So the integral of the last two terms over it is at most
\[
CB\bigl(\epsilon+C(\epsilon)\tau+V^{q-p}+\tau V\bigr)\bar D_{n-1}\qquad\text{for every }V\ge1 ,
\]
where we split at $|v|=V$. Choose first $\epsilon$ small and $V$ large, depending on $B$, and then $\tau$ small. So this is at most $\frac{\eta_1}4\bar D_{n-1}$. Since $\norm{\mathcal R}_{q-1}\le CB\bar D_{n-1}$, \eqref{h:eq:jlin} shows that after a contact with the wall $\ang v^q|D_n|\le C\tau B\bar D_{n-1}\le\frac{\eta_1}4\bar D_{n-1}$ for small $\tau$. Together $\bar D_n\le(1-\frac{\eta_1}2)\bar D_{n-1}$. So $k_n$ converges in $\norm\cdot_q$, uniformly for $t\le\tau$, and the fluxes converge uniformly for almost every $(t,y)$. The limit $f$ satisfies $\norm f_p\le B$ too, and $Q^+(k_n,k_n)$ and $\nu_{k_n}k_{n+1}$ converge in $\norm\cdot_{q-1}$. So we can pass to the limit in the integrated equation along almost every path. This proves (i).

\emph{Uniqueness.} For two solutions the difference $D=f-\tilde f$ solves \eqref{h:eq:linbox} with $\mu=\nu_b$, $b=\frac12(f+\tilde f)$ and $\mathcal R=2Q^+(b,D)-\nu_Db$. In the same way we get for a time $\tau$ that depends only on $P$ and $q$
\[
\sup_{[a,a+\tau]}\norm D_q\le C\norm{D(a)}_q+\bigl(1-\tfrac{\eta_1}2\bigr)\sup_{[a,a+\tau]}\norm D_q ,
\]
and the same argument bounds the difference of the fluxes. We repeat this at most $1+T/\tau$ times.

\emph{Mass.} Integrate the equation over all paths between two contacts with the wall, with the changes of variables in the first subsection. The gain and the loss are integrable and have the same integral over $v$. The integral of $|v\cdot n|\,\mathcal W\,j$ over $\{v\cdot n<0\}$ is $j$, so at almost every point of the wall as many particles leave as arrive.
\end{proof}

\begin{remark}
The proof uses no smallness of the mass, and of the functions $\theta$ and $U$ it uses only their bounds and Lemma~\ref{h:lem:short}. Of the domain we use only its finite diameter, the change of variables along the paths and Lemma~\ref{h:lem:short}, and the condition (a) only in this lemma. Near an edge with an angle smaller than $\pi$ a fixed part of the particles that leave the wall hits it again after a time that tends to zero as the starting point approaches the edge. If the wall moves there, or if its temperature changes quickly, then particles that were emitted one after the other can arrive at the same time, and we do not know whether the flux stays bounded. We work only with supremum norms and do not need that $f$ is continuous. So particles that hit the wall at a small angle, or pass very close to it, need no special care.
\end{remark}

\subsection{The first period}
For data with the bound $P$ the mass can be very small, and still a single particle can meet many others. For example, let the ball with the center $x_0$ and the radius $r_0$ lie in $\Omega$, let $r<r_0$, and let $f_0(y,w)=P\ang w^{-p}$ if $|y-x_0|<r_0$ and $|y+w-x_0|<r$, and $f_0=0$ for all other $(y,w)$. The mass is of the order $Pr^3$. But in free flight all these particles are at the time one closer to $x_0$ than $r$, and the density there is of the order $P$. So a particle can meet dense gas, and the supremum norm can grow. This effect does not last: as long as the norm is bounded, the gas that has collided is thin everywhere, if the mass is small enough, and then the flux at the walls becomes small too.

Let $f$ be a solution with $f(0)=f_0$. By Duhamel's formula
\begin{equation}\label{h:eq:three}
f(t,x,v)\le\mathbf 1_{\{t<t_{\mathrm b}\}}f_0(x-tv,v)+\mathbf 1_{\{t_{\mathrm b}<t\}}\mathcal W(t-t_{\mathrm b},y_{\mathrm b},v)\,j(t-t_{\mathrm b},y_{\mathrm b})+f^{\mathrm c}(t,x,v),
\end{equation}
\[
f^{\mathrm c}(t,x,v)=\int_0^{\min\{t,t_{\mathrm b}\}}Q^+(f,f)(t-s,x-sv,v)\dd s .
\]
The first term is an upper bound for the gas that moves freely since the time zero, the second one for the gas that left a wall and did not collide since then, and $f^{\mathrm c}$ for the gas that has \emph{collided after its last contact with the wall}. (If there was no contact, this means after the time zero.) So $f^{\mathrm c}$ depends on the time at which we start. We do not show this in the notation. In the first term $|v|\le\mathsf d/t$.

\begin{lemma}[Flux at the wall]\label{h:lem:flux3}
Let $j^{\mathrm c}(t,y)$ be the integral of $(v\cdot n(y))f^{\mathrm c}(t,y,v)$ over $v\cdot n(y)>0$, and let $m_0$ be the mass of $f$. Let $\tau_0$ and $\delta_0$ be the numbers in Lemma~\ref{h:lem:short}. For every time interval $I$ of length at most $\tau_0$
\begin{equation}\label{h:eq:hits3}
\int_I\int_{\partial\Omega}j\dd S\dd t\le\frac1{1-\delta_0}\Bigl(m_0+\int_I\int_\Omega\int Q^+(f,f)\dd v\dd x\dd t\Bigr).
\end{equation}
Let $\mathsf h(t)$ be the supremum of the left side over all such intervals $I\subset[0,t]$, or the integral over $[0,t]$ if $t<\tau_0$. Then for almost every $t$, with $\norm{f_0}_p\le P$,
\begin{equation}\label{h:eq:j3}
\sup_{\partial\Omega}j(t,\cdot)\le C\Bigl(\frac P{(1+t)^4}+\sup_{s\le t,\,\partial\Omega}j^{\mathrm c}(s,\cdot)+\mathsf h(t)\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
We count the hits by the beginning of the free flight that ends with them. The flight goes back to the beginning of $I$ without a collision and without a contact with the wall, or it began in $I$ with a collision, or it began in $I$ at the wall. The hits of the first kind contribute at most $m_0$, since each particle that is in the gas at the beginning of $I$ has at most one of them. The hits of the second kind contribute at most the integral of $Q^+(f,f)$. In the third case the flight takes less than the time $\tau_0$. By \eqref{h:eq:shortf} this is true for at most the part $\delta_0$ of the particles that are emitted at a point $z$ and a time $s$. So the left side of \eqref{h:eq:hits3} is at most the bracket on the right side plus $\delta_0$ times the left side.

For the second claim we use \eqref{h:eq:three} at the wall. The first term contributes at most $CP(1+t)^{-4}$, the integral of $|v|P\ang v^{-p}$ over $\{|v|\le\mathsf d/t\}$ or over $\R^3$. In the second term the flights with $t_{\mathrm b}\le\tau_0$ contribute at most $\delta_0$ times the supremum of $j$ over $[\max\{t-\tau_0,0\},t]\times\partial\Omega$, by \eqref{h:eq:shortb}. For the others we write $v=(y-z)/r$ with $z\in\partial\Omega$ and $r=t_{\mathrm b}$. Then $\dd v=|(y-z)\cdot n(z)|\,r^{-4}\dd S(z)\dd r$. So for $t>\tau_0$ these flights contribute at most
\[
C\int_{\tau_0}^tr^{-5}\int_{\partial\Omega}j(t-r,z)\dd S(z)\dd r\le C\,\mathsf h(t).
\]
Let $\mathsf N$ be the supremum over $s\le t$ of $\sup_{\partial\Omega}j(s,\cdot)$ divided by the bracket in \eqref{h:eq:j3} at the time $s$. The last two terms of this bracket do not decrease in time, and $1+s\le(1+\tau_0)(1+s-\tau_0)$ for $s\ge\tau_0$. So $\mathsf N\le C+(1+\tau_0)^4\delta_0\mathsf N\le C+\frac12(1+\delta_0)\mathsf N$. It is finite since $j$ is bounded, if we first add a small positive number to the bracket.
\end{proof}

\begin{lemma}[The gas that has collided is thin]\label{h:lem:collided3}
Let $p>6$. For $P_1\ge1$ and $\kappa\in(0,1)$ there is $m(P_1,\kappa)>0$ with the following property. Let $f$ be a solution on $[0,t_*]$, with any $t_*>0$, that has the mass $m_0\le m(P_1,\kappa)$, and let $\norm{f(0)}_p\le P$ with $1\le P\le P_1$ and $\norm{f(t)}_p\le P_1$ for all $t\le t_*$. Then for $0\le t\le t_*$, and in the second estimate for almost every such $t$,
\[
\mathfrak n[f^{\mathrm c}(t)]\le\kappa,\qquad\sup_{\partial\Omega}j(t,\cdot)\le C\Bigl(\frac P{(1+t)^4}+\kappa\Bigr),\qquad\mathfrak n[f(t)]\le C\Bigl(\frac P{(1+t)^3}+\kappa\Bigr).
\]
The constant $C$ does not depend on $P$, $P_1$, $\kappa$ and $t_*$.
\end{lemma}
\begin{proof}
We write $o(1)$ for numbers that tend to zero as $m_0\to0$ for fixed $P_1$ and $\kappa$, uniformly for all $t_*$ and all $t\le t_*$.

\emph{The gas that has collided.} We have $Q^+(f,f)\le CP_1^2\ang v^{1-p}$. So collisions with $s\le a$ contribute at most $CaP_1^2$ to the integral of $\ang v^2f^{\mathrm c}$ over $v$, for each $a\in(0,1)$, since $p>6$. For $s>a$ we have $|v|\le\mathsf d/a$, and we substitute $y=x-sv$. We have $f\le P_1\ang w^{-p}$, and the integrals of this majorant over all planes are at most $CP_1$. So by Carleman's formula \cite[(3.5)]{R1}
\[
\sup_vQ^+(f,f)(\cdot,y,v)\le CP_1\sup_v\int\frac{f(\cdot,y,w)}{|v-w|}\dd w\le CP_1^{4/3}\rho(\cdot,y)^{2/3},\qquad\rho=\int f\dd v .
\]
The integral of $\rho^{2/3}$ over $\Omega$ is at most $Cm_0^{2/3}$. Hence these collisions contribute at most
\[
C(a)\int_a^\infty s^{-3}\sup_{r\le t}\int_\Omega\sup_vQ^+(f,f)(r,y,v)\dd y\dd s\le C(a)P_1^{4/3}m_0^{2/3} .
\]
Choose $a$ small and then $m_0$ small. So the integral of $\ang v^2f^{\mathrm c}$ over $v$ is $o(1)$, uniformly in $x$. This proves the first bound for small $m_0$. At a point of the wall the same calculation gives $j^{\mathrm c}=o(1)$.

\emph{The flux.} We have $\int_\Omega\int Q^+(f,f)\dd v\dd x=\int_\Omega\int\nu_ff\dd v\dd x\le CP_1\int_\Omega\int\ang vf\dd v\dd x$, and the last integral is at most $CVm_0+CP_1V^{4-p}$ for every $V\ge1$. So it is $o(1)$, and by \eqref{h:eq:hits3} also $\mathsf h(t)=o(1)$. Now \eqref{h:eq:j3} gives the second bound.

\emph{The density.} We estimate $\mathfrak n[f(t)]$ by \eqref{h:eq:three}. The first term contributes at most $CP(1+t)^{-3}$. In the second term the particles that left the wall before the time $t/2$ have $|v|\le2\mathsf d/t$. So it contributes at most
\[
C\sup_{[t/2,t]}\sup_{\partial\Omega}j+\frac C{(1+t)^3}\sup_{[0,t]}\sup_{\partial\Omega}j\le C\Bigl(\frac P{(1+t)^3}+\kappa\Bigr).
\]
The third term contributes at most $\kappa$. This proves the last bound.
\end{proof}

\section{The gas becomes thin}\label{h:sec:thin}

In this section $f\ge0$ is a solution that starts at the time zero with mass $0<m_0\le1$ and $\norm{f(0)}_p\le P$. Since the walls are arbitrary, this is no restriction. We show that $f$ has the size of $m_0$ after some time. As in Section~\ref{h:sec:local} the bounds for the flux at the wall hold for almost every $t$, and the ones for $f(t)$ in $\Omega$ for every $t$. Let
\[
\mathsf J(t)=\sup_{\partial\Omega}j(t,\cdot),\qquad\mathsf S(t)=\sup_{x,v}\,\ang v^{p-1}Q^+(f,f)(t,x,v).
\]

\subsection{A quadratic inequality for the gain}
Collided gas of the age $s$, that is, gas that has moved freely for the time $s$ since its last collision and did not meet the wall in this time, has $|v|\le\mathsf d/s$. So we need to know how slow particles contribute to the gain. For $\alpha>0$ let $\chi_\alpha$ be the indicator function of $\{|v|<\alpha\}$.
\begin{lemma}\label{h:lem:gain}
Let $0\le b_1,b_2\le\ang v^{-p}$ and $0<\alpha,\beta\le2\mathsf d$. Then for all $v$
\[
\ang v^{p-1}Q^+(b_1,b_2)\le C,\qquad\ang v^{p-1}Q^+(b_1,\chi_\alpha)\le C\alpha^2,\qquad\ang v^{p-1}Q^+(\chi_\alpha,\chi_\beta)\le C\alpha^2\beta^2 .
\]
Moreover, $\ang v^{p-1}Q^+(g,g)\le C\norm g_p^{4/3}\bigl(\int g\dd w\bigr)^{2/3}$ for all functions $g=g(v)\ge0$ with $\norm g_p<\infty$.
\end{lemma}
\begin{proof}
The first bound follows from \eqref{h:eq:zhu3}. For the others we use the following form of Carleman's formula \cite[(3.5)]{R1}:
\begin{equation}\label{h:eq:carl}
Q^+(b,d)(v)=C\int\frac{b(w)}{|v-w|}\int_{\mathcal E(v,w)}d\,\dd\mathcal E\dd w=C\int\frac{d(w)}{|v-w|}\int_{\mathcal E(v,w)}b\,\dd\mathcal E\dd w ,
\end{equation}
where $\mathcal E(v,w)$ is the plane through $v$ that is orthogonal to $w-v$. The two forms show that $Q^+(b,d)(v)$ does not change if $b$ or $d$ is changed on a null set. So in integrals over planes we always take functions that satisfy the bounds of their norms for every velocity.

\emph{Second bound.} Take $d=\chi_\alpha$ in the first form. The integral over the plane is at most $\pi\alpha^2$. Let $w=v+\rho e$ with $\rho>0$ and $|e|=1$. The plane meets the ball $\{|w'|<\alpha\}$ only if $|v\cdot e|<\alpha$. Then
\[
\ang w^2+8\mathsf d^2\ge1+|v|^2+\rho^2-2\alpha\rho+8\mathsf d^2\ge1+|v|^2+\tfrac12\rho^2 ,
\]
since $\alpha\le2\mathsf d$. So $\ang w^2\ge c(\ang v^2+\rho^2)$. The set of these $e$ has a small measure, at most $C\min\{1,\alpha/|v|\}\le C\ang v^{-1}$. Hence
\[
Q^+(b_1,\chi_\alpha)\le C\alpha^2\ang v^{-1}\int_0^\infty\rho(\ang v^2+\rho^2)^{-p/2}\dd\rho\le C\alpha^2\ang v^{1-p}.
\]

\emph{Third bound.} The integral of $\chi_\beta$ over a plane is at most $\pi\beta^2$, and $\int\chi_\alpha(w)|v-w|^{-1}\dd w\le C\alpha^2$. Since the energy is conserved in a collision, $Q^+(\chi_\alpha,\chi_\beta)=0$ for $|v|^2\ge\alpha^2+\beta^2$.

\emph{Last bound.} Let $g\ne0$. One of the two particles before the collision has $\ang{\cdot}\ge\ang v/\sqrt2$. So by symmetry $Q^+(g,g)(v)$ is at most twice the second form in \eqref{h:eq:carl} with $d=g$ and with $b=g\mathbf 1_{\{\ang\cdot\ge\ang v/\sqrt2\}}$, whose integral over a plane is at most $C\norm g_p\ang v^{2-p}$. Let $\vartheta\in(0,\frac12]$. In the integral of $g(w)|v-w|^{-1}$ the part with $|v-w|\ge\vartheta\ang v$ is at most $(\vartheta\ang v)^{-1}\int g\dd w$. In the other part $\ang w\ge c\ang v$, and it is at most $C\vartheta^2\ang v^{2-p}\norm g_p\le C\vartheta^2\ang v^{-1}\norm g_p$. Let $\vartheta^3$ be a small constant times $\int g\dd w/\norm g_p$, which is bounded.
\end{proof}

\begin{lemma}\label{h:lem:quad}
Let $\norm{f(s)}_p\le P_1$ for $0\le s\le t$, where $t\ge4$ and $P_1\ge1$, and let
\begin{equation}\label{h:eq:udef}
u(t)=m_0+\frac{P_1}{t^2}+\sup_{[t/4,t]}\mathsf S+\int_1^t\frac{\mathsf S(t-s)}{s^2}\dd s .
\end{equation}
Then $\mathsf S(t)\le Cu(t)^2$, $\ \mathfrak n[f(t)]\le Cu(t)$ and $\mathsf J(t)\le Cu(t)$, where $C$ does not depend on $P_1$.
\end{lemma}
\begin{proof}
\emph{The flux.} Let $2\le t'\le t$, and let $a$ be a rational number with $\frac12t'<a<\frac34t'$. We use Lemma~\ref{h:lem:flux3} for the solution that starts at the time $a$. The gas that has collided since then and did not meet the wall after its last collision has at the time $s$ at most the density
\begin{equation}\label{h:eq:agecoll}
f^{\mathrm c}(s,x,v)\le\ang v^{1-p}\int_0^{\min\{s-a,\ \mathsf d/|v|\}}\mathsf S(s-r)\dd r .
\end{equation}
The integral of $|v|\ang v^{1-p}\,\mathsf d/|v|$ is finite. So $j^{\mathrm c}\le C\sup_{[t'/2,t']}\mathsf S$, and the integral of $Q^+(f,f)$ over $\Omega\times\R^3$ is at most $C\mathsf S$. By \eqref{h:eq:hits3} and \eqref{h:eq:j3}
\begin{equation}\label{h:eq:latej}
\mathsf J(t')\le C\Bigl(\frac{P_1}{t'^4}+m_0+\sup_{[t'/2,t']}\mathsf S\Bigr).
\end{equation}
So $\sup_{[t/2,t]}\mathsf J\le Cu(t)$. For $s\le t$ we also have $\mathsf J(s)\le CP_1$.

\emph{The density by ages.} We claim that
\begin{equation}\label{h:eq:ages}
f(t,x,v)\le C\ang v^{-p}\Bigl[u(t)+P_1\chi_{2\mathsf d/t}(v)+\int_1^t\mathsf S(t-s)\chi_{\mathsf d/s}(v)\dd s\Bigr].
\end{equation}
We use \eqref{h:eq:three}. In the first term $|v|<\mathsf d/t$. In the second one the last contact with the wall was after the time $t/2$, where $j\le Cu(t)$, or before it. In this case $j\le CP_1$ and $|v|<2\mathsf d/t$. For the third term we use \eqref{h:eq:agecoll} with the starting time zero. If $|v|\ge\mathsf d$, then the integral in it is at most $C\ang v^{-1}\sup_{[t-1,t]}\mathsf S$. If $|v|<\mathsf d$, the part with $r<1$ is at most $\sup_{[t-1,t]}\mathsf S$, and in the rest $|v|<\mathsf d/r$. Here $\ang v\le C$.

\emph{The gain.} Insert \eqref{h:eq:ages} in the bilinear form $Q^+$ and use Lemma~\ref{h:lem:gain} for each pair of terms. This gives
\[
\ang v^{p-1}Q^+(f,f)\le C\Bigl[u(t)+\frac{P_1}{t^2}+\int_1^t\frac{\mathsf S(t-s)}{s^2}\dd s\Bigr]^2\le Cu(t)^2 .
\]
The integral of $\ang v\chi_\alpha$ is at most $C\alpha^3$, and so $\mathfrak n[f(t)]\le Cu(t)$.
\end{proof}

\subsection{Chains of flights}
We need lower bounds for the flux. We say that two points $z,y\in\partial\Omega$ \emph{see each other} if the open segment between them lies in $\Omega$. For these points let
\[
\gamma(z,y)=|n(z)\cdot(y-z)|\,|n(y)\cdot(y-z)|,\qquad k(s;z,y,r)=\gamma(z,y)\,r^{-5}\,\mathcal W\Bigl(s,z,\frac{y-z}r\Bigr)\quad(r>0),
\]
and let $\gamma=0$ and $k=0$ for all other pairs. (Here we choose representatives of $\theta$ and $U$ that satisfy the bounds for the walls everywhere.) As in the proof of Lemma~\ref{h:lem:flux3}, with $v=(y-z)/r$, $k$ is the density with which a particle that the wall emits at the point $z$ at the time $s$ arrives at the point $y$ after the time $r$. Let $k_1=k$, and let
\[
k_{n+1}(s;z,y,r)=\int_0^r\int_{\partial\Omega}k_n(s;z,y',r')\,k(s+r';y',y,r-r')\dd S(y')\dd r'
\]
be the corresponding density for $n+1$ flights.

\begin{lemma}\label{h:lem:see}
There is an integer $N\ge1$, depending only on $\Omega$, and for every $R\ge1$ there is $c(R)>0$, depending also on the bounds for the walls, such that
\[
\sum_{n=1}^Nk_n(s;z,y,r)\ge c(R)\qquad\text{for all }s\in\R,\quad\text{almost all }z,y\in\partial\Omega,\quad1\le r\le R .
\]
This is also true if we admit only flights with $|v|\le2N\mathsf d$.
\end{lemma}
\begin{proof}
Let $\gamma_1=\gamma$ and $\gamma_{n+1}(z,y)=\int_{\partial\Omega}\gamma_n(z,y')\gamma(y',y)\dd S(y')$. We show that there are $N$ and $c>0$ with
\begin{equation}\label{h:eq:chain}
\gamma_1(z,y)+\dots+\gamma_N(z,y)\ge c\qquad\text{for almost all }z,y\in\partial\Omega .
\end{equation}
This proves the lemma: in the integral for $k_n(s;z,y,r)$ we admit only the flight times that are at least $\frac r{2n}$. These times fill a simplex with the volume $(r/2)^{n-1}/(n-1)!$, which is bounded from below for $1\le r\le R$. Moreover, $|v|\le2n\mathsf d/r\le2N\mathsf d$ for all flights, and there $\mathcal W$ is bounded from below.

\emph{Close to one point.} Since the boundary is Lipschitz, each $z_0\in\partial\Omega$ has a neighborhood $\mathcal U$ in $\partial\Omega$, a nonempty open set $\mathcal C\subset\Sph$ of directions and $r_0,c_1>0$ such that for all $e\in\mathcal C$
\[
z+se\in\Omega\quad(z\in\mathcal U,\ 0<s<r_0),\qquad|n(z)\cdot e|\ge c_1\quad\text{for almost all }z\in\mathcal U .
\]
For $z\in\mathcal U$ and $y\in\partial\Omega$ let $\mathsf g(z,y)=|n(y)\cdot(y-z)|$ if $z$ and $y$ see each other and $y-z$ has a direction in $\mathcal C$, and $\mathsf g(z,y)=0$ otherwise, also if $n(y)$ does not exist. Here $z$ may be any point of $\mathcal U$, also one without a normal. For almost every $z$ and every $y$ we have $\gamma(z,y)\ge c_1r_0\,\mathsf g(z,y)$. Each ray from $z$ with a direction $e\in\mathcal C$ has a first point $y$ on $\partial\Omega$, and $\dd e=|n(y)\cdot(y-z)|\,|y-z|^{-3}\dd S(y)$. Hence $\int\mathsf g(z,y)\dd S(y)>0$. For almost every $y$ the function $\mathsf g(\cdot,y)$ is lower semicontinuous on $\mathcal U$. Indeed, let $\partial\Omega$ be differentiable at $y$ and $\mathsf g(z,y)>0$. If $z'\in\mathcal U$ is close to $z$, then the direction of $y-z'$ is in $\mathcal C$. The segment from $z'$ to $y$ lies in $\Omega$ close to $z'$ by the choice of $\mathcal C$, close to $y$ since the boundary is differentiable at $y$ and $n(y)\cdot(y-z)\ne0$, and between by compactness. So by Fatou's lemma
\[
\liminf_{z,z'\to z_0}\int_{\partial\Omega}\mathsf g(z,y)\,\mathsf g(z',y)\dd S(y)\ge\int_{\partial\Omega}\mathsf g(z_0,y)^2\dd S(y)>0 .
\]
Therefore each $z_0$ has a neighborhood $\mathcal V$ in $\partial\Omega$ such that $\gamma_2$ is bounded from below almost everywhere in $\mathcal V\times\mathcal V$.

\emph{On one component.} Finitely many of these sets, $\mathcal V_1,\dots,\mathcal V_\ell$, cover $\partial\Omega$. We may assume that each of them lies in one component of $\partial\Omega$. If $\mathcal V_i$ and $\mathcal V_j$ meet, then their intersection has a positive area, and so $\gamma_4$ is bounded from below almost everywhere on $\mathcal V_i\times\mathcal V_j$. Since the components are connected, we come by a finite number of such steps from each $\mathcal V_i$ to every other one in the same component.

\emph{From one component to the others.} Suppose that $\partial\Omega$ is not connected. It has only finitely many components. Let $\mathcal A$ be the union of at least one of them, but not of all, and let $\mathcal B$ be the union of the others. It is enough to show that
\begin{equation}\label{h:eq:cross}
\int_{\mathcal A}\int_{\mathcal B}\gamma(z,y)\dd S(y)\dd S(z)>0 .
\end{equation}
For then there are $\mathcal V_i\subset\mathcal A$ and $\mathcal V_j\subset\mathcal B$ for which this integral over $\mathcal V_i\times\mathcal V_j$ is positive, and $\gamma_5$ is bounded from below almost everywhere on $\mathcal V_i\times\mathcal V_j$. The function $x\mapsto\operatorname{dist}(x,\mathcal A)-\operatorname{dist}(x,\mathcal B)$ is continuous on $\Omega$, negative near $\mathcal A$ and positive near $\mathcal B$. Since $\Omega$ is connected, it is zero at some point $x$. Let $\varrho$ be the common distance. The open ball with the center $x$ and the radius $\varrho$ lies in $\Omega$, and there are $a\in\mathcal A$ and $b\in\mathcal B$ on its surface. So the open segment between $a$ and $b$ lies in $\Omega$. There are points $a',b'$ outside of $\overline\Omega$ that are as close to $a$ and $b$ as we like. So there is a nonempty open set of pairs $(x',e)\in\Omega\times\Sph$ for which the line through $x'$ with the direction $e$ passes so close to $a'$ and $b'$ that it leaves $\Omega$ on one side at a point of $\mathcal A$ and on the other side at a point of $\mathcal B$. With $x'=z+se$ and with $y$ as the other end of the segment we have
\[
\dd x'\dd e=|n(z)\cdot e|\dd s\dd S(z)\,\frac{|n(y)\cdot(y-z)|}{|y-z|^3}\dd S(y)=\frac{\gamma(z,y)}{|y-z|^4}\dd s\dd S(z)\dd S(y).
\]
The set has a positive measure, and so \eqref{h:eq:cross} holds. This proves \eqref{h:eq:chain}.
\end{proof}
For a boundary of class $C^1$ see also Evans \cite[Proposition 1.7]{Evans} for chains of this kind.

\subsection{Bounds for all times}
\begin{proposition}\label{h:prop:thin}
Let $p>6$. There are $C_0\ge1$ and $c_0>0$, and for every $P\ge1$ there are $P_1$ and $m_2(P)>0$ with the following property. If $0<m_0\le m_2(P)$, then the solution exists for all $t\ge0$, and $\norm{f(t)}_p\le P_1$. With $t_1=m_0^{-2/3}$ we have
\begin{align}
\mathsf J(t)+\mathfrak n[f(t)]&\le C_0m_0,\quad\mathsf S(t)\le C_0m_0^2&&\text{for }t\ge t_1,\label{h:eq:thin1}\\
j(t,y)&\ge c_0m_0,\quad\nu_f(t,x,v)\ge c_0m_0\ang v&&\text{for }t\ge3t_1,\label{h:eq:thin2}\\
\norm{f(t)}_p&\le C_0m_0+P_1e^{-c_0m_0(t-3t_1)}&&\text{for }t\ge3t_1.\label{h:eq:thin3}
\end{align}
Here $C_0$ and $c_0$ depend only on $p$, $\Omega$ and the bounds for the walls, and $P_1$ also on $P$.
\end{proposition}
\begin{proof}
In Steps 1 to 4 let $f$ be a solution on $[0,t_*]$ with $\norm{f(t)}_p\le P_1$, where $P_1\ge P$ is chosen in Step 3. The constants $C$ do not depend on $P$, $P_1$ and $t_*$. We choose $P_1$ depending on $P$, then numbers $T_0\ge K\ge4$ depending on $P_1$, then $\kappa\in(0,1)$ and finally $m_0$.

\emph{Step 1. The gain is small.} By Lemma~\ref{h:lem:collided3} we have for small $m_0$
\begin{equation}\label{h:eq:apriori}
\mathfrak n[f(t)]\le C\Bigl(\frac P{(1+t)^3}+\kappa\Bigr),\qquad\mathsf J(t)\le C\Bigl(\frac P{(1+t)^4}+\kappa\Bigr)\qquad(0\le t\le t_*).
\end{equation}
With the last bound in Lemma~\ref{h:lem:gain} this gives $\mathsf S(t)\le C(P_1)\bigl((1+t)^{-2}+\kappa^{2/3}\bigr)$. The integral of $s^{-2}(1+t-s)^{-2}$ over $1<s<t$ is at most $Ct^{-2}$. So \eqref{h:eq:udef} gives
\begin{equation}\label{h:eq:usmall}
u(t)\le C(P_1)\Bigl(\frac1{t^2}+\kappa^{2/3}+m_0\Bigr)\qquad(4\le t\le t_*).
\end{equation}

\emph{Step 2. Absorption.} There is $K$, depending on $P_1$, such that for all sufficiently large $T_0\ge K$ and for small $\kappa$ and $m_0$, depending on $P_1$ and $T_0$, we have
\begin{equation}\label{h:eq:ubound}
u(t)\le C\Bigl(m_0+\frac K{t^2}\Bigr)\qquad(T_0\le t\le t_*).
\end{equation}
Let $\epsilon_0>0$ be a small constant. By \eqref{h:eq:usmall} we can choose $T_0$ and then $\kappa,m_0$ such that $u(t)\le\epsilon_0$ for $t\ge T_0$. So $\mathsf S(t)\le C\epsilon_0u(t)$ there, by Lemma~\ref{h:lem:quad}. Let $t_*\ge T_0$, and let $B$ be the smallest number with $u(t)\le B(m_0+Kt^{-2})$ on $[T_0,t_*]$. All times $t$ are in this interval. If $t\le4T_0$, then \eqref{h:eq:usmall} gives $u(t)\le Kt^{-2}$, for large $K$ and if $\kappa$ and $m_0$ are small, depending on $T_0$. Let $t\ge4T_0$. Then
\[
\sup_{[t/4,t]}\mathsf S+\int_1^{t-T_0}\frac{\mathsf S(t-s)}{s^2}\dd s\le C\epsilon_0B\Bigl(m_0+\frac K{t^2}\Bigr),\qquad\int_{t-T_0}^t\frac{\mathsf S(t-s)}{s^2}\dd s\le\frac C{t^2}\int_0^{T_0}\mathsf S\dd s\le\frac{C(P_1)}{t^2},
\]
if $\kappa^{2/3}T_0\le1$. For $K\ge C(P_1)\ge P_1$ this gives $u(t)\le(C+C\epsilon_0B)(m_0+Kt^{-2})$. So $B\le C+C\epsilon_0B$, and for small $\epsilon_0$ we get $B\le C$.

\emph{Step 3. The norm up to the time $1/m_0$.} Let $t_*\le1/m_0$. We use \eqref{h:eq:apriori} up to the time $T_0$ and then \eqref{h:eq:ubound} and Lemma~\ref{h:lem:quad}. We have $T_0\ge K$, and we may assume that $\kappa T_0\le1$. So
\[
\int_0^{t_*}\mathfrak n[f]\dd t\le C\Bigl(P+\kappa T_0+m_0t_*+\frac K{T_0}\Bigr)\le C(P+3),\qquad\sup_{[0,t_*]}\mathsf J\le C(P+1).
\]
By Lemma~\ref{h:lem:grow3} $\norm{f(t)}_p\le P_0:=CPe^{CP}$. This number does not depend on $P_1$. Let $P_1=2C'P_0$, where $C'\ge1$ is the constant in Proposition~\ref{h:prop:local3}(i). By this proposition a solution with $\norm{f(t_*)}_p\le2P_0$ exists on $[0,t_*+\tau(2P_0)]$ with a norm of at most $P_1$. We begin with $t_*=0$ and repeat this step, whose length is fixed. So the solution exists up to the time $1/m_0$, and $\norm f_p\le P_0$ there.

\emph{Step 4. After the time $t_1$.} Let $t_*\ge t_1$. For small $m_0$ we have $t_1\ge T_0$ and $Kt_1^{-2}=Km_0^{4/3}\le m_0$. So \eqref{h:eq:thin1} for $t\le t_*$ follows from \eqref{h:eq:ubound} and Lemma~\ref{h:lem:quad}.

\emph{Lower bounds.} Let $\frac52t_1\le t'\le t_*-1$. We divide the points $(x,v)$ by the free path $x-sv$, $0\le s\le t'/2$, that leads backward from them. It does not matter whether a particle has really moved on this whole path. If the path does not meet the wall, then $|v|\le2\mathsf d/t'$. So the gas at these points has at most the mass $CP_1t_1^{-3}=CP_1m_0^2$, also the gas that has just collided. If the path meets the wall, then $f(t',x,v)$ is the sum of two terms. The first one is the gas that left the wall there and did not collide since then. The second one is the integral of the gain along the path from the wall to $x$, with a damping factor of at most one that comes from the loss. It is at most $\ang v^{1-p}\,\frac{\mathsf d}{|v|}\sup_{[t'/2,t']}\mathsf S$, and so it contributes at most the mass $Cm_0^2$. Hence for small $m_0$ the first terms have together at least the mass $\frac34m_0$. This gas was emitted after the time $t'/2$. The part of the emitted particles that need more than the time $r$ for a flight is at most $C\min\{1,r^{-4}\}$, and $\mathsf J\le Cm_0$ after the time $t_1$. So the part of this gas that was emitted before the time $t'-R$ has at most the mass $CR^{-3}m_0$. For a large constant $R$ and small $m_0$ this gives
\[
\int_{t'-R}^{t'}\int_{\partial\Omega}j\dd S\dd s\ge\tfrac12m_0 .
\]
Let $t=t'+1$. We consider chains of at most $N$ flights with $|v|\le2N\mathsf d$ on each of them. Along such a chain of the total length at most $R+1$ in time the integral of $\nu_f$ is at most $C(R)m_0$, because $\nu_f\le C\ang v\,\mathfrak n[f]$. So for small $m_0$ the product of the factors $e^{-\int\nu_f}$ of its flights is at least $\frac12$. By Lemma~\ref{h:lem:see}, with at most $N$ flights after an emission in $[t'-R,t']$, $j(t,y)\ge\frac1{2N}c(R+1)\cdot\frac12m_0$ for almost every $y$, because for each $n\le N$ the flux $j(t,y)$ is at least the part of it that arrives after exactly $n$ flights of this kind. Now let $3t_1\le t\le t_*$, let $x\in\Omega$ and $1\le|v|\le2$, and let $m_0$ be so small that $\frac12t_1\ge1+\mathsf d$. The free path backward from $(x,v)$ meets the wall after at most the time $\mathsf d$, and there we have just found a lower bound for $j$. In Duhamel's formula along this path we keep only the term that comes from the wall, and the integral of $\nu_f$ along the path is at most $Cm_0$. So $f(t,x,v)\ge cm_0$ for these $v$, and therefore $\nu_f(t,x,v)\ge cm_0\ang v$ for all $v$. This proves \eqref{h:eq:thin2} for $t\le t_*$.

\emph{Step 5. The norm for all times.} Let $t_*\ge3t_1$, and consider $y=\ang v^pf$ along a path after the time $3t_1$. By \eqref{h:eq:thin1} and \eqref{h:eq:thin2}
\[
y'=\ang v^pQ^+(f,f)-\nu_fy\le\ang v\bigl(C_0m_0^2-c_0m_0\,y\bigr).
\]
At the time $3t_1\le1/m_0$ we have $y\le P_0$ by Step 3, and after a contact with the wall $y\le C\mathsf J\le Cm_0$. Since $\ang v\ge1$, this gives \eqref{h:eq:thin3} for $t\le t_*$, with $P_0$ in place of $P_1$ and a larger $C_0$. In particular $\norm{f(t_*)}_p\le2P_0$ for small $m_0$. So the solution exists on $[0,t_*+\tau(2P_0)]$ with $\norm f_p\le P_1$, and Steps 1, 2 and 4 hold on this larger interval too. The length $\tau(2P_0)$ does not depend on $t_*$, and so the solution exists for all times.
\end{proof}

\section{Two solutions approach each other}\label{h:sec:twosol}

\subsection{A gas without collisions}
For $t\ge s$ let $V(t,s)$ be the solution operator of $\partial_tg+v\cdot\nabla_xg=0$ in $\Omega$ with diffuse reflection at the walls, from the time $s$ to the time $t$, for functions $g$ of any sign. It exists by the part on linear equations in the proof of Proposition~\ref{h:prop:local3}, for data with $\norm g_q<\infty$ and any $q>5$. It preserves the integral $\int_\Omega\int g\dd v\dd x$, and $|V(t,s)g|\le V(t,s)|g|$. By $j[g]$ we denote the flux at the wall.
\begin{proposition}\label{h:prop:free}
Let $q>5$. For all $s\in\R$, $t\ge0$ and all $g$ with $\norm g_q<\infty$ and $\int_\Omega\int g\dd v\dd x=0$
\begin{equation}\label{h:eq:free3}
\sup_{\partial\Omega}\bigl|j[V(s+t,s)g]\bigr|+\mathfrak n[V(s+t,s)g]+\int_\Omega\int|V(s+t,s)g|\dd v\dd x\le\frac C{(1+t)^3}\,\norm g_q .
\end{equation}
Without the condition on the integral the left side is at most $C\norm g_q$. As always, the bounds for the flux hold for almost every $t$. The constant $C$ depends only on $q$, $\Omega$ and the bounds for the walls.
\end{proposition}
\begin{proof}
We may assume that $s=0$ and $\norm g_q\le1$. Let $g(t)=V(t,0)g$ and
\[
M(t)=\int_\Omega\int|g(t)|\dd v\dd x .
\]
This function does not increase, and $M(0)\le C$.

\emph{Fluxes.} For $h\ge0$ the proof of Lemma~\ref{h:lem:flux3} without collisions gives
\begin{equation}\label{h:eq:jfree}
\sup_{\partial\Omega}j[V(t,a)h]\le C\Bigl(\frac{\norm h_q}{(1+t-a)^4}+\int_\Omega\int h\dd v\dd x\Bigr)\qquad(t\ge a).
\end{equation}
With $a=0$ and $h=|g|$ we see that the flux of $g(t)$ is bounded by $C$. Hence $\norm{g(t)}_q\le C$. Now let $a$ be a rational number with $\frac12t<a<\frac34t$, and let $h=|g(a)|$. Since $M(a)\le M(t/2)$, this gives
\begin{equation}\label{h:eq:jM}
\sup_{\partial\Omega}|j[g(t)]|\le C\Bigl(\frac1{(1+t)^4}+M(t/2)\Bigr).
\end{equation}

\emph{A lower bound.} For every $B\ge1$ there are $T_B\ge1$ and $c_B>0$ such that for all $a$ and all $h\ge0$ with $\mu=\int_\Omega\int h\dd v\dd x$ and $\norm h_q\le B\mu$
\begin{equation}\label{h:eq:doeblin}
V(t,a)h\ge c_B\,\mu\,\mathbf 1_{\{1\le|v|\le2\}}\qquad(t\ge a+T_B).
\end{equation}
This follows as in Step 4 of the proof of Proposition~\ref{h:prop:thin}, now without collisions. Let $a=0$. The flux is at most $CB\mu$ by \eqref{h:eq:jfree}. The particles that did not touch the wall before the time $t'$ have at most the mass $CB\mu t'^{-3}$, and those with the last contact before the time $t'-R$ have at most the mass $CB\mu R^{-3}$. So for large $R$ and $t'$, depending on $B$, at least the mass $\mu/2$ was emitted in $[t'-R,t']$. By Lemma~\ref{h:lem:see} the flux at the time $t'+1$ is at least $\frac1{2N}c(R+1)\mu$ at almost every point of the wall. This holds for almost every large $t'$, and \eqref{h:eq:doeblin} follows.

\emph{Decay of the mass.} Let $\beta=16^{-4}$. We claim that there are $C',T'\ge1$ and $c'\in(0,1)$ such that for $t\ge1$
\begin{equation}\label{h:eq:massstep}
M(t)\ge C't^{-3}\ \text{ and }\ M(t)\ge\beta M(t/4)\qquad\text{imply}\qquad M(t+T')\le(1-c')M(t).
\end{equation}
Let $g^\pm$ be the positive and the negative part of $g(t)$. Since the integral of $g(t)$ is zero, each of them has the mass $M(t)/2$. The gas that did not touch the wall in $[t/2,t]$ has $|v|\le2\mathsf d/t$ and $|g(t)|\le C$. So its mass is at most $Ct^{-3}$, and this is at most $M(t)/4$ if $C'$ is large. For all other gas \eqref{h:eq:jM} gives
\[
|g(t)|\le C\ang v^{-q}\sup_{[t/2,t]\times\partial\Omega}|j|\le C\ang v^{-q}\bigl(t^{-4}+M(t/4)\bigr)\le C(1+\beta^{-1})\ang v^{-q}M(t).
\]
So $g^+$ and $g^-$ both have a part with at least the mass $M(t)/4$ to which \eqref{h:eq:doeblin} applies, with a number $B$ that depends only on $\beta$. Hence both functions $V(t+T',t)g^\pm$ are at least $cM(t)$ for $1\le|v|\le2$. Since $|b-d|=b+d-2\min\{b,d\}$ for $b,d\ge0$, this proves \eqref{h:eq:massstep}.

Let $t\ge1$, and suppose that $M(16t)>\max\{\beta M(t),\,C'(4t)^{-3}\}$. For all $s\in[4t,16t]$ we have $M(s)\ge M(16t)\ge C's^{-3}$ and $M(s)\ge\beta M(t)\ge\beta M(s/4)$. So \eqref{h:eq:massstep} holds at all these times, and $M(16t)\le(1-c')^{k}M(t)$, where $k$ is the integer part of $12t/T'$. For $t\ge t_0$ with a constant $t_0$ this is less than $\beta M(t)$, a contradiction. Therefore
\[
M(16t)\le\max\bigl\{16^{-4}M(t),\,C't^{-3}\bigr\}\qquad(t\ge t_0),
\]
and so $t^3M(t)$ is bounded.

\emph{Conclusion.} By \eqref{h:eq:jM} the flux is at most $C(1+t)^{-3}$ too. The gas that did not touch the wall in $[t/2,t]$ contributes at most $C(1+t)^{-3}$ to $\mathfrak n[g(t)]$, and the other gas at most $C\sup_{[t/2,t]}\sup_{\partial\Omega}|j|$. The last claim follows from \eqref{h:eq:jfree} with $h=|g|$.
\end{proof}
The rate $t^{-3}$ is optimal for the density and for the integral in \eqref{h:eq:free3}, because very slow gas does not touch the wall for a long time. For example, let the ball with the center $x_0$ and the radius $r$ lie in $\Omega$, let $g=1$ for $|x-x_0|<r$ and $|v|<1$, and let a bounded negative part with $1<|v|<2$ balance the integral. Then $V(s+t,s)g=1$ for $|x-x_0|<\frac r2$ and $|v|<\frac r{2t}$, if $t\ge r$. In domains with a boundary of class $C^2$, for walls whose temperature is a continuous function of the position alone, and for more general reflection laws, convergence of the gas without collisions is known in $L^1$ with this rate, up to an arbitrarily small loss in the exponent, for data in a weighted space \cite[Corollary 3]{Ber1}, see also \cite{Ber0}. We gave a proof because our walls may change with time, and because we need bounds for the supremum of the flux.

\subsection{The difference of two solutions}
\begin{proposition}\label{h:prop:two3}
For every $A\ge1$ there are $m_1,\lambda,C>0$, depending only on $A$, $p$, $\Omega$ and the bounds for the walls, such that the following holds for $0<m_0\le m_1$. Let $f$ and $\tilde f$ be two solutions for $t\ge0$ with mass $m_0$ that satisfy
\begin{equation}\label{h:eq:regime}
\norm{f(t)}_p\le Am_0,\qquad\nu_f(t,x,v)\ge\frac{m_0}A\ang v\qquad\text{for all }t\ge0,\ \text{and the same for }\tilde f.
\end{equation}
Then $\norm{f(t)-\tilde f(t)}_p\le Ce^{-\lambda m_0t}\,\norm{f(0)-\tilde f(0)}_p$ for $t\ge0$.
\end{proposition}
\begin{proof}
In this proof constants may depend on $A$. Let $g=f/m_0$, $\tilde g=\tilde f/m_0$, $D=g-\tilde g$ and $\delta(t)=\norm{D(t)}_p\le2A$. Then
\begin{equation}\label{h:eq:Deq}
\partial_tD+v\cdot\nabla_xD=m_0\mathcal R,\qquad\mathcal R=Q^+(D,g+\tilde g)-\nu_gD-\tilde g\int|v-w|D(w)\dd w .
\end{equation}
We have $\norm{\mathcal R(t)}_{p-1}\le C\delta(t)$ by \eqref{h:eq:zhu3}, applied to $|D|/\delta+g+\tilde g$ if $\delta(t)>0$. The function $D$ satisfies the boundary condition with its own flux, and $D$ and $\mathcal R$ have the integral zero.

\emph{Flux and density.} Let $T\ge1$, $t\ge T+1$ and $\bar\delta=\sup_{[t-T-1,t]}\delta$. We choose a rational number $a\in[t-T-1,t-T]$. By Duhamel's formula \eqref{h:eq:duhbox}
\[
D(t)=V(t,a)D(a)+m_0\int_a^tV(t,s)\mathcal R(s)\dd s .
\]
Proposition~\ref{h:prop:free} with $q=p$ for the first term and with $q=p-1$ for the second one gives
\begin{equation}\label{h:eq:fast3}
\sup_{\partial\Omega}|j[D(t)]|+\mathfrak n[D(t)]\le\omega_1\bar\delta,\qquad\omega_1=C(T^{-3}+m_0),
\end{equation}
because $T\le t-a$ and $(1+s)^{-3}$ is integrable. At the wall this holds for almost every $t$: for each of the countably many starting times $a$ the formula \eqref{h:eq:duhbox} and the bound of Proposition~\ref{h:prop:free} for $V(t,a)D(a)$ hold outside of a null set of times $t$, and by Fubini's theorem for almost every $t$ the bound for $V(t,s)\mathcal R(s)$ holds for almost every $s$. So $\omega_1$ is as small as we like, if first $T$ is large and then $m_0$ is small.

\emph{The norm.} Now let $t\ge T+1+K/m_0$ and $\bar\delta=\sup_{[t-T-1-K/m_0,\,t]}\delta$ with a constant $K$. We follow a path that ends at the time $t$ backward until it meets the wall or until the time $t-K/m_0$. For $y=\ang v^p|D|$
\[
y'\le m_0\bigl(\ang v^pQ^+(|D|,g+\tilde g)+\ang v^p\tilde g\,\nu_{|D|}-\nu_gy\bigr).
\]
At the wall $y\le C|j[D]|\le C\omega_1\bar\delta$.

If $|v|\ge1$, then the path has at most the length $\mathsf d/|v|$ in time and starts at the wall, for small $m_0$. The bracket is at most $C\ang v\bar\delta$. So $y(t)\le C(\omega_1+m_0)\bar\delta$.

Let $|v|<1$. The integrals of $g+\tilde g$ over planes are at most $C$. So by \eqref{h:eq:carl}, for $\varkappa\in(0,1)$,
\[
Q^+(|D|,g+\tilde g)\le C\int\frac{|D(w)|}{|v-w|}\dd w\le C(\varkappa^{-1}\omega_1+\varkappa^2)\bar\delta,\qquad\nu_{|D|}\le C\omega_1\bar\delta .
\]
Since $\nu_g\ge1/A$, we get $y(t)\le\max\{C\omega_1,e^{-K/A}\}\bar\delta+C(\varkappa^{-1}\omega_1+\varkappa^2)\bar\delta$.

Choose $K$ large, $\varkappa$ small, $T$ large and then $m_0$ small. With $L=T+1+K/m_0$ we get $\delta(t)\le\frac12\sup_{[t-L,t]}\delta$ for all $t\ge L$. So the supremum of $\delta$ over $[nL,(n+1)L]$ is at most half of the one over $[(n-1)L,nL]$ for $n\ge1$. For small $m_0$ we have $L\le2K/m_0$.

\emph{The first period.} It remains to show that $\delta(t)\le C\delta(0)$ for $t\le L$. Let $\delta_*(t)=\sup_{[0,t]}\delta$. Duhamel's formula from the time zero and Proposition~\ref{h:prop:free} give $|j[D(t)]|\le C(\delta(0)+m_0\delta_*(t))$. We integrate along a path from the time zero or from its last contact with the wall. The bracket above is at most $C\ang v\delta_*$. For $|v|\ge1$ we use the length of the path as before. So
\[
\delta_*(t)\le C\Bigl(\delta(0)+m_0\,\delta_*(t)+m_0\int_0^t\delta_*(s)\dd s\Bigr).
\]
For small $m_0$ Gronwall's inequality gives $\delta_*(t)\le C\delta(0)e^{Cm_0t}$, and $m_0L\le2K$.
\end{proof}

\subsection{Proof of Theorem \ref{h:thm:main}}
\emph{(i)} Uniqueness is Proposition~\ref{h:prop:local3}(ii). The rest is Proposition~\ref{h:prop:thin}, if we shift the time.

Let $A$ be the larger one of $2C_0$ and $1/c_0$ with the constants in Proposition~\ref{h:prop:thin}. It does not depend on $P$. Let $m_*\le\min\{m_2(P),m_1,1/A\}$. We may assume that $\lambda\le c_0$ and $P_1\ge C_0$. Let
\[
t_3=3t_1+\frac1{c_0m_0}\log\frac{P_1}{C_0m_0}.
\]
By \eqref{h:eq:thin2} and \eqref{h:eq:thin3} every solution as in (i) satisfies \eqref{h:eq:regime} for $t\ge s+t_3$. We claim that any two solutions $f,\tilde f$ as in (i) that start at the time $s$ satisfy
\begin{equation}\label{h:eq:forget3}
\norm{f(t)-\tilde f(t)}_p\le C(P)\,e^{-\lambda m_0(t-s)}\qquad(t\ge s),
\end{equation}
where $C(P)$ depends only on $P$, $p$, $\Omega$ and the bounds for the walls. For $t\ge s+t_3$ the left side is at most $Cm_0e^{-\lambda m_0(t-s-t_3)}$ by Proposition~\ref{h:prop:two3}, and
\[
m_0e^{\lambda m_0t_3}\le m_0e^{3\lambda m_0t_1}\,\frac{P_1}{C_0m_0}\le CP_1,
\]
since $\lambda\le c_0$ and $m_0t_1\le1$. For $s+3t_1\le t\le s+t_3$ the first term in \eqref{h:eq:thin3} is not larger than the second one, and for $t\le s+3t_1$ the norms are at most $P_1$. This proves \eqref{h:eq:forget3}.

\emph{(ii) and (iii)} For $\ell\ge1$ let $f_\ell$ be the solution that starts at the time $-\ell$ with a fixed function of mass $m_0$ whose norm is at most one. We can take a constant times $m_0\ang v^{-p}$ if $m_*$ is small. For $\ell'>\ell$ and large $\ell'-\ell$ we have $\norm{f_{\ell'}(-\ell)}_p\le Am_0\le1\le P$. So \eqref{h:eq:forget3} with $s=-\ell$ gives $\norm{f_\ell(t)-f_{\ell'}(t)}_p\le C(P)e^{-\lambda m_0(t+\ell)}$. If $\ell'-\ell$ is not large, we compare both functions with a third one that starts much earlier. Hence $f_\ell(t)$ converges in $\norm\cdot_p$, uniformly for $t$ in compact sets, and by Proposition~\ref{h:prop:local3}(ii) the fluxes converge in the essential supremum over compact time intervals. The limit is a function $F(t)$ with mass $m_0$ and $\norm{F(t)}_p\le Am_0$. So $A$ is the constant $C_0$ in the theorem. The collision terms converge in the norm $\norm\cdot_{p-1}$. So we can pass to the limit in the integrated equation along almost every path and in the boundary condition, and $F$ is a solution on $\R$. Every solution as in (i) satisfies \eqref{h:eq:forget3} with $\tilde f=F$. This is (iii). If $\tilde F$ is another solution on $\R$ with mass $m_0$ and $\norm{\tilde F(t)}_p\le P$ for all $t$, then \eqref{h:eq:forget3} holds for $F$, $\tilde F$ and all $s\le t$ with the same constant. Let $s\to-\infty$. So $\tilde F=F$.

\emph{(iv)} If the walls have the period $T$, then $F(\cdot+T)$ is a solution as in (ii) for the same walls, and so it is equal to $F$. If the walls do not change with time, this holds for every $T$. A steady state with mass $m_0$ and norm at most $P$ is a solution as in (ii).\hfill\qed

\begin{remark}[The order of the exponent]\label{h:rem:order}
The exponent $\lambda m_0$ in part (iii) has the right order in $m_0$, since very slow particles do not reach the wall for a long time, and until then only collisions remove them. Let the ball with the center $x_0$ and the radius $2r\le1$ be contained in $\Omega$, and let $f(0)$ have the mass $m_0$ and at most the norm $P$, with $f(0,x,v)=\frac12P$ for $|x-x_0|<2r$ and $|v|<r$. Such data exist if $r$ is small, depending on $p$, $m_0$ and $P$. Let $|x-x_0|<r$, $|v|<r$ and $t|v|<r$. Then the path $x-sv$, $0\le s\le t$, does not leave the ball, and $\nu_f\le C\,\mathfrak n[f]$ along it. By Step 3 of the proof of Proposition~\ref{h:prop:thin} and \eqref{h:eq:thin1} the integral of $\mathfrak n[f]$ over $[0,t]$ is at most $C(P+m_0t)$. Hence
\[
\norm{f(t)}_p\ge\tfrac12P\,e^{-C(P+m_0t)}\qquad\text{for all }t\ge0 .
\]
Since $\norm F_p\le C_0m_0$, the time after which $f$ has the size of $F$ is at least $\frac c{m_0}\log\frac1{m_0}$ for small $m_0$. If (iii) holds with $\lambda'$ in place of $\lambda$ and with a constant that does not depend on $m_0$, then $\frac12Pe^{-C(P+\tau)}-C_0m_0\le C(P)e^{-\lambda'\tau}$ for $\tau=m_0t$. We let first $m_0\to0$ and then $\tau\to\infty$. This gives $\lambda'\le C$.
\end{remark}

\subsection{The first order in the mass}
\begin{proposition}\label{h:prop:limit}
There is exactly one solution $G_*$ on $\R$ of the collisionless equation $\partial_tG+v\cdot\nabla_xG=0$ in $\Omega$ with diffuse reflection at the walls that has mass one and $\sup_{t}\norm{G_*(t)}_p<\infty$. The solution $F$ in Theorem~\ref{h:thm:main} satisfies for all $t$ and almost all $(x,v)$
\begin{equation}\label{h:eq:first}
\bigl|F(t,x,v)-m_0G_*(t,x,v)\bigr|\le Cm_0^2\Bigl(1+\frac1{|v|}\Bigr)\ang v^{-p}.
\end{equation}
So all moments of $F/m_0$ up to the order three converge to those of $G_*$ with an error of at most $Cm_0$, uniformly in $t$ and $x$.
\end{proposition}
\begin{proof}
Let $g_\ell(t)=V(t,-\ell)G(0)$ with integers $\ell\ge1$, where $G(0)$ is the multiple of $\ang v^{-p}$ with mass one. By Proposition~\ref{h:prop:free} the fluxes are bounded, and so $\norm{g_\ell(t)}_p\le C$. For $\ell'>\ell$ the difference $g_\ell(t)-g_{\ell'}(t)=V(t,-\ell)(G(0)-g_{\ell'}(-\ell))$ has the integral zero. So its flux at the wall is at most $C(1+t+\ell)^{-3}$, and the fluxes of $g_\ell$ converge in the essential supremum over compact time intervals. Let $v\ne0$. For large $\ell$ the free path that ends at $(t,x,v)$ has met the wall after the time $-\ell$, and $g_\ell(t,x,v)$ is $\mathcal W$ times the flux at the last contact. So $g_\ell(t,x,v)$ converges to a function $G_*(t,x,v)$. By dominated convergence $G_*$ has mass one. The same argument for the gas that arrives at the wall, along the paths from wall to wall, shows that its flux at the wall is the limit of the fluxes. So it is a solution with the claimed properties. Let $\tilde G$ be another one. Its difference from $G_*$ has the integral zero. By Proposition~\ref{h:prop:free} from the time $t-T$ to the time $t$ the integral of $|G_*(t)-\tilde G(t)|$ over $\Omega\times\R^3$ is at most $C(1+T)^{-3}\sup_s\norm{G_*(s)-\tilde G(s)}_p$ for every $T>0$. So $\tilde G=G_*$.

Now let $g=F/m_0$ and $D=g-G_*$. The norms $\norm g_p$ and $\norm D_p$ are at most $C$, and the integrals of $D$ and $Q(g,g)$ are zero. By Duhamel's formula \eqref{h:eq:duhbox}
\[
D(t)=V(t,a)D(a)+m_0\int_a^tV(t,s)Q(g,g)(s)\dd s\qquad(a<t).
\]
We take the integers $a=-1,-2,\dots$ as starting times. By Proposition~\ref{h:prop:free} with $q=p$ and $q=p-1$ the flux of $D$ is at most $C\bigl((1+t-a)^{-3}+m_0\bigr)$ for almost every $t>a$, and one null set of times is enough for all these $a$. Let $a\to-\infty$. So the flux is at most $Cm_0$. A path that ends at $(t,x,v)$ left the wall at most the time $\mathsf d/|v|$ earlier. Hence
\[
|D(t,x,v)|\le Cm_0\ang v^{-p}+Cm_0\ang v^{1-p}\,\frac{\mathsf d}{|v|}.
\]
This is \eqref{h:eq:first}, and since $p>6$, the integral of $\ang v^{3-p}(1+|v|^{-1})$ is finite.
\end{proof}

For walls at rest whose temperature does not depend on the time $G_*$ is known explicitly for every measurable function $\theta(y)$ between two positive numbers, see Sone \cite[Section 2.5]{Sone}. So we know the steady state in the first order. For a unit vector $e$ let $y_{\mathrm b}(x,e)$ be the point where the path $x-se$, $s>0$, meets the wall, and let $\dd e$ be the surface measure on $\Sph$.
\begin{corollary}[Walls at rest]\label{h:cor:rest}
Let $U=0$, and let the temperature $\theta=\theta(y)$ not depend on the time. Then
\begin{equation}\label{h:eq:Gstar}
G_*(x,v)=j_*\,\mathcal W(y_{\mathrm b}(x,v),v),\qquad\frac1{j_*}=\frac1{\sqrt{8\pi}}\int_\Omega\int_{\Sph}\theta(y_{\mathrm b}(x,e))^{-1/2}\dd e\dd x ,
\end{equation}
and the steady state $F$ satisfies, with errors of at most $Cm_0^2$ that are uniform in $x\in\Omega$,
\[
\int vF\dd v=O(m_0^2),\qquad\int\frac{|v|^2}2vF\dd v=\frac{2m_0j_*}\pi\int_{\Sph}\theta(y_{\mathrm b}(x,e))\,e\dd e+O(m_0^2).
\]
At almost every point $y$ of the wall the heat that the wall gives to the gas, per unit of area and time, is
\begin{equation}\label{h:eq:heat}
2m_0j_*\Bigl[\theta(y)-\frac1\pi\int_{\{e\cdot n(y)>0\}}(e\cdot n(y))\,\theta(y_{\mathrm b}(y,e))\dd e\Bigr]+O(m_0^2),
\end{equation}
again with a uniform error.
\end{corollary}
\begin{proof}
For $U=0$ and a unit vector $e$ the integrals of $\rho^2$, $\rho^3$ and $\frac12\rho^5$ times $\mathcal W(y,\rho e)$ over $\rho>0$ are $(8\pi\theta)^{-1/2}$, $1/\pi$ and $2\theta/\pi$. \emph{The second one does not depend on the temperature.} So the flux of the function $\mathcal W(y_{\mathrm b}(x,v),v)$ at a point $y$ of the wall is $\frac1\pi\int_{\{e\cdot n(y)>0\}}e\cdot n(y)\dd e=1$. Therefore the function in \eqref{h:eq:Gstar} is a steady solution without collisions, and its mass is one. By Proposition~\ref{h:prop:limit} it is $G_*$. The integral of $vG_*$ is $\frac{j_*}\pi\int_{\Sph}e\dd e=0$, and the other formulas follow in the same way from \eqref{h:eq:first}. At the wall \eqref{h:eq:first} holds for the gas that arrives, by the same proof, because this gas is also at the end of a free flight. The emitted gas is known from the flux and carries the energy $2\theta(y)$ per particle. This gives \eqref{h:eq:heat}. Since $G_*\ge c$ for $1\le|v|\le2$, the density of $F$ is at least $cm_0$ for small $m_0$. So the mean velocity of the gas is at most $Cm_0$.
\end{proof}
So in the first order the temperature of the wall causes no flow of mass, and the walls exchange heat in the same way as black bodies exchange radiation, with $\theta$ in place of the fourth power of the temperature. The leading term in \eqref{h:eq:heat} is zero at almost every point only if $\theta$ is constant almost everywhere. Indeed, the last term in the bracket is $\mathsf K\theta$ with a symmetric Markov operator $\mathsf K$ on $L^2(\partial\Omega)$, and by \eqref{h:eq:chain} the sum $\mathsf K+\dots+\mathsf K^N$ has a positive kernel.

\part{A gas cloud in empty space}\label{part:space}

\section{The problem and the results}\label{c:sec:intro}

The notation of this part is its own. There are no walls, and the gas has finite mass, except in Theorem~\ref{c:thm:haff}. A gas that expands into empty space becomes thin, and one expects that its collisions become rare. Does it become free, that is, does it finally move as if there were no collisions? For clouds in $\R^3$ that are small in a suitable sense this is true \cite{ISh,BGGL}. We study a gas whose state depends on one space variable $x$, while the velocities $v=(v_1,v_2,v_3)$ have three components. This is a plane layer of gas in empty space. It can expand in one direction only. In free flight the density of a typical cloud decreases only like $1/t$, and the integral of $1/t$ diverges. This is the critical case. For the hard-sphere Boltzmann equation
\begin{equation}\label{c:eq:B0}
\partial_tf+v_1\partial_xf=Q(f,f),\qquad f=f(t,x,v)\ge0,\quad x\in\R,\ v\in\R^3 ,
\end{equation}
we prove that the answer is no. Mass and energy of the layer, per unit area, are finite, and nothing is assumed to be small. The precise setting is in Section~\ref{c:sec:cloud}, where $v_\perp=(v_2,v_3)$.
\begin{itemize}
\item \textbf{A cubic estimate for all time.} The integral of $|v-w|^3f(t,x,v)f(t,x,w)$ over all velocities, all $x$ and all $t>0$ is at most $64e^{8m}E$, where $m$ is the mass and $E$ the energy (Theorem~\ref{c:thm:cubic}). So fast collisions are rare. This is our main tool.
\item \textbf{The gas never becomes free.} In every solution with positive mass the integral of the collision frequency along almost every free path is infinite, from every starting time on. So a particle that is in the gas at a given time collides again with probability one, and it collides infinitely often (Remark~\ref{c:rem:cloudtagged}). The total number of collisions is infinite, and $f(t,x+tv_1,v)$ does not converge in $L^1$ as $t\to\infty$ (Theorem~\ref{c:thm:cloud}(i)).
\item \textbf{It cools to temperature zero.} The thermal energy tends to zero, in the mean over the time intervals $[t,2t]$ (Theorem~\ref{c:thm:cloud}(ii)). For data with a finite logarithmic moment in $x$ we also have a rate: if in the thermal energy $|v-w|^2$ is replaced by $\min\{|v-w|^2,1\}$, then its logarithmic mean over $[1,T]$ is at most of the order $(\log T)^{-2/5}$ (Proposition~\ref{c:prop:rate}). For the thermal energy itself no prescribed rate holds for all these data, however slow it is (Remark~\ref{c:rem:norate}).
\item \textbf{All heat becomes motion.} The distribution of $v$ converges, no energy is lost to large velocities, and $x/t-v_1$ tends to zero in probability with respect to $f(t)/m$ (Theorem~\ref{c:thm:cloud}(iii)). If the solution is even in $v_\perp$ at all times, then the mean of $|v_\perp|^2$ with respect to $f(t)/m$ tends to zero, the thermal energy tends to zero without a mean in time, and in the limit the whole energy is the energy of the expansion (Theorem~\ref{c:thm:cloud}(iv)). In free flight the orthogonal velocities would never change.
\item \textbf{Few collisions.} For bounded data with velocity decay of order larger than six, finite energy and a finite logarithmic moment in $x$ there is a solution for all time, it is unique among the solutions that are locally bounded in time in the weighted norm of the data, and the number of collisions up to the time $T$ is at most $C\log(2+T)$ (Proposition~\ref{c:prop:exist}).
\item \textbf{Exact rates for the linear profile.} We consider the solutions $f=\frac1tG(\log t,v-\frac xte_1)$, whose mean velocity is $x/t$ and whose density does not depend on $x$. They have infinite mass. Then the mean temperature of the two orthogonal directions is of the order $(\log t)^{-2}$ and the one in the direction of the expansion of the order $(\log t)^{-3}$. The mean number of collisions of a particle up to the time $t$ is of the order $\log\log t$, and a tagged particle almost surely does not fly freely forever. All three rates hold as upper and lower bounds (Theorem~\ref{c:thm:haff} and Remark~\ref{c:rem:tagged}).
\end{itemize}

\subsection{Fast collisions are rare, slow collisions decide}\label{c:sub:fast}
For certain bounded kernels $B$ the estimate
\[
\int_0^\infty\!\int B\,|v-w|^2f(t,x,v)f(t,x,w)\dd v\dd w\dd x\dd t<\infty
\]
for solutions of finite mass and energy on the line is due to Cercignani \cite{Cer92,Cer05}. Wynter considers kernels that are bounded above by a decaying function of the relative velocity, vanish for $|v-w|\le R_0$ and satisfy a condition on the angles. For them \cite[Lemma 5.1]{Wyn} states the estimate for classical solutions, and \cite[Lemma 5.2]{Wyn} proves it for a class of solutions of low regularity that is defined there. If the kernel depends on the angle, then $B$ stands for its integral over the directions. Under similar conditions Biryuk, Craig and Panferov \cite{BCP} used such estimates on bounded time intervals for solutions that are periodic in $x$. Theorem~\ref{c:thm:cubic} is this estimate for the kernel of hard spheres, $B=|v-w|$. We are not aware of an earlier proof of it. For a gas between two walls and bounded time intervals Proposition~\ref{prop:cubic} is a similar estimate, with the same weight.

If the kernel vanishes for $|v-w|\le R_0$, then such an estimate bounds the total number of collisions for all time, and the gas becomes free as $t\to\infty$. For kernels that depend only on $|v-w|$ see Remark~\ref{c:rem:kernel}. Under the conditions on the kernel in \cite{Wyn} and for data with an additional bound in $W^{1,1}$ Wynter also proved that the density tends to zero uniformly in $x$. So a cut of the slow collisions changes the behavior for large times completely. Beale \cite{Beale} proved that solutions of the Broadwell model with finite mass become free in one space dimension, without any smallness. There the relative velocities take finitely many values. For hard spheres the relative velocities at the same point tend to zero in the mean over the gas and over time, but the total number of collisions is infinite.

\subsection{Other earlier work}\label{c:sub:earlier}
\emph{Large data in one space dimension.} For hard spheres Zhu \cite[Theorem 1.1]{Zhu} proved a bound on every finite time interval, for data of any size with velocity decay of order larger than six and finite entropy relative to a Maxwellian. Global existence is stated there as a consequence, with a sketch of the proof \cite[Corollary 1.2]{Zhu}. Our bound for the number of collisions follows the method of that paper. In \cite{R1} it is shown that on the circle such solutions converge to equilibrium exponentially fast. On the line a gas of finite mass has no equilibrium. We are not aware of an earlier result on its behavior for large times without a cut of the kernel.

\emph{Expansion into the vacuum.} Illner and Shinbrot \cite{ISh} constructed global solutions for small data in $\R^3$, which become free. Bardos, Gamba, Golse and Levermore \cite{BGGL} proved scattering for data near global Maxwellians that are small in a suitable sense.

\emph{Homoenergetic solutions.} The linear profile is a homoenergetic solution. Cercignani \cite{Cer89} proved an existence theorem for homoenergetic affine flows. James, Nota and Vel\'azquez \cite{JNV1,JNV2,JNV3} studied their behavior for large times, and Kepka \cite{Kepka} and Liu, Peng and Zou \cite{LPZ} continued this work. The results in \cite[Section 5]{Kepka} contain hard spheres for certain shear flows, but not the planar expansion. The planar expansion and its reduction to an equation in $\log t$ are in \cite[Section 5.2.1]{JNV1}, under the name of planar shear with $K=0$. James, Nota and Vel\'azquez constructed self-similar solutions for it if the kernel has the homogeneity $\gamma=0$ and the collisions are strong enough, and they gave a formal expansion if $\gamma<0$. For this flow the tables of results in \cite{JNV1,JNV2} do not contain the case $\gamma>0$, and hard spheres have $\gamma=1$. In \cite{JNV3} they describe flows in which the shear is much stronger than the collisions, but each particle still collides infinitely often. They derive this formally for a model problem and suggest to prove it, also for the Boltzmann equation. Theorem~\ref{c:thm:haff} proves this effect for a different flow, the planar expansion of hard spheres.

\emph{Haff's law.} Haff \cite{Haff} found the decay $t^{-2}$ of the temperature of a homogeneous gas with inelastic collisions, and Mischler and Mouhot \cite{MM06} proved it. Here the collisions are elastic, and the law appears with $\log t$ in place of $t$.

\subsection{Idea of the proof}\label{c:sub:idea}
\emph{The cubic estimate.} Bony's functional \cite{Bony}, which goes back to an idea of Tartar \cite{Tar}, bounds $\int_0^\infty\int(v_1-w_1)^2f(v)f(w)\dd v\dd w\dd x\dd t$. It does not see the orthogonal components of the relative velocity, and it has one power less than we need. We use two other facts. First, a collision distributes the relative velocity uniformly over all directions. So orthogonal velocities are turned into velocities in the direction of the expansion, and the integral of a convex function $h(v_1)$ grows, up to a loss from pairs whose relative velocity has a large component in the direction $e_1$. Second, this loss is compensated by transport. We multiply $h(v_1)f$ by $e^{-8M(t,x)}$, where $M(t,x)$ is the mass to the right of $x$. A particle that moves to the right faster than the gas around it does in the mean overtakes mass, so its weight increases. If $h$ does not decrease, then for each pair of particles this gain from the transport is at least twice what the collisions of the pair can take away, in the mean over the directions of the collision. With $h(v_1)=v_1^2$ for $v_1>0$ and its mirror image this gives the estimate. The weight depends on $t$ and $x$ only, and so it does not disturb the collisions.

\emph{Large times.} If the density decreases like $1/t$, the cubic estimate is an integral with respect to $\mathrm dt/t$ of a mean value of $|v-w|^3$, and $\mathrm dt/t$ has infinite mass. So the relative velocities at the same point tend to zero in the mean. The estimate also controls the change of every average of a function of $v$ with bounded second derivatives. This gives the limit distribution, and no energy is lost.

Suppose now that a part of the gas with positive mass flies freely after some time. Then the orthogonal velocities of this part near $x=ty$ have a limit distribution, along a sequence of times and for almost every $y$, and this distribution has a density. For a set of $y$ of positive measure it is not zero. So it is not concentrated at one point, and the relative velocities at the same point do not tend to zero. This is a contradiction.

\emph{The linear profile.} In the frame that moves with the gas the expansion lowers $|w_1|$ and does not change $w_\perp$. For the upper bound we show that the fourth moment is soon comparable with the square of the energy $E$. Then, in a time of the order $E^{-1/2}$ on the scale of $\log t$, the collisions bring altogether a fixed fraction of the energy into the direction $e_1$, where the expansion takes it away. For the lower bound we use the first moment of $|w_\perp|$. The expansion does not change it, and a collision lowers it by at most a constant times the smaller one of the two orthogonal velocities.

\subsection{What we do not prove}\label{c:sub:limits}
We expect that at fixed $x/t$ the temperature of a general cloud also decays like $(\log t)^{-2}$. Proposition~\ref{c:prop:rate} gives only a slower rate, in the mean, for the whole cloud, and with $\min\{|v-w|^2,1\}$ in place of $|v-w|^2$. Without the symmetry in Theorem~\ref{c:thm:cloud}(iv) we control the thermal energy only in the mean over $[t,2t]$, and we do not know whether the limit distribution of $v_\perp$ for given $v_1$ is concentrated at one point.

\section{Setting and exact statements}\label{c:sec:cloud}

We consider the hard-sphere Boltzmann equation
\begin{equation}\label{c:eq:Bl}
\partial_tf+v_1\partial_xf=Q(f,f),\qquad f=f(t,x,v)\ge0,\quad x\in\R,\ v\in\R^3 ,
\end{equation}
\begin{gather*}
Q(f,f)=\int_{\R^3\times\Sph}|v-w|\,(f'f'_*-ff_*)\dd w\dd\sigma,\\
v'=V+\tfrac12|u|\sigma,\quad w'=V-\tfrac12|u|\sigma,\quad V=\tfrac{v+w}2,\quad u=v-w,
\end{gather*}
where $\dd\sigma$ is the uniform probability measure on $\Sph$, and $f_*=f(t,x,w)$, $f'=f(t,x,v')$, $f'_*=f(t,x,w')$. Let $\ang v=(1+|v|^2)^{1/2}$, and let $\nu_f(t,x,v)=\int|v-w|f(t,x,w)\dd w$ be the collision frequency. We write $V_1,u_1$ for the first components, and $\int\!ff_*$ for integrals over $v$ and $w$ at the same $(t,x)$.

\begin{definition}\label{c:def:sol}
A \emph{solution} is a function $f\ge0$ in $C([0,\infty);L^1(\R\times\R^3))$ with positive mass $m=\int f(0)\dd v\dd x$ that satisfies \eqref{c:eq:Bl} along almost every characteristic in integrated form, such that $\int|v|^2f(t)\dd v\dd x\le E$ for all $t$ with a finite number $E$, and such that for every $T$
\begin{equation}\label{c:eq:S3}
\int_0^T\!\int|u|(1+|v|+|w|)\,ff_*\dd v\dd w\dd x\dd t<\infty .
\end{equation}
A solution on $[0,T]$ has these properties on this time interval.
\end{definition}
We always use the representative of $f$ that is absolutely continuous along characteristics on bounded time intervals. Statements along characteristics hold for almost every $(x,v)$, with one exceptional set for all times. In a collision $|v'|+|w'|\le2(|v|+|w|)$. So by \eqref{c:eq:S3} the integral of $(1+|v|)|Q(f,f)|$ over $[0,T]\times\R\times\R^3$ is finite, and we may test the equation with functions $\varphi(v)$ such that $|\varphi|\le C(1+|v|)$. For almost every $t$, and in integrated form for all times,
\begin{equation}\label{c:eq:test}
\frac{\mathrm d}{\mathrm dt}\int\varphi f\dd v\dd x=\frac12\int|u|\,ff_*\Bigl(\int\Delta\varphi\dd\sigma\Bigr)\dd v\dd w\dd x,\qquad\Delta\varphi=\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w).
\end{equation}
In particular mass and momentum are conserved. No smallness, no entropy and no bound on the density is assumed. By Lemma~\ref{c:lem:avg} below the energy is constant, so one can take $E=\int|v|^2f(0)\dd v\dd x$.

\begin{proposition}[Existence]\label{c:prop:exist}
Let $p>6$, and let $f_0\ge0$ have positive mass, $\ang v^pf_0\in L^\infty$ and $\int(1+|v|^2+\log(1+|x|))f_0\dd v\dd x<\infty$. Then \eqref{c:eq:Bl} has exactly one solution with datum $f_0$ for which $\ang v^pf$ is bounded on bounded time intervals. If $f_0$ is even in $v_\perp=(v_2,v_3)$, so is $f(t)$. There is $C$, depending on $f_0$, with
\begin{equation}\label{c:eq:logT}
\int_0^T\!\int|u|\,ff_*\dd v\dd w\dd x\dd t\le C\log(2+T)\qquad\text{for all }T>0 .
\end{equation}
\end{proposition}
Zhu bounds solutions on the line for data with $\ang v^pf_0\in L^\infty$ and finite entropy relative to a fixed Maxwellian \cite[Theorem 1.1]{Zhu}, and states global existence for them, with a sketch of the proof \cite[Corollary 1.2]{Zhu}. This excludes data of finite mass, because the Maxwellian has infinite mass on the line.

Our main tool is a new estimate for all time.

\begin{theorem}[Cubic estimate]\label{c:thm:cubic}
Every solution satisfies
\[
\int_0^\infty\!\int|v-w|^3ff_*\dd v\dd w\dd x\dd t\le64\,e^{8m}E .
\]
\end{theorem}
So for every $r>0$ the number of collisions with a relative velocity of at least $r$ is finite. Per unit of area it is at most $64e^{8m}E/r^2$. Here a collision counts for both particles. The estimate also controls the averages of smooth functions of $v$.

\begin{theorem}\label{c:thm:cloud}
Let $f$ be a solution.
\begin{itemize}
\item[(i)] \emph{The gas never stops colliding.} For every $s\ge0$ and almost every $(x,v)\in\R\times\R^3$
\begin{equation}\label{c:eq:nofree}
\int_s^\infty\nu_f\bigl(r,x+(r-s)v_1,v\bigr)\dd r=\infty .
\end{equation}
Moreover $\int_0^\infty\int|u|ff_*\dd v\dd w\dd x\dd t=\infty$, and $f(t,x+tv_1,v)$ does not converge in $L^1(\R\times\R^3)$ as $t\to\infty$.
\item[(ii)] \emph{It cools to temperature zero.} Let $\rho(t,x)=\int f\dd v$ and
\[
\mathcal T(t)=\int_{\{\rho>0\}}\frac1{\rho}\int|u|^2\,ff_*\dd v\dd w\dd x .
\]
Then $\int_t^{2t}\mathcal T(s)\frac{\mathrm ds}s\to0$ as $t\to\infty$.
\item[(iii)] \emph{The distribution of the velocities has a limit, and no energy is lost.} The integral of $|v|^2f(t)$ over $x$ and $v$ does not depend on $t$. There is a measure $\mu_\infty$ on $\R^3$ with
\[
\int\varphi(v)f(t,x,v)\dd v\dd x\to\int\varphi\dd\mu_\infty\qquad(t\to\infty)
\]
for every continuous $\varphi$ with $|\varphi|\le C(1+|v|^2)$. The joint distribution of $(x/t,v)$ under $f(t)$ converges weakly to the one of $(v_1,v)$ under $\mu_\infty$.
\item[(iv)] \emph{All heat becomes motion.} If $f(t,x,v_1,v_\perp)=f(t,x,v_1,-v_\perp)$ for all $t$, then $\mu_\infty$ is concentrated on the axis $\{v_\perp=0\}$, the whole energy is $\int v_1^2\dd\mu_\infty$, and $\mathcal T(t)\to0$ as $t\to\infty$, without a mean in time.
\end{itemize}
\end{theorem}
A particle that starts at the time $s$ at $x$ with velocity $v$ has no collision until the time $t$ with the probability $\exp(-\int_s^t\nu_f(r,x+(r-s)v_1,v)\dd r)$. So \eqref{c:eq:nofree} says: for each starting time $s$ almost every particle that is in the gas at this time collides again, with probability one. We can use \eqref{c:eq:nofree} for all integers $s$ together. So along almost every free path the integral of the collision frequency is infinite from every starting time on. Remark~\ref{c:rem:cloudtagged} says it for the whole path of a particle.

Where $\rho>0$ let $\bar v(t,x)$ be the mean velocity and $\theta(t,x)$ the temperature, that is, $3\rho\theta=\int|v-\bar v|^2f\dd v$. Then $\int|u|^2ff_*\dd v\dd w=6\rho^2\theta$. So $\mathcal T=2\int|v-\bar v|^2f\dd v\dd x$ is twice the thermal part of the energy $\int|v|^2f\dd v\dd x$.

\begin{proposition}[A rate for every cloud]\label{c:prop:rate}
Let $f$ be a solution with $\int\log(1+|x|)f(0)\dd v\dd x<\infty$, and let $\mathcal T_{\mathrm{cut}}$ be defined as $\mathcal T$, but with $\min\{|u|^2,1\}$ in place of $|u|^2$. (Only this mean value is changed, not the collisions.) There is $C$, depending only on $m$, $E$ and this integral, with
\[
\frac1{\log T}\int_1^T\mathcal T_{\mathrm{cut}}(t)\,\frac{\mathrm dt}t\le C(\log T)^{-2/5}\qquad\text{for all }T\ge e .
\]
\end{proposition}
\begin{remark}[No rate without the cut-off]\label{c:rem:norate}
For $\mathcal T$ itself there is no such rate, not even with a constant that depends on the datum, and not even for bounded data with velocity decay of any order. Let $V_n=e^n$, $L_n=\exp(V_n^2)$ and $m_n=n^{-2}V_n^{-2}$, let $g_n$ be probability densities on $\R^3$ that are uniformly bounded, even in $v_\perp$ and supported in the unit balls around $\pm V_ne_2$, and let
\[
f_0(x,v)=\sum_{n\ge1}\frac{m_n}{L_n}\mathbf 1_{\{0<x<L_n\}}\,g_n(v).
\]
Mass, energy and $\int\log(1+|x|)f_0$ are finite, since $\log L_n=V_n^2$, and $\ang v^pf_0$ is bounded for every $p$. Let $f$ be the solution of Proposition~\ref{c:prop:exist}. For $|v|\le V_n+1$ and $t\le T_n:=L_n^{1/2}$ the mean of $\int_0^t\nu_f(s,z+sv_1,v)\dd s$ over $0<z<L_n$ is at most $\frac t{L_n}(m|v|+(mE)^{1/2})$, and this tends to zero as $n\to\infty$. So by Jensen's inequality, for large $n$ at least one half of the $n$-th packet has had no collision up to the time $T_n$. Since $f$ is even in $v_\perp$, we get $\mathcal T(t)\ge2\int|v_\perp|^2f(t)\dd v\dd x\ge\frac c{n^2}$ for $t\le T_n$ (see the proof of Theorem~\ref{c:thm:cloud}(iv)). As $\log T_n=\frac12e^{2n}$, the mean of $\mathcal T$ over $[1,T_n]$ with respect to $\dd t/t$ is at least $c(\log\log T_n)^{-2}$. The same data with other numbers $V_n$ exclude every prescribed rate. Let $\omega(T)\to0$ as $T\to\infty$. Choose $V_n\ge e^n$ so large that $\omega(T_n)\le n^{-4}$ for $T_n=\exp(V_n^2/2)$. Then the mean of $\mathcal T$ over $[1,T_n]$ is still at least $\frac c{n^2}$, and so it is not bounded by a constant times $\omega(T_n)$.
\end{remark}
For $\mathcal T_{\mathrm{cut}}$ we expect a faster rate, see Theorem~\ref{c:thm:haff}, but not the one of that theorem for the whole cloud at once. Near the edge the density is small, and there the gas should cool later.

\emph{Comparison.} Free flight alone does not do this. For $Q=0$ and a cloud that occupies a bounded interval in $x$ at the beginning the spread of $v_1$ at a given $x$ is at most of the order $1/t$, but the distribution of $v_\perp$ in the whole cloud does not change at all. The spread of $v_\perp$ at a given $x$ can change, because particles with different $v_1$ separate. But in the mean over the cloud it does not tend to zero. To see this, choose a particle at random. At the time zero it has the position $X_0$ and the velocity $V$ with the distribution $f(0)/m$, and at the time $t$ it is at $X_t=X_0+tV_1$. This is a function of $X_0$ and $V_1$. So for the variances of $V_\perp$ under these conditions we have
\[
\mathbb E\,\mathrm{Var}(V_\perp\,|\,X_t)\ge\mathbb E\,\mathrm{Var}(V_\perp\,|\,X_0,V_1)>0\qquad\text{for all }t\ge0,
\]
because for given $X_0$ and $V_1$ the distribution of $V_\perp$ has a density. So in these directions the gas cools to zero only by collisions, and by Theorem~\ref{c:thm:cloud}(i) there are infinitely many of them. Let now a gas fly freely in two or three directions, and let it occupy a bounded region at the beginning, with a bounded function $f(0)$ that decays fast enough in $v$. Then its density is at most of the order $t^{-2}$ or $t^{-3}$, and collisions are expected to stop. For thin clouds in $\R^3$ this is known \cite{ISh,BGGL}. In one space dimension the density of such a cloud decreases only like $1/t$ in free flight. The integral of $1/t$ diverges, and this is the critical case. The Broadwell model, a gas with six velocities, is different: its solutions of finite mass become free even in one space dimension \cite{Beale}.

The linear profile, with the mean velocity $x/t$, shows the rates. We write $e_1=(1,0,0)$, $w_\perp=(w_2,w_3)$ and $G_*=G(\tau,w_*)$. A mild solution of \eqref{c:eq:homo} satisfies this equation in integrated form along the curves $\dot w_1=-w_1$, $\dot w_\perp=0$.

\begin{theorem}[Cooling law for the linear profile]\label{c:thm:haff}
Let $p>8$, and let $G_0\ge0$ be a function on $\R^3$ with $\ang w^pG_0\in L^\infty$, positive mass $\varrho$ and mean zero. Then
\begin{equation}\label{c:eq:homo}
\partial_\tau G=\partial_{w_1}(w_1G)+Q(G,G),\qquad G(0)=G_0,
\end{equation}
has exactly one mild solution $G\ge0$ on $[0,\infty)$ for which $\ang w^pG$ is bounded on bounded time intervals, and
\[
f(t,x,v)=\frac1tG\Bigl(\log t,\,v-\frac xt\,e_1\Bigr),\qquad t\ge1,
\]
satisfies \eqref{c:eq:Bl}. Let $\mathcal T_1$ and $\mathcal T_\perp$ be the temperatures of $f$ in the direction $e_1$ and, as a mean, in the two orthogonal directions, that is, $\varrho\mathcal T_1=\int w_1^2G\dd w$ and $2\varrho\mathcal T_\perp=\int|w_\perp|^2G\dd w$ at $\tau=\log t$. Let $\mathcal N(t)=\varrho^{-1}\int_0^{\log t}\int|w-w_*|GG_*\dd w\dd w_*\dd\tau$ be the mean number of collisions in the time interval $[1,t]$ of a particle whose velocity in the moving frame has the distribution $G_0/\varrho$ at the time $t=1$ (see Remark~\ref{c:rem:tagged}). There are $c,C>0$, depending on $G_0$, such that
\begin{align*}
c(1+\log t)^{-2}&\le\mathcal T_\perp(t)\le C(1+\log t)^{-2}&&(t\ge1),\\
c(1+\log t)^{-3}&\le\mathcal T_1(t)\le C(1+\log t)^{-3}&&(t\ge e),\\
c\log(1+\log t)&\le\mathcal N(t)\le C\log(1+\log t)&&(t\ge1).
\end{align*}
\end{theorem}
The condition on the mean is no restriction, since a translation in $x$ and a change of the inertial frame in the orthogonal directions remove the mean. The solution $f$ has infinite mass on the line, so it is not a solution in the sense of Definition~\ref{c:def:sol}, and Theorems~\ref{c:thm:cubic} and~\ref{c:thm:cloud} do not apply to it. These are homoenergetic solutions with a planar expansion. James, Nota and Vel\'azquez studied them for kernels of homogeneity $\gamma\le0$, and the reduction to \eqref{c:eq:homo} is in \cite[Section 5.2.1]{JNV1}, see also \cite[Section 4.2.2]{JNV2}. For hard spheres the collisions are weaker than the expansion, but they do not freeze in the sense of \cite{JNV3}. A velocity that a collision turns into the direction $e_1$ is lost to the expansion. So in the orthogonal plane the gas behaves like a gas with inelastic collisions, and the law for $\mathcal T_\perp$ is the one of Haff \cite{Haff} in the variable $\log t$. The heat that is left is almost only orthogonal to the expansion.

\section{The cubic estimate}

For certain bounded kernels $B$ the bound for $\int_0^\infty\int B|u|^2ff_*$ is due to Cercignani \cite{Cer92,Cer05}, see \cite[Lemma 5.1]{Wyn}. The method is to test the equation with $v_1^2$ and to use Bony's functional \cite{Bony}, which controls $\int_0^\infty\int u_1^2ff_*$. For hard spheres, where $B=|u|$, this method leaves the term $|u|u_1^2$. We control it with a weight that depends on the mass to the right of $x$.

\begin{proof}[Proof of Theorem~\ref{c:thm:cubic}]
\emph{Step 1. A functional.} Let $M(t,x)=\int_x^\infty\rho(t,y)\dd y\in[0,m]$. Let $h\ge0$ be a convex and nondecreasing function on $\R$ with $h(r)\le C_h(1+|r|)$, and
\[
U_h(t)=\int h(v_1)\,e^{-8M(t,x)}f(t,x,v)\dd v\dd x,\qquad D_h=\int\bigl(h(v_1')+h(w_1')-h(v_1)-h(w_1)\bigr)\dd\sigma .
\]
We claim that for every $T>0$
\begin{equation}\label{c:eq:Uh}
U_h(T)-U_h(0)\ge\frac12\int_0^T\!\int e^{-8M}ff_*\bigl[8u_1\bigl(h(v_1)-h(w_1)\bigr)+|u|D_h\bigr]\dd v\dd w\dd x\dd t .
\end{equation}
The formal computation is short. By the conservation of mass $\partial_tM=\int w_1f(t,x,w)\dd w$, and $\partial_xM=-\rho$. So
\[
(\partial_t+v_1\partial_x)e^{-8M}=8e^{-8M}\int(v_1-w_1)f(t,x,w)\dd w .
\]
Multiply by $h(v_1)f$, integrate, and exchange $v$ and $w$. The weight does not depend on $v$, so the collisions give the term with $D_h$, as in \eqref{c:eq:test}.

For a proof let $\delta>0$, and let $j\in C^1(\R)$ be nondecreasing with $j(z)=0$ for $z\le-\delta$, $j(z)=1$ for $z\ge\delta$ and an even derivative $j'\le C/\delta$, where $C$ does not depend on $\delta$. Let $M^\delta(t,x)=\int j(y-x)\rho(t,y)\dd y$, and let $U^\delta$ be defined with $M^\delta$ in place of $M$. The integral of $Q(f,f)(t,y,\cdot)$ over the velocities is zero for almost every $(t,y)$. So by the equation for $f$ we have $(\partial_t+v_1\partial_x)M^\delta=\int j'(y-x)(w_1-v_1)f(t,y,w)\dd w\dd y$. So the transport contributes to the derivative of $U^\delta$, after an exchange of $(x,v)$ and $(y,w)$,
\[
\mathcal A_\delta=4\int j'(y-x)(v_1-w_1)\bigl[h(v_1)e^{-8M^\delta(t,x)}-h(w_1)e^{-8M^\delta(t,y)}\bigr]f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y .
\]
For $|x-y|\le\delta$ the two exponentials differ by at most $8\omega(\delta)$, where $\omega(\delta)$ is the supremum of $\int_{|z-x|\le2\delta}\rho(t,z)\dd z$ over $x\in\R$ and $t\le T$. It tends to zero as $\delta\to0$, because $f\in C([0,T];L^1)$. Hence
\[
\mathcal A_\delta\ge4\int j'(y-x)e^{-8M^\delta(t,x)}(v_1-w_1)\bigl(h(v_1)-h(w_1)\bigr)f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y-C\omega(\delta)X_\delta(t),
\]
with $X_\delta(t)=\int j'(y-x)|v_1-w_1|(1+|v_1|+|w_1|)f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y$. The integral of $X_\delta$ over $[0,T]$ is bounded independently of $\delta$. To see this, differentiate the integral of
\[
\bigl(j(y-x)-\tfrac12\bigr)\,\mathrm{sgn}(w_1-v_1)\,(1+|v_1|+|w_1|)\,f(t,x,v)f(t,y,w)
\]
in time. This integral is bounded by a constant that depends only on $m$ and $E$. Transport gives $X_\delta$. The contribution of the collisions is at most $C(m+(mE)^{1/2})\int(1+|v|)|Q(f,f)|\dd v\dd x$ in absolute value, for every $\delta$, and its integral over $[0,T]$ is finite. Now let $\delta\to0$. The integrand of the main integral in the lower bound for $\mathcal A_\delta$ is nonnegative, since $h$ does not decrease. If we multiply out the product $(v_1-w_1)(h(v_1)-h(w_1))$, the integral over $w$ gives four moments of $f(t,y,\cdot)$ that are integrable in $y$. So for almost every $(t,x)$, where $x$ is a Lebesgue point of these moments, and for every $v$ the integral over $(y,w)$ converges to its value at $y=x$. Hence Fatou's lemma gives \eqref{c:eq:Uh}, where $U^\delta$ and the term with $D_h$ converge by dominated convergence, the latter because of \eqref{c:eq:S3}.

\emph{Step 2. The bracket is not negative.} Let $V_1=\frac12(v_1+w_1)$ and $G(z)=h(V_1+z)+h(V_1-z)$. This function is even and convex, and $G'$ denotes its right derivative. We have $v_1'=V_1+\frac12|u|\sigma_1$ and $w_1'=V_1-\frac12|u|\sigma_1$, and $|\sigma_1|$ is uniformly distributed on $[0,1]$. So $D_h=\int_0^1G(\frac12|u|r)\dd r-G(\frac12|u_1|)$.

\emph{Case 1: $|u|<4|u_1|$.} We may assume $v_1>w_1$. Since $h$ does not decrease,
\[
D_h\ge G(0)-G(\tfrac12u_1)=2h(V_1)-h(v_1)-h(w_1)\ge-\bigl(h(v_1)-h(w_1)\bigr).
\]
So the bracket in \eqref{c:eq:Uh} is at least $4u_1(h(v_1)-h(w_1))\ge0$.

\emph{Case 2: $|u|\ge4|u_1|$.} By Jensen's inequality
\[
D_h\ge G(\tfrac14|u|)-G(\tfrac18|u|)\ge\tfrac18|u|\,G'(\tfrac18|u|)\ge0 .
\]

\emph{Step 3. The square.} Let $h_n(r)=0$ for $r\le0$, $h_n(r)=r^2$ for $0\le r\le n$ and $h_n(r)=2nr-n^2$ for $r\ge n$. Use \eqref{c:eq:Uh} for $h_n$ and let $n\to\infty$. On the left side we have monotone convergence, since $h_n(v_1)$ increases to at most $v_1^2$. By Step 2 and Fatou's lemma \eqref{c:eq:Uh} holds for $h_+(r)=(\max\{r,0\})^2$, with the lower bounds of Step 2 in place of the bracket. For $h_+$ and $V_1\ge0$ we have $G'(z)\ge2z$ for $z\ge0$, so in Case 2 the bracket is at least $\frac1{32}|u|^3$.

The reflection $x\mapsto-x$, $v_1\mapsto-v_1$ gives the same for $h_-(r)=(\min\{r,0\})^2$ and the mass to the left of $x$. We add the two inequalities. In Case 1 the sum of the two brackets is at least
\[
4u_1\bigl(v_1|v_1|-w_1|w_1|\bigr)\ge2|u_1|^3\ge\tfrac1{32}|u|^3 .
\]
In Case 2 it is at least $\frac1{32}|u|^3$, because $V_1\ge0$ or $V_1\le0$. Both weights are at least $e^{-8m}$, and the sum of the two functionals is at most $\int v_1^2f\dd v\dd x\le E$. So $\frac1{64}e^{-8m}\int_0^T\int|u|^3ff_*\le E$ for all $T$.
\end{proof}

\begin{remark}\label{c:rem:kernel}
The proof uses two properties of the kernel: it is at most $|u|$, and it depends only on $|u|$, so that $\sigma$ is uniformly distributed. Let $B=B(|u|)$ with $0\le B\le|u|$, and let $f$ be a solution in the sense of Definition~\ref{c:def:sol}, but with $B$ in place of $|u|$ in the equation and in \eqref{c:eq:S3}. Then the proof gives $\int_0^\infty\int B|u|^2ff_*\le64e^{8m}E$. Suppose that also $B=0$ for $|u|\le R_0$ with a number $R_0>0$, for example $B=|u|\mathbf 1_{\{|u|>R_0\}}$. Then the total number of collisions $\int_0^\infty\int Bff_*$ is at most $64e^{8m}E/R_0^2$, and $f(t,x+tv_1,v)$ converges in $L^1$. So the mass of the particles that collide after the time $s$ tends to zero as $s\to\infty$, in contrast to Theorem~\ref{c:thm:cloud}(i). If $B$ depends only on $|u|$, vanishes for $|u|\le R_0$ and satisfies $B\le C|u|$ for some $C$, for example if it is bounded, then we can apply this to the function $Cf$ and the kernel $B/C$, with $e^{8Cm}$ in place of $e^{8m}$. This is a statement on solutions. We do not prove their existence for such kernels. For kernels that depend on the angle of the collision, and for the conditions that one needs then, see \cite{Wyn,BCP}.
\end{remark}

\begin{lemma}[Averages in $v$]\label{c:lem:avg}
Let $\varphi\in C^2(\R^3)$ with $|\nabla^2\varphi|\le1$ in the operator norm. Then for $0\le s<t$
\begin{equation}\label{c:eq:avgt}
\Bigl|\int\varphi f(t)\dd v\dd x-\int\varphi f(s)\dd v\dd x\Bigr|\le\frac14\int_s^t\!\int|u|^3ff_*\dd v\dd w\dd x\dd r .
\end{equation}
The energy $\int|v|^2f(t)\dd v\dd x$ is constant in time. Moreover
\begin{equation}\label{c:eq:ui}
\sup_{t\ge0}\int_{\{|v|>L\}}|v|^2f(t)\dd v\dd x\to0\qquad\text{as }L\to\infty .
\end{equation}
\end{lemma}
\begin{proof}
The four velocities are $V\pm\frac12u$ and $V\pm\frac12|u|\sigma$. By Taylor's formula $|\Delta\varphi|\le\frac12|u|^2$. For $\varphi$ with compact support \eqref{c:eq:avgt} follows from \eqref{c:eq:test}. In general we use $\varphi_n(v)=\varphi(v)\chi(v/n)$ with $\chi\in C^2_c(\R^3)$ and $\chi=1$ near $0$. Since $|\varphi|\le C(1+|v|^2)$ and $|\nabla\varphi|\le C(1+|v|)$, the second derivatives of $\varphi_n$ are bounded independently of $n$, and $\Delta\varphi_n\to\Delta\varphi$. So by Theorem~\ref{c:thm:cubic} we can pass to the limit in the integrated form of \eqref{c:eq:test}, and then use the bound for $\Delta\varphi$. For $\varphi=|v|^2$ we have $\Delta\varphi=0$, and the energy is constant.

Let $\phi\in C^2(\R^3)$ have bounded second derivatives, with $\phi\ge0$, $\phi=0$ for $|v|\le1$ and $\phi\ge\frac12|v|^2$ for $|v|\ge2$, and let $\varphi_L(v)=L^2\phi(v/L)$. The second derivatives of $\varphi_L$ are bounded independently of $L$, and $\Delta\varphi_L=0$ if $|v|^2+|w|^2\le L^2$. So
\[
\sup_{t\ge0}\int\varphi_Lf(t)\dd v\dd x\le\int\varphi_Lf(0)\dd v\dd x+C\int_0^\infty\!\int_{\{|v|^2+|w|^2>L^2\}}|u|^3ff_*\dd v\dd w\dd x\dd t .
\]
The right side tends to zero as $L\to\infty$, again by Theorem~\ref{c:thm:cubic}.
\end{proof}

\section{Proof of Theorem~\ref{c:thm:cloud} and Proposition~\ref{c:prop:rate}}

We write
\[
b(t)=t\int|u|^3ff_*\dd v\dd w\dd x,\qquad\int_0^\infty b(t)\,\frac{\mathrm dt}t\le64\,e^{8m}E .
\]
If the density decreases like $1/t$, then $b(t)$ is a mean value of $|u|^3$, and it is integrable with respect to $\dd t/t$. This is only a motivation. The proofs do not use a bound for the density. We need that few particles are far away: for $R,t>0$
\begin{equation}\label{c:eq:tight}
\int_{\{|x|>Rt\}}f(t)\dd v\dd x\le2\int_{\{|x|>Rt/2\}}f(0)\dd v\dd x+\frac{8E}{R^2}.
\end{equation}
To see this, let $r>0$, $\chi(x)=\min\{(|x|-r)_+/r,1\}^2$ and $X(t)=\int\chi f(t)\dd v\dd x$. Since $|\chi'|\le\frac2r\chi^{1/2}$ almost everywhere, we have $|X'|\le\frac2r(XE)^{1/2}$, and so $X(t)^{1/2}\le X(0)^{1/2}+\frac trE^{1/2}$. Take $r=\frac12Rt$.

\begin{proof}[Proof of (iii)]
By \eqref{c:eq:avgt} and Theorem~\ref{c:thm:cubic} the integral $\int\varphi f(t)\dd v\dd x$ has a limit for every $\varphi\in C^2$ with bounded second derivatives. By \eqref{c:eq:ui} there is $\mu_\infty$ as claimed, because on each ball every continuous function is a uniform limit of such functions, and \eqref{c:eq:ui} controls the rest.

Let $a\in C^2_c(\R)$ and $\varphi\in C^2_c(\R^3)$. For $0<t_0<t_1$ and $t\in[t_0,t_1]$ let
\[
\psi_t(x,v)=a\Bigl(\frac{x+(t_1-t)v_1}{t_1}\Bigr)\varphi(v) .
\]
This function is constant along free flight, and its second derivatives in $v$ are bounded independently of $t,t_0,t_1$ and $x$. So
\[
\Bigl|\int a\bigl(\tfrac x{t_1}\bigr)\varphi(v)f(t_1)\dd v\dd x-\int a\bigl(\tfrac{x+(t_1-t_0)v_1}{t_1}\bigr)\varphi(v)f(t_0)\dd v\dd x\Bigr|\le C\int_{t_0}^\infty b(t)\,\frac{\mathrm dt}t .
\]
For fixed $t_0$ let $t_1\to\infty$. The second integral tends to $\int a(v_1)\varphi(v)f(t_0)\dd v\dd x$. So the upper limit of the distance of the first integral from this number is at most the right side. Then let $t_0\to\infty$. So the claim holds for the test function $a(y)\varphi(v)$. For $t\ge1$ the distributions of $(x/t,v)$ are tight by \eqref{c:eq:tight} and the energy bound. This gives weak convergence.
\end{proof}

\begin{proof}[Proof of (ii) and of Proposition~\ref{c:prop:rate}]
Let $R\ge1$ and $\kappa>0$. On the set $\{|x|\le Rt,\ \rho\ge\kappa/t\}$ we use H\"older's inequality, first in $(v,w)$ and then in $x$:
\begin{equation}\label{c:eq:hoelder}
\begin{aligned}
\int\frac1\rho\int|u|^2ff_*\dd v\dd w\dd x&\le\int\rho^{-1/3}\Bigl(\int|u|^3ff_*\dd v\dd w\Bigr)^{2/3}\dd x\\
&\le\Bigl(\frac{2Rt^2}\kappa\Bigr)^{1/3}\Bigl(\frac{b(t)}t\Bigr)^{2/3}=\Bigl(\frac{2R}\kappa\Bigr)^{1/3}b(t)^{2/3}.
\end{aligned}
\end{equation}
Note that $\frac1\rho\int ff_*\dd v\dd w=\rho$. So where $|u|$ is bounded, the rest is at most a constant times its mass: the part with $|x|>Rt$ is bounded by \eqref{c:eq:tight}, and the part with $|x|\le Rt$ and $\rho<\kappa/t$ has mass at most $2R\kappa$.

\emph{(ii).} Let $L\ge1$. If $|v|>L$ or $|w|>L$, then $|u|^2\le4|v|^2\mathbf 1_{\{|v|>L\}}+4|w|^2\mathbf 1_{\{|w|>L\}}$. So these velocities contribute at most $8\int_{\{|v|>L\}}|v|^2f(t)\dd v\dd x$ to $\mathcal T(t)$. For the others $|u|^2\le4L^2$. As $\int_t^{2t}b^{2/3}\frac{\mathrm ds}s\le(\int_t^{2t}b\,\frac{\mathrm ds}s)^{2/3}\to0$,
\[
\limsup_{t\to\infty}\int_t^{2t}\mathcal T(s)\frac{\mathrm ds}s\le CL^2\Bigl(\frac E{R^2}+R\kappa\Bigr)+C\sup_{s\ge0}\int_{\{|v|>L\}}|v|^2f(s)\dd v\dd x .
\]
Let first $\kappa\to0$, then $R\to\infty$, and then $L\to\infty$, and use \eqref{c:eq:ui}.

\emph{The rate.} The first term on the right side of \eqref{c:eq:tight}, integrated over $t\in[1,\infty)$ with $\dd t/t$, is at most $2\int\log^+(2|x|)f(0)\dd v\dd x\le C$. Let $\tau=\log T\ge1$. By \eqref{c:eq:hoelder} and H\"older's inequality in $t$
\[
\int_1^T\mathcal T_{\mathrm{cut}}(t)\,\frac{\mathrm dt}t\le C\Bigl(1+\frac\tau{R^2}+R\kappa\tau+\Bigl(\frac R\kappa\Bigr)^{1/3}\tau^{1/3}\Bigr).
\]
With $R=\tau^{1/5}$ and $\kappa=\tau^{-3/5}$ the right side is at most $C\tau^{3/5}$.
\end{proof}

\begin{proof}[Proof of (iv)]
Since $f(t,x,\cdot)$ is even in $v_\perp$, the integral of $(v_\perp\cdot w_\perp)ff_*$ over $v$ and $w$ is zero. So $\int|u|^2ff_*\dd v\dd w\ge2\rho\int|v_\perp|^2f\dd v$, and $\mathcal T(t)\ge2\int|v_\perp|^2f(t)\dd v\dd x$. By (ii) there are times $t_k\to\infty$ with $\mathcal T(t_k)\to0$. By (iii) $\int|v_\perp|^2\dd\mu_\infty=0$. This is the first claim, and since no energy is lost, $\int v_1^2\dd\mu_\infty$ is the whole energy.

For the last claim let $L\ge1$ and $\eta_L(y)=\max\{-L,\min\{y,L\}\}$. For every $c\in\R$ we have $\int|u|^2ff_*\dd v\dd w\le2\rho\int|v-ce_1|^2f\dd v$. With $c=\eta_L(x/t)$
\[
\mathcal T(t)\le2\int\Bigl(|v_\perp|^2+\bigl(v_1-\eta_L(\tfrac xt)\bigr)^2\Bigr)f(t)\dd v\dd x .
\]
The integrand is a continuous function of $(x/t,v)$ that is bounded by $C_L(1+|v|^2)$. By (iii) and \eqref{c:eq:ui} the right side tends to $2\int(|v_\perp|^2+(v_1-\eta_L(v_1))^2)\dd\mu_\infty\le2\int_{\{|v_1|>L\}}v_1^2\dd\mu_\infty$. This tends to zero as $L\to\infty$.
\end{proof}

The next lemma says that the gas fills the whole phase space at once.
\begin{lemma}[Positivity]\label{c:lem:positive}
Let $f$ be a solution. For every $t>0$ we have $f(t,x,v)>0$ for almost every $(x,v)\in\R\times\R^3$.
\end{lemma}
\begin{proof}
\emph{Velocities.} Along almost every characteristic $f$ is absolutely continuous and nonnegative. So its derivative along the characteristic is zero almost everywhere on the set $\{f=0\}$, and there $Q^+(f,f)=0$ by \eqref{c:eq:Bl}, where $Q^+$ is the gain term, since $\nu_f$ is finite almost everywhere. Hence for almost every $(t,x)$ the function $F=f(t,x,\cdot)$ satisfies $Q^+(F,F)=0$ almost everywhere outside of $S=\{F>0\}$. We claim that $S$ has full measure in $\R^3$ if $\rho(t,x)>0$. Let $c$ be a point of density of $S$, let $D$ be the ball with center $c$ and radius $r$, and $A=D\setminus S$. If $v$ and $w$ have at most the distance $r/2$ from $c$, then $|v'-c|^2+|w'-c|^2=|v-c|^2+|w-c|^2\le\frac12r^2$, and so $v',w'\in D$. Hence $Q^+(\mathbf 1_D,\mathbf 1_D)\ge c_0r^4$ on the ball with center $c$ and radius $r/2$. By Carleman's formula \cite[(3.5)]{R1}, with $\mathbf 1_A$ in the outer integral, the terms with $\mathbf 1_A$ are at most $Cr^2\int_A|v-w|^{-1}\dd w\le Cr^2|A|^{2/3}$, and for small $r$ this is less than $\frac12c_0r^4$. So $Q^+(\mathbf 1_S,\mathbf 1_S)>0$ on the smaller ball. Since $F>0$ on $S$, also $Q^+(F,F)>0$ there, and $S$ contains almost all points of this ball. Now let $S$ contain almost all points of a ball with center $c$ and radius $r'$, and let $r'\le|v-c|<\sqrt2\,r'$. The points $v$ and $c$ are opposite corners of a square, and its other two corners $v'$, $w'$ have the distance $|v-c|/\sqrt2<r'$ from $c$. In all collisions close to this one $v'$ and $w'$ are in the ball too, and by Carleman's formula the collisions in which $v'$ or $w'$ is in a given null set do not contribute. So $Q^+(F,F)(v)>0$, and $S$ contains almost all points of the ball with radius $\sqrt2\,r'$. We repeat this.

\emph{Positions.} For $V,T>0$ the integral of $\nu_f(r,x+(r-s)v_1,v)$ over $s<r<T$, $x\in\R$ and $|v|\le V$ is finite. So $\int_s^t\nu_f(r,x+(r-s)v_1,v)\dd r<\infty$ for almost every $(x,v)$, and by Duhamel's formula
\begin{equation}\label{c:eq:spread}
f(s,x,v)>0\quad\text{implies}\quad f(t,x+(t-s)v_1,v)>0\qquad\text{for }t>s\text{ and almost every }(x,v).
\end{equation}
By the first part there are arbitrarily small times $s>0$ such that for almost every $x$ in the set $\mathcal X=\{\rho(s,\cdot)>0\}$ we have $f(s,x,v)>0$ for almost every $v$. This set has positive measure. Let $t>s$. For each $y$ the set of all $v$ with $y-(t-s)v_1\in\mathcal X$ has positive measure, and so $\rho(t,y)>0$ for almost every $y$ by \eqref{c:eq:spread}. For almost every $t>s$ the first part now gives $f(t)>0$ almost everywhere, and by \eqref{c:eq:spread} this is true for every $t>s$.
\end{proof}

\begin{proof}[Proof of (i)]
The main step is the following claim. \emph{Let $g\ge0$ be a function in $L^1(\R\times\R^3)$ with}
\begin{equation}\label{c:eq:below}
f(t,x,v)\ge g(x-tv_1,v)-r_t(x,v),\qquad\norm{r_t}_{L^1}\to0\quad(t\to\infty).
\end{equation}
\emph{Then $g=0$ almost everywhere.} Suppose that $g$ has positive mass. For a disc $A\subset\R^2$ let
\[
G_A(t,y)=t\int_{\{v_\perp\in A\}}f(t,ty,v)\dd v,\qquad n_A(y)=\int_\R\int_Ag(z,y,v_2,v_3)\dd v_2\dd v_3\dd z .
\]
We show that $(n_A-G_A(t,\cdot))_+\to0$ in $L^1(\R)$. By \eqref{c:eq:below} it is enough to show that $G_A\to n_A$ in $L^1(\R)$ if we replace $f(t,x,v)$ by $g(x-tv_1,v)$ in the definition of $G_A$. With $z=t(y-v_1)$ the integral becomes $\int\int_Ag(z,y-\frac zt,v_2,v_3)\dd v_2\dd v_3\dd z$. For almost every $z$ this converges in $L^1(\mathrm dy)$ by the continuity of translations, and dominated convergence in $z$ gives the convergence.

For almost every $y$ the function $(v_2,v_3)\mapsto\int g(z,y,v_2,v_3)\dd z$ is the density of a finite measure on $\R^2$, and for a set of $y$ of positive measure this measure is not zero. A measure with a density is not concentrated at one point. So for such $y$ there are two disjoint closed discs with rational centers and radii that both have positive measure. There are countably many pairs of discs. Hence there are discs $A,B$ with a positive distance $d$ such that $n_An_B>0$ on a set of positive measure. For $v_\perp\in A$ and $w_\perp\in B$ we have $|u|\ge d$. Thus
\[
b(t)\ge d^3\,t\int\Bigl(\int_{\{v_\perp\in A\}}f\dd v\Bigr)\Bigl(\int_{\{w_\perp\in B\}}f\dd w\Bigr)\dd x=d^3\int G_A(t,y)G_B(t,y)\dd y .
\]
Take times $t\to\infty$ that realize the lower limit of the right side, and among them a sequence for which $(n_A-G_A)_+$ and $(n_B-G_B)_+$ tend to zero almost everywhere. Fatou's lemma shows that this lower limit is at least $d^3\int n_An_B\dd y>0$. This contradicts $\int_1^\infty b(t)\dd t/t<\infty$ and proves the claim.

Now let $s\ge0$, and let $H(z,v)=f(s,z,v)\exp(-\int_s^\infty\nu_f(r,z+(r-s)v_1,v)\dd r)$. This is the density of the particles that fly freely after the time $s$. By Duhamel's formula $f(t,z+(t-s)v_1,v)\ge H(z,v)$ for $t\ge s$. So \eqref{c:eq:below} holds with $g(x,v)=H(x+sv_1,v)$ and $r_t=0$ for $t\ge s$. The claim gives $H=0$. So \eqref{c:eq:nofree} holds for almost every $(x,v)$ with $f(s,x,v)>0$, and by Lemma~\ref{c:lem:positive} this is almost every $(x,v)$ if $s>0$. For $s=0$ use the time $s=1$ on the same free path. If $f(t,x+tv_1,v)$ converged to a function $g$ in $L^1$, then $g$ would have the mass $m>0$ and satisfy \eqref{c:eq:below}, in contradiction to the claim. Finally, if the number of collisions were finite, then $Q(f,f)$ would be integrable over $[0,\infty)\times\R\times\R^3$, and $f(t,x+tv_1,v)$ would converge in $L^1$.
\end{proof}

\begin{remark}[The path of a particle]\label{c:rem:cloudtagged}
Let $f$ be a solution and $s\ge0$. We follow a particle in the given gas $f$. At the time $s$ its state has the distribution $f(s)/m$. It flies freely, and at $(t,x)$ with velocity $v$ it collides at the rate $|v-w|f(t,x,w)\dd w\dd\sigma$ and then has the velocity $v'$. This defines its path as long as its collisions do not accumulate. We show below that they do not. Let $\int_Bf^{(n)}(t)\dd v\dd x/m$ be the probability that it had exactly $n$ collisions between $s$ and $t$ \emph{and} that its state at the time $t$ is in $B$. Then $f^{(0)}(t)$ is the part of $f(s)$ that flies freely until the time $t$, and $f^{(n+1)}$ solves the linear equation
\[
\partial_tf^{(n+1)}+v_1\partial_xf^{(n+1)}=\int|u|f^{(n)}(t,x,v')f(t,x,w')\dd\sigma\dd w-\nu_ff^{(n+1)},\qquad f^{(n+1)}(s)=0 .
\]
The gain term shows that the time, the position and the new velocity of the $(n+1)$-st collision have a joint density. So after a collision the particle almost surely does not start on one of the exceptional free paths. By induction $f^{(0)}+\dots+f^{(n)}\le f$ for every $n$, because $f$ solves the same equation with $f$ in place of $f^{(n)}$. The mean number of collisions up to a time $T$, if we count only the first $n$ of them, is $\frac1m\int_s^T\int\nu_f(f^{(0)}+\dots+f^{(n-1)})\dd v\dd x\dd t$. This is at most the number below, for every $n$. So by monotone convergence the mean number of all collisions up to the time $T$ is at most
\[
\frac1m\int_s^T\!\int|u|\,ff_*\dd v\dd w\dd x\dd t<\infty ,
\]
and almost surely there are only finitely many of them on bounded time intervals. Only now we know that no particle is lost: the mass of $f^{(0)}+\dots+f^{(n)}$ at the time $T$ is $m-\int_s^T\int\nu_ff^{(n)}\dd v\dd x\dd t$, and the sum of the last integrals over all $n$ is finite. Hence the sum of all $f^{(n)}(t)$ has the mass $m$ and is equal to $f(t)$. At each time $t\ge s$ the state of the particle has the distribution $f(t)/m$. Now we use Theorem~\ref{c:thm:cloud}(i) at all rational times $t\ge s$. Almost surely the particle has a collision after each of these times. \emph{So almost surely it collides infinitely often, and the times of its collisions tend to infinity.}
\end{remark}

\section{Existence and the number of collisions}
From the first paper \cite{R1} we use the following estimate, which is due to Zhu \cite[Lemma 4.1 and its proof]{Zhu}. Let $p>6$. There are $\eta\in(0,\frac12)$ and $C_p$ such that for $F=F(v)\ge0$ with $\norm F_p<\infty$
\begin{equation}\label{c:eq:41}
\ang v^pQ^+(F,F)(v)\le\norm F_p\Bigl[(1-\eta)\nu_F(v)+C_p\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|F(w)\dd w\Bigr],
\end{equation}
where $\norm F_p$ is the essential supremum of $\ang v^pF$, $Q^+$ is the gain term and $\nu_F(v)=\int|v-w|F(w)\dd w$.
\begin{proof}[Proof of Proposition~\ref{c:prop:exist}]
Let $\norm g_1$ be the norm of $g$ in $L^1(\R\times\R^3)$, let $\norm g_p$ now be the essential supremum of $\ang v^p|g(x,v)|$ over $x$ and $v$, and let $\mathfrak m_3[g]$ be the essential supremum over $x$ of $\int\ang v^3|g(x,v)|\dd v$. For $p>6$ we have $\mathfrak m_3[g]\le C\norm g_p$. The integral of $\ang v^3f$ over the whole line can be infinite. So we always combine the local moment $\mathfrak m_3$ with the mass: since $|v-w|(\ang v^2+\ang w^2)\le C(\ang v^3+\ang w^3)$,
\begin{equation}\label{c:eq:pair}
\int|v-w|\bigl(\ang v^2+\ang w^2\bigr)|g(x,v)h(x,w)|\dd v\dd w\dd x\le C\bigl(\mathfrak m_3[g]\norm h_1+\mathfrak m_3[h]\norm g_1\bigr).
\end{equation}

\emph{Uniqueness.} Let $f,g$ be solutions on $[0,T]$ with the same datum and with norms $\norm\cdot_p$ of at most $P$, and let $d=f-g$. By \eqref{c:eq:pair} all integrals with the weight $\ang v^2$ converge absolutely. So the proof of \cite[Lemma 5.3]{R1} applies: the exchange of incoming and outgoing velocities leaves only the local moment $\mathfrak m_3[f+g]$ and gives
\begin{equation}\label{c:eq:Xd}
\int\ang v^2|d(t)|\dd v\dd x\le CP\int_0^t\!\int\ang v^2|d(s)|\dd v\dd x\dd s .
\end{equation}
Hence $d=0$. In particular $f(t)$ is even in $v_\perp$ if $f_0$ is.

\emph{Local existence.} We use the approximation with delay of \cite[Lemma 6.1]{R1}. For $\epsilon\in(0,1)$ let $k\ge0$ solve
\[
\partial_tk+v_1\partial_xk+\nu_lk=Q^+(l,l),\qquad k(0)=f_0,
\]
where $l(t,x,v)=k(t-\epsilon,x-\epsilon v_1,v)$ for $t\ge\epsilon$ and $l(t,x,v)=f_0(x-tv_1,v)$ for $t<\epsilon$. The pointwise bounds in \cite{R1} hold without change on the line. So there are $\tau>0$ and $B\ge1$, depending only on $p$ and $\norm{f_0}_p$, such that on $[0,\tau]$
\[
\norm k_p\le B,\qquad\norm l_p\le B,\qquad|k-l|\le CB^2\min\{\epsilon\ang v,1\}\ang v^{-p}.
\]
Hence $\mathfrak m_3[k-l]\to0$ as $\epsilon\to0$, uniformly on $[0,\tau]$.

Now we consider the integrals over $x$. The mass of $l(t)$ is the mass of $k$ at an earlier time. By \eqref{c:eq:pair} the integral of $Q^+(l,l)$ is at most $CB\sup_{s\le t}\norm{k(s)}_1$. Gronwall's inequality bounds $\norm k_1$ on $[0,\tau]$, independently of $\epsilon$. Then \eqref{c:eq:pair} also bounds the integrals of $\ang v^2Q^+(l,l)$ and of $\nu_lk$, and so $\int\ang v^2k\dd v\dd x$. Along a characteristic $k$ and $l$ differ by the integral of $Q^+(l,l)-\nu_lk$ over a time of length at most $\epsilon$. So $\norm{k-l}_1\le C\epsilon$. Write the equation as $\partial_tk+v_1\partial_xk=Q(k,k)+e$. By \eqref{c:eq:pair}
\[
\int\ang v^2|e|\dd v\dd x\le C\bigl(\mathfrak m_3[k-l]\,\norm{k+l}_1+\mathfrak m_3[k+l]\,\norm{k-l}_1\bigr)\to0 .
\]
So \eqref{c:eq:Xd}, with the two errors as sources, shows that the functions $k$ converge as $\epsilon\to0$, in $L^1$ with the weight $\ang v^2$ and uniformly for $t\le\tau$. As in \cite{R1} the limit $f\ge0$ solves the equation on $[0,\tau]$, because the integral of $|Q(l,l)-Q(f,f)|$ over $v$ and $x$ is at most $CB\int\ang v|l-f|\dd v\dd x$. Moreover $\norm f_p\le B$. By \eqref{c:eq:pair} the integral of $|u|(1+|v|^2+|w|^2)ff_*$ is finite on bounded time intervals. So mass and energy are conserved and \eqref{c:eq:S3} holds. Since $Q(f,f)$ is integrable and translations are continuous in $L^1$, $f$ is continuous in time with values in $L^1$. The solution can be continued as long as $\mathfrak n(t)=\norm{f(t)}_p$ is bounded. So we have to bound $\mathfrak n(t)$ on each interval $[0,T]$ on which the solution exists. Let $\mathfrak D(t)=\int\mathfrak D(t,x)\dd x$ with
\begin{gather*}
\mathfrak D(t,x)=\frac14\int|u|(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*}\dd\sigma\dd v\dd w,\\
N(I)=\int_I\int|u|ff_*\dd v\dd w\dd x\dd t,\qquad K(I)=\int_I\int|u||f'f'_*-ff_*|\dd\sigma\dd v\dd w\dd x\dd t .
\end{gather*}
Here $(r-s)\log\frac rs$ is zero if $r=s=0$, and infinite if exactly one of the two numbers is zero.

\emph{The entropy inequality.} The function $\log(1+|x|)$ changes along characteristics at most at the rate $|v_1|$, and collisions conserve the mass at each point $x$. So, first with bounded truncations of the logarithm, $\int\log(1+|x|)f(t)\dd v\dd x$ is bounded on $[0,T]$. Since $-r\log r\le r\mathsf w+e^{-\mathsf w}$ for $r\ge0$ and $\mathsf w=2\log(1+|x|)+|v|^2$, the function $f\log f(t)$ is integrable for each $t$. We claim that
\begin{equation}\label{c:eq:entline}
\int f(T)\log f(T)\dd v\dd x+\int_0^T\mathfrak D\dd t\le\int f_0\log f_0\dd v\dd x .
\end{equation}
Let $\phi$ be a smooth function on $\R$ with $0\le\phi\le1$, $\phi=1$ on $[-1,1]$ and $\phi=0$ outside of $[-2,2]$, and let $\phi_R(x)=\phi(x/R)$. For fixed $R$ we follow the proof of \cite[Lemma 3.1]{R1} for the integral of $\phi_Rf_\epsilon\log f_\epsilon$ with $f_\epsilon=f+\epsilon e^{-|v|^2}$. The weight $\phi_R$ does not depend on $v$. The region in $x$ is bounded, and $|f_\epsilon\log f_\epsilon|\le C\ang v^{-5}$ with a constant that does not depend on $\epsilon$, since $p>6$. So the errors in the collision term vanish as $\epsilon\to0$, the other integrals converge, and Fatou's lemma applies to the dissipation. We get
\[
\begin{aligned}
\int\phi_Rf\log f(T)\dd v\dd x+\int_0^T\!\int\phi_R\,\mathfrak D(t,x)\dd x\dd t\le{}&\int\phi_Rf_0\log f_0\dd v\dd x\\
&+\frac CR\int_0^T\!\int_{\{R\le|x|\le2R\}}|v_1||f\log f|\dd v\dd x\dd t .
\end{aligned}
\]
Let $V\ge1$. Since also $|f\log f|\le C\ang v^{-5}$, the velocities $|v|>V$ contribute at most $CT/V$ to the last term. For $|v|\le V$ we use $|f\log f|\le Cf^{1/2}$ and the Cauchy--Schwarz inequality. These velocities contribute at most $C(V)TR^{-1/2}m^{1/2}$. Let first $R\to\infty$ and then $V\to\infty$. This proves \eqref{c:eq:entline}.

\emph{Growth of the entropy.} Let $\mathsf W=\log(1+T)+2\log(1+\frac{|x|}{1+T})+|v|^2$. Then $\int e^{-\mathsf W}\dd v\dd x$ is an absolute constant, and
$-r\log r\le r\mathsf W+e^{-\mathsf W}$ for $r\ge0$. The function $\log(1+\frac{|x|}{1+T})$ changes along characteristics at most at the rate $\frac{|v_1|}{1+T}$. So its integral against $f(T)$ is at most $\int\log(1+|x|)f_0\dd v\dd x+(mE)^{1/2}$. This bounds the integral of the negative part of $f\log f(T)$ by $C\log(2+T)$. The integral of $f|\log f|$ is the one of $f\log f$ plus twice the one of this negative part. So with \eqref{c:eq:entline}
\begin{equation}\label{c:eq:Dlog}
\int f|\log f|(T)\dd v\dd x+\int_0^T\mathfrak D\dd t\le C\log(2+T).
\end{equation}

\emph{Collisions.} We follow Zhu \cite[Lemmas 2.2 and 3.2]{Zhu}. Let $\Phi(t)=\frac12\int\mathrm{sgn}(y-x)\,\mathrm{sgn}(w_1-v_1)f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y$. (To differentiate it, replace $\frac12\mathrm{sgn}(z)$ by $j(z)-\frac12$ with $j$ from the proof of Theorem~\ref{c:thm:cubic}, and let $\delta\to0$. For each $v$ almost every $x$ is a Lebesgue point of $y\mapsto\int|v_1-w_1|f(t,y,w)\dd w$, so Fatou's lemma gives the inequality that we need.) Transport changes $\Phi$ at the rate $\int|u_1|ff_*\dd v\dd w\dd x$, and collisions change it at most at the rate $m\int|Q(f,f)|\dd v\dd x$. So $\int_I\int|u_1|ff_*\le m^2+mK(I)$. The mean of $|v_1'-w_1'|$ over $\sigma$ is $\frac12|u|$, and an exchange of incoming and outgoing velocities gives
$\frac12N(I)\le\int_I\int|u_1|ff_*+K(I)$. Finally $K(I)\le2(N(I)\int_I\mathfrak D)^{1/2}$ by the Cauchy--Schwarz inequality. Hence $N(I)\le C(1+m)^2(1+\int_I\mathfrak D)$, and \eqref{c:eq:logT} follows from \eqref{c:eq:Dlog}.

\emph{The bound for $\mathfrak n(t)$.} Now constants may depend on $T$. By \eqref{c:eq:Dlog} the integral of $f(t)$ over a set $\mathcal A\subset\R\times\R^3$ is at most $\omega(|\mathcal A|)$ for $t\le T$, with $\omega(r)\to0$ as $r\to0$, because the integral over $\{f>A\}$ is at most $C/\log A$ for $A\ge2$. Let $I\subset[0,T]$ be an interval, $b\in\R$, $F=f\mathbf 1_{\{w\in\mathcal V\}}$ with a measurable set $\mathcal V\subset\R^3$, and $\ell\in(0,1]$. As in \cite[Lemma 3.3]{R1}, first for rational end points of $I$ and rational $\ell$, and then for all by approximation with smaller intervals and smaller $\ell$, but with the function
$\frac12\mathrm{sgn}(z)$ or $\frac12\mathrm{sgn}(z)(1-|z|/\ell)_+$ of $z=y-x-bt$, the flux $\int_I\int|w_1-b|F(t,x+bt,w)\dd w\dd t$ is, for almost every $x$, at most
\[
\mathsf m_F+\tfrac12K(I)\qquad\text{and at most}\qquad\sup_{t\in I}\int_{\{|y-x-bt|<\ell\}}F\dd w\dd y+\frac{|I|}{2\ell}\sup_{t\in I}\int|w_1-b|F\dd w\dd y+\tfrac12K(I),
\]
where $\mathsf m_F$ is the supremum over $I$ of the integral of $F$ over $\R\times\R^3$. In the first term of the second bound the part with $|w|\le\ell^{-1/4}$ is at most $\omega(C\ell^{1/4})$, and the part with $|w|>\ell^{-1/4}$ is at most $E\ell^{1/2}$. In the second term the integral of $|w_1-b|F$ is at most $(mE)^{1/2}+|b|m$. Divide $[0,T]$ into successive intervals $J=[a,a']$, each as long as possible with length at most $\tau$ and $\int_J\mathfrak D\le\delta_1$. By \eqref{c:eq:Dlog} their number is at most $2+T/\tau+C\log(2+T)/\delta_1$, whatever the size of $\mathfrak n(t)$ is. By the bounds for $K$ and $N$ we have $K(J)\le C\delta_1^{1/2}$ for $\delta_1\le1$. Let $\bar{\mathfrak n}=\sup_J\mathfrak n$. By \eqref{c:eq:41}, $y=\ang v^pf$ satisfies along a characteristic
\[
y'\le(1-\eta)\bar{\mathfrak n}\nu_f-\nu_fy+C_p\bar{\mathfrak n}h,\qquad h=\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|f\dd w .
\]
So $y\le\mathfrak n(a)+(1-\eta)\bar{\mathfrak n}+C_p\bar{\mathfrak n}\int_Jh$. We use the two bounds for the flux with $b=v_1$ and $\mathcal V=\{\ang w\ge\eta\ang v\}$. By Fubini's theorem they hold for almost every $(x,v)$. For $|v|\ge R_0$ use the first bound, where $\mathsf m_F\le C(\eta)ER_0^{-2}$. For $|v|\le R_0$ use the second one with $\ell=|J|^{1/2}$. If first $R_0$ is large and then $\tau\le1$ and $\delta_1$ are small, then $C_p\int_Jh\le\frac\eta2$ in both cases, and $\bar{\mathfrak n}\le\frac2\eta\mathfrak n(a)$. So $\mathfrak n\le(2/\eta)^N\mathfrak n(0)$ on $[0,T]$, where $N$ is the number of the intervals.
\end{proof}
So for the data in Proposition~\ref{c:prop:exist} the number of collisions up to the time $T$ tends to infinity, but not faster than $\log T$.

\section{The linear profile}
\begin{proof}[Proof of Theorem~\ref{c:thm:haff}: existence]
A direct computation shows that $f$ satisfies \eqref{c:eq:Bl} if $G$ satisfies \eqref{c:eq:homo}. The mass $\varrho$ of $G$ is constant, the mean stays zero, and the energy does not increase. We understand \eqref{c:eq:homo} in the mild form, along the curves $\dot w_1=-w_1$, $\dot w_\perp=0$. Local existence is proved as for \eqref{c:eq:Bl}. The approximation $K$ with the delay $\epsilon$ satisfies along these curves
\[
\frac{\mathrm d}{\mathrm d\tau}K=K+Q^+(L,L)-\nu_LK,\qquad L(\tau,w)=K(\tau-\epsilon,e^\epsilon w_1,w_\perp)\quad(\tau\ge\epsilon),
\]
and $L(\tau,w)=G_0(e^\tau w_1,w_\perp)$ for $\tau<\epsilon$. The first term $K$ comes from the compression of the velocities. On a time interval of length $h$ it adds at most a factor $e^h$ to the norm $\norm\cdot_p$, and the weight $\ang w^p$ does not increase along the curves. In integrals over $w$ it is compensated by the Jacobian $e^{-h}$ of the map $w\mapsto(e^{-h}w_1,w_\perp)$. (In $L$ we leave out the factor $e^\epsilon$. So the delay does not increase the norm, and the error is as small as before.) For uniqueness let $g$ be the difference of two solutions. The expansion does not increase $\int\ang w^2|g|\dd w$, and the collision term is treated as in \cite[Lemma 5.3]{R1}. We have to bound $\mathfrak n(\tau)=\norm{G(\tau)}_p$. Along the curves $\dot w_1=-w_1$ the weight $\ang w^p$ does not increase. So by \eqref{c:eq:41} the function $y=\ang w^pG$ satisfies along such a curve
\[
y'\le y+(1-\eta)\mathfrak n\,\nu_G-\nu_Gy+C_p\mathfrak n\int_{\{\ang{w_*}\ge\eta\ang w\}}|w_{*1}-w_1|G(w_*)\dd w_* .
\]
The last integral is at most $C\int\ang{w_*}^2G(w_*)\dd w_*\le C_0$. Let $\bar{\mathfrak n}$ be the supremum of $\mathfrak n$ on $[a,a+h]$. Then $\bar{\mathfrak n}\le e^h\bigl(\max\{\mathfrak n(a),(1-\eta)\bar{\mathfrak n}\}+CC_0h\bar{\mathfrak n}\bigr)$. If $h$ is small, depending only on $\eta$ and $CC_0$, this gives $\bar{\mathfrak n}\le2\mathfrak n(a)$. So $\mathfrak n$ grows at most exponentially, and the solution exists for all $\tau$.
\end{proof}

In the rest of the section $M_k=\int|w|^kG\dd w$, $E=M_2$, $E_1=\int w_1^2G\dd w$ and $E_\perp=E-E_1$. The moments up to order five are bounded on bounded time intervals, because $p>8$. The constants $C,c>0$ depend on $G_0$. We write $u=w-w_*$ and $V=\frac12(w+w_*)$. The mean of $w_1'^2+w_{*1}'^2-w_1^2-w_{*1}^2$ over $\sigma$ is $\frac16|u|^2-\frac12u_1^2$. So
\begin{equation}\label{c:eq:EP}
E'=-2E_1,\qquad E_\perp'=-\mathcal P,\qquad\mathcal P=\frac1{12}\int|u|^3GG_*\dd w\dd w_*-\frac14\int|u|u_1^2GG_*\dd w\dd w_* .
\end{equation}
In particular $E$ does not increase.

\begin{proof}[Proof of Theorem~\ref{c:thm:haff}: upper bound for the energy]
\emph{Fourth moments.} We have $|w|^4+|w_*|^4=\frac12(|w|^2+|w_*|^2)^2+2(V\cdot u)^2$. After the collision the mean over $\sigma$ of the last term is $\frac23|V|^2|u|^2$. So the mean change of $|w|^4+|w_*|^4$ is
\[
\tfrac23|V|^2|u|^2-2(V\cdot u)^2\le-\tfrac13\bigl(|w|^4+|w_*|^4\bigr)+C\bigl(|w|^3|w_*|+|w||w_*|^3\bigr),
\]
because it is a polynomial of degree four with the value $-\frac13|w|^4$ for $w_*=0$. The expansion contributes $-4\int w_1^2|w|^2G\dd w\le0$ to $M_4'$. With $|w|-|w_*|\le|u|\le|w|+|w_*|$ this gives
\[
M_4'\le-\tfrac13\varrho M_5+C(M_1M_4+M_2M_3)\le-cM_4^{5/4}+C\bigl(E^{1/2}M_4+E^{3/2}M_4^{1/2}\bigr).
\]
Let $\tau_0\ge0$ and $s=E(\tau_0)^{1/2}$. For $\tau\ge\tau_0$ we have $E\le s^2$. As long as $M_4\ge C's^4$ with a large $C'$, the first term dominates, and $M_4'\le-\frac c2M_4^{5/4}$. Hence $M_4(\tau)\le C\max\{s^4,(\tau-\tau_0)^{-4}\}$. In particular
\begin{equation}\label{c:eq:M4}
M_4(\tau)\le Cs^4\qquad\text{for }\tau\ge\tau_0+\tfrac1s .
\end{equation}

\emph{The time in which $E$ falls to a quarter.} Let $\tau_*\ge\tau_0$ be any time with $E(\tau_*)\ge\frac14s^2$. We claim that $\tau_*-\tau_0\le\frac Cs$. For $\tau_*\le\tau_0+\frac1s$ this is clear. Let $\tau\in[\tau_0+\frac1s,\tau_*]$. By Jensen's inequality and $\int|u|^2GG_*=2\varrho E$ the first integral in $\mathcal P$ is at least $\varrho^2(2E/\varrho)^{3/2}\ge cs^3$. For $L\ge1$ we split the second one at
$|u|=Ls$. With \eqref{c:eq:M4}
\[
\int|u|u_1^2GG_*\dd w\dd w_*\le Ls\int u_1^2GG_*\dd w\dd w_*+\frac1{Ls}\int|u|^4GG_*\dd w\dd w_*\le2\varrho LsE_1+\frac{C}Ls^3 .
\]
Fix $L$ so large that $\mathcal P\ge cs^3-CsE_1$. By \eqref{c:eq:EP} the integral of $\mathcal P$ over $[\tau_0+\frac1s,\tau_*]$ is at most $s^2$, and the one of $E_1$ is at most $\frac12s^2$. So $cs^3(\tau_*-\tau_0-\frac1s)\le s^2+Cs^3$, which proves the claim, because $s\le E(0)^{1/2}\le C$.

\emph{Conclusion.} $E$ is continuous and does not increase, and by the claim it tends to zero. Let $\tau_k$ be the last time with $E(\tau_k)=4^{-k}E(0)$. The claim with $\tau_0$ replaced by $\tau_k$ gives $\tau_{k+1}-\tau_k\le C2^k$. So $\tau_k\le C2^k$, and $E(\tau)\le C(1+\tau)^{-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:thm:haff}: the other bounds]
\emph{Upper bounds.} We know $E(\tau)\le C(1+\tau)^{-2}$ and $M_4(\tau)\le C\max\{E(\tau_0)^2,(\tau-\tau_0)^{-4}\}$ for $\tau>\tau_0\ge0$. With $\tau_0=\tau/2$ for $\tau\ge1$ we get
\begin{equation}\label{c:eq:M4all}
M_4(\tau)\le C(1+\tau)^{-4},\qquad M_3\le(EM_4)^{1/2}\le C(1+\tau)^{-3}\qquad(\tau\ge0).
\end{equation}
By \eqref{c:eq:EP}, $E_1'=-2E_1+\mathcal P$, and $|u|^3\le4(|w|^3+|w_*|^3)$ gives $\mathcal P\le\varrho M_3$. So
\begin{equation}\label{c:eq:E1up}
E_1(\tau)\le e^{-2\tau}E_1(0)+C\int_0^\tau e^{-2(\tau-r)}(1+r)^{-3}\dd r\le C(1+\tau)^{-3} .
\end{equation}

\emph{Lower bound for $\mathcal T_\perp$.} Let $a(\tau)=\int|w_\perp|G\dd w$. The expansion does not change $a$, because $|w_\perp|$ does not depend on $w_1$. So
\[
a'=\frac12\int|u|\,GG_*\Bigl(\int\Delta\dd\sigma\Bigr)\dd w\dd w_*,\qquad\Delta=|w_\perp'|+|w_{*\perp}'|-|w_\perp|-|w_{*\perp}| .
\]
For every $\sigma$
\begin{equation}\label{c:eq:Delta}
\Delta\ge-2\min\{|w_\perp|,|w_{*\perp}|\} .
\end{equation}
Indeed, let $|w_{*\perp}|\le|w_\perp|$. Since the momentum is conserved, $|w_\perp'|+|w_{*\perp}'|\ge|w_\perp'+w_{*\perp}'|=|w_\perp+w_{*\perp}|\ge|w_\perp|-|w_{*\perp}|$.

Now $|u|\le|w_\perp|+|w_{*\perp}|+|w_1|+|w_{*1}|$, and therefore
\[
|u|\min\{|w_\perp|,|w_{*\perp}|\}\le2|w_\perp||w_{*\perp}|+|w_1||w_{*\perp}|+|w_{*1}||w_\perp| .
\]
Let $a_1=\int|w_1|G\dd w\le(\varrho E_1)^{1/2}$. By \eqref{c:eq:E1up}, $\int_0^\infty a_1\dd\tau\le C$. We get $a'\ge-Ca^2-Ca_1a$. The function $b(\tau)=a(\tau)\exp(C\int_0^\tau a_1)$ satisfies $b'\ge-Cb^2$, and $b(0)=a(0)>0$. So $b\ge c(1+\tau)^{-1}$, and $a\ge c(1+\tau)^{-1}$. Finally $2\varrho\mathcal T_\perp=E_\perp\ge a^2/\varrho$.

\emph{Lower bound for $\mathcal T_1$.} By the last step and \eqref{c:eq:M4all}, $E\ge c(1+\tau)^{-2}$ and $M_4\le C(1+\tau)^{-4}$. As in the proof of the upper bound, with $s=(1+\tau)^{-1}$ and a large constant $L$,
\[
\mathcal P\ge c\,s^3-CLs\,E_1-\frac CLs^3\ge c\,(1+\tau)^{-3}-CE_1 .
\]
So $E_1'\ge-CE_1+c(1+\tau)^{-3}$, and this gives $E_1\ge c(1+\tau)^{-3}$ for $\tau\ge1$.

\emph{Number of collisions.} We have $\int|u|^2GG_*=2\varrho E$, and $\int|u|^4GG_*\le C(1+\tau)^{-4}$ by \eqref{c:eq:M4all}. By H\"older's inequality
\[
c(1+\tau)^{-1}\le\Bigl(\int|u|^2GG_*\Bigr)^{3/2}\Bigl(\int|u|^4GG_*\Bigr)^{-1/2}\le\int|u|GG_*\le\varrho\Bigl(\int|u|^2GG_*\Bigr)^{1/2}\le C(1+\tau)^{-1},
\]
where the integrals are over $w$ and $w_*$. Integrate over $0\le\tau\le\log t$.
\end{proof}

\begin{remark}\label{c:rem:tagged}
We follow a particle in the moving frame. It starts at a time $\tau_0$ with any distribution of velocities with a finite mean of $|w|$, for example $G(\tau_0)/\varrho$. Almost surely it does not fly freely forever. With the velocity $w$ it collides at the rate $\nu_G(w)=\int|w-w_*|G(w_*)\dd w_*$ per unit of $\tau$. Since $G$ has mean zero, $\nu_G(w)\ge\varrho|w|$, and the triangle inequality gives $\nu_G(w)\ge\int|w_*|G\dd w_*-\varrho|w|$. So $\nu_G(w)\ge\frac12\int|w_*|G\dd w_*\ge\frac12a(\tau)\ge c(1+\tau)^{-1}$ for all $w$. The integral of this rate over $\tau$ diverges along every free path. So the probability that it has no collision after a given time is zero. On bounded time intervals it has only finitely many collisions. Indeed, $|w'|\le|w|+|w_*|$, so collisions raise the mean of $|w|$ at most at the rate $\int|w-w_*||w_*|G(w_*)\dd w_*\le M_1|w|+M_2$, and the expansion does not raise it. Stop the particle after its $n$-th collision. The mean of $|w|$ is then finite, by induction on $n$: if the particle collides with the velocity $w$, then the mean of $|w'|$ is at most $|w|+(M_1|w|+M_2)/\nu_G(w)$, and $\nu_G$ is bounded from below on bounded time intervals. By Gronwall's inequality the mean of $|w|$ is bounded on bounded time intervals, uniformly in $n$, and so is the mean of the rate $\nu_G(w)\le\varrho|w|+M_1$. For $n\to\infty$ we see that the mean number of collisions is finite. If the distribution at $\tau=0$ is $G_0/\varrho$, then as in Remark~\ref{c:rem:cloudtagged} the one at the time $\tau$ is $G(\tau)/\varrho$, and the mean number of collisions up to $\tau=\log t$ is $\mathcal N(t)$.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{AC} L. Arkeryd and C. Cercignani, \emph{A global existence theorem for the initial-boundary value problem for the Boltzmann equation when the boundaries are not isothermal}, Arch. Rational Mech. Anal. \textbf{125} (1993), 271--287.
\end{thebibliography}
\end{document}